\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  10pt,
  a4paper,
]{article}
\usepackage{xcolor}
\usepackage[margin=22mm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{mathrsfs}
\usepackage{graphicx}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} % provide euro and other symbols
\else % if luatex or xetex
  \usepackage{unicode-math} % this also loads fontspec
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{% use microtype if available
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} % disable protrusion for tt fonts
}{}
\makeatletter
\@ifundefined{KOMAClassName}{% if non-KOMA class
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{% else
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{% if KOMA class
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{longtable,booktabs,array}
\usepackage{calc} % for calculating minipage widths
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\usepackage{microtype}
\usepackage{fvextra}
\usepackage{seqsplit}
\DefineVerbatimEnvironment{Highlighting}{Verbatim}{breaklines,breakanywhere,commandchars=\\\{\}}
\DefineVerbatimEnvironment{verbatim}{Verbatim}{breaklines,breakanywhere}
\allowdisplaybreaks[2]
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\makeatletter
\@ifundefined{xmpquote}{}{}
\makeatother
\hypersetup{
  pdfauthor={Idris Ali Shaik},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={Blue},
  pdfcreator={LaTeX via pandoc}}

\author{Idris Ali Shaik}
\date{}

\hypersetup{pdftitle={Positive density of Collatz convergence at every rate above 3/log(4/3)},pdfsubject={Revised source draft, 1 October 2026}}
\begin{document}
\section{\texorpdfstring{Positive density of Collatz convergence at
every rate above
\(3/\log(4/3)\)}{Positive density of Collatz convergence at every rate above 3/\textbackslash log(4/3)}}\label{positive-density-of-collatz-convergence-at-every-rate-above-3log43}

Idris Ali Shaik\\
Independent researcher (unaffiliated)\\
\href{mailto:shaikidris@apache.org}{\nolinkurl{shaikidris@apache.org}}\\
\href{https://orcid.org/0009-0009-9699-9712}{ORCID:
0009-0009-9699-9712}\\
Revised source draft, 1 October 2026\\
Based on \href{https://doi.org/10.5281/zenodo.22871622}{published
version 1.0.0, 21 September 2026}\\
© 2026 Idris Ali Shaik. Licensed under CC BY 4.0.

\subsection{Abstract}\label{abstract}

We prove that a positive proportion of positive integers reach \(1\)
within \(c\log x\) ordinary Collatz steps for every fixed
\(c>3/\log(4/3)\), with one positive lower natural-density bound
independent of \(c\). For each fixed positive target not divisible by
three, the same range of times holds with a target-dependent bound,
irrespective of its subsequent orbit. Targets divisible by three have
predecessor basins of natural density zero. Diagonalization gives one
positive-density set with a vanishing excess above the limiting time
coefficient.

The proof extends weighted inverse trajectories from a fixed finite
family of roots and preserves positive weighted mass at every
sufficiently large scale. We derive an explicit Fourier-decay estimate,
at frequencies not divisible by three, for an auxiliary distribution on
residue classes. Its proof uses paired geometric valuations and their
exact binomial first-passage law. At order \(6409\), the coefficient
\(C\) satisfies \(\log_2\log_2\log_2 C<176\), compared with \(>2^{172}\)
for the explicit coefficient in Mazur's work. Fractional-moment
certificates, residue-capacity bounds, and an enlarged family of roots
give explicit density estimates after harmonic and dyadic counting.
Further refinements locate surviving mass within the root family, retain
conditional residue information, and recover additional distinct sources
with a bounded extra step cost.

The primitive-decay theorem and the main qualitative density conclusions
are formalized in Lean 4. The coefficient-size comparison and the
complete optimized density bounds remain paper proofs.

\textbf{Keywords:} Collatz problem; hitting times; lower natural
density; inverse trajectories; Fourier decay; formal verification.

\textbf{2020 Mathematics Subject Classification:} 11B83, 37P99.

\subsection{Introduction and main
results}\label{introduction-and-main-results}

\subsubsection{Ordinary hitting times and lower
density}\label{ordinary-hitting-times-and-lower-density}

Write \(\mathbb N=\{1,2,3,\ldots\}\). The ordinary Collatz map is \[
 \operatorname{Col}(x)=
 \begin{cases}
  x/2,&x\text{ even},\\
  3x+1,&x\text{ odd}.
 \end{cases}
\] The Collatz conjecture asserts that every positive integer eventually
reaches \(1\). Throughout this paper, convergence means reaching \(1\),
and each application of \(\operatorname{Col}\) counts as one step.

For a positive target \(y\), let \(\tau_y(x)\) be the least nonnegative
integer \(j\) such that \(\operatorname{Col}^j(x)=y\), with
\(\tau_y(x)=\infty\) when there is no such \(j\). All unmarked
logarithms are natural, and \(\log_2\) denotes base two. Put \[
 c_0=\frac3{\log(4/3)},\qquad
 \mathcal G_c(y)=\{x\ge1:\tau_y(x)\le c\log x\},\qquad
 \mathcal G_c=\mathcal G_c(1).
\] The notation \[
 \mathcal G=\{x\ge1:\tau_1(x)\le(10431/1000)\log x\}
\] is used for the fixed numerical specialization. For
\(S\subseteq\mathbb N\), its lower natural density is \[
 \underline d(S)=\liminf_{X\to\infty}\frac{\#(S\cap[1,X])}{X}.
\] Our results count both even and odd integers and give lower bounds at
every sufficiently large cutoff. A positive lower natural density is
weaker than density one and does not assert that the natural density
exists. For a starting integer greater than one, reaching one also
witnesses descent; our conclusions control the time to reach one, rather
than only a drop below the starting value.

\subsubsection{Main results}\label{main-results}

\textbf{Theorem I.1 (positive density at every rate above \(c_0\)).}
There is an explicitly computable constant \(c_*>0\) such that, for
every real \(c>c_0\), \[
 \liminf_{Y\to\infty}\frac1Y
 \#\{x\in\mathbb N:x\le Y,\ \tau_1(x)\le c\log x\}
 \ge c_*>0.                                           \tag{I.main}
\]

The constant \(c_*\) is independent of \(c\). For each fixed \(c>c_0\)
and \(0<d<c_*\), the proportion is at least \(d\) at every sufficiently
large cutoff; that cutoff may depend on \(c\) and \(d\). The finite
certificates and effective finite-search approximation defining \(c_*\)
are given in (D.densityrecipe).

The ratio \(c_0\approx10.42817849\) arises from geometric valuations
with \(\Pr(K=k)=2^{-k}\), \(k\ge1\). One accelerated odd step has mean
ordinary cost \(1+\mathbb EK=3\) and mean logarithmic contraction
\(\mathbb EK\log2-\log3=\log(4/3)\). Related stochastic stopping-time
models are surveyed in {[}5{]}. The exact stopped means (S.means) and
the weighted inverse construction connect this ratio to the counting
theorem. The \hyperref[endpoint_scope]{endpoint discussion} describes
the role of the strict inequality \(c>c_0\).

\textbf{Theorem I.2 (every fixed target coprime to three).} For every
positive integer \(y\) with \(3\nmid y\), there is an effectively
defined \(d_y>0\) such that \[
 \forall c>c_0:\qquad
 \underline d(\mathcal G_c(y))\ge d_y.                 \tag{I.targets}
\] The estimate applies irrespective of the orbit after the target is
reached. Its constant is fixed before \(c\). The
\hyperref[fixed_targets]{fixed-target construction} gives the root-score
recipe and its one-period refinement (D.oneperiodscore). The restriction
on \(y\) is exact: when \(3\mid y\), its predecessor basin is
\(\{2^j y:j\ge0\}\), which has natural density zero. Disjoint
predecessor basins also preclude a positive constant uniform over all
admissible targets.

An elementary maximum estimate gives the common-clock result without the
large finite moment tables: \[
 \forall c>c_0:\qquad
 \underline d(\mathcal G_c)\ge d_{\rm qual}>0.        \tag{I.qualitative}
\] Both the root score and the coarse residue level in
(D.elementarydensity) are chosen before \(c\). The qualitative argument
can also use Tao's reference-law mixing estimates {[}1{]}. The common
density has the diagonal consequence (D.vanishingclock): there is one
positive-density set on which \(\tau_1(x)\le(c_0+\eta(x))\log x\) for a
nonincreasing \(\eta(x)\to0\).

Section 12 strengthens the quantitative construction while leaving the
clock threshold and qualitative scope unchanged. It replaces a
worst-case allocation of surviving mass by a bound on its location in
the root list, improves the conditional moment input, and counts
additional distinct inverse sources. For every eligible seed stage
\(n\), it supplies the explicit bound
\(\mathcal C_{\rm rev}(W_{\rm pre}(n))\) in (P.density). The final
fresh-source step alone improves its preceding complete formula by at
least \(4727/4704\); that factor is not the total improvement. Both an
exact product-profile alternative and the conditional-moment formula are
retained. These additions are paper proofs, outside the eighteen
selected statements in the current Lean package.

\subsubsection{Root scores and explicit density
bounds}\label{root-scores-and-explicit-density-bounds}

The construction begins with a finite family of odd \emph{roots} with
specified paths to the target. A reference distribution modulo powers of
three assigns a marker to each inverse trajectory. A \emph{root score}
\(W>0\) is a guaranteed sum of persistent marked weights, each divided
by its root. Sections 7--8 construct the baseline rational score
\(W_*\in(0,2^{-4096}]\).

There are four density estimates for a given score. The formula
\(c_{\rm MV}(W)\) uses maximum and centered second-moment bounds;
\(c_{\rm FM}(W)\) adds a direct \(3/2\)-moment with twelve-step
propagation; \(c_{{\rm FM},16}(W)\) also uses sixteen-step propagation;
and \(c_{\rm comp}(W)\) uses complementary residue capacity. Section 10
defines these functions by optimization over the coarse residue level,
with a common mixing envelope and counting conversion.

For every \(0<W\le2^{-4096}\), writing \(a=\log_2(1/W)\), we prove \[
 \frac{c_{\rm FM}(W)}{c_{\rm MV}(W)}
 >
 2^{\,2^{(a-9)/95}/1000-2a-31}>2.                     \tag{I.gain}
\] At the same score, (Q.sixteengain) gives
\(c_{\rm comp}(W)>c_{{\rm FM},16}(W)>(1369/625)c_{\rm FM}(W)\). These
comparisons concern the complete optimized lower-bound formulas. Their
absolute size is estimated in Section 11.

\textbf{Quantitative refinement of the root pool.} The
residue-completion construction in \hyperref[appendix_roots]{Appendix C}
supplies a score
\(W_{\mathcal F}^{\rm joint}=W_{\mathcal F}^{\rm joint}(q_N,P)\), where
\(q_N\) and \(P\) are the startup level and residual mass from
(R.residual)--(R.score). It satisfies \[
 W_{\mathcal F}^{\rm joint}>\mathfrak A_bW_*,
 \qquad
 \mathfrak A_b=2.9273409933\ldots\times10^{275},
 \qquad b=2^{25}.                                    \tag{I.rootgain}
\] For comparisons within the twelve-step formula, define \[
 \begin{aligned}
 c_*&:=c_{\rm FM}(W_*),\\
 c_{\rm amp}&:=c_{\rm FM}(\mathfrak A_bW_*),\\
 c_{\rm joint}&:=c_{\rm FM}(W_{\mathcal F}^{\rm joint}).
 \end{aligned}
                                                        \tag{I.constants}
\] The combined density bound is \[
 \begin{aligned}
 \underline d(\mathcal G_c)&\ge c_{\rm comp}(W_{\mathcal F}^{\rm joint})\\
                         &>c_{\rm joint}>c_{\rm amp}>c_*>0
                           \qquad(c>c_0).
 \end{aligned}                                        \tag{I.rootdensity}
\] The first comparison follows from (Q.sixteengain), and the remaining
ones from (Q.cubicscore) and (C.domainguard). All constants are
independent of \(c\). The root construction redistributes valuations
along fixed trajectories and subtracts their sum from the incoming
inverse step. This preserves the total ordinary clock for each seed and
index. Backward residue completion and prefix-height estimates produce
residue-complete nonrecurrent root blocks.

\subsubsection{The counting mechanism}\label{the-counting-mechanism}

Exact affine formulas identify the valuation words that give positive
integer trajectories. After normalization by the roots and
identification of repeated representations, the aggregate weight of a
source \(x\) is at most \(1/x\). Thus source weight \(u\) in
\([X,\Lambda X)\) already requires at least \(uX\) distinct integers.
Harmonic allocation and counting their disjoint dyadic towers give the
sharper conversion used in Section 10.

The analytic step bounds primitive Fourier coefficients of the reference
law. Appendix E derives an explicit coefficient using the original pair
process, its binomial first-passage law, and separated phase triangles.
Section 6 converts this estimate into all-level mixing with exponent
\(2314/25\) and coefficient \(C_6=2C_{\rm primitive}20^{6409}+2\). This
controls the total variation of the root marks and the error in passing
to a fixed coarse level.

Splitting a reference word gives a mixture of affine permutations.
Jensen's inequality therefore bounds a moment at a combined level by the
product of the moments at the two component levels, for every real order
\(p\ge1\). The finite direct \(3/2\)-moment certificates extend to all
levels through this product inequality. Hölder's inequality, applied to
both occupied and complementary residue capacity, converts marked mass
into source mass.

For example, the second-moment bound \(M_2(12)\le6.803\) and mean one
give \(M_{3/2}(12)\le\sqrt{6.803}\approx2.608256\), whereas direct
calculation gives \(M_{3/2}(12)\le2.113605\). The counting denominators
from the second-moment block at sixteen and fractional block at twelve
have rates \[
 8.685^{1/16}\approx1.14465106,\qquad
 2.113605^{1/6}\approx1.13284538.
\] The slower growth of the latter compensates for its extra power of
the residual marked mass, as (I.gain) shows. The direct depth-sixteen
fractional certificate further reduces its denominator rate to
\(1.10650942918\ldots\).

The seed words have exact depth \(b_j\) and total valuation in
\([2b_j-\lceil b_j^{3/5}\rceil,2b_j+\lceil b_j^{3/5}\rceil]\). Their
reference survival is at least \(24/25\). A summable variation bound
then supplies a fixed positive root score. Varying the continuation and
terminal parameters gives every fixed \(c>c_0\) with this same score;
\(10431/1000=10.431\) is one numerical specialization.

\subsubsection{Relation to previous
work}\label{relation-to-previous-work}

Classical stopping-time and density results include the work of Terras
{[}9{]}, Everett {[}10{]}, and Korec {[}11{]}. These concern descent
along an orbit, whereas reaching a prescribed fixed target is the
stronger event considered here. Lagarias {[}12{]} surveys the problem
and its generalizations; Inselmann {[}13{]} studies approximation of the
map and average total stopping time. These provide context for the
distinction between a descent witness, a hitting-time bound, and a
counting theorem for convergence.

Krasikov and Lagarias {[}6{]} use difference inequalities and a
computer-assisted argument to obtain at least \(X^{0.84}\) predecessors
below \(X\) for each fixed positive target coprime to three, once \(X\)
is sufficiently large. Tao {[}1{]} proves that the minimum of a Collatz
orbit is below any prescribed function tending to infinity for almost
all starting integers in logarithmic density. His proof develops the
reference-law and Fourier methods used here.

Mazur {[}3{]} obtains convergence to \(1\) within \((523/50)\log x\)
ordinary steps on a set of positive lower natural density, with an
explicit finite cutoff. We build on his weighted inverse-trajectory and
terminal-counting framework. The analytic and trajectory estimates used
in our density proof are derived in this paper, including the primitive
Fourier bound in Appendix E. The pairing and separated-triangle method
follows Tao {[}1, Section 7{]} and its explicit development in {[}3{]};
our first-passage calculation works directly with the original pair
process and supplies the coefficient used throughout.

The main clock result gives one density constant for every fixed
\(c>3/\log(4/3)\). The moment estimates, complementary capacity, and
root completion provide its quantitative refinements. Section 11
compares their formulas with the bound in {[}3{]}, including its
distinct finite-cutoff recipe. Appendix A compares the two seed
constructions at a common analytic coefficient.

Mazur {[}4{]} also proves positive lower natural density of predecessors
for each fixed positive target coprime to three. Theorem I.2 supplies
ordinary hitting times throughout \(c>c_0\), with one effective
target-dependent constant. Its root construction applies independently
of the orbit after the target is reached.

The author's earlier preprints treat two related descent questions. The
polylogarithmic-descent paper {[}7{]} gives natural-density-one
conclusions with a common landing for the shortcut and ordinary orbits,
logarithmic passage times, and control of the preceding trajectories.
The endpoint-transport paper {[}8{]} proves an exceptional-set pullback
estimate and applies it to stretched-logarithmic descent. Their target
scales still grow with the starting value, so those results do not by
themselves imply convergence to one. Here the target is fixed and the
conclusion is positive lower natural density, rather than density one.
The earlier papers are comparisons, not inputs to the proof below.

\subsubsection{Terminology and recurring
notation}\label{notation_overview}

A \emph{source} is a starting integer being counted, a \emph{target} is
the integer to be reached, and a \emph{root} is a selected odd
intermediate integer with a specified finite path to that target. A
\emph{valuation word} records the positive numbers of halvings between
successive odd states. The finite initial word families form the
\emph{seed}. A \emph{graft} is the finite transition to the stopped
blocks used to continue the inverse trajectories.

A \emph{persistent mark} is a lower bound valid at every later stage.
Its weighted sum, rather than each individual mark, is positive. A
\emph{residue-complete block} has one root in every unit residue class
at the chosen modulus; \emph{unit} means coprime to three. A root family
is \emph{nonrecurrent} when no positive accelerated iterate of a member
belongs to the family, including the same member.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Notation
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Meaning
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\operatorname{Col},\tau_y(x)\) & Ordinary Collatz map and first
hitting time; an odd step and every halving are counted separately. \\
\(c,c_0\) & Ordinary-step coefficient and the ratio \(3/\log(4/3)\). \\
\(c_*,c_{\rm amp},c_{\rm joint}\) & Density constants in
(I.constants). \\
\(G_q,\mathcal U_q\) & All residues and unit residues modulo \(3^q\). \\
\(f_q,\rho_q,H_q\) & Mean-one reference density, its rescaling
\((2/3)f_q\), and the reference fan. \\
\(W,W_*\) & A root score and the baseline score. \\
\(W_{\rm pre}(n),\mathcal C_{\rm rev}\) & Prefix-based root score and
retained quantitative alternatives in Section 12. \\
\(c_{\rm MV},c_{\rm FM},c_{{\rm FM},16},c_{\rm comp}\) &
Maximum/variance, twelve-step fractional, sixteen-step fractional, and
complementary-capacity density formulas. \\
\(m,k(X)\) & Fixed coarse residue level and finer level growing with the
cutoff. \\
\end{longtable}
}

Symbols confined to a construction have local meanings. The schedule
coefficient \(L\) in Sections 3--5 is distinct from \(L=2\log2\) in
counting; the seed sizes \(b_j\) are distinct from the growing terminal
size \(b\); and the accelerated map \(U\) in Section 1 is distinct from
the source mass \(U\) in Section 10. Local notation tables accompany the
terminal and counting arguments.

\subsubsection{Proof architecture and order of
choices}\label{proof_architecture}

The argument passes from analytic mixing to persistent root scores, then
to integer source families and density: \[
 \begin{array}{c}
 \text{Primitive Fourier decay (Appendix E)}\\
 \downarrow\\
 \text{Reference mixing and a fixed persistent root score}\\
 \downarrow\\
 \text{Source families at every large scale, for each }c>c_0\\
 \swarrow\qquad\searrow\\
 \text{Elementary maximum bound}\qquad\text{Direct moment bounds}\\
 \searrow\qquad\swarrow\\
 \text{Harmonic and dyadic counting}\\
 \downarrow\\
 \text{Positive lower natural density}.
 \end{array}
\] The \hyperref[quantitative_reduction]{quantitative reduction} states
the source-family theorem and counting estimates first. Sections 1--2
establish the exact word identities and transfer bounds. Sections 3--5
construct all-scale sources from mixing and persistent-root estimates,
proved in Sections 6--8. Sections 9--10 give the moment and counting
arguments, and Section 11 compares their explicit bounds. Section 12
then revisits the seed, root allocation, terminal shell and counting
stages in that order, keeping all costs needed by the final density
consumer. The forward references from the construction are thus
discharged before its final application.

The principal dependencies are summarized below. Equations retain their
mnemonic labels; theorem numbers follow the section numbers, with I and
R for the introduction and the preliminary reduction.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Conclusion
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Inputs used
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Proof location
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Primitive decay & Exact pair law, first passage, phase geometry &
Appendix E \\
Reference mixing & Primitive decay and finite Fourier decomposition &
Section 6 \\
Persistent positive root score & Mixing, seed survival, finite root
period & Sections 7--8 \\
Sources at every large scale & Exact word laws, persistent score, finite
graft & Sections 1--5 \\
Common-clock convergence and fixed-target hitting & Source families,
capacity bounds, harmonic and dyadic counting & Section 10 \\
Quantitative improvements & Direct moment certificates, coefficient
comparison, larger root scores & Sections 9--11; Appendices B--C \\
Profile and entropy consequences & Affine mixtures, projectivity,
summable mixing & Appendix D \\
Revised quantitative family & Coupled seed and root prefixes;
radius-four sources; conditional moments, joint allocation and fresh
inverse sources & Section 12 \\
\end{longtable}
}

Appendix A compares fixed-depth and first-crossing seeds. Appendix B
proves monotonicity in the analytic coefficient.
\hyperref[appendix_roots]{Appendix C} establishes the root refinement;
\hyperref[appendix_reference_consequences]{Appendix D} develops
concentration-profile and entropy consequences.
\hyperref[appendix_primitive_local]{Appendix E} contains the
primitive-decay proof required for the explicit theorem.

The analytic coefficient, seed, finite root pool, and moment
certificates are fixed first. The root score and mixing envelope
determine the coarse counting level, independently of the clock. Next
choose \(c>c_0\), its positive terminal parameter, an error tolerance,
and a finite graft. The counting cutoff then tends to infinity. The root
pool and graft remain fixed while the terminal trajectories and their
precision grow. The final counting argument uses finitely many disjoint
intervals before taking its remaining limits.

\subsection{From source families to
density}\label{quantitative_reduction}

This section isolates the estimates used in counting. The intervening
construction will supply the source families in the theorem below; its
proof can be read after the quantitative purpose of those families is
clear.

\subsubsection{The reference distribution and source-family
theorem}\label{the-reference-distribution-and-source-family-theorem}

For an integer \(m\ge0\), let \(G_m=\mathbb Z/3^m\mathbb Z\), and write
\(\langle h\rangle_m=3^{-m}\sum_{r\in G_m}h(r)\). Take independent
positive integers \(K_i\) with \(\Pr(K_i=a)=2^{-a}\), and put
\(S_i=K_1+\cdots+K_i\). The reference law \(\mu_m\) is the distribution
of \(\sum_{i=1}^m3^{i-1}2^{-S_i}\) in \(G_m\), where powers of two are
inverted modulo \(3^m\). Its density relative to the uniform measure is
\(f_m(r)=3^m\mu_m(r)\), and \(\rho_m=(2/3)f_m\). The empty sum gives
\(f_0=1\). Section 2 relates this reference law to weighted integer
trajectories by exact affine transfer identities.

The weighted sum needed after reducing terminal trajectories is \[
 F_j(x)=4^jx+(4^j-1)/3,\qquad
 H_m(x)=\sum_{j\ge0}4^{-j}\rho_m(F_j(x)).
\] We call this sum the reference fan. Each \(F_j\) permutes \(G_m\), so
\(\langle H_m\rangle_m=8/9=:\mu\). The
\hyperref[chapter09]{reference-moment section} proves its exact relation
to \(f_{m+1}\) and its moment estimates.

\textbf{Theorem R.1 (all-scale source families).} The root construction
supplies a fixed rational score \(W_*>0\). For every fixed \(c>c_0\),
every \(\eta>0\) and every fixed \(\Lambda>16\), a single finite
extension of the construction works at all sufficiently large real
\(X\). It gives a finite odd-source set
\(S_X\subseteq\mathcal G_c\cap[X,R_XX)\), weights \(0\le a_x\le1/x\),
and an integer \(k(X)\), such that \[
 W_*-\eta\le\sum_{x\in S_X}a_xH_{k(X)}(x),\qquad
 R_X<\Lambda,\quad R_X\longrightarrow16,\quad
 k(X)\longrightarrow\infty,\quad 3^{k(X)}/X\longrightarrow0.
                                                        \tag{I.sources}
\] The roots and score are independent of \(c,\eta,\Lambda,X\).

This is (N.everyclock), with the actual radius supplied by (N.selector)
and (N.scales); (R.graftinput) proves its root and mixing premises. The
score is defined by the finite recipe (R.score).

\subsubsection{General moments give lower bounds for physical source
mass}\label{general-moments-give-lower-bounds-for-physical-source-mass}

Fix a coarse level \(m\ge2\). Let \(\epsilon_m\) be the mixing-error
envelope (M.envelope), with its explicitly specified positive integer
coefficient \(C_6\). In particular, for every \(n\ge m\), \[
 \langle|f_n-f_m\circ\pi_{n,m}|\rangle_n\le\epsilon_m
 \le C_6m^{-2314/25},
\] where \(\pi_{n,m}\) is reduction from \(G_n\) to \(G_m\). Put
\(L=2\log2\), \(\kappa=(8/9)L\), and \(p_m=(W-\kappa\epsilon_m)_+\),
where \(t_+=\max\{t,0\}\) and \(W\) is a score for which the
source-family conclusion holds.

For \(s>1\), suppose \(B_{s,m}\ge\langle H_m^s\rangle_m\). The total
source mass \(U=\sum_xa_x\) then has the limiting lower bound \[
 v_{s,m}(W)=
 \frac{p_m^{s/(s-1)}}{(LB_{s,m})^{1/(s-1)}}.          \tag{I.generalp}
\] More precisely, every strict smaller nonnegative mass is available at
every sufficiently large scale, after fixing the error allowance.

Here is the key inequality. With \(Q=3^m\), the actual residue masses
\(w_r=\sum_{x\equiv r\ (Q)}a_x\) obey \[
 w_r\le\frac{T_X}{Q},\qquad
 T_X=\frac QX+\frac12\log R_X\longrightarrow L.
\] Indeed, odd representatives in a residue class have spacing \(2Q\).
Weighted Hölder therefore gives \[
 \sum_rw_rH_m(r)
 \le U^{1-1/s}\left(\sum_rw_rH_m(r)^s\right)^{1/s}
 \le U^{1-1/s}(T_XB_{s,m})^{1/s}.
\] The fine-to-coarse error tends to at most \(\kappa\epsilon_m\).
Taking limits with \(m,s\) fixed yields (I.generalp). The proof of
(D.generalp) below supplies the precise tolerance and all-scale
quantifiers. The finite-cutoff estimates use \(T_X\); their limiting
coefficient is \(L\).

Distinct odd sources have disjoint sets of multiples by powers of two,
and these multiples remain in \(\mathcal G_c\), since \(c\log2>1\).
Keeping their weights while counting gives the conversion \[
 \mathcal D(u)=\frac{32}{225}(e^{2u}-1),\qquad
 0\le u\le\tfrac12\log(3/2),\qquad
 \underline d(\mathcal G_c)\ge\mathcal D(u).            \tag{I.conversion}
\] Here \(u\) must be available in every sufficiently late interval of
every fixed ratio greater than sixteen. The proof is (D.radial). For the
constructed range \(0<W\le27/2^{27}\), all mass bounds used here lie
within this domain.

At \(s=3/2\), the direct certificate gives \(B_{3/2,m}=\mathcal B_m\),
where \(\mathcal B_m^2\le5(57/50)^m\), and (I.generalp) is
\(p_m^3/(L^2\mathcal B_m^2)\). The formula \(c_{\rm FM}(W)\) retains the
maximum of this branch and the maximum/variance branches, then optimizes
the coarse level using the same conversion \(\mathcal D\). Thus each of
the long construction's inputs has a specific role: the root score
supplies marked mass, mixing bounds the error in changing level, and
concentration bounds force enough actual source mass to be counted.

\textbf{Corollary R.2 (a simple rational density bound).} For a rational
source-family score \(0<W\le27/2^{27}\), define \[
 m_\circ=\max\left\{2,\left\lceil
             \left(\frac{5C_6}{2W}\right)^{25/2314}
                         \right\rceil\right\}.
\] Then \[
 \underline d(\mathcal G_c)\ge c_{\rm FM}(W)>
 \frac4{1125}W^3\left(\frac{57}{50}\right)^{-m_\circ}.
                                                        \tag{I.rational}
\] The choice gives \(p_{m_\circ}>W/2\); (D.explicit) proves the
remaining constants and the integer-power recipe for \(m_\circ\). This
convenient rational bound is weaker than the optimized formula. In
particular it applies to \(W=W_*\), giving an explicit lower bound
without first carrying out the full optimization.

\subsection{1. Exact valuation words and physical
trajectories}\label{chapter01}

We first relate a finite list of valuations to a congruence class of
trajectories and an exact affine formula. Reversing that formula
constructs predecessors of a known convergent integer. The resulting
weight bound, after histories with the same starting integer are
combined, will be the input to the final count.

For a prime \(p\) and a positive integer \(n\), write \(\nu_p(n)\) for
the largest integer \(a\ge0\) such that \(p^a\) divides \(n\).

Let \(U(x)=(3x+1)/2^{\nu_2(3x+1)}\) on positive odd integers. An
ordinary Collatz step sends odd \(x\) to \(3x+1\), and even \(x\) to
\(x/2\). One \(U\)-step of valuation \(k\) comprises \(k+1\) ordinary
steps.

\subsubsection{Exact local certificates}\label{exact-local-certificates}

For a word \(w=(k_1,\ldots,k_d)\) of positive integers, put \[
 S_j=\sum_{i\le j}k_i,\quad S_0=0,\qquad
 B_0=0,\quad B_j=3B_{j-1}+2^{S_{j-1}}.                  \tag{W.data}
\] A certificate \(\operatorname{WordCert}(r,E,w)\) consists of a
positive odd representative \(r\), an integer \(E\ge S_d+1\), and the
finite checks \(\nu_2(3U^{j-1}(r)+1)=k_j\) for \(1\le j\le d\). An empty
word is allowed, with \(E\ge1\).

Here a \emph{source} is the starting integer of the forward trajectory,
and its \emph{endpoint} is the value reached after the word. The
congruence condition \(x\equiv r\pmod{2^E}\) is called a
\emph{cylinder}. Specifying a value to \(e\) bits of precision means
fixing its residue modulo \(2^e\).

\textbf{Theorem 1.1 (word invariance, affine endpoint, and precision).}
Every positive \(x\equiv r\pmod{2^E}\) has exactly the certified word
and satisfies \[
 U^j(x)=\frac{3^jx+B_j}{2^{S_j}}\quad(0\le j\le d).      \tag{W.affine}
\] For \(x=r+2^Eh>0\), \[
 U^d(x)=U^d(r)+3^d2^{E-S_d}h.                           \tag{W.output}
\] The guaranteed output precision is \(E-S_d\) bits, and cannot
uniformly be increased by one bit on this entire cylinder. If
\(2^{S_d}>3^d\), descent holds for every such source with
\(x>B_d/(2^{S_d}-3^d)\). The word takes exactly \(S_d+d\) ordinary
steps.

\emph{Proof.} Suppose the two trajectories agree in valuations through
step \(j-1\). Their next pre-division numerators differ by
\(3^j(x-r)/2^{S_{j-1}}\), divisible by \(2^{E-S_{j-1}}\). Since
\(E-S_{j-1}\ge k_j+1\), this does not change the known valuation
\(k_j\). Division gives the next affine formula and difference,
completing induction. The coefficient of \(h\) in (W.output) has exact
valuation \(E-S_d\), since \(3^d\) is odd. Two consecutive sufficiently
large nonnegative \(h\)'s give positive sources and endpoints differing
by that valuation, so no stronger uniform precision is possible. Descent
is exactly \((2^{S_d}-3^d)x>B_d\). Summing \(k_j+1\) gives the clock.
\(\square\)

\textbf{Lemma 1.2 (one source cylinder per word).} Every positive
valuation word is realized by exactly one odd residue class modulo
\(2^{S_d+1}\). That cylinder has Haar probability \(2^{-S_d}\) among odd
2-adic integers.

In finite terms, exactly one of the \(2^{S_d}\) odd residue classes
modulo \(2^{S_d+1}\) realizes the word. Haar probability assigns equal
mass to these classes.

\emph{Proof.} The empty word is the odd class modulo two. Suppose a
prefix of total valuation \(S\) has its unique class modulo \(2^{S+1}\).
By (W.output), refining it modulo \(2^{S+k+1}\) makes its current
endpoint run bijectively over odd residues modulo \(2^{k+1}\), because
the variable coefficient is twice a unit. Exactly one residue obeys
\(3y+1\equiv2^k\pmod{2^{k+1}}\), the condition for valuation \(k\). That
residue is odd, and the selected source class has positive
representatives. Induction proves existence and uniqueness. The product
of the successive Haar fractions \(2^{-k}\) is \(2^{-S_d}\). The later
counting argument uses the actual weights of integer sources.
\(\square\)

\subsubsection{Orientation and affine
composition}\label{orientation-and-affine-composition}

An inverse word \((k_1,\ldots,k_d)\) attached to an odd root \(M\) means
\[
 x_0=M,\qquad x_i=(2^{k_i}x_{i-1}-1)/3.                 \tag{W.inverse}
\] It is physically realized when every \(x_i\) is positive, odd, and
integral. We use \emph{physical} only to distinguish these actual
integer trajectories from the auxiliary residue-class calculations
introduced later. Then \(U(x_i)=x_{i-1}\), and the chronological forward
word from \(x_d\) is \((k_d,\ldots,k_1)\), not the displayed inverse
order. Direct substitution gives \[
 M=3^d2^{-S_d}x_d+C_w,\qquad
 C_w=\sum_{i=1}^d3^{i-1}2^{-S_i}.                       \tag{W.offset}
\] The totals \(S_d,d\) and the clock \(S_d+d\) are reversal invariant;
prefix tests and additive offset formulas are not.

\emph{Proof.} Solve the next inverse step as
\(x_{i-1}=3\,2^{-k_i}x_i+2^{-k_i}\). Substitution into
\(M=3^{i-1}2^{-S_{i-1}}x_{i-1}+C_{i-1}\) adds \(3^{i-1}2^{-S_i}\) to the
offset and gives the next slope. Induction proves (W.offset). Oddness of
\(x_{i-1}\) in \(3x_i+1=2^{k_i}x_{i-1}\) proves the valuation is exactly
\(k_i\). \(\square\)

If \(M=\omega_1y+C_1\) and \(y=\omega_2x+C_2\), then \[
 M=\omega_1\omega_2x+C_1+\omega_1C_2.                  \tag{W.compose}
\] This composition formula will be used when new inverse blocks are
attached to a finite history. It retains the order of the blocks and
their offsets.

\subsubsection{Convergent roots and uniqueness of source
weights}\label{convergent-roots-and-uniqueness-of-source-weights}

The \emph{pre-1 odd basin} of a root consists of the odd integers whose
forward trajectory visits that root before reaching one. A family of
words is \emph{prefix-free} if no selected word is a proper initial
segment of another. \emph{Parsing} a concatenation means identifying the
cuts between its component words. These two properties will prevent a
trajectory from being counted more than once.

For \(s\ge1\), let \(R_s=(4^s-1)/3\). It is positive and odd,
\(3R_s+1=2^{2s}\), and \(U(R_s)=1\). For \(s>1\), its first ordinary
hitting time of one is \(2s+1\); \(R_1=1\) has hitting time zero.
Distinct \(R_s>1\) have disjoint pre-1 odd basins: after visiting one of
them a trajectory has next odd value one, where it remains. It cannot
visit another root, or visit the same root twice before reaching one.

A physically realized complete history ending at \(R_s>1\), with source
\(x\) and physical weight \(\omega=3^d2^{-S_d}\), satisfies \[
 x\omega\le R_s                                       \tag{W.charge}
\] by the nonnegative offset in (W.offset). Under a deterministic
prefix-free stopping/parsing rule, a source and root admit at most one
complete retained history: the orbit and valuations are unique, the root
is visited at most once, and parsing has no choice. Thus the same weight
bound applies after grouping by actual source, provided compression
preimages have first been identified rather than counted as additional
reduced histories.

Normalize the weight at root \(R_s\) by dividing by \(R_s\), and pool
distinct such roots. Basin disjointness gives the aggregate weight bound
\(a_x\le1/x\), not one copy of that bound per root. The later
terminal-compression proof must establish unique reduced-history parsing
before invoking this conclusion.

\textbf{Lemma 1.3 (source weights for a nonrecurrent root family).} Let
\(\mathcal P\) be a finite set of distinct positive odd roots such that
\[
 U^j(M)\ne L
 \quad(M,L\in\mathcal P,\ j\ge1),                    \tag{W.antichain}
\] including \(M=L\). Then a source visits the pool at most once. Under
the same deterministic parsing and identification of compression
preimages, \[
 a_x=\sum_{M\in\mathcal P}\frac1M
          \sum_{\substack{z\ {\rm reduced\ from}\ M\\x_z=x}}\omega_z
 \le\frac1x.                                         \tag{W.poolcharge}
\] Indeed, two visits in chronological order would violate
(W.antichain). The single visit fixes its valuation word and its parsed
history, and \(x\omega_z\le M\) follows from (W.offset). Distinct
convergent roots form such a pool whenever none is a forward iterate of
another; a root greater than one that reaches one cannot recur. The
nonrecurrence condition is imposed on the actual orbit. \(\square\)

\textbf{Lemma 1.4 (one-step roots of an arbitrary odd unit).} For
\(y>0\) odd, \(3\nmid y\), define \[
 e(y)=\begin{cases}2,&y\equiv1\pmod3,\\1,&y\equiv2\pmod3,\end{cases}
 \qquad
 X_t(y)=\frac{2^{2t+e(y)}y-1}{3}\quad(t\ge0).          \tag{W.constructor}
\] These are precisely the positive odd predecessors of \(y\), without
repetition, with exact valuation \(2t+e(y)\). Integrality determines the
parity of that valuation, and \(3X_t(y)+1=2^{2t+e(y)}y\) proves the
claim. There is no odd predecessor when \(3\mid y\). With \(R_0=0\), one
also has \(X_t(y)=2^{e(y)}yR_t+(2^{e(y)}y-1)/3\). For \(q\ge1\), the
multiplier is invertible modulo \(3^q\), so the root-period proof in
Section 2, which also applies to nonnegative indices, shows that every
\(3^q\) consecutive \(t\)'s give every residue once. Filtering out
nonunits retains exactly \(2\cdot3^{q-1}\) roots. \(\square\)

\textbf{Lemma 1.5 (removing a possible cycle predecessor).} For any
function \(F\) and fixed \(y\), at most one \(z\) with \(F(z)=y\) is
periodic. The nonperiodic points in that fiber satisfy the analogue of
(W.antichain). A periodic predecessor puts \(y\) on its cycle, where
there is exactly one cyclic predecessor of \(y\). If \(F^j(z)=w\),
\(j>0\), for two predecessors, then \(F^j(y)=y\) and \(w=F^{j-1}(y)\);
thus \(w\) is periodic. This also rules out recurrence of one
nonperiodic predecessor. \(\square\)

\textbf{Corollary 1.6 (the complete finite-depth hierarchy).} Define \[
 \mathcal C_0=\{1\},\qquad
 \mathcal C_{d+1}
 =\{X_t(y):y\in\mathcal C_d,\ 3\nmid y,\ t\ge0,\ X_t(y)>1\}.
 \tag{W.depthclasses}
\] Then \(\mathcal C_d\) is exactly the set of positive odd integers
with first accelerated hitting time \(d\) to one. Induct on \(d\), using
(W.constructor) and uniqueness of the next odd value. Excluding one
prevents extending its cycle, and \(3\mid y\) supplies no predecessors.
For \(d\ge1\), different members of \(\mathcal C_d\) cannot lie on one
another's forward orbit: such a visit would strictly decrease the
remaining first-hitting depth. Thus every finite subset is an antichain.
The hierarchy exhausts finite convergent odd trajectories, without
asserting that every odd integer belongs to a finite level.

\subsection{2. Reference transfer and capacity of physical
histories}\label{chapter02}

The word formulas now connect actual trajectories to the auxiliary
residue distribution of {[}1, 2{]}. The affine transfer follows {[}3,
§2{]}, and the selected-family comparison follows {[}3, §3{]}. We give
their proofs with the word orientation and normalization used here, then
bound the total trajectory weight in each residue class. These capacity
bounds will compare weighted sums with the reference distribution. The
quantitative mixing estimate is stated here and proved in the later
mixing section.

\subsubsection{The reference law and its
normalization}\label{the-reference-law-and-its-normalization}

Write \(G_q=\mathbb Z/3^q\mathbb Z\), including the one-point group
\(G_0\), and \(\langle f\rangle_q=3^{-q}\sum_{y\in G_q}f(y)\). A dyadic
rational has an unambiguous image in every \(G_q\): a fraction with
denominator a power of two is evaluated using the inverse of that
denominator modulo \(3^q\). At positive levels, the units are the
residues not divisible by three. We call \(q\) the \emph{ternary residue
level} of the modulus \(3^q\). For \(n\ge m\), let
\(\pi_{n,m}:G_n\to G_m\) be reduction modulo \(3^m\). On an auxiliary
probability space let \(K_i\) be independent with \(\Pr(K_i=a)=2^{-a}\),
\(a\ge1\), and put \(S_i=K_1+\cdots+K_i\). Define

\[
 C_n=\sum_{i=1}^n3^{i-1}2^{-S_i}\pmod{3^n},\quad
 \mu_n(y)=\Pr(C_n=y),\quad f_n=3^n\mu_n,\quad
 \rho_n=\frac23 f_n.                                  \tag{T.law}
\]

Thus \(f_0=1\) and \(\rho_0=2/3\). This normalization is applied once.
The function \(f_n\) is the probability density relative to the uniform
measure on \(G_n\), and \(\rho_n\) is its scaled version. A
\emph{marker} means the numerical factor \(\rho_n(x\bmod3^n)\). To mark
a trajectory weight, multiply it by this factor at the current end of
the inverse construction, which is the source of the corresponding
forward trajectory. Its \emph{marked mass} is the sum of those products,
whereas \emph{unmarked mass} is the sum of the weights themselves.
Markers are not indicator functions. In particular
\(\langle f_n\rangle_n=1\) and \(\langle\rho_n\rangle_n=2/3\). For
\(n\ge1\) their support consists of units. Reversing the iid word shows
that \(C_n\) has the same law as \(n\) iterations of
\(y\mapsto(3y+1)/2^K\) starting at zero. We use the inverse- prefix
order because its affine offset is exactly the one in (W.offset).

For \(n\ge m\), the first \(m\) terms of \(C_n\) are \(C_m\) and every
later term is zero modulo \(3^m\). Consequently \(\mu_n\) projects to
\(\mu_m\). Equivalently, the average of \(f_n\) over each fiber of
\(G_n\to G_m\) is \(f_m\). This is the projectivity identity for the
reference law.

The only analytic premise in this section is a fixed nonnegative
envelope \(\epsilon_m\) satisfying, for every \(n\ge m\ge1\),

\[
 \langle|f_n-f_m\circ\pi_{n,m}|\rangle_n\le\epsilon_m.
                                                               \tag{T.mix}
\]

Section 6 specifies the explicit coefficient and mixing envelope used in
the density formula. The left side is the unhalved L1 distance after
uniform lifting, averaged over the full residue group. For \(\rho\), the
distance is multiplied by \(2/3\).

\subsubsection{One word as an affine
injection}\label{one-word-as-an-affine-injection}

Fix an inverse word \(w\) of length \(d\) and total valuation \(A\). Let
\(\omega_w=3^d2^{-A}\) and \(C_w\) be its offset from (W.offset). If
\(q\ge d\), the map

\[
 J_{w,q}:G_{q-d}\longrightarrow G_q,\qquad
 J_{w,q}(z)=C_w+3^d2^{-A}z                              \tag{T.injection}
\]

is well defined and injective. Its image is the single fiber
\(y=C_w\bmod3^d\). Indeed, changing \(z\) by \(3^{q-d}\) changes the
expression by a multiple of \(3^q\), and \(2^{-A}\) is a unit. This also
proves bijectivity onto that fiber. For a real function \(g\) on
\(G_{q-d}\), define

\[
 (\mathcal T_{w,q}g)(y)=
 \begin{cases}
  \omega_w g(J_{w,q}^{-1}(y)),&y\in\operatorname{im}J_{w,q},\\
  0,&\text{otherwise}.
 \end{cases}                                          \tag{T.operator}
\]

\textbf{Lemma 2.1 (exact transfer norms).} This operator is linear and
positive, and

\[
 \langle\mathcal T_{w,q}g\rangle_q=2^{-A}\langle g\rangle_{q-d},
 \qquad
 \langle|\mathcal T_{w,q}g|\rangle_q
       =2^{-A}\langle|g|\rangle_{q-d}.                 \tag{T.norm}
\]

\emph{Proof.} Sum over the affine image using its unique preimage. The
scaling is \(3^{-q}\omega_w3^{q-d}=2^{-A}\). Positivity makes the same
calculation valid for absolute values. The empty word gives the
identity, including \(q=0\). \(\square\)

At an odd integer root \(M\), membership in this affine image is
equivalent to integrality of the last inverse endpoint. It also implies
integrality of every earlier endpoint. More explicitly, the inverse
recurrence has denominator \(3^i\) at step \(i\), and the full inverse
numerator reduced modulo \(3^i\) is its step-\(i\) numerator multiplied
by the unit \(2^{A-S_i}\). Each integral endpoint is odd by induction,
since the numerator \(2^{k_i}x_{i-1}-1\) is odd.

Positivity is a separate condition. If \(M>C_w\), then \(M>C_v\) for
each prefix \(v\), because the offset partial sums increase. The
identities \(x_i=(M-C_{w|i})/\omega_{w|i}\) prove every endpoint
positive. Under this condition the value of (T.operator) at \(M\) is
exactly the physical inverse word weight times its endpoint marker. The
condition \(M>C_w\) therefore identifies the residue transfer with
positive integer trajectories.

\subsubsection{Prefix-free stopping and its exact
deficit}\label{prefix-free-stopping-and-its-exact-deficit}

Let \(V\) be a finite prefix-free set of inverse words, each of length
at most \(h\). Set \(p(V)=\sum_{w\in V}2^{-A(w)}\) and \(q=h+k\), where
\(k\ge1\). A length-\(q\) iid word can have at most one prefix in \(V\);
therefore \(p(V)\le1\). Put

\[
 A_{V,q}=\sum_{w\in V}\mathcal T_{w,q}\rho_{q-|w|},\qquad
 L_{V,q,k}=\sum_{w\in V}\mathcal T_{w,q}
                  (\rho_k\circ\pi_{q-|w|,k}).          \tag{T.selected}
\]

\textbf{Lemma 2.2 (selected reference density).} Pointwise
\(0\le A_{V,q}\le\rho_q\), and

\[
 \langle A_{V,q}\rangle_q=
 \langle L_{V,q,k}\rangle_q=\frac23p(V),\qquad
 \langle\rho_q-A_{V,q}\rangle_q=\frac23(1-p(V)).        \tag{T.deficit}
\]

\emph{Proof.} Condition the length-\(q\) iid word on having prefix
\(w\). Its remaining \(q-|w|\) letters are independent geometric
variables, and its offset is \(C_w+\omega_w C_{\rm tail}\). Its
contribution to the full density is therefore
\(\mathcal T_{w,q}\rho_{q-|w|}\). The prefix events are disjoint. Their
union gives the selected nonnegative subdensity, proving the pointwise
inequality. Its mean and that of \(L\) follow from (T.norm) and
\(\langle\rho_r\rangle=2/3\). Subtract the means for the last identity.
This also covers \(V\) empty or containing the empty word. \(\square\)

\textbf{Theorem 2.3 (finite stopping transfer).} For \(1\le\ell\le q\),

\[
 \left\langle\left|L_{V,q,k}-\rho_\ell\circ\pi_{q,\ell}\right|
 \right\rangle_q
 \le\frac23\{p(V)\epsilon_k+\epsilon_\ell+1-p(V)\}
 \le\frac23\{\epsilon_k+\epsilon_\ell+1-p(V)\}.          \tag{T.stopped}
\]

\emph{Proof.} Replace each coarse \(\rho_k\) by \(\rho_{q-|w|}\). The
triangle inequality, (T.norm), and (T.mix) bound the replacement cost by
\((2/3)\epsilon_k\sum_w2^{-A(w)}\). The selected density differs from
\(\rho_q\) by the exact nonnegative deficit in (T.deficit). Finally
replace \(\rho_q\) by the lifted \(\rho_\ell\) at cost
\((2/3)\epsilon_\ell\). The family retains its original reference
weights. \(\square\)

The same statements apply to any fixed subfamily of \(V\). If the family
is chosen differently for different physical parents, this theorem alone
does not control that choice: partition the parents by their chosen
family and pay the comparison for each nonempty group, or prove a
different coupling.

\subsubsection{Capacity of actual integer
histories}\label{capacity-of-actual-integer-histories}

Let \(\mathcal H\) be a finite family of physically realized inverse
histories from a fixed positive odd root \(M\). We call a pair
consisting of the word length and total valuation a \emph{tag}. At most
\(T\ge0\) distinct total tags \((d,A)\) occur. Assume that each history
has weight \(\omega=3^d2^{-A}\le\sigma\), where \(\sigma\ge0\), offset
in \([c_-,c_+]\), where \(c_-\le c_+\), and that within each tag an
integer source supports at most one history. Write \(C=c_+-c_-\) and

\[
 H_q(a)=\sum_{h\in\mathcal H:\,x_h\equiv a\ (3^q)}\omega_h.
\]

\textbf{Theorem 2.4 (offset-window capacity).} For every \(q\ge0\) and
every residue \(a\),

\[
 3^qH_q(a)\le T(C+3^q\sigma),\qquad
 \left|\sum_aH_q(a)\psi(a)\right|
       \le T(C+3^q\sigma)\langle|\psi|\rangle_q.        \tag{T.capacity}
\]

\emph{Proof.} Fix a tag. Its slope \(\omega\) is constant, and
\(M=\omega x_h+C_h\) confines all sources to an interval of length
\(C/\omega\). Sources in a residue class modulo \(3^q\) have spacing at
least \(3^q\). With no duplicate source within the tag, there are at
most \(1+C/(\omega3^q)\) of them. Multiplication by \(\omega\) bounds
their mass by \(\sigma+C/3^q\). Sum at most \(T\) tags. Pairing the
pointwise bound with \(|\psi|\) proves the second inequality.
\(\square\)

Any restriction of \(\mathcal H\) obeys the same bound, without
renormalization. If total depth and valuation are both at most \(S\),
one may take \(T=(S+1)^2\). For \(B\) concatenated blocks of slopes at
most \(\beta\), one may take \(\sigma=\beta^B\). The boundary term
\(3^q\sigma\) is retained at every level.

Pairing (T.stopped) with such a parent histogram yields a physical
marked variation bound of

\[
 \frac23T(C+3^q\sigma)
       (\epsilon_k+\epsilon_\ell+1-p(V)).              \tag{T.pairing}
\]

To identify this pairing with an orbit extension, check both integrality
and positivity as above for every selected child. All comparisons remain
exact when the formal residue class contains just one occupied physical
source.

\subsubsection{A finite root period}\label{a-finite-root-period}

\textbf{Lemma 2.5 (root residues).} For \(q\ge0\), every interval of
\(3^q\) consecutive positive indices \(s\) contains exactly one
\(R_s=(4^s-1)/3\) in each residue modulo \(3^q\). For \(q\ge1\), \(R_s\)
is a unit exactly when \(3\) does not divide \(s\).

\emph{Proof.} For \(t\ge1\), \(\nu_3(4^t-1)=1+\nu_3(t)\). If
\(3\nmid t\), then \((4^t-1)/3=1+4+\cdots+4^{t-1}\) is \(t\) modulo
three. Next, if \(a\equiv1\pmod3\), then \(a^2+a+1\) has valuation one:
writing \(a=1+3z\) gives \(3(1+3z+3z^2)\). Factoring \(a^3-1\) shows
that multiplying \(t\) by three raises the valuation by one. This proves
the formula for all \(t\). Now \(R_{s+t}-R_s=4^s(4^t-1)/3\) has
valuation \(\nu_3(t)\). Two indices have the same root residue exactly
when they agree modulo \(3^q\). Finally \(R_s\equiv s\pmod3\).
\(\square\)

A finite root family can therefore realize a full ternary average
exactly. To use this average uniformly at later stages, we must also
control the total subsequent change of the marks at each fixed root.

\subsection{3. Stopped reference blocks and a global continuation
schedule}\label{chapter03}

The preceding identities apply to any suitable finite word family. We
now construct families by stopping when the affine slope first becomes
small enough. Grouping several stopped words controls both size growth
and the ordinary step count. Crucially, these families depend on the
prescribed block index, not on the integer to which they are attached.
Their probability space is the reference law of (T.law).

\subsubsection{A constant-slope stopping
rule}\label{a-constant-slope-stopping-rule}

Let \(\lambda=\log_2 3\) and \(\beta=1/8\). For an inverse word \(w\)
define its depth \(d\), total valuation \(A\), displacement
\(Y=A-\lambda d\), and ordinary step count \(R=A+d\). Its slope is
\(2^{-Y}\), so the displacement is the negative base-two logarithm of
that slope. Let \(\tau\) be the first positive depth with
\(\sum_{i\le\tau}(K_i-\lambda)\ge3\). Write \(Y,R\) also for the stopped
totals. For integer \(E\ge1\), let \(V(E)\) consist of first-crossing
words with \(A<E\), and set \(p(E)=\sum_{w\in V(E)}2^{-A(w)}\),
\(\varepsilon(E)=1-p(E)\).

The set \(V(E)\) is finite because its positive parts sum to at most
\(E-1\), and prefix-free because a first-crossing word cannot properly
extend another. It may be empty for small \(E\). Every word in it has
slope at most \(\beta\).

\textbf{Lemma 3.1 (stopped exponential moments).} The stopping time is
almost surely finite, and \(\mathbb E e^{sR}<\infty\) for some \(s>0\).
The vector \((Y,R)\) has an exponential moment in a neighborhood of
zero.

\emph{Proof.} Put \(X=K-\lambda\). Its mean is \(2-\lambda>0\). Its MGF
is finite around zero, so for some \(t>0\), \(q=\mathbb E e^{-tX}<1\).
If \(\tau>n\), the displacement at depth \(n\) is below three. Markov's
inequality gives

\[
 \Pr(\tau>n)\le e^{3t}q^n.                             \tag{S.tautail}
\]

For small \(s>0\), let \(g(s)=\mathbb E e^{2s(K+1)}\); choose \(s\) with
\(g(s)q<1\). On \(\tau=n\), \(R=\sum_{i\le n}(K_i+1)\). By
Cauchy--Schwarz and \(\Pr(\tau=n)\le\Pr(\tau>n-1)\),

\[
 \mathbb E(e^{sR};\tau=n)
       \le g(s)^{n/2}e^{3t/2}q^{(n-1)/2}.
\]

Summing the geometric majorant proves the claim. Since
\(|Y|\le(1+\lambda)R\), a sufficiently small joint exponential moment
follows. \(\square\)

\textbf{Lemma 3.2 (exact stopped means and concentration).} Set
\(\mu_Y=\mathbb EY\) and \(\mu_R=\mathbb ER\). Then

\[
 \mu_Y=(2-\lambda)\mathbb E\tau\ge3,\quad
 \mu_R=3\mathbb E\tau,\quad
 \frac{\mu_R}{(\log2)\mu_Y}=\frac3{\log(4/3)}.          \tag{S.means}
\]

For each fixed \(\delta>0\) there are finite positive
\(C_\delta,c_\delta\) such that independent stopped copies obey

\[
 \Pr\left(\left|\sum_{i=1}^lY_i-l\mu_Y\right|>\delta l
       \ \text{or}\
       \left|\sum_{i=1}^lR_i-l\mu_R\right|>\delta l\right)
       \le C_\delta e^{-c_\delta l}.                  \tag{S.corridor}
\]

\emph{Proof.} The event \(\tau\ge i\) depends only on
\(K_1,\ldots,K_{i-1}\). Independence and absolute integrability allow
summing \(\mathbb E[K_i1_{\tau\ge i}]=2\Pr(\tau\ge i)\). Thus
\(\mathbb E\sum_{i\le\tau}K_i=2\mathbb E\tau\), which gives the two
means without an unbounded optional-stopping assertion. The stopped
displacement is at least three pointwise. The ratio follows from
\((2-\lambda)\log2=\log(4/3)\). For a centered coordinate \(Z=Y-\mu_Y\)
or \(R-\mu_R\), its log-MGF is differentiable at zero with derivative
zero. Choose \(t>0\) small enough that
\(\log\mathbb Ee^{tZ}<t\delta/2\), and likewise for \(-Z\). Markov's
inequality bounds each of the four tails by \(e^{-t\delta l/2}\); take
the minimum exponent and sum the four bounds. \(\square\)

These constants are effective: (S.tautail) and the displayed geometric
majorant give explicit tails for stopped-word expectations and MGFs. At
fixed depth, a large-valuation tail is bounded by the geometric MGF; the
depth tail is bounded by the majorant above. Finite rational searches
for strict inequalities therefore terminate. Their numerical
optimization is not used in the density score.

\subsubsection{An elementary precision tail with a fully fixed
range}\label{an-elementary-precision-tail-with-a-fully-fixed-range}

\textbf{Lemma 3.3 (two-binomial-tail certificate).} For every integer
\(E\ge256\),

\[
 \varepsilon(E)\le2e^{-E/75}\le2^{-E/100}.              \tag{S.timeout}
\]

\emph{Proof.} Put \(N=\lfloor2E/5\rfloor\) and
\(L=\lceil\lambda N+3\rceil\). If \(L\le\sum_{i\le N}K_i<E\), then the
displacement has crossed three by depth \(N\) and the first-crossing
total is below \(E\). Consequently

\[
 \varepsilon(E)\le
 \Pr\{\operatorname{Bin}(L-1,1/2)\ge N\}
 +\Pr\{\operatorname{Bin}(E-1,1/2)\le N-1\}.           \tag{S.binomial}
\]

This is the exact waiting-time correspondence: the sum of \(N\) positive
geometric variables is the trial of the \(N\)-th success. Both \(E-1\)
and \(N-1\) in the second event are essential.

For a sum of \(n\ge1\) fair bits, either centered tail at distance
\(a\ge0\) is at most \(e^{-2a^2/n}\). Indeed a centered bit has MGF
\(\cosh(t/2)\le e^{t^2/8}\), since the derivative of \(\log\cosh u\) is
\(\tanh u\le u\) for \(u\ge0\); symmetry handles \(-t\). Independence
and optimization at \(t=4a/n\) prove the bound.

Use \(\lambda<8/5\), proved by \(3^5<2^8\). With \(n=L-1\),

\[
 n<\tfrac85N+3\le\tfrac{16}{25}E+3\le\tfrac23E,\qquad
 N-\tfrac n2>\tfrac15N-\tfrac32
       \ge\tfrac2{25}E-\tfrac{17}{10}\ge\tfrac1{15}E.
\]

The last inequalities hold for \(E\ge256\). The first probability in
(S.binomial) is therefore at most \(e^{-E/75}\). In the second event the
downward distance is \((E-1)/2-(N-1)\ge E/10+1/2\), so its probability
is at most \(e^{-E/50}\). Their sum is at most \(2e^{-E/75}\). Finally
\(\log2<7/10\): the first four terms of \(e^{7/10}\) sum to more than
two. Thus \(E(1/75-(\log2)/100)\ge256(19/3000)>\log2\), proving the
second bound. \(\square\)

This conservative exponent fixes an effective continuation schedule. It
does not replace the sharper reference survival certificate used for the
initial word family. In the next section we show that changing to this
continuation after a sufficiently long initial history loses arbitrarily
little marked mass, with that initial choice fixed before the cutoff
limit.

\subsubsection{Global indices, finite parsing, and bounded
offsets}\label{global-indices-finite-parsing-and-bounded-offsets}

Fix once and for all

\[
 E_i=\lceil1000\log_2(i+2)\rceil\quad(i\ge1).           \tag{S.precision}
\]

Then \(E_i\ge256\) and (S.timeout) gives
\(\varepsilon(E_i)\le(i+2)^{-10}\). For any word of depth \(d\),
(W.offset) and \(K_i\ge1\) give

\[
 0\le C_w\le\sum_{i=1}^d3^{i-1}2^{-i}
       =(3/2)^d-1.                                   \tag{S.offset}
\]

For concatenated words \(w_i\in V(E_i)\), successive slopes are at most
\(\beta\). The composition identity (W.compose) bounds the complete
offset by the fixed finite number

\[
 C_\infty=\sum_{i\ge1}\beta^{i-1}
                    ((3/2)^{E_i-1}-1)<\infty.         \tag{S.offsetsum}
\]

The bracket grows at most polynomially in \(i\), while \(\beta^{i-1}\)
is geometric. A ratio bound on a polynomial-geometric tail gives
effective truncation. The factors \(\beta^{i-1}\) provide the
accumulated contraction in this sum.

Concatenations of a prescribed finite number of prefix-free blocks have
a unique parsing. Parse the first word at its first crossing, remove it,
and repeat with the next prescribed precision. If one concatenation
properly extended another with the same number of component blocks, this
parsing would force every component to agree and leave no extension.
Thus the concatenation family is prefix-free, as is every restriction of
it.

\subsubsection{Rational corridors and finite
selection}\label{rational-corridors-and-finite-selection}

Fix a rational outer tolerance \(\delta>0\). Effective approximation of
(S.means) supplies rational centers satisfying \[
 |\widetilde\mu_Y-\mu_Y|<\delta/4,\qquad
 |\widetilde\mu_R-\mu_R|<\delta/4.                    \tag{S.centers}
\] For a concatenation of \(l\) stopped blocks retain the rational inner
bounds \[
 |Y-\widetilde\mu_Yl|\le(\delta/2)l,\qquad
 |R-\widetilde\mu_Rl|\le(\delta/2)l.                  \tag{S.innercorridor}
\] The true \(\delta/4\)-corridor is contained in this inner corridor,
which is contained in the true \(\delta\)-corridor. Both inclusions
follow from the triangle inequality. Thus selection preserves the outer
geometric bounds while its rejected mass is controlled by (S.corridor)
at tolerance \(\delta/4\).

This is a decidable finite selection. The \(R\)-comparison is rational.
For a rational endpoint \(a/b\), \(b>0\), comparison of
\(Y=A-d\log_2 3\) with \(a/b\) reduces, when \(bA-a\ge0\), to comparing
the integers \(2^{bA-a}\) and \(3^{bd}\). If \(bA-a<0\), its sign
decides the comparison; depth zero is rational. Both inequalities
defining the absolute-value bound are handled this way.

For the continuation construction, use the effective constants
\(C_{\delta/4},c_{\delta/4}\) from (S.corridor). Every transition and
macroblock below uses these concentration constants, while its geometric
conclusions use the outer tolerance \(\delta\).

\subsubsection{Parent-independent macroblocks at the actual current
count}\label{parent-independent-macroblocks-at-the-actual-current-count}

Fix \(\delta=1/20000\) for the later clock, choose the centers above,
and take a fixed \(L>0\) with \(c_{\delta/4} L>10\). For cumulative
original-block count \(B\ge0\), define

\[
 \ell(B)=\lceil L\log(B+2)\rceil,\qquad
 B_{j+1}=B_j+\ell(B_j).                               \tag{S.schedule}
\]

A \emph{macroblock} groups \(\ell(B)\) successive stopped blocks. The
next family \(\mathcal C_B\) consists of concatenations
\(w_i\in V(E_i)\), \(B<i\le B+\ell(B)\), satisfying the following
decidable displacement and step-count corridors:

\[
 |\sum Y(w_i)-\widetilde\mu_Y\ell(B)|\le(\delta/2)\ell(B),\qquad
 |\sum R(w_i)-\widetilde\mu_R\ell(B)|\le(\delta/2)\ell(B).
                                                        \tag{S.macro}
\]

It is finite, prefix-free, and independent of the physical parent. Its
reference mass \(p_B\) obeys

\[
 1-p_B\le\ell(B)(B+3)^{-10}
                  +C_{\delta/4} e^{-c_{\delta/4}\ell(B)}
       =O((B+2)^{-9}),\qquad
 h_B\le\sum_{i=B+1}^{B+\ell(B)}(E_i-1)
       =O(\log^2(B+2)).                               \tag{S.macrodeficit}
\]

\emph{Proof.} Independently sample complete stopped blocks. They have
total mass one by (S.tautail); restarting after a finite stopping word
gives the same law because each concatenation has probability equal to
the product of its word probabilities. Reject if any block exceeds its
prescribed precision or either inner corridor fails. By
(S.centers)--(S.innercorridor), that failure implies failure of the true
quarter-tolerance corridor. The union bound, (S.timeout), and
(S.corridor) give the estimate. The depth bound follows from
\(d\le A<E_i\) for every component. Since \(\ell(B)=O(\log(B+2))\) and
\(c_{\delta/4} L>10\), the final polynomial bound has constants
independent of the starting count \(B_0\). \(\square\)

In particular \(p_B>0\) eventually. At a fixed starting \(B_0\), every
retained continuation satisfies the summed corridors, with only its
fixed incoming prefix contributing additive constants. The map from
displacement and step count to valuation and depth is invertible:

\[
 d=(R-Y)/(1+\lambda),\qquad
 A=(\lambda R+Y)/(1+\lambda).                         \tag{S.tags}
\]

Windows of width \(O(B)\) in both \(Y,R\) therefore permit
\(O((B+1)^2)\) total integer tags, with constants depending only on the
fixed corridors. Applying (T.capacity) retains this tag cost, the offset
envelope, and the boundary term \(3^q\beta^B\). At
\(k=\lceil B/1000\rceil\) and \(q=k_{\rm next}+h_B\), \(q/B\) tends to
\(1/1000<\log_3 8\), so that boundary term decays exponentially. For the
full history from block one, if \(\epsilon_k\le C_6/k^6\), (T.pairing)
has summable increments: the unrestricted \(O(B^2\log^2 B)\) tag bound
times \(O(B^{-6}+B^{-9})\) is summable even over every integer \(B\).
The tighter corridor tag count removes the harmless \(\log^2 B\) factor
when its literal hypotheses are available.

For the literal application, set \(k_{\rm old}=\lceil B/1000\rceil\),
\(k_{\rm new}=\lceil(B+\ell(B))/1000\rceil\), and \(q=k_{\rm new}+h_B\).
In (T.stopped), use \(k=k_{\rm new}\) and its \(\ell=k_{\rm old}\). The
hypotheses \(1\le k_{\rm old}\le q\) hold for \(B\ge1\). Any initial
\(B=0\) stage is separate finite bookkeeping; positive-level mixing is
used only for the eventual tail above.

When the continuation starts after a large count \(B_0\), the schedules
(S.precision) and (S.schedule) use that actual count. Restarting a fixed
small macro index would leave an initial rejection probability without a
bound. The next section also retains the number of incoming tags in the
error bound and proves that its product with the continuation tail tends
to zero as the initial history is extended.

\subsection{4. A finite graft with uniformly vanishing weighted
loss}\label{chapter04}

We need to extend a family with positive marked mass while retaining
control of the trajectories' sizes and step counts. An initial family of
words is called a \emph{seed family}. A \emph{graft} keeps a finite
initial segment of seed blocks, appends a finite transition, and then
continues with the stopped macroblocks of the preceding section. Its
\emph{splice index} is the number of seed blocks retained. The estimate
below bounds the marked mass lost in this change of continuation,
uniformly in the root.

Quantitative reference mixing and lower bounds on the seed marks are
explicit premises here. They are established in the mixing, seed-mark
and persistent-root sections. All estimates below retain the actual
inverse-history weights \(\omega=3^d2^{-A}\).

\subsubsection{The seed words and their geometric
interface}\label{the-seed-words-and-their-geometric-interface}

Fix an integer \(b_0\ge32^5\), and define \[
 b_{t+1}=b_t+\lfloor b_t/100\rfloor,\quad
 m_b=\lceil b^{3/5}\rceil,\quad
 \gamma=\frac{201}{200},\quad g=\frac{2013}{2000}.
                                                               \tag{G.seed}
\] Here \(t\) counts seed blocks. At stage \(t\), take exactly the words
\[
 V_t=\{w:|w|=b_t,\quad |A(w)-2b_t|\le m_{b_t}\}.
                                                               \tag{G.fixedseed}
\] The parameter \(b_t\) also specifies the parent-size threshold
\(16^{b_t}\). Every family is finite, since its positive letters have
bounded total valuation, and prefix-free, since all its words have the
same length. The seed fixes the depth and restricts the total valuation.
The later stopped blocks retain their own first-crossing rule from
\hyperref[chapter03]{Section 3}; their survival and graft estimates are
established separately below.

For a positive odd root \(M\ge16^{b_0}\), let \(\mathcal P_t(M)\)
contain the physically realized concatenations of the first \(t\) such
words. The empty concatenation at \(t=0\) is included. Histories retain
their complete words and cuts; identical copies are not counted as
different histories. Write \(x_h,\omega_h,C_h\) for source, slope and
offset. All integral positive odd sources are admitted, including
nonunits; markers at positive level vanish on the latter.

\textbf{Lemma 4.1 (seed geometry and actual capacity).} Set

\[
 C_{\rm tag}=20(4b_0+1),\quad
 C_{\rm in}=C_{\rm tag}(2^{b_0+1}+16^{b_0}),\quad
 P_t=C_{\rm in}(t+1)^3g^t .                           \tag{G.capacityconstant}
\]

Every history in \(\mathcal P_t(M)\) satisfies

\[
 x_h\ge16^{b_t},\quad
 \omega_h\le16^{b_0-b_t},\quad
 0\le C_h\le2^{b_0+1},\quad
 b_0\gamma^t\le b_t\le b_0(101/100)^t.                \tag{G.prefix}
\]

There are at most \(C_{\rm tag}(t+1)^3g^t\le P_t\) total depth/valuation
tags. For \(H^{\rm in}_{t,q}(a)=\sum_{h:x_h\equiv a\ (3^q)}\omega_h\),

\[
 3^q H^{\rm in}_{t,q}(a)\le P_t\quad(0\le q\le2b_t).
                                                               \tag{G.incapacity}
\]

These bounds are independent of the root and persist under restriction
of the history family without renormalization.

\emph{Proof.} Write \(\lambda=\log_2 3<8/5\), using \(3^5<2^8\). For
\(b\ge32^5\), \(m_b/b\le2b^{-2/5}\le1/512\), so every selected word
satisfies \[
 Y=A-\lambda b\ge(2-\lambda)b-m_b>b/3,\qquad
 C_w\le(3/2)^b-1<2^b.                               \tag{G.seedgeometry}
\] The offset estimate is (S.offset). At a parent \(R\ge16^b\), it gives
\(R-C_w>R/2\), and hence \[
 x=\frac{R-C_w}{\omega_w}>2^{b/3-1}R,\qquad
 \omega_w<2^{-b/3}.
\] Since \(b/3-1\ge4\lfloor b/100\rfloor\) on the stated range,
\(x\ge16^{\lfloor b/100\rfloor}R\) and
\(\omega_w\le16^{-\lfloor b/100\rfloor}\). This also gives positivity
for every compatible word and its prefixes. Multiplying proves the
endpoint and slope bounds in (G.prefix).

The composition identity (W.compose) bounds the total offset by \[
 \sum_{j<t}16^{b_0-b_j}2^{b_j}
 \le2^{b_0}\sum_{j\ge0}2^{-3j}<2^{b_0+1},
\] since \(b_j-b_0\ge j\). Also \(\lfloor b/100\rfloor\ge b/200\) for
\(b\ge200\); the recurrence bounds in (G.prefix) follow.

For the tag count put \(B_*=\sum_{j<t}b_j\) and
\(m_*=\sum_{j<t}m_{b_j}\). Total depth is exactly \(B_*\), and total
valuation lies in \([2B_*-m_*,2B_*+m_*]\). There are therefore at most
\(2m_*+1\) total depth/valuation tags. The exact comparison
\((101/100)^3<g^5\), together with \(m_b\le2b^{3/5}\), gives
\(m_*\le2t b_0^{3/5}g^t\), whence \[
 2m_*+1\le(4b_0+1)(t+1)g^t
          \le C_{\rm tag}(t+1)^3g^t.                \tag{G.seedtags}
\] We retain the latter conservative constant in the continuation
estimates.

A source and the total depth determine the canonical forward word; the
prescribed block lengths determine all seed cuts. There is at most one
history per source in each tag. Apply (T.capacity) with offset width
\(2^{b_0+1}\) and slope bound \(16^{b_0-b_t}\). If \(q\le2b_t\), its
boundary term is at most \(16^{b_0}(9/16)^{b_t}\le16^{b_0}\), giving
(G.incapacity). Restriction can only remove nonnegative weights.
\(\square\)

\subsubsection{Inputs and parameter order for the
graft}\label{inputs-and-parameter-order-for-the-graft}

Assume (T.mix) with \(\epsilon_k\le C_6/k^6\) for \(k\ge1\), where the
nonnegative \(C_6\) is fixed. The density recipe uses the particular
source coefficient to be specified in its mixing section; the present
implication holds for any coefficient satisfying this premise. For
\(t\ge0\) put \(a_t=\lfloor b_t/4\rfloor\ge1\), and define the incoming
mark

\[
 Z_t(M)=\sum_{h\in\mathcal P_t(M)}
             \omega_h\,\rho_{a_t}(x_h\bmod3^{a_t}).    \tag{G.inmark}
\]

The geometric lemma above does not assert that this mark is positive.
The later seed-score argument is to supply a fixed finite nonempty pool
\(\mathcal R\) of distinct positive odd roots, all at least
\(16^{b_0}\), and numbers \(z_M\ge0\) such that, for some fixed \(N\),

\[
 Z_t(M)\ge z_M\quad(t\ge N,\ M\in\mathcal R),\qquad
 0<W\le\sum_{M\in\mathcal R}\frac{z_M}{M}.             \tag{G.marks}
\]

The graft theorem preserves the pool, its persistent lower marks
\(z_M\), and its score \(W\). When counting sources we additionally
require (W.antichain) and finite paths from the roots to the chosen
target.

Fix the stopping section's \(\delta=1/20000\), \(\beta=1/8\), means
\(\mu_Y,\mu_R\), rational centers (S.centers), and concentration
constants \(C_{\delta/4},c_{\delta/4}>0\) at tolerance \(\delta/4\).
Choose one integer \(L\ge1\) with \(c_{\delta/4} L>10\). The global
precisions are \(E_i=\lceil1000\log_2(i+2)\rceil\), and macro lengths
are \(\ell(B)=\lceil L\log(B+2)\rceil\). All these choices precede the
splice index \(t\), and \(t\) will precede any physical counting cutoff.

\subsubsection{The transition and its error
bound}\label{the-transition-and-its-error-bound}

At a proposed splice \(t\), write

\[
 E=\lfloor\sqrt{b_t}\rfloor,\quad B_0=\lfloor E/4\rfloor,\quad
 k_0=\lceil B_0/1000\rceil,\quad Q=2b_t.               \tag{G.transition}
\]

Take \(B_0\) words from \(V(E)\), and retain the concatenation only if
its total displacement and step count satisfy \[
 |Y-\widetilde\mu_YB_0|\le(\delta/2)B_0,\qquad
 |R-\widetilde\mu_RB_0|\le(\delta/2)B_0.
\] These decidable inner bounds imply the outer \(\delta\)-corridors
about the true means, by (S.centers)--(S.innercorridor). This fixed
transition family is finite, prefix-free and independent of the physical
parent. It has maximum depth at most \(B_0(E-1)\le b_t/4\). For
\(E\ge256\), its reference mass \(p_t\) obeys

\[
 1-p_t\le B_0\,2^{-E/100}
                      +C_{\delta/4} e^{-c_{\delta/4} B_0}.   \tag{G.transitionfailure}
\]

Indeed sample \(B_0\) complete stopped blocks first, of total reference
mass one. The union of their precision failures has probability at most
\(B_0\varepsilon(E)\); (S.timeout) and the quarter-tolerance
concentration bound give the two terms. Retained words keep their
original reference weights.

Apply this same family to each incoming endpoint, keeping its original
weight. Mark the resulting physical endpoint at level \(k_0\), and call
the total \(Z^{\rm hyb}_{t,0}(M)\). Physical realization for every
compatible branch will be established below before using the comparison.
For sufficiently large \(t\), \(k_0\ge1\), \(a_t\le Q\), and the maximum
transition depth plus \(k_0\) is at most \(Q\). Use (T.stopped) with the
possibly enlarged depth bound \(h=Q-k_0\), rather than requiring \(Q\)
to be the minimal possible level. Then (G.incapacity) gives

\[
 |Z^{\rm hyb}_{t,0}(M)-Z_t(M)|
 \le D_t^{\rm tr}:=
 \frac23P_t\left\{\frac{C_6}{k_0^6}+\frac{C_6}{a_t^6}
                   +B_0\,2^{-E/100}
                   +C_{\delta/4} e^{-c_{\delta/4} B_0}\right\}.          \tag{G.transitiondebit}
\]

The bound includes both mixing terms and the rejected reference mass. In
particular, the incoming estimate is used only at its allowed level
\(Q=2b_t\).

This error bound tends to zero uniformly in the root. To see the
dependence explicitly, for \(E\ge256\) one has \[
 E\ge\sqrt{b_t}/2,\quad
 \sqrt{b_t}/16\le B_0\le\sqrt{b_t}/4,\quad
 k_0\ge\sqrt{b_t}/16000,\quad a_t\ge b_t/8.
\] For fixed \(c>0\), \(e^{-cu}\le r!c^{-r}u^{-r}\), by the \(r\)-th
term of the exponential series. Use \(r=7\) on the precision term,
including its factor \(B_0\), and \(r=6\) on the corridor term. It
follows that \(D_t^{\rm tr}\le C_{\rm tr}P_t b_t^{-3}\) for a fixed
effective \(C_{\rm tr}\). Since \(g<\gamma^3\),
\((t+1)^3(g/\gamma^3)^t\to0\), as required.

\subsubsection{Composed offsets and realization of every retained
branch}\label{composed-offsets-and-realization-of-every-retained-branch}

It is useful to replace the stopped section's infinite offset envelope
by a finite rational upper bound. Let

\[
 \overline C_\infty=
 \sum_{i=1}^{1997}8^{1-i}(i+2)^{1000}
       +\frac43\,8^{-1997}2000^{1000}.                \tag{G.offsetconstant}
\]

Then \(C_\infty\le\overline C_\infty\). In fact
\((3/2)^{E_i-1}-1<(i+2)^{1000}\). For \(D_i=8^{1-i}(i+2)^{1000}\) and
\(i\ge1998\), the binomial theorem gives \[
 \frac{D_{i+1}}{D_i}
 =\frac18\left(1+\frac1{i+2}\right)^{1000}
 \le\frac1{8(1-1000/(i+2))}\le\frac14.
\] Summing this geometric tail proves the assertion.

The transition counts as the first \(B_0\) appended stopped blocks. Its
exceptional common precision \(E\) is not substituted into the later
logarithmic schedule. At every later macro start use its actual
cumulative appended count:

\[
 B_{j+1}=B_j+\ell(B_j),\qquad
 \mathcal C_{B_j}\text{ uses the indices }B_j<i\le B_{j+1}.
                                                               \tag{G.continuation}
\]

Every complete appended word, through any such stage, has slope at most
\(\beta^B\) and offset at most \[
 C_{\rm app}\le
       \frac{(3/2)^{E-1}}{1-\beta}+\overline C_\infty .
\] For the transition this is a geometric sum over its \(B_0\)
contractions. For the later blocks the preceding contractions are
\(\beta^{i-1}\), including the transition, so their contribution is a
tail of the global envelope. The continuation therefore uses its actual
cumulative block index.

Compose with an incoming seed history: \[
 M=\omega_{\rm pre}\omega_{\rm app}x+
                  C_{\rm pre}+\omega_{\rm pre}C_{\rm app}.
\] By (G.prefix), \(E\le b_t\), and \(3/2<2\),

\[
 \omega_{\rm pre}C_{\rm app}
 \le16^{b_0}\left\{\frac87\,2^{-3b_t}
                  +\overline C_\infty\,2^{-4b_t}\right\}
       \longrightarrow0.                             \tag{G.offsetabsorption}
\]

Choose a fixed splice threshold so that the displayed bound is at most
one thereafter, and put \(C_*:=2^{b_0+1}+1\). Every total offset is then
at most \(C_*<16^{b_0}\le M\), uniformly in root, stage and level. The
same bound holds for prefixes of a selected appended word, whose offset
partial sums only increase. By (T.injection), compatibility gives
integrality of every endpoint; the strict offset margin and (W.inverse)
give positivity and oddness. Thus each formal compatible branch counted
by the transfer is exactly a physical branch with the stated valuations.
These are precisely the branches used in the transition and continuation
comparisons.

\subsubsection{Uniform continuation capacity and its complete
tail}\label{uniform-continuation-capacity-and-its-complete-tail}

The transition corridor and all subsequent macro corridors add. At a
cumulative count \(B\ge B_0\), every retained appended word satisfies \[
 |Y_{\rm app}-\mu_YB|\le\delta B,\qquad
 |R_{\rm app}-\mu_RB|\le\delta B.                      \tag{G.totalcorridor}
\] Under (S.tags), the possible depths occupy an interval of length
\(4\delta B/(1+\lambda)\), and the valuations an interval of length
\(2\delta B\). Since \(\lambda>1\) and \(2\delta<1\), there are at most
\((B+1)^2\) appended integer tags. Together with the incoming tag count
this permits at most \(P_t(B+1)^2\) combined total tags.

Within a combined total tag, a source determines its complete forward
word. Its reversal determines the first \(t\) seed cuts, then the
\(B_0\) transition first crossings and all later prescribed macro cuts.
Hence there is at most one history per source in a tag, even if multiple
pairs of incoming/appended tags have the same sum. Applying (T.capacity)
anew, with the composed offset width and \(\omega_{\rm pre}\le1\), gives

\[
 3^qH^{\rm hyb}_{t,B,q}(a)
       \le P_t(B+1)^2(C_*+3^q\beta^B)
                           \qquad(q\ge0).             \tag{G.hybridcapacity}
\]

Unlike (G.incapacity), this fresh spacing estimate is valid at every
level. All its constants were fixed before \(t\).

For definiteness, the following explicit threshold suffices to control
the boundary term:

\[
 B_{\rm cap}=[400000(L+1)]^2,\quad
 D_{\rm mac}=L+1+C_{\delta/4},\quad
 K_{\rm var}=\frac83(C_*+1)(2C_6\,1000^6+D_{\rm mac}). \tag{G.tailconstants}
\]

At a macro start \(B\), put \(B'=B+\ell(B)\), \(k=\lceil B/1000\rceil\),
\(k'=\lceil B'/1000\rceil\), and \[
 h_B=\sum_{i=B+1}^{B'}(E_i-1),\qquad q(B)=k'+h_B.
\] For every \(B\ge B_{\rm cap}\), \(q(B)\le B/2\), and therefore
\(3^{q(B)}\beta^B\le1\). Here is a direct bound with no hidden
dependence on the splice. Write \(a=L+1\). For \(B\ge2\),
\(\ell(B)\le a\log(B+2)\). The inequality \(\log x\le4x^{1/4}\) for
\(x\ge1\) shows \(\ell(B)\le5a B^{1/4}\le B\) at the stated threshold.
For the corresponding indices, \(i+2\le2(B+2)\). Since \(\log2>1/2\),
one obtains \[
 h_B\le4000a\log^2(B+2),\qquad
 q(B)\le B/1000+4002a\log^2(B+2).
\] Also \(\log^2(B+2)\le16\sqrt{B+2}\le24\sqrt B\). Using
\(\sqrt B\ge400000a\), the last bound is at most \[
 \left(\frac1{1000}+\frac{96048}{400000}\right)B
       =\frac{96448}{400000}B<B/2.
\] The logarithmic inequalities follow from the exponential series and
\(\log2=\int_1^2x^{-1}\,dx>1/2\); no numerical fit is used.

The macro failure estimate (S.macrodeficit) satisfies the explicit bound
\[
 1-p_B\le \frac{D_{\rm mac}}{(B+2)^9}.
\] Indeed \(\ell(B)\le(L+1)(B+2)\), and
\(e^{-c_{\delta/4}\ell(B)}\le(B+2)^{-c_{\delta/4} L}\le(B+2)^{-10}\).
Both marker errors are at most \(C_6(1000/B)^6\). Pair (T.stopped) at
\(k',k,q(B)\) with (G.hybridcapacity); all these are positive marker
levels once \(B\ge B_{\rm cap}\). The marked increments satisfy

\[
 |Z^{\rm hyb}_{t,j+1}(M)-Z^{\rm hyb}_{t,j}(M)|
             \le K_{\rm var}P_t B_j^{-4}.             \tag{G.increment}
\]

This uses \((B+1)^2\le4B^2\), the boundary bound, and the two distinct
mixing costs. The current marker in \(Z^{\rm hyb}_{t,j}\) is always
\(\rho_{\lceil B_j/1000\rceil}\).

The visited \(B_j\)'s are increasing integers. For \(B_0\ge2\), \[
 \sum_{n\ge B_0}n^{-4}
 \le\int_{B_0-1}^\infty x^{-4}\,dx
 =\frac1{3(B_0-1)^3}\le3B_0^{-3}.
\] Consequently the total continuation error bound, including its first
macro, is at most \(3K_{\rm var}P_tB_0^{-3}\). The bound is uniform in
the splice.

\subsubsection{The graft theorem and the fixed-root
quantifiers}\label{the-graft-theorem-and-the-fixed-root-quantifiers}

\textbf{Theorem 4.2 (finite graft).} At all sufficiently late splices
\(t\), the construction above is physically realized and, for every
\(j\ge0\) and every positive odd root \(M\ge16^{b_0}\),

\[
 |Z^{\rm hyb}_{t,j}(M)-Z_t(M)|\le\Delta_t,\qquad
 \Delta_t=D_t^{\rm tr}+3K_{\rm var}P_tB_0^{-3}
                     \longrightarrow0.              \tag{G.graft}
\]

Each hybrid marked sequence has a nonnegative limit, with the same
bound. If the fixed pool satisfies (G.marks), then for every \(\eta>0\)
there is one finite common splice \(t\ge N\) such that

\[
 \sum_{M\in\mathcal R}\frac{Z^{\rm hyb}_{t,j}(M)}M
                  \ge W-\eta\qquad(j\ge0).            \tag{G.pool}
\]

The same holds for its limit. Neither the root pool nor \(W\) depends on
\(\eta\), the stage or any subsequent counting cutoff.

\emph{Proof.} Choose \(t\) beyond the offset threshold, with \(E\ge256\)
and \(B_0\ge B_{\rm cap}\). The realization argument validates the
finite transition comparison and every continuation comparison. Sum
(G.increment) and (G.transitiondebit) to obtain (G.graft). Absolute
summability gives the limit and preserves nonnegativity.

The transition error bound has already been shown to tend to zero. For
the other term, (G.prefix) and \(B_0\ge\sqrt{b_t}/16\) imply \[
 P_tB_0^{-3}
 \le4096C_{\rm in}b_0^{-3/2}(t+1)^3
                         (g/\gamma^{3/2})^t\longrightarrow0,
\] because \[
 \gamma^3-g^2=\frac{16263}{8000000}>0 .
\] All thresholds and constants are independent of the root and of the
chosen later splice; they are effective from the displayed rules and the
effective stopped-law constants.

Finally fix the pool and let \(S=\sum_{M\in\mathcal R}1/M>0\). Choose a
single \(t\ge N\) with \(\Delta_tS<\eta\). Use \(Z_t(M)\ge z_M\) and sum
(G.graft) with the positive coefficients \(1/M\). This proves (G.pool)
for the pooled marks. If \(\eta<W\), at least one retained family is
nonempty at every stage. The choice of \(t\) is made before a physical
cutoff is introduced. \(\square\)

\subsubsection{State supplied to the terminal
construction}\label{state-supplied-to-the-terminal-construction}

For the convergence-to-one specialization, suppose the fixed pool is a
convergent antichain satisfying (W.antichain), with specified finite
root-to-one paths. This includes (R.pool). For the fixed pool and
splice, let \[
 A_t^{\max}=\sum_{r<t}(2b_r+m_{b_r}),\qquad
 T_t^{\max}=\sum_{r<t}(3b_r+m_{b_r}).
\] The fixed depths and valuation windows give these upper bounds on
incoming valuation and ordinary step count. In particular
\(\omega_{\rm pre}\ge2^{-A_t^{\max}}\). Let \(M_-=\min\mathcal R\),
\(M_+=\max\mathcal R\), and
\(T_{\mathcal R}=\max_{M\in\mathcal R}\tau_1(M)\), finite by the
specified paths. Immediate predecessors of one are a special case. For
every retained source at a central count \(B=B_j\),

\[
 \begin{split}
 (\mu_Y-\delta)B+\log_2(M_--C_*)
     &\le\log_2x
       \le(\mu_Y+\delta)B+\log_2M_++A_t^{\max},\\
 \tau_1(x)&\le(\mu_R+\delta)B+T_t^{\max}+T_{\mathcal R}.
 \end{split}                                         \tag{G.terminalstate}
\]

Indeed \(x=(M-C_{\rm total})2^{Y_{\rm app}}/\omega_{\rm pre}\); use
\(0\le C_{\rm total}\le C_*<M_-\), the two slope bounds, and
(G.totalcorridor). The ordinary step count is the actual sum \(A+d\),
and adding the root-to-one path gives the second line. These
inequalities are uniform over the whole fixed finite pool, even if some
root families are empty.

The terminal construction will use these bounds to obtain sources in a
common interval at every sufficiently large scale. It must retain the
same histories, weights and one fixed splice throughout.

\subsubsection{Connection to the terminal
construction}\label{connection-to-the-terminal-construction}

The seed used here is the fixed-depth family (G.fixedseed). The
estimates above control the transition and continuation errors uniformly
in the root. Reference mixing and the persistent seed-mark premise
(G.marks) are the two remaining inputs to this construction; the later
sections prove them with the choices needed here. The next step is to
place the resulting sources in short intervals at every sufficiently
large scale.

\subsection{5. Terminal sources at every sufficiently large
scale}\label{chapter05}

The preceding graft preserves a fixed pool's marked mass while
controlling the displacement and ordinary step count of its histories.
Here we place the outer sources in a short multiplicative interval at
every large scale, compress their terminal overshoot, and count each
physical source once. This is the interface used by all the later
density bounds.

The shifted first-crossing barrier follows {[}3, §3{]}; terminal scale
selection, even overshoot compression and the reference fan follow {[}3,
§5{]}. We prove the probability and integer-trajectory estimates needed
here, including the ordinary clock for the compressed sources.

\subsubsection{Graft and terminal parameter
lookup}\label{terminal_notation}

The numerical construction below uses \(\theta=1/1000\). The
parameterized source theorem allows every fixed \(0<\theta\le1/1000\);
the table records both choices.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Quantities
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Role and order of choice
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Definition
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\mathcal R,W\) & Fixed roots and persistent score, chosen before the
clock; counting also uses nonrecurrence & (G.marks), (W.antichain) \\
\(y_\star,T_{\mathcal R}\) & Fixed target and finite maximum
root-to-target path length; \(y_\star=1\) in the convergence
construction & (G.terminalstate), (N.targetfamily) \\
\(\theta,\delta=\theta/20\) & Terminal ratio and concentration
tolerance; positive and fixed before the splice & (N.everyclock),
(N.parammargin) \\
\(L,\ell(B),E_i\) & Macro-block length
\(\ell(B)=\lceil L\log(B+2)\rceil\) and global word precisions; \(L\)
depends on \(\delta\) & (S.schedule), (S.precision) \\
\(t,B_0,B\) & Seed splice index, initial appended block count, and
current appended block count & (G.transition), (G.terminalstate) \\
\(\mu_Y,\mu_R\) & Mean binary displacement and ordinary step cost per
stopped block & (S.means) \\
\(\widetilde\mu_Y,\widetilde\mu_R\) & Rational centers for the inner
corridor; concentration is used at tolerance \(\delta/4\) & (S.centers),
(S.innercorridor) \\
\(b=\lfloor\theta B\rfloor,\ k=\lceil\theta B\rceil\) & Terminal size
and reference level, growing with the stage & (N.stage),
(N.everyclock) \\
\(w_b,l_b,h_b,e_b,r_b\) & Crossing window, overshoot scale and range of
terminal shifts & (N.parameters) \\
\(u,K=e_b\) & Parent-dependent barrier shift and retained overshoot cap
& (N.words), (N.stage) \\
\(I_B,R_X\) & Common interval of counting cutoffs and actual
source-shell radius & (N.common), (N.everyclock) \\
\end{longtable}
}

Here \(B\) counts stopped reference blocks; it is not the number of
valuation letters. The seed sizes \(b_j\) and the terminal size \(b\)
are distinct. After the clock and tolerance are fixed, the splice and
its schedules stay fixed while \(B,b,k\) grow with the counting cutoff.

\subsubsection{A finite terminal family and its exact reference
deficit}\label{a-finite-terminal-family-and-its-exact-reference-deficit}

Let \(\lambda=\log_2 3\) and \(J(v)=\lceil\lambda v\rceil\) for
nonnegative integers \(v\), with \(J(0)=0\). For an integer \(b\ge200\),
put

\[
 w_b=\lfloor3b/5\rfloor,\quad l_b=b-w_b,\quad h_b=b+w_b,
 \quad e_b=\lfloor b/100\rfloor,\quad
 r_b=2w_b-J(w_b)-2e_b.                               \tag{N.parameters}
\]

The integer \(r_b\) is nonnegative. More precisely,

\[
 \frac{229}{1000}b-2\le r_b
       \le\frac35(2-\lambda)b,\qquad e_b\ge b/200.    \tag{N.radius}
\]

Indeed \(\lambda<317/200\), as \(3^{200}<2^{317}\). Using
\(w_b\ge3b/5-1\), \(J(w_b)\le\lambda w_b+1\), and \(e_b\le b/100\) gives
the lower bound with additive loss less than two. The upper bound
follows from \(J(w_b)\ge\lambda w_b\) and \(e_b\ge0\). The last floor
inequality holds for every \(b\ge200\).

For an integer \(0\le u\le2r_b\), define the nondecreasing integer
barrier

\[
 H_{b,u}(s)=2b+J((s-b)_+)-J((b-s)_+)+u-r_b.           \tag{N.barrier}
\]

For an inverse word \(v=(k_1,\ldots,k_d)\), write
\(A_s=\sum_{i\le s}k_i\). For an integer cap \(K\ge0\), let
\(\mathcal V(b,u,K)\) consist of words satisfying

\[
 l_b<d\le h_b,\quad A_s<H_{b,u}(s)\ (l_b\le s<d),
 \quad 0\le A_d-H_{b,u}(d)\le K.                    \tag{N.words}
\]

The miss at \(l_b\) is required; the first crossing is the first one
after that depth, not necessarily the first one from depth zero. This
family is finite, since depth and total valuation are bounded, and
prefix-free: a proper extension of a selected word already has its
eligible crossing. Its unnormalized reference mass is
\(p(b,u,K)=\sum_{v\in\mathcal V(b,u,K)}2^{-A_d}\).

\textbf{Lemma 5.1 (two endpoint tails and overshoot).} Uniformly over
the indicated integers \(b,u,K\),

\[
 1-p(b,u,K)\le2e^{-b/64000}+2^{-(K+1)}.              \tag{N.deficit}
\]

\emph{Proof.} In the geometric reference law, put \(S_s=A_s-2s\). The
exact endpoint identities are

\[
 H_{b,u}(l_b)-2l_b=2e_b+u,\qquad
 H_{b,u}(h_b)-2h_b=u-2r_b-2e_b.                     \tag{N.endpoints}
\]

If the lower-endpoint miss or subsequent crossing by \(h_b\) fails, then
\[
 S_{l_b}\ge2e_b\quad\hbox{or}\quad S_{h_b}<-2e_b.
\] For the second implication, a miss at \(l_b\) with no eligible hit
leaves \(A_{h_b}<H_{b,u}(h_b)\le2h_b-2e_b\). This is an event on the
incoming state and its reference continuation.

The exact waiting-time correspondence used in (S.binomial) gives

\[
 \begin{split}
 \Pr(S_{l_b}\ge2e_b)
 &=\Pr\{\operatorname{Bin}(2l_b+2e_b-1,1/2)\le l_b-1\},\\
 \Pr(S_{h_b}<-2e_b)
 &=\Pr\{\operatorname{Bin}(2h_b-2e_b-1,1/2)\ge h_b\}.
 \end{split}                                         \tag{N.coin}
\]

The respective distances from the binomial means are both \(e_b+1/2\).
Both numbers of trials are positive, and at most \(16b/5\): for the
first, \(2l_b+2e_b-1\le(41/50)b+1\le b\); for the second use
\(h_b\le8b/5\). The fair-coin Chernoff bound proved in the stopping
section and \(e_b\ge b/200\) therefore bound each probability by \[
 \exp\left(-\frac{2(e_b+1/2)^2}{16b/5}\right)
 \le e^{-b/64000}.
\]

For an eligible first-hit prefix ending at depth \(d-1\), let
\(a=H_{b,u}(d)-A_{d-1}\). The preceding miss and monotonicity of the
barrier imply \(a\ge1\). Conditional on the next valuation being at
least \(a\), the probability that it exceeds \(a+K\) is exactly
\(2^{-(K+1)}\). Sum over disjoint first-hit events. The overshoot
failure has mass \(2^{-(K+1)}\) times the uncapped crossing mass, hence
at most \(2^{-(K+1)}\). This proves (N.deficit). \(\square\)

\subsubsection{Physical realization, compression, and a sharp
shell}\label{physical-realization-compression-and-a-sharp-shell}

For a terminal parent \(y\ge16^b\), every residue-compatible word in
\(\mathcal V(b,u,K)\) is physically realized. In fact (S.offset) gives

\[
 0\le C_v\le(3/2)^d-1<2^b,\qquad
 C_v/y<\eta_b:=8^{-b}.                              \tag{N.offset}
\]

Here \(d\le8b/5\) and \((3/2)^8<2^5\). Compatibility gives integrality
of every prefix by (T.injection); the strict offset margin gives
positivity, oddness and the exact valuations by (W.inverse). This
applies to all caps, not only to the compressed family. If the parent is
a multiple of three, no nonempty inverse word is compatible; its
positive-level marker is also zero.

The terminal \emph{overshoot} is the excess of the total valuation over
its crossing barrier. The next lemma reduces an arbitrary retained
overshoot to zero or one by removing an even number from the last
valuation. The resulting source relation leads to an affine family,
called the \emph{fan}.

For \(j\ge0\) put

\[
 F_j(x)=4^jx+\frac{4^j-1}{3},\qquad
 H_k(x)=\sum_{j\ge0}4^{-j}\rho_k(F_j(x)).              \tag{N.fan}
\]

The second series is convergent, since \(\rho_k\) is a bounded function
on a finite residue group. All its arguments are reduced modulo \(3^k\).
Thus \(H_k(x)\) combines all the reference factors in the fan, with
their relative weights. Keeping the index of a fan member will preserve
the identity of the original history during compression.

\textbf{Lemma 5.2 (even overshoot compression).} A physical word with
overshoot \(O\le K\) has a unique image consisting of a word with
overshoot at most one and the integer \(j=\lfloor O/2\rfloor\). Its
parent, earlier inverse endpoints, shift and depth are unchanged. If
\(x\) and \(v\) are the reduced source and complete physical weight, the
original source and weight are

\[
 x_{\rm old}=F_j(x),\qquad v_{\rm old}=4^{-j}v.        \tag{N.compress}
\]

\emph{Proof.} Subtract \(2j\) from the last valuation. If the preceding
total is \(A_{d-1}\), the old last valuation is
\(H_{b,u}(d)-A_{d-1}+O\), whose first term is at least one. The new
valuation is positive and its overshoot is zero or one. Earlier misses
and the first-crossing depth are unchanged. Removing an even number
preserves last-step admissibility modulo three. The reduced word has the
same offset bound (N.offset), so every inverse endpoint remains positive
and odd.

At the common penultimate endpoint, the identity \(3F_j(x)+1=4^j(3x+1)\)
gives the source formula. The total valuation has fallen by \(2j\),
giving the weight formula. Raising that last valuation by \(2j\)
recovers the original word. Thus the map is injective while the fan
index is retained. \(\square\)

Define

\[
 g_b=2(1-\eta_b),\quad
 L_b(y)=\frac{4^b y}{4\,2^{r_b}3^b},\quad
 L_b^\sharp(y)=g_bL_b(y),\quad
 \mathcal R_b=\frac{16}{1-\eta_b}.                    \tag{N.scales}
\]

\textbf{Lemma 5.3 (source bounds after compression).} Every compatible
terminal source with overshoot at most one satisfies

\[
 2^uL_b^\sharp(y)\le x
       \le\frac8{1-\eta_b}\,2^uL_b^\sharp(y).         \tag{N.shell}
\]

\emph{Proof.} For \(d=b+v\), the rounding error \(J(v)-\lambda v\)
belongs to \([0,1)\); for \(d=b-v\), its negative belongs to \((-1,0]\).
Consequently, with overshoot at most one, \[
 \tfrac12(4/3)^b2^{u-r_b}
       \le2^{A_d}3^{-d}\le4(4/3)^b2^{u-r_b}.
\] Use \(x=(y-C_v)2^{A_d}3^{-d}\), (N.offset), and the definition of
\(L_b^\sharp\). \(\square\)

For every \(L_b^\sharp(y)<X\le2^{2r_b}L_b^\sharp(y)\), choose the least
integer \(u=u(y,X)\) with \(2^uL_b^\sharp(y)\ge X\). Then

\[
 1\le u\le2r_b,\quad
 X\le2^uL_b^\sharp(y)<2X,\quad
 X\le x<\mathcal R_bX.                              \tag{N.selector}
\]

The strict lower endpoint explains why the chosen shift is at least one;
the reference estimates also include the unused boundary shift zero. The
ratio \(\mathcal R_b\) tends to 16. The offset estimate (N.offset) gives
the stated finite-radius correction.

\subsubsection{One common interval for the fixed
pool}\label{one-common-interval-for-the-fixed-pool}

Assume (T.mix) with \(\epsilon_k\le C_6/k^6\), and the admissible pool
and persistent marks (G.marks), with the convergent antichain specified
at (G.terminalstate). Fix a sufficiently late graft as in (G.graft). Its
current appended counts are \(B=B_j\), with \(B_{j+1}=B_j+\ell(B_j)\).
Write

\[
 b=\lfloor B/1000\rfloor,\quad k=\lceil B/1000\rceil,
 \quad K=e_b,\quad \delta=1/20000.                  \tag{N.stage}
\]

From (G.terminalstate), there are fixed constants \(c_-,c_+,c_\tau\),
uniform over the whole finite pool, such that every current endpoint
\(y\) satisfies

\[
 (\mu_Y-\delta)B+c_-\le\log_2y\le(\mu_Y+\delta)B+c_+,
 \quad \tau_1(y)\le(\mu_R+\delta)B+c_\tau.            \tag{N.central}
\]

These constants include the chosen finite seed/graft and the root-to-one
paths. They do not depend on the terminal cutoff or later stage. Since
\(\mu_Y\ge3\), all these endpoints satisfy \(y\ge16^b\) eventually. We
always work beyond that threshold and \(b\ge200\).

Put \[
 a(B)=\log_2g_b+(2-\lambda)b-r_b-2,
\] \[
 A(B)=(\mu_Y+\delta)B+c_++a(B),\qquad
 D(B)=(\mu_Y-\delta)B+c_-+a(B)+2r_b,
 \quad I_B=(2^{A(B)},2^{D(B)}].                      \tag{N.common}
\]

Every \(X\in I_B\) is in the selector interval for every retained
endpoint: its lower endpoint dominates all \(L_b^\sharp(y)\), and its
upper endpoint is below all \(2^{2r_b}L_b^\sharp(y)\). The interval
(N.common) uses the fixed deterministic bounds for the whole pool.

\textbf{Lemma 5.4 (coverage of a half-line).} At all sufficiently late
central stages \(I_B\) is nonempty, consecutive intervals overlap, and
their union contains every sufficiently large real number. A stage
chosen for \(X\to\infty\) necessarily has \(B\to\infty\).

\emph{Proof.} From (N.radius) and \(b\ge B/1000-1\),

\[
 D(B)-A(B)=2r_b-2\delta B+c_--c_+
       \ge\frac{179}{500000}B-C                    \tag{N.room}
\]

for a fixed \(C\). To check consecutive overlap, use the deterministic
endpoints themselves. If \(b'\ge b\), the floor and ceiling formulas
give \(w_{b'}-w_b\le(3/5)(b'-b)+1\), \(e_{b'}-e_b\le(b'-b)/100+1\), and
\(J(w_{b'})-J(w_b)\le\lambda(w_{b'}-w_b)+1\). Thus
\(|r_{b'}-r_b|\le3(b'-b)+7\). Also \(|\log_2g_{b'}-\log_2g_b|\le1\).
With \(B'=B+\ell(B)\), we have \(b'-b\le\ell(B)/1000+1\), so both
\(|A(B')-A(B)|\) and \(|D(B')-D(B)|\) are \(O(\log(B+2))\). All
constants here were fixed with the graft. This logarithmic change is
smaller than the positive linear width in (N.room), proving both
inequalities needed for consecutive intersection.

Finally (N.radius) gives \(a(B)\ge\log_2g_b+(2/5)(2-\lambda)b-2\), which
tends to infinity. Both interval ends therefore tend to infinity. Their
consecutive intersections make the tail union an interval unbounded
above, hence it contains a half-line. Any fixed finite collection of the
\(I_B\)'s is bounded. Thus selecting an interval containing an
increasingly large \(X\) forces its stage to increase. \(\square\)

\subsubsection{Controlling the parent-dependent terminal
choice}\label{controlling-the-parent-dependent-terminal-choice}

For each \(X\in I_B\), append \(\mathcal V(b,u(y,X),K)\) to each current
endpoint \(y\), retaining the complete history. Let
\(Z^{\rm ter}_{B,X}(M)\) be its physical mass at root \(M\), marked by
\(\rho_k\) at the original, uncompressed outer source. Write
\(Z^{\rm hyb}_{B}(M)\) for the current graft mark.

The terminal family depends on \(y\), so a single common-family transfer
cannot be applied to all parents at once. Partition them by their
selected integer shift. There are at most \(2r_b+1\le2b+1\le B\) groups
at the stages under consideration. Each restricted histogram inherits
(G.hybridcapacity) without renormalization.

Use the ambient level \(q=h_b+k\), child marker \(k\), and old marker
\(k\) in (T.stopped). At \(B\ge200000\), \[
 q\le\tfrac{13}{5}b+1\le\tfrac{13}{5000}B+1\le B/2,
 \qquad 3^q\beta^B\le1.
\] The all-level graft capacity is therefore applicable, and every
compatible terminal branch is physical by (N.offset). Sum the
comparisons only after restricting to the actual shift groups. It
follows that

\[
 \sup_{X\in I_B}|Z^{\rm ter}_{B,X}(M)-Z^{\rm hyb}_{B}(M)|
 \le d_B:=\frac23 P_t(B+1)^2(C_*+1)(2r_b+1)
       \left(\frac{2C_6}{k^6}+2e^{-b/64000}+2^{-(e_b+1)}\right)
 \longrightarrow0.                                \tag{N.payment}
\]

Here \(P_t,C_*\) are the fixed graft constants. The limit is uniform in
\(M\) and \(X\): \(k\ge B/1000\), \(b\ge B/2000\) eventually, and the
right side is \(O(P_tB^{-3})\) plus polynomial factors times decaying
exponentials. Both marker substitutions, the selected-family deficit,
the shift count, and the level boundary are included in this bound.

\subsubsection{Aggregate source weights and the terminal
fan}\label{aggregate-source-weights-and-the-terminal-fan}

Replace each terminal family by its physically realized family with
overshoot at most one, retaining the same central histories,
parent-dependent shift, and fixed stage. Count each complete reduced
history just once, not once for each original that compresses to it. For
a reduced history \(z\) from root \(M\), denote its weight and source by
\(v(z)\) and \(x_z\).

At a fixed root \(M\) in the convergent antichain, a source determines
its complete forward orbit and cannot visit \(M\) twice. Reversing its
uniquely determined word recovers the seed cuts, the fixed transition
stops, and the prescribed subsequent stopped-block and macro cuts. The
current parent is then determined, its shift is the selector \(u(y,X)\),
and the terminal word is fixed. Thus a source supports at most one
complete reduced history at this stage.

The affine identity gives \(x_zv(z)\le M\). The pool satisfies
(W.antichain), so (W.poolcharge) applies after identifying reduced
histories. After division by the root and grouping by actual source,
this gives

\[
 a_x:=\sum_{M\in\mathcal R}\frac1M
             \sum_{z:x_z=x}v(z)\le\frac1x.           \tag{N.charge}
\]

By (N.compress), originals inject into pairs \((z,j)\). First sum only
this finite image, then enlarge to all reduced histories and all
\(j\ge0\), using nonnegativity. The normalized original terminal mark
satisfies

\[
 \mathscr A_{B,X}:=\sum_{M\in\mathcal R}
                      \frac{Z^{\rm ter}_{B,X}(M)}M
       \le\sum_x a_xH_k(x).                         \tag{N.fancharge}
\]

The fan index is summed only in the marked inequality. The reduced
source weights in (N.charge) count each history once at the single
selected stage.

\subsubsection{Fine precision and the reduced-source
clock}\label{fine-precision-and-the-reduced-source-clock}

For any current endpoint \(y\), the lower end of the common interval
gives \[
 X>L_b^\sharp(y)
   \ge\frac{g_b16^b}{4\,3^b},
\] because \(r_b\le2b\). Since \(k\le b+1\),

\[
 \frac{3^k}{X}\le\frac{12}{g_b}(9/16)^b
                  \longrightarrow0.                \tag{N.precision}
\]

This includes the genuine ceiling case \(k=b+1\). The limit is uniform
over all cutoffs in the common interval. Also \(k\to\infty\) with the
selected stage.

For every terminal word of cap \(K=e_b\), monotonicity of \(J\),
\(u-r_b\le r_b\), and the exact radius identity imply \[
 A_d\le2b+J(w_b)+r_b+e_b=2b+2w_b-e_b,
 \quad A_d+d\le3b+3w_b-e_b\le\frac{24}{5}b.
\] The family with overshoot at most one has the same last bound, since
\(e_b\ge2\). Thus the looser retained coefficient \(481/100\) also
bounds its terminal step count.

The reduced source itself is eventually at least its current parent:
from (N.shell), \(u\ge0\), and (N.radius), \[
 \log_2\frac{x}{y}
 \ge\log_2g_b+(2-\lambda)b-r_b-2
 \ge\log_2g_b+\frac25(2-\lambda)b-2>0.
\] Combining this size bound with (N.central) gives, uniformly over
reduced sources and cutoffs, \[
 \limsup \frac{\tau_1(x)}{\log x}
 \le\frac{\mu_R+\delta+481/100000}
             {(\log2)(\mu_Y-\delta)}.               \tag{N.clock}
\] Here the limit runs through the central stages, and fixed prefix/root
step counts are already included in \(c_\tau\). The denominator is a
lower bound on the logarithm of the reduced source, not that of its
larger original.

By (S.means), the right side is decreasing in \(\mu_Y\ge3\). At three it
is \[
 \frac9{(3-\delta)\log(4/3)}
       +\frac{\delta+481/100000}{(3-\delta)\log2}
 <\frac{1747479290400}{167532267749}
 <\frac{10431}{1000}.                                \tag{N.clockmargin}
\] For a short exact verification, the positive atanh series
\(\log((1+z)/(1-z))=2\sum_{j\ge0}z^{2j+1}/(2j+1)\) gives
\(\log(4/3)>2(1/7+1/(3\cdot7^3)+1/(5\cdot7^5))\) and
\(\log2>2(1/3+1/(3\cdot3^3)+1/(5\cdot3^5))>693/1000\). Substituting
these lower bounds gives the displayed rational upper bound; the final
cross-multiplied gap is \[
 10431\cdot167532267749
       -1000\cdot1747479290400=49794489819>0.
\] The series follows by integrating the geometric series on \([0,z]\).
Because (N.clock) is uniform, increasing the stage threshold for each
fixed finite extension ensures that every later reduced source satisfies
the literal ordinary step bound \(\tau_1(x)\le(10431/1000)\log x\).

\subsubsection{The all-scale physical source-family
theorem}\label{the-all-scale-physical-source-family-theorem}

\textbf{Theorem 5.5.} Suppose the mixing and finite-pool premises of
(G.marks) hold with certified score \(W>0\), and the pool is a
convergent antichain as specified at (G.terminalstate). For every
\(\varepsilon>0\) and every fixed \(\Lambda>16\), one can choose one
finite common graft and a threshold \(X_0\) such that, for every real
\(X\ge X_0\), there are a finite set of odd sources \(S_X\), nonnegative
weights \(a_x\), a level \(k(X)\), and a normalized original terminal
mark \(\mathscr A_X\) satisfying

\[
 \begin{split}
 S_X&\subseteq[X,\Lambda X)\cap
          \{x:\tau_1(x)\le(10431/1000)\log x\},\qquad a_x\le1/x,\\
 W-\varepsilon&\le\mathscr A_X\le\sum_{x\in S_X}a_xH_{k(X)}(x),\\
 k(X)&\longrightarrow\infty,\qquad 3^{k(X)}/X\longrightarrow0.
 \end{split}                                        \tag{N.sourcefamily}
\]

The fixed pool and \(W\) do not depend on \(\varepsilon,\Lambda,X\). The
graft and its schedules are fixed before \(X\); its selected terminal
stage and shift families may depend on \(X\).

\emph{Proof.} Put \(a=\min\{\varepsilon/2,W/4\}>0\). Use (G.pool) to fix
one common graft with central normalized marks at least \(W-a\) at every
later stage. The reciprocal-root sum \(S=\sum_{M\in\mathcal R}1/M\) is
fixed and finite. By (N.payment), \(Sd_B<a\) eventually, so
\(\mathscr A_{B,X}\ge W-2a\ge W-\varepsilon\) uniformly on \(I_B\). In
particular positive original terminal mass is retained.

Increase this fixed stage threshold until the common intervals cover
their tail, \(\mathcal R_b<\Lambda\), and the reduced-source clock
holds. For every sufficiently large \(X\), select one of these intervals
containing it and take its whole pooled reduced family. Apply
(N.selector), (N.charge), and (N.fancharge). The stage must tend to
infinity with \(X\), so (N.precision) gives both final limits. All
limiting assertions are uniform over the cutoffs in each selected
interval. The graft is fixed at the chosen positive error tolerance.
\(\square\)

\subsubsection{Clocks arbitrarily close to the stopped-mean
ratio}\label{clocks-arbitrarily-close-to-the-stopped-mean-ratio}

Put \(c_0=3/\log(4/3)\). The fixed numerical construction above has a
parameterized version with the same incoming pool and score.

\textbf{Theorem 5.6 (parameterized source families).} Under the mixing
and persistent-pool hypotheses of (G.marks), with the same convergent
antichain, for every fixed \(c>c_0\), every \(\varepsilon>0\), and every
fixed \(\Lambda>16\), the conclusion of (N.sourcefamily) holds with
\(c\log x\) in place of \((10431/1000)\log x\). More precisely, the same
fixed score \(W\) and root pool admit sources satisfying \[
 \begin{split}
 S_X&\subseteq[X,R_XX)\cap\{x:\tau_1(x)\le c\log x\},
       \qquad 0\le a_x\le1/x,\\
 W-\varepsilon&\le\mathscr A_X\le
                    \sum_{x\in S_X}a_xH_{k(X)}(x),\\
 R_X&<\Lambda,\quad R_X\longrightarrow16,\quad
 k(X)\longrightarrow\infty,\quad3^{k(X)}/X\longrightarrow0.
 \end{split}                                         \tag{N.everyclock}
\] One finite graft and its schedules are fixed before all sufficiently
large real \(X\). They may depend on \(c,\varepsilon,\Lambda\); the root
pool and \(W\) do not.

\emph{Proof.} We check each estimate affected by the new parameter. Fix
a rational \(0<\theta\le1/1000\), put \(\delta=\theta/20\), choose
rational centers (S.centers), and choose concentration constants
\(C_{\delta/4},c_{\delta/4}\) at tolerance \(\delta/4\), with an integer
\(L\ge1\) satisfying \(c_{\delta/4} L>10\). Use the decidable inner
selectors (S.innercorridor) in the transition and macroblocks. Retain
the stopped law, \(\beta=1/8\), global precisions (S.precision), and
seed families. Use the same macro schedule with this \(L,\delta\), and
replace every appended marker level by \(\lceil\theta B\rceil\). All
these choices precede the splice.

At a splice \(t\), retain \(E=\lfloor\sqrt{b_t}\rfloor\),
\(B_0=\lfloor E/4\rfloor\), and \(Q=2b_t\), and take
\(k_0=\lceil\theta B_0\rceil\). The transition rejection bound
(G.transitionfailure) holds with the new concentration constants.
Eventually \[
 B_0\ge\sqrt{b_t}/16,\quad
 k_0\ge\theta\sqrt{b_t}/16\ge1,\quad
 B_0(E-1)+k_0\le Q.
\] The unchanged incoming capacity is therefore available at \(Q\). The
two substitutions and rejected mass in (G.transitiondebit) give
\(D_t^{\rm tr}\le C_{\rm tr}(\theta)P_tb_t^{-3}\to0\), using the same
exponential-series bounds as before. The offsets and slopes have not
changed, so (G.offsetabsorption) still proves physical realization of
every compatible branch at a sufficiently late splice.

The new transition and macro corridors still sum to (G.totalcorridor).
Since \(2\delta<1\), the appended tag count is at most \((B+1)^2\), and
the full capacity remains (G.hybridcapacity), including its incoming
multiplier \(P_t\). At a macro start put \(B'=B+\ell(B)\),
\(k=\lceil\theta B\rceil\), \(k'=\lceil\theta B'\rceil\), and
\(q(B)=k'+h_B\). The same depth bound gives \[
 q(B)\le\theta B+4002(L+1)\log^2(B+2)\le B/2
 \quad\bigl(B\ge[400000(L+1)]^2\bigr).
\] Indeed \(\theta\le1/1000\), so the explicit boundary calculation
following (G.tailconstants) applies. With \[
 K_{\rm var}(\theta)=\frac83(C_*+1)
       \bigl(2C_6\theta^{-6}+L+1+C_{\delta/4}\bigr),
\] the increment is at most \(K_{\rm var}(\theta)P_tB^{-4}\).
Consequently the combined transition and continuation error is at most
\[
 \Delta_t(\theta)=D_t^{\rm tr}
                 +3K_{\rm var}(\theta)P_tB_0^{-3}\longrightarrow0.
                                                        \tag{N.paramgraft}
\] The crucial incoming-factor estimate is unchanged: \[
 P_tB_0^{-3}\le4096C_{\rm in}b_0^{-3/2}(t+1)^3
                         (g/\gamma^{3/2})^t\longrightarrow0,
 \qquad \gamma^3-g^2=16263/8000000>0.
\] Thus one sufficiently late common splice meets any prescribed
positive pool tolerance. The constants may grow as
\(\theta\downarrow0\); only a fixed positive \(\theta\) is being used in
this limit.

Now take \(b=\lfloor\theta B\rfloor\), \(k=\lceil\theta B\rceil\), and
\(K=e_b\) at the terminal stage. The state (G.terminalstate) holds with
the new \(\delta\) and fixed prefix constants. Since
\(\mu_Y-\delta>4\theta\), every central endpoint satisfies \(y\ge16^b\)
eventually. Use the same terminal barriers, radii and common intervals
(N.common). Their width is \[
 D(B)-A(B)\ge
       \bigl((458/1000)\theta-2\delta\bigr)B-O(1)
       =\frac{179}{500}\theta B-O(1).                \tag{N.paramroom}
\] Floors and ceilings now give \(b'-b\le\theta\ell(B)+1\); the changes
in both interval endpoints are still \(O_\theta(\log B)\). The positive
linear width implies consecutive overlap, and both endpoints tend to
infinity by the same bound on \(a(B)\). These intervals therefore cover
a half-line at this fixed \(\theta\).

The selected-shift partition still has at most \(2b+1\le B\) groups
eventually. Since \(k\le b+1\), its level is
\(q=h_b+k\le(13/5)b+1\le B/2\) eventually. Formula (N.payment) therefore
holds literally with the new \(b,k\). Its right side is
\(O_\theta(P_tB^{-3})\) plus polynomial factors times exponentials
decaying in \(\theta B\): use \(k\ge\theta B\) and \(b\ge\theta B/2\)
eventually. It tends to zero uniformly over the fixed pool and every
cutoff in the selected interval. This retains both marker costs and the
cost of the parent-dependent choice.

Compression, its injection with a retained fan index, and (N.charge) are
unchanged. The actual radius is still \(16/(1-8^{-b})\to16\). The
ceiling bound \(k\le b+1\) gives (N.precision), so \(3^k/X\to0\) and
\(k\to\infty\). The reduced source is still at least its parent
eventually. Its terminal ordinary step cost is at most
\((481/100)b\le(481/100)\theta B\), hence uniformly \[
 \limsup\frac{\tau_1(x)}{\log x}\le c_\theta:={
       \mu_R+\theta/20+(481/100)\theta\over
                   (\log2)(\mu_Y-\theta/20)}.
                                                        \tag{N.paramclock}
\] Using (S.means) and \(\mu_Y\ge3\) yields \[
 0<c_\theta-c_0
 =\theta\frac{(1+c_0\log2)/20+481/100}
                  {(\log2)(\mu_Y-\theta/20)}<3\theta.
                                                        \tag{N.parammargin}
\] For the strict last bound, \(\log(4/3)>2/7>3/11\) implies \(c_0<11\),
and \(2/3<\log2<7/10\). The numerator of the last fraction is less than
\(1049/200\), whereas three times its denominator exceeds
\(6-1/10000>1049/200\). Choose the fixed rational \(\theta\) also to
satisfy \(3\theta<c-c_0\). Then \(c_\theta<c\), so one eventual
threshold gives the literal clock \(c\log x\) for every later reduced
source.

Finally choose one splice meeting the first half of the desired
normalized mark tolerance, using (N.paramgraft), and then a stage
threshold meeting the terminal half by (N.payment). Enlarge the latter
for the common half-line, radius, size, and clock bounds. The proof of
(N.sourcefamily) now gives (N.everyclock) for every real cutoff beyond
one threshold. The seed, persistent pool and score were fixed before
\(\theta\), so none depends on \(c\). \(\square\)

\subsubsection{Sources reaching a fixed
target}\label{sources-reaching-a-fixed-target}

\textbf{Theorem 5.7 (fixed-target source families).} Let \(y_\star>0\)
be a fixed integer. Suppose a nonempty finite odd pool satisfies
(G.marks) and (W.antichain), and each root has a specified finite
ordinary path to \(y_\star\). Retain the same mixing hypothesis as in
(N.everyclock). For every fixed \(c>c_0\), every \(\varepsilon>0\), and
every \(\Lambda>16\), every conclusion of that theorem holds with
\(\mathcal G_c(y_\star)\) in place of \(\mathcal G_c\): \[
 \begin{gathered}
 S_X\subseteq[X,R_XX)\cap\mathcal G_c(y_\star),\qquad 0\le a_x\le1/x,\\
 W-\varepsilon\le\mathscr A_X\le\sum_{x\in S_X}a_xH_{k(X)}(x),\\
 R_X\to16,\qquad k(X)\to\infty,\qquad3^{k(X)}/X\to0.
 \end{gathered}
                                                        \tag{N.targetfamily}
\] The pool, target and score precede \(c\); the graft and cutoff may
depend on \(c,\varepsilon,\Lambda\). No convergence of \(y_\star\) is
assumed.

\emph{Proof.} The seed realization, variation and graft proofs are
uniform for all odd roots above \(16^{b_0}\). Let \(T_{\mathcal R}\) now
be the maximum of the specified root-to-target path lengths.
Concatenation gives \(\tau_{y_\star}(x)\le A+d+T_{\mathcal R}\) for a
word of total valuation \(A\) and length \(d\). Thus the second line of
(G.terminalstate) and (N.central) holds with \(\tau_{y_\star}\) and this
finite additive constant; all source-size bounds are unchanged.

The terminal selector, shift partition and two marker error bounds
depend on those size bounds and incoming capacity. Their proofs are
unchanged. Nonrecurrence gives a unique root visit and hence the same
complete valuation word and deterministic cuts. After the same
compression identification, (W.poolcharge) supplies (N.charge); the
finite-image injection still supplies (N.fancharge).

The reduced source is at least its parent eventually, and its terminal
ordinary cost is still bounded by \((481/100)\theta B\). Consequently
(N.paramclock) holds for \(\tau_{y_\star}\), with precisely the same
\(c_\theta\). Choose \(3\theta<c-c_0\) and apply (N.parammargin). The
finite target-path cost disappears in that ratio. All interval overlap,
radius and precision statements concern the same constructed sources, so
the final assembly proves (N.targetfamily). \(\square\)

\subsubsection{Why the present estimates stop short of the
endpoint}\label{endpoint_scope}

Every fixed \(\theta>0\) gives \(c_\theta-c_0>0\) in (N.parammargin).
Taking \(\theta\) smaller controls this upper-bound gap but does not
remove it. Setting \(\theta=0\) would instead give \(b=k=0\), outside
the terminal construction, and \(\delta=0\), outside its
positive-tolerance concentration estimates. It also removes the positive
linear width in (N.paramroom), the parameterized form of (N.room), which
makes consecutive cutoff intervals overlap.

The graft constants contain \(\theta^{-6}\), and the limiting arguments
fix \(\theta\) before the splice and cutoff. A shrinking-parameter
construction would require additional uniform control of these errors,
coverage and clock slack. The common lower-density bound for \(c>c_0\)
does not supply that control or pass automatically to \(c=c_0\). The
nonquantitative diagonal consequence (D.vanishingclock) does give an
unspecified vanishing clock loss; it requires no uniform
shrinking-parameter estimates.

\subsubsection{From source families to
density}\label{from-source-families-to-density}

The result above gives the precise interval coverage, aggregate source
weights and ordinary clock needed for counting. Its mixing and
persistent-mark premises are inherited through (G.marks). We now
establish those premises, then return to this source family to derive
the explicit density bound.

\subsection{6. Explicit reference mixing from primitive Fourier
decay}\label{chapter06}

The construction compares reference densities at different ternary
levels. We now bound the error in replacing a finer distribution by the
uniform lift of a coarser one. The explicit Fourier-decay theorem proved
in Appendix E supplies the input. The Fourier decomposition below gives
a bound valid at every finer level; we then optimize its auxiliary
parameter. This error bound controls both the continuing seed
construction and the final conversion from marked mass to source weight.

\subsubsection{The primitive theorem and the quantitative
target}\label{the-primitive-theorem-and-the-quantitative-target}

Use the reference law \(\mu_n\) of (T.law). For a function
\(p:G_n\to\mathbb C\), set

\[
\widehat p(\xi)=\sum_{x\in G_n}p(x)e^{2\pi i\xi x/3^n}.
\]

The Fourier transform is unnormalized. A frequency \(\xi\in G_n\) is
primitive when \(3\nmid\xi\). We first work with any fixed real
\(C\ge1\) satisfying the following input:

\[
 |\widehat{\mu_n}(\xi)|\le C n^{-6409}
 \quad(n\ge1,\ \xi\in G_n,\ 3\nmid\xi).                 \tag{M.primitive}
\]

The canonical numerical choice of \(C\) and the local theorem asserting
this input are given in the final subsection. The proofs up to that
instantiation are uniform in every such \(C\).

Write \(h=\log2\), \(\gamma=\log(4/3)\), \(\lambda=\log3/\log2\), and
fix

\[
 D=C20^{6409},\quad C_6=2D+2,\quad
 m_0=2^{80},\quad A=2314/25.
                                                               \tag{M.constants}
\]

For real \(80\le v\le679/5\), put

\[
 a(v)=6407-\tfrac12hv^2,\qquad q_v=hv,
\] \[
 E_v(x)=2D x^{-a(v)}
 +\frac{32}{q_v^2\log x}x^{1-q_v}
 +2x^{-q_v}+2x^{-q_v-1}\qquad(x\ge m_0).               \tag{M.widthbound}
\]

The target is, for every integer \(1\le m\le n\),

\[
 \operatorname{Osc}(m,n):=
 \sum_{x\in G_n}|\mu_n(x)-3^{m-n}\mu_m(x\bmod3^m)|
 \le\epsilon_m,                                      \tag{M.target}
\] \[
 \epsilon_m=
 \begin{cases}
 \min\{2,C_6m^{-A}\},&m<m_0,\\
 \min\{2,C_6m^{-A},\min_{80\le v\le679/5}E_v(m)\},&m\ge m_0.
 \end{cases}                                         \tag{M.envelope}
\]

Uniform lifting divides each probability at level \(m\) equally among
its \(3^{n-m}\) refinements at level \(n\). Thus
\(\operatorname{Osc}(m,n)\) is the sum of absolute differences from that
lift. The \emph{mixing envelope} \(\epsilon_m\) bounds this error for
every finer level at once.

All logarithms in this section are natural. The coefficient \(C\) is
fixed first. The width \(v\) is fixed during each proof, but every
estimate has the same displayed cutoff throughout its compact range.
Consequently one may optimize \(v\) at a fixed coarse level \(m\); it
never depends on a physical source or on a subsequent counting cutoff.

\subsubsection{A head selected by its first
crossing}\label{a-head-selected-by-its-first-crossing}

Fix \(n\ge m_0\), write \(L=\log n\), and use independent valuations
\(\Pr(K_i=a)=2^{-a}\), \(a\ge1\). Put \(S_i=\sum_{j\le i}K_j\),
\(S_0=0\). For a word \(w=(k_1,\ldots,k_d)\), define its dyadic offset
and its integer cleared offset by

\[
 C(w)=\sum_{i=1}^d3^{i-1}2^{-S_i},\qquad
 B(w)=2^{S_d}C(w)=\sum_{i=1}^d3^{i-1}2^{S_d-S_i}.       \tag{M.offset}
\]

Here the \(S_i\) are the partial sums of that word. The empty offset is
zero. For concatenated words \(w,t\), direct splitting gives

\[
 C(wt)=C(w)+3^{|w|}2^{-S_{|w|}}C(t).                  \tag{M.split}
\]

This is the inverse-prefix orientation of (T.law).

A word is \(v\)-typical at ambient length \(n\) if every nonempty
contiguous subword of length \(r\) has valuation sum within
\(v(\sqrt{rL}+L)\) of \(2r\). Let \(F_{n,v}\) be the failure of this
condition for the full length-\(n\) word. Set

\[
 Q=\lambda n-v^2L.
                                                               \tag{M.gatelevel}
\]

For \(0\le k<n\) and \(0\le l<2n\), the \((k,l)\) head family consists
of typical words of length \(d=k+1\), total \(S_d=l\), with
\(S_k\le Q<S_{k+1}\). Positivity of the valuations makes this crossing
unique. The remaining tail keeps its unrestricted law.

We record explicitly why these families cover every globally typical
word and why their residue maps are injective at the common cutoff.

\textbf{Lemma 6.1 (common scalar margins).} Throughout
\(80\le v\le679/5\) and \(n\ge m_0\), one has \(L>4\) and

\[
 ((3/2)v^2+v)L\le(3/200)n,\qquad
 ((5/2)v^2+v)L\le(3/10)n.                             \tag{M.logbudgets}
\]

Also \(1<\lambda<8/5\), \(693/1000<h<347/500\), and \(2/7<\gamma<1/3\).

\emph{Proof.} The logarithmic bounds follow, for example, from the
positive series \[
 \log\frac{1+t}{1-t}
 =2\sum_{j\ge0}\frac{t^{2j+1}}{2j+1}\quad(0<t<1),
                                                               \tag{M.logseries}
\] obtained by integrating the geometric series. At \(t=1/3\), ten terms
give a lower bound \(H_-\), and the omitted tail is at most \[
 \frac{2\,3^{-21}}{21(1-1/9)}.
\] Direct rational comparison gives \[
 693/1000<H_-<h<H_+:=H_-+
 \frac{2\,3^{-21}}{21(1-1/9)}<693147181/10^9<347/500.
                                                               \tag{M.logbounds}
\] At \(t=1/7\), the first term gives \(\gamma>2/7\); the upper bound
follows from \(\log(1+1/3)<1/3\). Finally \(3>2\) and \(3^5<2^8\) give
the bounds on \(\lambda\).

For \(x>0\), \(\log x\le\sqrt x\). Indeed, with \(z=\sqrt x/2\),
\(\log z\le z-1\) and \(\log2\le1\) imply this inequality. For
\(n\ge2^{80}\), therefore \(L\le\sqrt n\) and \(\sqrt n\ge2^{40}\). Both
coefficients in (M.logbudgets) increase with \(v\). The exact
comparisons \[
 (3/2)136^2+136<(3/200)2^{40},\qquad
 (5/2)136^2+136<(3/10)2^{40}
\] prove the result. Also \(L\ge80h>4\). \(\square\)

\textbf{Lemma 6.2 (head location).} Every globally typical word has a
unique head in the families above. Every nonempty head family satisfies

\[
 20k\le17n,\qquad
 Q<l\le Q+2vL<2n.                                    \tag{M.headlocation}
\]

\emph{Proof.} The second budget implies \(v^2L\le n\), so \(Q>0\). The
inequality \[
 v\sqrt{sL}\le s/10+(5/2)v^2L
                                                               \tag{M.youngindex}
\] follows by completing a square. Applied with \(s=n\), typicality and
(M.logbudgets) give \(S_n\ge(8/5)n>Q\). Thus there is a unique first
crossing at a depth \(k+1\le n\), and its prefix is typical.

For a nonempty head, typicality of its prefix of length \(k\) and
\(S_k\le Q\) give, when \(k>0\), \[
 (19/10)k\le\lambda n+((3/2)v^2+v)L
 <(323/200)n.
\] Hence \(20k<17n\). The case \(k=0\) also satisfies the asserted
bound. The last valuation is at most \(2+v(\sqrt L+L)\le2vL\): use
\(\sqrt L\le L/2\), \(L\ge4\), and \(v\ge17\). Consequently
\(l\le Q+2vL=\lambda n-v(v-2)L<2n\). This proves both coverage and the
stated finite index ranges. \(\square\)

\textbf{Lemma 6.3 (small cleared offset).} Every head satisfies

\[
 0<B(w)<3^n.                                        \tag{M.headsmall}
\]

\emph{Proof.} Its prefix sums obey \(S_i\ge2i-v(\sqrt{iL}+L)\).
Therefore, writing \(j=i-1\), \[
 B(w)\le2^{l-2}\sum_{j=0}^{d-1}
  \exp\{-\gamma j+hv(\sqrt{(j+1)L}+L)\}.
\] Completing a square once more gives \[
 hv\sqrt{(j+1)L}
 \le(3\gamma/4)(j+1)+\frac{h^2v^2L}{3\gamma}.
\] The remaining geometric sum is at most
\((1-e^{-\gamma/4})^{-1}<16<e^{16}\). For the first inequality,
\(\gamma/4>1/14\) and \(e^{1/14}\ge1+1/14>16/15\) suffice. With
\(l\le\lambda n-v^2L+2vL\), it follows that \[
 B(w)<3^n\exp\{Q_*(v)L+K_*\},
\] \[
 Q_*(v)=v^2\left(-h+\frac{h^2}{3\gamma}\right)+3hv,
 \qquad K_*=-2h+3\gamma/4+16.                         \tag{M.headmargin}
\] The bounds in (M.logbounds) give \[
 -h+\frac{h^2}{3\gamma}<-\frac{196637}{1500000},
 \qquad
 Q_*(v)<-\frac{196637}{1500000}v^2+\frac{1041}{500}v.
\] The displayed quadratic is decreasing for \(v\ge80\) and is less than
\(-672\) at 80. Also \(K_*<17\). Since \(L>4\), the exponent is
negative. Positivity of every summand proves the lower bound.
\(\square\)

\textbf{Lemma 6.4 (head injection and its second moment).} At fixed
\(d,l\), the map from a head to \(C(w)\bmod3^n\) is injective. Let
\(p_{k,l}\) be the nonnegative sub-probability mass function on \(G_n\)
obtained by mapping the \((k,l)\) head family with its original iid
weights. Then

\[
 \sum_{y\in G_n}p_{k,l}(y)^2\le2^{-l}.                \tag{M.headL2}
\]

\emph{Proof.} We first show that \(B(w)\), together with \(d,l\),
determines the word. For \(d=1\), its only valuation is \(l\). For
\(d\ge2\), \[
 B(w)-3^{d-1}=2^{k_d}B(k_1,\ldots,k_{d-1}).
\] The shorter cleared offset is odd: its last summand is odd and every
earlier summand is even. Thus \(k_d\) is exactly the 2-adic valuation of
the positive left side. Divide by \(2^{k_d}\), reduce the total from
\(l\) to \(l-k_d\), and induct.

Equality of the source residues, multiplied by the common unit \(2^l\),
gives equality of the cleared offsets modulo \(3^n\). By (M.headsmall)
they are equal as integers, and the preceding decoding applies. Each
accepted head has probability exactly \(2^{-l}\). Injection makes every
occupied atom of \(p_{k,l}\) equal to \(2^{-l}\); hence its squared sum
is \(2^{-l}\sum_y p_{k,l}(y)\le2^{-l}\). Empty families give zero.
\(\square\)

\subsubsection{Tail levels and the squared Fourier
estimate}\label{tail-levels-and-the-squared-fourier-estimate}

For any real vector \(p\) on \(G_n\), define its uniform fiber average
and its oscillation by

\[
 (\mathsf A_{m,n}p)(x)=3^{m-n}
   \sum_{y\equiv x\ (3^m)}p(y),\qquad
 \mathsf O_{m,n}(p)=\|p-\mathsf A_{m,n}p\|_1.
                                                               \tag{M.average}
\]

Projectivity makes \(\mathsf O_{m,n}(\mu_n)=\operatorname{Osc}(m,n)\).
The averaging map is positive, mass-preserving and L1-contracting. For
real vectors \(p,t\) and convolution \((p*t)(x)=\sum_y p(y)t(x-y)\), the
following finite identity is the precise use of Fourier cancellation.

\textbf{Lemma 6.5 (finite collision bound).} If \(1\le m\le n\) and
\(|\widehat t(\xi)|\le\delta\) at every frequency not divisible by
\(3^{n-m}\), with \(\delta\ge0\), then

\[
 \mathsf O_{m,n}(p*t)^2\le
 \delta^2 3^n\sum_y|p(y)|^2.                          \tag{M.collision}
\]

\emph{Proof.} The geometric character sum on a fiber shows that the
Fourier transform of \(\mathsf A_{m,n}\) keeps exactly the frequencies
divisible by \(3^{n-m}\), and sets all others to zero. Orthogonality of
the same characters gives Parseval in the present normalization:
\(\sum_\xi|\widehat p(\xi)|^2=3^n\sum_y|p(y)|^2\). Also
\(\widehat{p*t}=\widehat p\,\widehat t\), by changing variables in the
finite double sum. If \(z=p*t-\mathsf A_{m,n}(p*t)\), these identities
and Cauchy--Schwarz give \[
 \|z\|_1^2\le3^n\sum_y|z(y)|^2
 =\sum_{3^{n-m}\nmid\xi}|\widehat p(\xi)\widehat t(\xi)|^2
 \le\delta^2\sum_\xi|\widehat p(\xi)|^2.
\] This proves the claim, including the empty discarded-frequency set
when \(m=n\). \(\square\)

Now assume \(9n\le10m\le10n\) and consider a nonempty \((k,l)\) head
family. Its length \(d=k+1\) satisfies \(d\le m\): by (M.headlocation),
\(m-k\ge n/20\ge1\). Set \(T=n-d\). Let \(t_{k,l}\) be the law on
\(G_n\) of \(3^d2^{-l}C_T\), using the remaining independent \(T\)
valuations. The selected full-word submass is exactly \[
 c_{k,l}=p_{k,l}*t_{k,l}.                            \tag{M.convolution}
\] Indeed, (M.split) has this form, and the tail is unrestricted and
independent of the head; all heads in this slice have the same \(d,l\).

For a discarded frequency, choose its nonzero representative and put
\(t=\nu_3(\xi)<n-m\). Multiplication by \(2^{-l}\) preserves this
valuation. Since \(d\le m\), one has \(t<T\). The character applied to
\(3^d2^{-l}C_T\) has conductor \(3^r\), where \[
 r=T-t\ge m-k\ge n/20.                               \tag{M.tailconductor}
\] Projectivity identifies its expectation with a primitive Fourier
coefficient of \(\mu_r\), at a unit frequency; hence (M.primitive)
yields \[
 |\widehat t_{k,l}(\xi)|\le Cr^{-6409}
 \le Dn^{-6409}.                                    \tag{M.taildecay}
\] The conductor bound gives the factor \(20^{6409}\).

\textbf{Proposition 6.6 (general-width high-regime estimate).} For
\(80\le v\le679/5\), \(n\ge m_0\) and \(9n\le10m\le10n\), \[
 \operatorname{Osc}(m,n)
 \le2Dn^{-a(v)}+2\Pr(F_{n,v}).                       \tag{M.high}
\]

\emph{Proof.} By (M.collision), (M.headL2) and (M.taildecay), \[
 \mathsf O_{m,n}(c_{k,l})^2
 \le D^2n^{-12818}3^n2^{-l}
 <D^2n^{-12818+hv^2},
\] where the strict crossing \(l>Q=\lambda n-v^2L\) gives
\(3^n2^{-l}<n^{hv^2}\). Taking the square root preserves half the
entropy exponent, before summing any slices.

The first-crossing head events for different \((k,l)\) are disjoint.
Their union includes all globally typical words by (M.headlocation).
Consequently \[
 \mu_n=\sum_{k<n,\ l<2n}c_{k,l}+b,\qquad
 b\ge0,\quad\sum_y b(y)\le\Pr(F_{n,v}).
\] There are at most \(2n^2\) slices. An empty slice contributes zero.
Linearity of averaging, the triangle inequality, and
\(\mathsf O_{m,n}(b)\le2\|b\|_1\) prove (M.high). The prefix families
have not been normalized by their success masses. \(\square\)

\subsubsection{The reference rejection
probability}\label{the-reference-rejection-probability}

The preceding decomposition has isolated the rejected mass. We now bound
that mass directly under the reference law, without charging all
interval lengths at their worst common rate.

\textbf{Lemma 6.7 (geometric log-MGF at its pole).} Put \(X=K-2\) and
\(c=1/h\). Define \(g(s)=\log\mathbb E e^{sX}\) for every real \(s<h\).
For \(0\le\theta<h\), \[
 g(\theta):=\log\mathbb E e^{\theta X}
 =-\theta-\log(2-e^\theta)
 \le\frac{\theta^2}{1-c\theta}.
                                                               \tag{M.mgf}
\] For every \(\theta\ge0\), \(g(-\theta)\le\theta^2\).

\emph{Proof.} Summing the geometric series gives the equality. One has
\(g(0)=g'(0)=0\) and \(g''(\theta)=2e^\theta/(2-e^\theta)^2\). For
\(H(\theta)=\theta^2/(1-c\theta)\), \(H''=2/(1-c\theta)^3\). Their ratio
is \[
 R(\theta)=\frac{e^\theta(1-c\theta)^3}{(2-e^\theta)^2}.
\] It starts at one and is nonincreasing if \[
 F(\theta)=3c(2-e^\theta)-(1-c\theta)(2+e^\theta)\ge0.
\] On \([0,h]=[0,1/c]\), \(F(0)=3(c-1)>0\), \(F(h)=0\), and
\(F''(\theta)=-e^\theta(c+1-c\theta)<0\). Concavity proves \(F\ge0\),
hence \(g''\le H''\). Integrate twice from zero. For the other sign,
\(g''(-\theta)\le2\) for \(\theta\ge0\); the same integration gives
\(g(-\theta)\le\theta^2\). \(\square\)

\textbf{Lemma 6.8 (two-sided sum bound).} For \(r\ge1,z>0\) and
independent copies \(X_1,\ldots,X_r\), \[
 \Pr\{|\textstyle\sum_{i=1}^rX_i|
          \ge2\sqrt{rz}+cz\}\le2e^{-z}.               \tag{M.chernoff}
\]

\emph{Proof.} For either sign apply the exponential Markov inequality at
\(\theta=s/(1+cs)<h\), \(s=\sqrt{z/r}\). The log-MGF bound gives
exponent \(-\theta(2\sqrt{rz}+cz)+r\theta^2/(1-c\theta)=-z\). Add the
two tails. \(\square\)

\textbf{Proposition 6.9 (length-sensitive failure).} With \(q=vh\) and
\(L=\log n\), \[
 \Pr(F_{n,v})\le
 \frac{16}{q^2L}n^{1-q}+n^{-q}+n^{-q-1}.              \tag{M.failure}
\]

\emph{Proof.} For an interval of integer length \(1\le r\le L\), use
\(z=qL+(q/2)\sqrt{rL}\) in (M.chernoff). Writing \(s=\sqrt{r/L}\le1\),
its threshold divided by \(L\) is at most \[
 2s\sqrt{q+(q/2)s}+c(q+(q/2)s)
 \le v+s(2\sqrt{3q/2}+v/2)\le v(1+s).
\] The last inequality is equivalent to \(v\ge24h\), valid on the stated
range. Thus failure of this interval's typicality has probability at
most \(2n^{-q}e^{-(q/2)\sqrt{rL}}\). There are at most \(n\) starts at
each length. The decreasing-integrand comparison and substitution
\(u=\sqrt{xL}\) give \[
 \sum_{r\ge1}e^{-(q/2)\sqrt{rL}}
 \le\int_0^\infty e^{-(q/2)\sqrt{xL}}\,dx
 =\frac8{q^2L}.
\] This proves the first term in (M.failure).

For \(r>L\), use \(z=(q+2)L\). Its threshold is at most
\(v(\sqrt{rL}+L)\), because \[
 v\ge2\sqrt{q+2}+2c.
\] To check this uniformly, use \(h<7/10\), \(c<3/2\);
\((v-3)^2>4((7/10)v+2)\) at \(v=80\), with positive derivative
thereafter. Each long interval therefore fails with probability at most
\(2n^{-q-2}\). Bounding their number by the total \(n(n+1)/2\) gives the
remaining two terms. The strict failure events are contained in the
non-strict tail events just estimated. \(\square\)

Combining (M.high) and (M.failure) gives \[
 \operatorname{Osc}(m,n)\le E_v(n)
 \quad(n\ge m_0,\ 9n\le10m\le10n).                    \tag{M.localmixing}
\]

\subsubsection{From nearby levels to the full compact
envelope}\label{from-nearby-levels-to-the-full-compact-envelope}

For \(m\le r\le n\), projectivity and uniform lifting give \[
 \operatorname{Osc}(m,n)\le
 \operatorname{Osc}(m,r)+\operatorname{Osc}(r,n).      \tag{M.triangle}
\] To see the normalization, insert \(3^{r-n}\mu_r\) between the two
vectors defining \(\operatorname{Osc}(m,n)\). The second difference is
the uniform lift of \(\mu_r-3^{m-r}\mu_m\), whose L1 norm is unchanged.

Every power appearing in (M.widthbound) exceeds 8 throughout the width
range. Indeed \(a(v)\ge a(679/5)>8\) by (M.logbounds), and
\(q_v-1\ge80H_--1>8\). The positive terms are decreasing in \(x\). Since
\((11/10)^8>2\), \[
 2E_v((11/10)x)<E_v(x)\quad(x\ge m_0),                \tag{M.contraction}
\] also for the term with \(1/\log x\), which is decreasing.

\textbf{Theorem 6.10 (all high levels).} For every fixed permitted
width, \[
 \operatorname{Osc}(m,n)\le E_v(m)
 \quad(n\ge m\ge m_0).                               \tag{M.allhigh}
\]

\emph{Proof.} Induct on \(n-m\), simultaneously for all pairs. The equal
case is zero. Put \(r=\lfloor10m/9\rfloor\). Since \(m\ge m_0>90\),
\(r\ge(11/10)m>m\). If \(n\le r\), (M.localmixing) and monotonicity give
\(E_v(n)\le E_v(m)\). Otherwise \(m<r<n\): apply (M.localmixing) to
\((m,r)\), the induction hypothesis to \((r,n)\), and then
(M.triangle)--(M.contraction). The result is at most
\(2E_v(r)\le2E_v((11/10)m)<E_v(m)\). The induction uses the geometric
sequence of intermediate levels. \(\square\)

\textbf{Theorem 6.11 (full quantitative mixing).} The target (M.target)
with the envelope (M.envelope) holds. In particular \[
 \operatorname{Osc}(m,n)\le C_6m^{-2314/25}
 \le C_6m^{-92}\le C_6m^{-6}\quad(1\le m\le n).         \tag{M.powers}
\]

\emph{Proof.} Take \(v_*=6749/50\). Use the ten-term rational bounds
\(H_-\) and \(H_+\) in (M.logbounds); the two margins below exceed
\(7/1000\) and \(1/1000\), respectively. These give \[
 6407-\tfrac12v_*^2H_+>2314/25,\qquad
 v_*H_--1>2314/25.
                                                               \tag{M.exponentguards}
\] For \(m\ge m_0\), (M.allhigh) therefore implies \[
 \operatorname{Osc}(m,n)
 \le m^{-A}\left(2D+\frac{32}{q_{v_*}^2\log m}
                  +\frac2m+\frac2{m^2}\right)
 <(2D+2)m^{-A}=C_6m^{-A}.
\] The bracket after \(2D\) is less than two already with
\(q_{v_*}>80(693/1000)>55\), \(\log m>4\), and \(m\ge2^{80}\). For
\(m<m_0\), both compared vectors are probability masses, so
\(\operatorname{Osc}(m,n)\le2\). On the other hand \(C\ge1\) and
\(A<100\) give \[
 C_6>2\,20^{6409}>2^{25637}>2^{8001}>
 2(2^{80})^A.
\] Thus \(2<C_6m^{-A}\) also in this range.

For each fixed \(m\ge m_0\), \(v\mapsto E_v(m)\) is continuous on the
closed interval \([80,679/5]\), so it attains its minimum. All its
values are bounds for the same \(\operatorname{Osc}(m,n)\); take their
minimum along with the power bound and the universal bound two. This
proves (M.envelope). The two weaker powers follow from \(m\ge1\).
\(\square\)

For the paper's normalized markers the exact identity is \[
 \left\langle|\rho_n-\rho_m\circ\pi_{n,m}|\right\rangle_n
 =\frac23\operatorname{Osc}(m,n)\le\frac23\epsilon_m.   \tag{M.marker}
\] This discharges (T.mix) for the complete retained envelope, and also
its sixth-order specialization used in the finite graft and terminal
source sections. The order-92 seed variation bound and the later density
optimization use the stronger statements with the same \(C_6\).

\subsubsection{The explicit coefficient}\label{the-explicit-coefficient}

The finite recipe in (E.recipe) specifies our coefficient: \[
 C_{\rm primitive}:=C_{6409}^{\rm loc}\ge1.           \tag{M.canonicalC}
\] \textbf{Theorem 6.12 (primitive input).} This coefficient satisfies
(M.primitive).

\emph{Proof.} Apply (E.primitive) at \(B=6409\). Its law is (T.law), its
transform is unnormalized, its frequencies are precisely those not
divisible by three, and it covers every positive level. \(\square\)

Together with the preceding uniform-in-\(C\) conversion, this fixes
\(D=C_{\rm primitive}20^{6409}\) and \(C_6=2D+2\) for the seed,
root-score and density recipes. The coefficient and all startup choices
precede the physical counting cutoff and the chosen clock.

For comparisons only, (E.mazur-coefficient) preserves the earlier source
integer \(C_{\rm primitive}^{\rm Maz}\). The adapter in {[}3{]} is \[
 C_{\rm Maz}=2C_{\rm primitive}^{\rm Maz}20^{6409}+2+2^{481}>C_6.
                                                               \tag{M.sourceadapter}
\] The strict comparison follows from (E.coefficientcomparison). Section
11 compares against this fixed coefficient. Appendix A compares
fixed-depth and first-crossing seeds at a common primitive coefficient.

Appendix E uses the pairing and separated-triangle method of {[}1,
Section 7{]} and {[}3{]}. The preceding argument converts its
coefficient into the envelope (M.envelope), used by the seed and
counting constructions.

\subsection{7. Seed marks and variation bounds uniform over
roots}\label{chapter07}

We return to the seed families defined in the continuation construction.
Their reference average can be evaluated exactly, but an average at one
stage does not guarantee that any fixed root keeps a positive mark
later. Using the preceding mixing estimate, we bound the total change at
each root over all subsequent stages. The next section combines this
variation bound with positive reference survival to choose the required
fixed roots.

\subsubsection{The finite mark and its exact
normalization}\label{the-finite-mark-and-its-exact-normalization}

Fix an integer \(b=b_0\ge32^5\). Use the fixed-depth seed families
(G.fixedseed), with \[
 b_{j+1}=b_j+\lfloor b_j/100\rfloor,\quad
 m_j=\lceil b_j^{3/5}\rceil,\quad
 a_j=\lfloor b_j/4\rfloor.                            \tag{B.parameters}
\] Thus \(V_j=\{w:|w|=b_j,\ |A(w)-2b_j|\le m_j\}\). Set \[
 p_j=\sum_{w\in V_j}2^{-A(w)},\qquad
 D_N=\sum_{j<N}b_j,\quad q_N=D_N+a_N.                 \tag{B.conductor}
\] Every \(V_j\) is prefix-free, so \(0\le p_j\le1\). For \(N\ge0\),
concatenate one word from each \(V_0,\ldots,V_{N-1}\) and call the
resulting set \(\mathcal V_N\). At \(N=0\) it contains the empty word.
The prescribed lengths determine all cuts. The family \(\mathcal V_N\)
is prefix-free, of exact length \(D_N\), and independent reference
letters give \[
 \sum_{w\in\mathcal V_N}2^{-A(w)}=\prod_{j<N}p_j.      \tag{B.product}
\] The product is one at \(N=0\), and zero if one chosen family is
empty.

On \(G_{q_N}\) define the backward seed mark by the finite sum \[
 g_N(y)=\sum_{w\in\mathcal V_N}\mathcal T_{w,q_N}
       (\rho_{a_N}\circ\pi_{q_N-|w|,a_N})(y).           \tag{B.mark}
\] Here \(\mathcal T\) is (T.operator). For a word of length \(d\) and
valuation \(A\), its nonzero summand is
\(3^d2^{-A}\rho_{a_N}(z\bmod3^{a_N})\), where \(y=C_w+3^d2^{-A}z\) in
\(G_{q_N}\). Here \(q_N-d=a_N\) for every complete seed word, so the
payload has exactly the required residual precision. No choice of a
physical root occurs in this definition, and no family is normalized by
its surviving probability.

\textbf{Lemma 7.1 (finite mean and support).} For every \(N\ge0\), \[
 g_N\ge0,\quad g_N(y)=0\ (3\mid y),\qquad
 \langle g_N\rangle_{q_N}=\frac23\prod_{j<N}p_j,
 \quad
 \frac{1}{2\,3^{q_N-1}}\sum_{3\nmid y}g_N(y)=\prod_{j<N}p_j.
                                                               \tag{B.mean}
\]

\emph{Proof.} Positivity follows from (T.operator). The full-group mean
of each summand is \((2/3)2^{-A(w)}\) by (T.norm), since lifting the
marker does not change its mean. Sum and use (B.product). For a nonempty
word, \(C_w\equiv2^{-k_1}\pmod3\), so its affine image contains only
units. For the empty word, \(a_N\ge1\) and the marker itself vanishes on
nonunits. There are exactly \(2\,3^{q_N-1}\) units; converting the
full-group mean to the unit-relative mean cancels the factor \(2/3\).
The calculation is an exact average over a complete residue period.
\(\square\)

\subsubsection{A pointwise cap for the seed
mark}\label{a-pointwise-cap-for-the-seed-mark}

The iid reversal in (T.law) gives the recursion \[
 \rho_{r+1}(y)=
 3\sum_{\substack{a\ge1\\2^ay\equiv1\ (3)}}
       2^{-a}\rho_r\left((2^ay-1)/3\bmod3^r\right).    \tag{B.recursion}
\] The argument is well defined for \(y\bmod3^{r+1}\). On the coset
\(y\equiv1\pmod3\), the allowed letters are even and their total
coefficient is one; on \(y\equiv2\pmod3\), they are odd and their total
coefficient is two. There are no allowed letters on the third coset.
Consequently \[
 \|\rho_r\|_\infty\le\frac23\,2^r\qquad(r\ge0).       \tag{B.markercap}
\] Indeed, iterate the factor-two bound starting at \(\rho_0=2/3\).

For completeness, this bound extends to a finite prefix-free stopping
tree without assuming equal leaf depths. Give each leaf a nonnegative
payload at most \(B\), and suppose the tree has maximum depth \(D\). At
a node of depth \(d\), its remaining weighted transfer is at most
\(2^{D-d}B\). A leaf has value at most \(B\le2^{D-d}B\). An internal
node is a positive sum over its allowed next letters; the total
one-letter coefficient at any residue is at most two by (B.recursion).
Downward induction therefore proves the bound at that node. A node
cannot be both a leaf and an internal node because the family is
prefix-free. Missing branches contribute zero. The induction uses the
residual level at each node; the padding in (B.mark) ensures that every
leaf payload is defined there.

Apply this argument with \(D=D_N\) and \(B=(2/3)2^{a_N}\). It gives \[
 0\le g_N(y)\le B_{q_N}:=\frac23\,2^{q_N}.             \tag{B.cap}
\] Thus the cap is proved pointwise. It is not deduced from the mean.

\subsubsection{Realization at physical
roots}\label{realization-at-physical-roots}

For every positive odd integer \(M\ge16^b\), let \(Z_N(M)\) be the
physical mark (G.inmark), with the same complete words and cuts. Then \[
 Z_N(M)=g_N(M\bmod3^{q_N})\qquad(N\ge0).              \tag{B.physical}
\]

To prove this, fix a word in \(\mathcal V_N\). Membership of the root
residue in its affine image is, by (T.injection), equivalent to
integrality of its full inverse endpoint and implies integrality of all
earlier endpoints. At the first block the parent is at least \(16^b\).
The local seed estimate in the proof of (G.prefix) gives a strictly
positive offset margin for every compatible word and a new endpoint at
least \(16^{b_1}\). Repeat at successive blocks. All endpoints are
positive and odd and have exactly the prescribed valuations; no further
root-dependent rejection is necessary. Equivalently, the total offset
bound \(C_w\le2^{b+1}<16^b\le M\) gives positivity at every prefix.

Conversely every physical history in \(\mathcal P_N(M)\) arises from one
such compatible complete word. Its cuts have the prescribed fixed block
lengths. Formula (T.operator) assigns exactly its actual slope weight
and endpoint marker. Summing proves (B.physical), including the empty
history at \(N=0\). Nonunit endpoints may be retained in the physical
family; their positive-level marker is zero. This changes neither side
of the identity.

\subsubsection{A fixed-time estimate for the valuation
window}\label{a-fixed-time-estimate-for-the-valuation-window}

Work only on the auxiliary iid probability space. Write
\(S_B=\sum_{i=1}^B(K_i-2)\). For \(B\ge32^5\),
\(m=\lceil B^{3/5}\rceil\) satisfies \[
 m\ge32^3,\qquad \frac mB\le2B^{-2/5}\le\frac1{512},
 \qquad \frac{m^2}B\ge B^{1/5}.                       \tag{B.widthguards}
\] By (M.mgf) and \(1/\log2<3/2\), \[
 \log\mathbb E e^{\theta(K-2)}
 \le\frac{\theta^2}{1-(3/2)\theta}\quad(0\le\theta<2/3),
 \qquad
 \log\mathbb E e^{-\theta(K-2)}\le\theta^2\quad(\theta\ge0).
                                                               \tag{B.mgf}
\] Independence and Markov's inequality, with \(\theta=m/(2B+(3/2)m)\)
for the positive tail and \(\theta=m/(2B)\) for the negative tail, give
\[
 \Pr(S_B\ge m)\le e^{-m^2/(4B+3m)},\qquad
 \Pr(S_B\le-m)\le e^{-m^2/(4B)}.                      \tag{B.fixedtime}
\] The seed failure \(|S_B|>m\) is contained in the union of these two
events. In particular \[
 1-p_j\le2\exp\!\left(-\frac{m_j^2}{4b_j+3m_j}\right)
 \le2\exp\!\left(-\frac{b_j^{1/5}}{4+3/512}\right).
                                                               \tag{B.failure}
\] The positive-tail denominator includes the geometric MGF's \(3m\)
correction. No stopping-window or overshoot error term is needed for
this seed.

\subsubsection{The increment before simplifying its
constants}\label{the-increment-before-simplifying-its-constants}

All reference mixing below uses the fixed coefficient \(C_6\) from
(M.constants), with (M.powers) at order 92. A generic order-six
coefficient is not sufficient. At stage \(j\), put \(B=b_j\) and \[
 \ell=a_j=\lfloor B/4\rfloor,\quad
 k=a_{j+1}=\lfloor(B+\lfloor B/100\rfloor)/4\rfloor,
 \quad q=B+k.                     \tag{B.incrementlevels}
\] Both marker levels are at least one and \(k\ge\ell\ge B/8\). For the
last inequality, \(\lfloor B/4\rfloor\ge B/4-1\ge B/8\) when \(B\ge8\).
Moreover \[
 \ell\le q,\qquad
 q\le\left(1+\frac{101}{400}\right)B
       =\frac{501}{400}B<2B.                          \tag{B.paidconductor}
\] Thus the comparison level stays within (G.incapacity)'s allowance.

Define \(L=L_{V_j,q,k}\) by (T.selected), and let \(H^{\rm in}_{j,q}\)
be the actual incoming histogram of (G.incapacity). The same
root-independent family \(V_j\) is applied to each parent. Its affine
compatibility is exactly physical realization: (G.prefix) puts that
parent at least at \(16^B\), so every compatible extension is positive.
Uniqueness of the prescribed cut and multiplication of the slope weights
then give the exact signed identity \[
 Z_{j+1}(M)-Z_j(M)=
 \sum_{y\in G_q}H^{\rm in}_{j,q}(y)
       [L(y)-\rho_\ell(\pi_{q,\ell}y)].              \tag{B.incrementidentity}
\] There is no conditioning or division by retained mass in this
formula. Combining (T.stopped), (G.incapacity) and (M.powers) proves,
simultaneously for every positive odd \(M\ge16^b\) and every \(j\ge0\),
\[
 |Z_{j+1}(M)-Z_j(M)|\le\frac23P_j
       \left(\frac{C_6}{k^{92}}+\frac{C_6}{\ell^{92}}+1-p_j\right).
                                                               \tag{B.rawincrement}
\]

In particular this retains the actual incoming tag factor
\(20(4b+1)(j+1)^3(2013/2000)^j\). Its capacity coefficient is \[
 P_j=20(4b+1)(2^{b+1}+16^b)(j+1)^3(2013/2000)^j.
\] The \(16^b\) term bounds the finite-modulus boundary error
\(3^q\omega\); it has not been discarded as a negligible asymptotic
term. The two mixing costs and the valuation-window failure are three
separate costs in (B.rawincrement).

\subsubsection{An every-generation majorant with the retained
coefficient}\label{an-every-generation-majorant-with-the-retained-coefficient}

Put \[
 \alpha=100999/100000,\quad g=2013/2000,\quad
 \lambda_{\rm var}=g\alpha^{-92},\quad
 S_{92}=8\cdot465!\cdot576^{465}. \tag{B.rates}
\] For every integer \(B\ge100000\), \[
 B+\lfloor B/100\rfloor\ge(101/100)B-1
       \ge\alpha B.
\] All floors in (B.parameters) meet this condition, so
\(b_j\ge b\alpha^j\). There is no omitted early-stage exception.

Since \(4+3/512<2333/100\), (B.failure) is at most
\(2e^{-b_j^{1/5}/(2333/100)}\). For \(B\ge1\), use \(2333/100<576\),
followed by the degree-465 exponential-series term, to get \[
 2e^{-B^{1/5}/(2333/100)}
 \le8B e^{-B^{1/5}/576}
 \le8\cdot465!\,576^{465}B^{1-465/5}
 =S_{92}B^{-92}.                                    \tag{B.polynomialfailure}
\] Also \(465!<512^{465}\) and \(576<1024\), whence \(S_{92}<2^{8838}\).
The actual coefficient in \hyperref[chapter06]{the reference-mixing
section} satisfies \(C_6>2^{25637}\), so \(S_{92}<C_6\). This absorption
uses the size of the coefficient; an arbitrary mixing hypothesis without
that size condition would not suffice.

Let \[
 H_b^*=\frac23(4b+1)22(2^{b+1}+16^b).
\] Replacing the smaller tag coefficient 20 by 22 and using
\(k,\ell\ge b_j/8\) gives \[
 |Z_{j+1}(M)-Z_j(M)|
 \le H_b^*(j+1)^3
  \frac{2C_6\,8^{92}+S_{92}}{b^{92}}\lambda_{\rm var}^j.
                                                               \tag{B.onerate}
\] The incoming factor \(g^j\) is included in \(\lambda_{\rm var}^j\).
Exact rational comparisons give \[
 \frac25<\lambda_{\rm var}<\frac{41}{100}<\frac12.
                                                               \tag{B.ratebounds}
\] Also \(4b+1\le5b\) and \(2^{b+1}\le16^b\), so \(H_b^*\le220b16^b\).
Finally \[
 220(2\,8^{92}+1)<2^{467}.                           \tag{B.coefficientguard}
\] Indeed \(8^{92}=2^{276}\), \(2\,8^{92}+1<2^{278}\) and \(220<2^8\),
giving even the upper bound \(2^{286}<2^{467}\). We retain the displayed
conservative coefficient for the startup recipe; optimizing that
variation coefficient is a separate question.

\textbf{Theorem 7.2 (seed variation uniformly over roots).} With exactly
\[
 F_b=2^{467}b16^b(C_6+1),
\] every positive odd \(M\ge16^b\) satisfies, at every \(j\ge0\), \[
 \boxed{|Z_{j+1}(M)-Z_j(M)|
       \le F_b(j+1)^3\lambda_{\rm var}^j.}            \tag{B.variation}
\]

\emph{Proof.} In (B.onerate), use \(b^{-92}\le1\), \(S_{92}<C_6\),
\(H_b^*\le220b16^b\) and (B.coefficientguard), then \(C_6<C_6+1\). All
bounds are independent of the root and valid starting at \(j=0\).
\(\square\)

Consequently \(Z_j(M)\) converges to a nonnegative limit, and for all
integers \(n\ge N\ge0\), \[
 |Z_n(M)-Z_N(M)|\le
 F_b\sum_{j\ge N}(j+1)^3\lambda_{\rm var}^j.          \tag{B.tail}
\] The series converges by \(0<\lambda_{\rm var}<1/2\); sum finite
increments first and then bound by its entire nonnegative tail. The same
bound holds for the limit. Nonnegativity of that limit does not imply it
is positive.

\subsubsection{Persistent marks for the root
construction}\label{persistent-marks-for-the-root-construction}

The exact finite mark, cap, mean and physical identity are
(B.mark)--(B.physical). The full later-generation loss is (B.tail). To
obtain (G.marks), the next step must still certify positive infinite
reference survival, choose a finite \(N\) for which the entire variation
tail fits the retained budget, and select one fixed finite convergent
root pool. \hyperref[chapter08]{The persistent-root section} retains the
exact residual (R.residual) and minimum score (R.score); the full
variation tail supplies persistence at the fixed roots.

The positive-level markers vanish on nonunit terminal children, which
have no further integral inverse child. This permits all positive odd
histories to be included in (B.physical). The geometric moment estimate
and the mixing bound of Section 6 give the variation bound used below.

\textbf{Coefficient scope.} The same proof of (B.variation) and (B.tail)
applies with \(C_6\) replaced throughout by any fixed integer
\(\widehat C>2^{8838}\) for which (T.mix) holds with \[
 \widehat\epsilon_m=\min\{2,\widehat C m^{-2314/25}\}.
                                                        \tag{B.coefficientscope}
\] Indeed this supplies both the order-92 and order-six estimates, and
\(S_{92}<2^{8838}<\widehat C\) supplies the coefficient in (B.onerate).
The remaining bounds are the same scalar inequalities. With
\(\widehat F_b=2^{467}b16^b(\widehat C+1)\), the survival theorem in the
next section is unchanged, its variation tail still tends to zero, and
its finite startup and root-pool recipes give a positive score. The
startup inequalities use \(t=\lceil\log_2\widehat F_b\rceil
\ge4b\), which is retained.

The sufficient condition \(\widehat C>2^{8838}\) is used through
\(S_{92}<\widehat C\) in (B.onerate). The startup bound
\(t\ge4b=2^{27}>25637\) holds for every \(\widehat C\ge1\). Thus the
finite startup argument applies throughout this coefficient range; the
explicit construction takes \(\widehat C=C_6\).

\subsection{8. Infinite survival and a fixed persistent root
score}\label{chapter08}

The preceding section bounded the total future variation of the seed
marks. We now show that their reference average stays above that loss
after a fixed initial stage. A complete finite period of known
convergent roots realizes the reference average. Allocating the
remaining mass among these roots gives a positive lower bound for their
reciprocal-root weighted sum, called the \emph{root score}. This
establishes (G.marks), the premise needed by the finite continuation and
terminal-source constructions. The survival estimate below uses a
summable fixed-time tail and small rational inequalities.

\subsubsection{A short proof of reference
survival}\label{a-short-proof-of-reference-survival}

Fix \(b=32^5=2^{25}\), retaining the fixed-depth stage families, success
masses \(p_j\), floors \(b_j\) and marks of Section 7. Put \[
 \alpha=\frac{100999}{100000},\qquad r=\frac{504}{503},\qquad
 u=\frac{511}{64},\qquad d_j=2e^{-ur^j}.              \tag{R.deficits}
\] The recurrence gives \(b_j\ge b\alpha^j\), and the exact comparisons
\[
 100999\,503^5-100000\,504^5=32325056940257>0,\qquad
 \frac{32}{4+3/512}=\frac{16384}{2051}>\frac{511}{64}
                                                               \tag{R.survivalguards}
\] show that (B.failure) implies \(0\le1-p_j\le d_j\).

The function \(f(t)=e^{-ur^t}\) is decreasing on \([0,\infty)\). Thus
\(\sum_{j\ge0}f(j)\le f(0)+\int_0^\infty f(t)\,dt\). Substitution
\(x=ur^t\), followed by \(\log r>1/504\), gives \[
 \sum_{j\ge0}d_j
 <2e^{-u}\left[
  1+504\left(\frac1u-\frac1{u^2}+\frac2{u^3}\right)\right].
                                                               \tag{R.survivalsum}
\] Here \(\log(1+x)>x/(1+x)\) for \(x>0\) follows by integration of
\(1/(1+t)\). For the integral estimate used in (R.survivalsum), write \[
 \int_u^\infty\frac{e^{-x}}x\,dx
 =e^{-u}\int_0^\infty\frac{e^{-t}}{u+t}\,dt
 \le e^{-u}\left(\frac1u-\frac1{u^2}+\frac2{u^3}\right).
\] The pointwise inequality \(1/(u+t)\le1/u-t/u^2+t^2/u^3\) holds for
\(t\ge0\); multiplication by \(u+t\) leaves the nonnegative remainder
\(t^3/u^3\). Integrating \(1,t,t^2\) against \(e^{-t}\) gives \(1,1,2\).

The required numerical comparisons are: \[
 \frac1u-\frac1{u^2}+\frac2{u^3}
 =\frac{15142976}{133432831}<\frac{227}{2000},
 \qquad e^u>2920.                                   \tag{R.exponentialguard}
\] For the second use \(u=8-1/64\), \[
 e^8>\sum_{k=0}^{16}\frac{8^k}{k!}
   =\frac{70233453593}{23648625},\qquad
 e^{-1/64}>63/64,
\] and \[
 63\cdot70233453593
 -2920\cdot64\cdot23648625=5252536359>0.
\] Consequently \[
 \sum_{j\ge0}(1-p_j)
 <\frac2{2920}\left(1+504\frac{227}{2000}\right)
 =\frac{14551}{365000}<\frac1{25}.                   \tag{R.failurebudget}
\] For a finite product, \(\prod_{j<N}p_j\ge1-\sum_{j<N}(1-p_j)\), by
induction from \((1-a)(1-b)\ge1-a-b\) for \(0\le a,b\le1\). The finite
products decrease in \([0,1]\), so their limit exists. We have therefore
proved \[
 \boxed{\Pi=\frac{24}{25},\qquad
 \prod_{j<N}p_j>\Pi\ (N\ge0),\qquad
 \prod_{j\ge0}p_j\ge\Pi.}                            \tag{R.certificate}
\] This proves survival from the displayed rational inequalities. The
finite reference-moment tables are separate inputs to the quantitative
density formula.

\subsubsection{Complete variation tail and earliest positive
startup}\label{complete-variation-tail-and-earliest-positive-startup}

For the canonical score use \(C_6\) from \hyperref[chapter06]{the
reference-mixing section}. The qualitative alternative
(B.coefficientscope) may replace it throughout this section by
\(\widehat C\), retaining both the order-92 estimate and its scalar size
condition. A coefficient supplying only order six does not suffice.
Define

\[
 F_b=2^{467}b16^b(C_6+1),\quad
 t=\lceil\log_2F_b\rceil,\quad L=\lceil\log_2(t+1)\rceil,
\] \[
 a=2013\,100000^{92},\quad d=2000\,100999^{92},\quad
 \lambda=a/d,\quad
 V(n)=2^tT_3(n,\lambda),\quad
 T_3(n,z)=\sum_{j\ge n}(j+1)^3z^j.                    \tag{R.variationdata}
\]

Thus \(t\) is an integer, \(F_b\le2^t\), \(t\ge4b=2^{27}\), and
\(t<2^L\). The canonical arithmetic specification of \(C_6\) makes \(t\)
an effective integer; it is not necessary to print its expansion. By
(B.tail), for every admissible root \(M\) and every \(j\ge n\),

\[
 |Z_j(M)-Z_n(M)|\le V(n).                             \tag{R.latermarks}
\]

For \(0<z<1\), expanding \((n+1+h)^3\) and summing the four absolutely
convergent geometric moment series gives

\[
 T_3(n,z)=z^n\left[
 \frac{(n+1)^3}{1-z}+
 \frac{3(n+1)^2z}{(1-z)^2}+
 \frac{3(n+1)z(1+z)}{(1-z)^3}+
 \frac{z(1+4z+z^2)}{(1-z)^4}\right].                  \tag{R.exacttail}
\]

The geometric moments follow by differentiating \(\sum_{h\ge0}z^h\) on
any compact subinterval of \((0,1)\), or directly by multiplying their
convergent sums by \(1-z\). Hence this is an exact rational function at
\(z=\lambda\). Also \(V(n)-V(n+1)=2^t(n+1)^3\lambda^n>0\).

The rational inequalities (B.ratebounds) give \(2/5<\lambda<41/100\).
The additional finite integer comparison is

\[
 2^{131}2013^{100}100000^{9200}
       <2000^{100}100999^{9200},\qquad
 \lambda^{100}<2^{-131}.                             \tag{R.hundredrate}
\]

If \(n\ge16\) and \(0<z\le41/100\), successive terms of \(T_3(n,z)\)
have ratio at most \((41/100)(18/17)^3<1/2\); the last inequality is
\(478224<491300\). Therefore

\[
 T_3(n,z)<2(n+1)^3z^n.                               \tag{R.tailmajorant}
\]

For the fixed-budget comparison and a finite upper bound on the startup,
put \(N_{\rm fixed}=\lceil100(t+3L+214)/131\rceil\). For all integers
\(t\ge25637\),

\[
 17\le N_{\rm fixed}\le(100t+300L+21530)/131\le4t/5.         \tag{R.searchguard}
\]

For the upper bound write \(k=\lfloor\log_2t\rfloor\ge14\), so
\(L=k+1\). It suffices that \(1500(k+1)+107650\le24\,2^k\). At \(k=14\)
this is \(130150\le393216\); its right increment exceeds its left
increment 1500 for every later \(k\). The ceiling bound and the
elementary lower bound on \(N_{\rm fixed}\) give the other claims.

The hundred-step comparison applies to every integer exponent:
\((\lambda^n)^{100}<2^{-131n}\) for \(n\ge1\). No divisibility condition
on \(n\) is present. Since \(\lambda^{-1}<5/2\), (R.searchguard) and
(R.tailmajorant) imply

\[
 \begin{split}
 V(N_{\rm fixed}-1)
 &<2^{t+1}N_{\rm fixed}^3\lambda^{N_{\rm fixed}-1}\\
 &<2(4/5)^3(5/2)\,2^{t+3L-131N_{\rm fixed}/100}\\
 &\le(64/25)2^{-214}<3\,2^{-214}<\Pi.
 \end{split}                                         \tag{R.searchendpoint}
\]

Consequently the exact definitions

\[
 N=\min\{n\ge16:V(n)<\Pi\},\qquad
 P=\Pi-V(N)>0                                       \tag{R.residual}
\]

make sense, with \(16\le N\le N_{\rm fixed}-1\). Strict monotonicity of
\(V\) permits rational binary search on this finite interval. All values
below 16 fail the positivity predicate: the tail then contains
\(17^3\lambda^{16}>17^3 2^{-32}\), and multiplication by \(2^t\) already
exceeds one. This defines the startup by a finite integer recipe. The
exact value \(\Pi=24/25\), and then the whole residual \(P\), are
retained.

For later quantitative comparisons one needs more than \(P>0\). Let
\(e=d-a>0\), and for any integer \(n\ge0\) define

\[
 U_n=d\big[(n+1)^3e^3+3(n+1)^2ae^2+
           3(n+1)a(d+a)e+a(d^2+4ad+a^2)\big].
\]

Substitution into (R.exacttail) gives
\(T_3(n,\lambda)=a^nU_n/[d^n(d-a)^4]\). If \(P(n)=\Pi-V(n)>0\), its
numerator over the common denominator \(25d^n(d-a)^4\) is a positive
integer. Because \(d<2^{11+17\cdot92}=2^{1575}\),

\[
 P(n)\ge[25d^n(d-a)^4]^{-1}
                  >2^{-1575n-6305}>2^{-1575n-7324}.                  \tag{R.denominator}
\]

Here \(25<2^5\); the final weaker bound is retained for the startup
comparison. No reduced-denominator calculation or lower bound on the
numerical distance to a threshold is assumed. The integer \(2^t\) adds
no denominator.

\subsubsection{The fixed finite convergent root
pool}\label{the-fixed-finite-convergent-root-pool}

Write \(q=q_N\) as in (B.conductor), and let

\[
 H=2b+1,\quad
 \mathcal S_q=\{s\in\mathbb Z:H\le s<H+3^q,\ 3\nmid s\},
 \quad R_s=(4^s-1)/3,\quad K_q=2\,3^{q-1},\quad
 B_q=(2/3)2^q.                                      \tag{R.pool}
\]

Here \(q\ge\lfloor b/4\rfloor=2^{23}\). \hyperref[chapter02]{The
reference-transfer section}'s root-period lemma proves that
\(s\mapsto R_s\bmod3^q\) is a bijection from \(\mathcal S_q\) onto the
unit residues. Thus this is a finite pool of exactly \(K_q\) distinct
roots. Each is odd and \(R_s\ge R_H=(4\,16^b-1)/3>16^b>1\). Moreover
\(3R_s+1=4^s\), so its next accelerated odd iterate is one, and its
ordinary stopping time is \(1+2s\). The root pool and its maximum clock
are finite and fixed before any physical counting cutoff.

Set \(g_s=g_N(R_s\bmod3^q)\). By (B.mean), (B.cap), (B.physical), and
the reference survival bound,

\[
 0\le g_s\le B_q,\quad Z_N(R_s)=g_s,\quad
 \sum_{s\in\mathcal S_q}g_s
       =K_q\prod_{j<N}p_j\ge K_q\Pi.                 \tag{R.rootmean}
\]

The unit-relative mean on the right is \(\prod p_j\), not
\((2/3)\prod p_j\). The latter is the full-group mean before restricting
to unit support. This step is an exact finite period, not
equidistribution of actual sources.

Define the persistent lower marks by

\[
 z_s=(g_s-V(N))_+.
\]

They satisfy \(0\le z_s\le B_q\), and since \((x-y)_+\ge x-y\),

\[
 \sum_s z_s\ge K_qP,\qquad
 Z_j(R_s)\ge z_s\quad(j\ge N,\ s\in\mathcal S_q).     \tag{R.persistence}
\]

For the second claim use (R.latermarks) and \(Z_j\ge0\). The bound
includes the entire future variation tail. No assumption that every root
survives is made.

\subsubsection{Exact weighted allocation and discharge of the graft
input}\label{exact-weighted-allocation-and-discharge-of-the-graft-input}

For \(q\ge1\) and \(0\le p\le1\), define

\[
 W(q,p)=\min\left\{\sum_{s\in\mathcal S_q}\frac{v_s}{R_s}:
       0\le v_s\le B_q,\quad \sum_s v_s\ge K_qp\right\},
 \qquad W_*=W(q_N,P).                             \tag{R.score}
\]

The fixed constant \(W_*\) names the score for the chosen construction:
\(N\) is the earliest stage with positive guaranteed residual, and the
full residual \(P=\Pi-V(N)\) is retained. The minimum accounts for the
least favorable allocation of that residual among the specified roots.

The constant \(H\) remains fixed. The feasible region is nonempty (take
\(v_s=p\), since \(B_q\ge4/3\)), compact, and finite dimensional. The
objective is continuous, so the minimum exists. Its coefficients are
strictly positive; a minimizer has total mass exactly \(K_qp\), by
decreasing some coordinate if necessary. For \(p>0\),
\(W(q,p)\ge K_qp/\max_s R_s>0\).

For the following evaluation only, relabel the roots in decreasing order
as \(R_1>\cdots>R_{K_q}\). Write \(h=\lfloor K_qp/B_q\rfloor\),
\(r_0=K_qp-hB_q\). Since \(p\le1<B_q\), \(h<K_q\). Then

\[
 W(q,p)=B_q\sum_{i=1}^{h}R_i^{-1}+r_0R_{h+1}^{-1}.    \tag{R.greedy}
\]

Indeed, if a smaller root has positive mass and a larger root has spare
capacity, moving the minimum of those two amounts to the larger root
strictly decreases the objective. Repeating this exchange proves the
displayed formula, including zero mass, exact cap boundaries, and one
partial cap. At fixed \(q\), \(W(q,p)\) is continuous and strictly
increasing in \(p\): between cap boundaries its slope is one of the
positive numbers \(K_q/R_i\).

For later comparisons, decreasing the level also has a precise effect on
the minimum. At fixed \(H\), \(q\ge2\) and \(0<p\le1\), \[
 W(q+1,p)<3\,4^{-(3^q+1)}W(q,p).                    \tag{R.conductormonotone}
\] Indeed, allocate mass \(3p\) to each unit index in the last interval
\([H+2\cdot3^q,H+3^{q+1})\) of \(\mathcal S_{q+1}\). It contains exactly
\(K_q\) such indices; the allocation is feasible, since \(B_{q+1}\ge3\)
and \(3K_q=K_{q+1}\). Its smallest root exceeds \(4^{3^q+1}\) times the
largest root in \(\mathcal S_q\): the index gap is at least \(3^q+1\),
and \(R_{s+\Delta}>4^\Delta R_s\). Compare this feasible upper bound
with \(W(q,p)\ge K_qp/\max_{\mathcal S_q}R_s\). Iterating gives, for
\(Q>q\ge2\), \[
 W(q,p)>
 (4/3)^{Q-q}2^{\,3^Q-3^q}W(Q,p).                    \tag{R.conductorgain}
\] This comparison uses the exact cap and minimum-allocation definition,
rather than assuming that a smaller root pool automatically helps.

By (R.persistence), the actual lower vector \((z_s)\) is feasible in
(R.score). Thus

\[
 0<W_*\le\sum_{s\in\mathcal S_q}\frac{z_s}{R_s},
 \qquad Z_j(R_s)\ge z_s\quad(j\ge N).                 \tag{R.graftinput}
\]

This is precisely (G.marks), with one fixed finite root pool, one fixed
startup, and the same explicit score \(W_*\). The score is a lower
certificate obtained by minimum allocation; it is not the unknown actual
weighted sum of the marks and need not equal that sum.

The fixed-pool graft theorem (G.pool) supplies the input to
(N.sourcefamily) with ordinary clock \((10431/1000)\log x\). Its
parameterized version (N.paramgraft)--(N.everyclock) supplies, for every
fixed \(c>c_0\), the same score, aggregate source-weight bound and
coverage at every large real scale with clock \(c\log x\). The order is:
canonical constants, certificate, startup, pool and score; then \(c\), a
positive terminal ratio, a positive graft tolerance and one finite
splice; finally every sufficiently large cutoff. No root or seed
precision is selected afresh as a function of that cutoff. The terminal
stage and level may vary along the fixed graft schedule, as in
(N.sourcefamily).

\subsubsection{General residue-complete blocks and their common
score}\label{general-residue-complete-blocks-and-their-common-score}

Let \(\mathcal F\) be a nonempty finite collection of disjoint root
blocks. Fix \(q\ge2\). Each block has one odd root \(M_i(r)\ge16^b\) in
every unit residue \(r\bmod3^q\). Put \[
 \mathcal U_q=(\mathbb Z/3^q\mathbb Z)^\times,\qquad
 A_{\mathcal F}(r)=\sum_i\frac1{M_i(r)},\qquad
 \mathcal V(q,p)=\{v:0\le v_r\le B_q,\ \sum_rv_r\ge K_qp\},
\] \[
 W_{\mathcal F}^{\rm joint}(q,p)
   =\min_{v\in\mathcal V(q,p)}\sum_rv_rA_{\mathcal F}(r),\qquad
 W_i(q,p)=\min_{v\in\mathcal V(q,p)}\sum_r\frac{v_r}{M_i(r)}.
                                                        \tag{R.jointscore}
\] Here \(0<p\le1\); at \(p=0\) every score is zero. Each minimum
exists, is positive and is rational for rational \(p\).

For the persistent-mark application, specialize to the selected startup
\(N\) and put \[
 \boxed{q=q_N,\qquad p=P.}                            \tag{R.markapplication}
\] Retain the corresponding \(B_q,K_q\). Then \(z_r=(g_N(r)-V(N))_+\) is
feasible by the mean, capacity and full variation bounds (B.mean),
(B.cap) and (R.latermarks), as in (R.persistence). Thus the joint score
is an available persistent score whenever the union has the required
counting and target-path properties. The finite allocation statements
below remain valid for every \(q\ge2\) and \(0\le p\le1\).

\textbf{Proposition 8.1 (shared allocation and coverage).} \[
 W_{\mathcal F}^{\rm joint}(q,p)\ge\sum_iW_i(q,p),
                                                        \tag{R.jointdominance}
\] with equality exactly when all block objectives have a common
minimizing residue allocation. In particular \[
 \min_r A_{\mathcal F}(r)\ge a_{\mathcal F}
 \quad\Longrightarrow\quad
 W_{\mathcal F}^{\rm joint}(q,p)\ge K_qp\,a_{\mathcal F}.
                                                        \tag{R.coverage}
\]

\emph{Proof.} The feasible set is nonempty and compact. Since every cost
is positive, a minimizer uses total mass exactly \(K_qp\). The exchange
argument of (R.greedy) fills the smallest costs first and proves
rationality. All blocks use one common residue vector. For every
feasible vector each summand is at least its separate minimum; equality
in their sum requires equality in every summand. The coverage bound
follows by multiplying its coefficient bound by the total mass.
\(\square\)

\textbf{Lemma 8.2 (affine block comparison).} Suppose a block uses the
baseline indices \(\mathcal S_q\), is residue-complete, and has \[
 M_s=\alpha R_s+\frac{\alpha-1}{3},\quad0<\alpha<1.
 \qquad
 W_M(q,p)>\alpha^{-1}W(q,p)\quad(p>0).                \tag{R.blockcomparison}
\] Indeed \(M_s<\alpha R_s\) pointwise. Evaluate the strict reciprocal
inequality at a minimizer for this block; at least one coordinate has
positive mass. The baseline-root objective of that vector is at least
\(W(q,p)\). This argument uses the common cap and total mass and does
not assume invariance of \(g_N\) under the residue permutation. A proved
upper coefficient \(\alpha\le\beta<1\) gives the weaker factor
\(\beta^{-1}\). These finite comparisons will be used in Appendix C.

\subsubsection{Quantitative score bounds and the fixed-recipe
optimum}\label{quantitative-score-bounds-and-the-fixed-recipe-optimum}

For \(p>0\), every root in \(\mathcal S_q\) is less than
\(4^{H+3^q}/12\). Hence the required total mass gives

\[
 W(q,p)>8p\,3^q4^{-(H+3^q)}.                         \tag{R.scorelower}
\]

For \(q\ge3\) and \(0<p\le1\), the upper half-period of indices
\(H+(3^q+1)/2\le s<H+3^q\) contains at least \(3^{q-1}-1\) indices not
divisible by three. This follows either by counting residues modulo
three in that interval or by deleting at most one excess multiple of
three from its two-thirds proportion. Its total capacity is at least
\((3^{q-1}-1)(2/3)2^q\ge2\,3^{q-1}=K_q\): \((1-3^{1-q})2^q\ge3\) already
holds at three and increases. Every root there exceeds \(2^{3^q}\),
because \(H\ge1\) and \(2s\ge2H+3^q+1\). A feasible allocation supported
there proves

\[
 W(q,p)\le3^q2^{-3^q}.                               \tag{R.scoreupper}
\]

For \(p=0\) this bound follows from \(W(q,0)=0\). The bound concerns the
minimum, not every feasible vector. The right side decreases for integer
\(q\ge1\), as its successive ratio is \(3\,2^{-2\cdot3^q}<1\). At the
actual \(q\ge2^{23}>18\), use \(3^q<2^{2q}\) and \(3^{18}-36=387420453\)
to obtain

\[
 0<W_*<2^{-134217727}<2^{-4096}.                   \tag{R.scoredomain}
\]

This supplies the small-score domain of the fractional-moment density
comparison without evaluating the score or using an empirical estimate.

It is also useful to retain why this particular startup is optimal
within the fixed certificate and rounded one-rate majorant. For the
level \(q(n)=q_n\),

\[
 q(n)\ge bn,\qquad H\le8q(n)+7,\qquad
 q(n+1)\ge q(n)+1.                                  \tag{R.conductorguards}
\]

The first follows by retaining \(b_j\ge b\) in its sum, the second from
\(q(n)\ge\lfloor b/4\rfloor\), and the third from the new positive
summand and nondecreasing terminal quarter. Fix any later \(n>N\) and
any \(0<p\le1\), and put \(q=q_N\). By (R.scoreupper) and its
monotonicity, the later score is at most \(3^{q+1}2^{-3^{q+1}}\).
Combining (R.scorelower), (R.denominator) at \(N\), and
(R.conductorguards), gives

\[
 \begin{split}
 \log_2\frac{W_*}{W(q(n),p)}
 &>3^q-2H+3-\log_2 3-1575N-7324\\
 &>3^q-17q-7337\ge12193.
 \end{split}                                         \tag{R.startupoptimum}
\]

Here \(1575N\le q\) since \(b>1575\). The last function equals 12193 at
\(q=9\) and has positive successive increments \(2\,3^q-17\); all actual
levels exceed nine. Earlier startups leave no positive guaranteed budget
under this same majorant. At \(N\), (R.residual) is the largest budget
it allows, and fixed-level score monotonicity shows that no smaller
budget improves the score. Every later startup loses even if allowed
budget one. Thus the selected startup and its full residual uniquely
optimize this minimum-score recipe. This does not optimize the
underlying variation coefficient, reference family, actual marks, or
alternative root pools. The rational residual condition and large-level
condition are essential: an arbitrary tiny real budget in an earlier
small pool need not beat a later pool.

The coefficient dependence of the startup, residual, and root score is
proved in \hyperref[appendix_provenance]{Appendix B}.

\subsubsection{The score used in
counting}\label{the-score-used-in-counting}

The fixed-depth survival proof, complete variation bound and earliest
positive allocation provide the score used below. They use the affine
transfer, root-period, capacity and finite-graft estimates proved in the
preceding sections. Appendix A compares this score with the central
first-crossing benchmark.

The reproducibility archive contains the rational survival and rate
checks. The all-stage estimates use the primitive coefficient
(M.canonicalC); (B.coefficientscope) gives the variant with a general
mixing coefficient. We next estimate the reference moments used to
convert the score into an ordinary counting bound.

\subsection{9. Reference moments and their finite
certificates}\label{chapter09}

We now bound the concentration of the reference fan by its maximum,
variance, and average power of order \(3/2\). The counting section will
use these three bounds to turn a guaranteed marked sum into a lower
bound on total source weight. All moments concern the auxiliary law
(T.law). A product inequality propagates finite moment bounds to every
level, so finite certificates suffice for the estimates used at
arbitrarily large moduli.

\subsubsection{Orientation and a conditional affine
mixture}\label{orientation-and-a-conditional-affine-mixture}

Let \(T_a(x)=(3x+1)/2^a\), interpreted in the appropriate ternary ring.
The composition \(T_{a_n}\cdots T_{a_1}(0)\) is \[
 \sum_{i=1}^n3^{n-i}2^{-(a_i+\cdots+a_n)}.
\] Reversing a finite iid word turns this into the offset sum in
(T.law), without changing its probability \(2^{-\sum a_i}\). Thus the
forward random affine construction and the inverse-prefix construction
have the same law at every level. The physical histories retain the
orientation fixed in (W.inverse).

For \(p\ge1\) put \[
 M_p(n)=\langle f_n^p\rangle_n,\qquad A_n=\max_{G_n}f_n.
                                                        \tag{F.norms}
\] All averages in this section are over the full group, including zero
and the nonunits. We have \(M_1(n)=1\), \(M_p(0)=A_0=1\).

\textbf{Theorem 9.1 (moment inheritance).} For integers \(u,v\ge0\) and
real \(p\ge1\), \[
 M_p(u+v)\le M_p(u)M_p(v),\qquad A_{u+v}\le A_uA_v.
                                                        \tag{F.inheritance}
\]

\emph{Proof.} Zero-length blocks give equality. Otherwise condition on
the last \(v\) forward valuations, a word \(w\) with probability
\(\theta_w\). Its affine action is \(b_w+3^vc_wx\), where \(c_w\) is a
ternary unit. For \(y\in G_v\), write the lifts as \(y+3^vz\),
\(z\in G_u\). For each word with \(b_w\equiv y\pmod{3^v}\), the equation
for the final residue determines the preceding residue as an affine
permutation \(x=\psi_w(z)\) of \(G_u\). Independence of the two
reference blocks gives the exact identity \[
 f_{u+v}(y+3^vz)=3^v
   \sum_{w:b_w\equiv y\ (3^v)}\theta_w f_u(\psi_w(z)).
                                                        \tag{F.mixture}
\] The nonnegative coefficients sum to \(f_v(y)\). If this sum vanishes,
the whole fiber vanishes. Otherwise divide by it and apply Jensen's
inequality to the probability mixture. Every \(\psi_w\) preserves the
full average, so averaging first over \(z\) and then over \(y\) gives
the first assertion. Bounding each \(f_u\) by \(A_u\) instead gives
\(f_{u+v}(y+3^vz)\le A_uf_v(y)\), proving the second. Countably many
words cause no problem: the functions on each finite group are bounded,
and the coefficients have finite sum; Jensen follows by truncation and
one remainder atom, or directly for a countable probability
distribution. \(\square\)

For a probability law on a finite group, its collision probability is
the sum of the squared point probabilities: this is the chance that two
independent samples agree. In particular the normalized collision energy
is \(M_2(n)=3^n\sum_y\mu_n(y)^2\), and is submultiplicative. General
\(p\) matters: interpolation between the maximum and this second moment
does not supply the smaller direct \(p=3/2\) table below.

The general convex-order inequality and the divergence consequences of
moment inheritance are collected in
\hyperref[appendix_reference_consequences]{Appendix D}. The moment
inequality above is all that is needed for the finite certificates and
their propagation below.

\subsubsection{The whole affine fan and the exact coset
split}\label{the-whole-affine-fan-and-the-exact-coset-split}

Conditioning on the last forward valuation gives \[
 f_{n+1}(y)=3\sum_{\substack{a\ge1\\2^ay\equiv1\ (3)}}
 2^{-a}f_n\left((2^ay-1)/3\bmod3^n\right).
                                                        \tag{F.transfer}
\] The divisibility condition and the modulus \(3^{n+1}\) on \(y\) make
the argument well defined. Define \[
 F_j(x)=4^jx+(4^j-1)/3,\qquad
 H_m(x)=\sum_{j\ge0}4^{-j}\rho_m(F_j(x)),\qquad
 \phi_m(x)=(3x+1)/2\pmod{3^{m+1}}.
                                                        \tag{F.fan}
\] Every \(F_j\) permutes \(G_m\); the series converges absolutely. The
map \(\phi_m:G_m\to G_{m+1}\) is a bijection onto the \(2\pmod3\) coset:
equality of its values is equivalent to equality of its inputs modulo
\(3^m\). At its image the allowed exponents in (F.transfer) are
\(a=2j+1\), with predecessor \(F_j(x)\). Therefore \[
 H_m(x)=\frac49f_{m+1}(\phi_m(x)).                     \tag{F.fanidentity}
\] If \(y\equiv1\pmod3\), shifting its even admissible exponents down by
one proves \(f_{n}(2y)=2f_n(y)\) for \(n\ge1\). The nonunit coset is
zero. Since multiplication by two bijects the two unit cosets, the
\(p\)-power sums on them have ratio \(1:2^p\). Consequently \[
 \langle H_m^p\rangle_m=
       \frac{3(8/9)^p}{1+2^p}M_p(m+1),\qquad
 \langle H_m\rangle_m=\frac89=:\mu,
 \quad \langle H_m^2\rangle_m=\frac{64}{135}M_2(m+1).
                                                        \tag{F.fanmoments}
\] These constants use full-group averages, not unit-relative ones. The
maximum likewise lies in the \(2\)-coset, since every value on the
\(1\)-coset is doubled on its image. Thus \[
 \|H_m\|_\infty=\frac49 A_{m+1}.                      \tag{F.fanmax}
\]

The word with all \(m+1\) valuations equal to one has probability
\(2^{-(m+1)}\) and endpoint \(-1\pmod{3^{m+1}}\). Since
\(\phi_m(-1)=-1\), it also proves the coherent lower bound \[
 H_m(-1)\ge\frac23(3/2)^m.                            \tag{F.spike}
\] This all-depth family rules out a polynomial fan maximum. It does not
rule out a polynomial collision or fractional moment, because its
support occupies a decreasing fraction of the residue group.

\subsubsection{The finite inequalities used by the density
recipe}\label{the-finite-inequalities-used-by-the-density-recipe}

The finite certificate consists precisely of \[
 A_d\le a_d\quad(0\le d\le16),\qquad
 M_2(d)\le e_d\quad(0\le d\le16),\qquad
 M_{3/2}(d)\le b_d\quad(0\le d\le16),                 \tag{F.finitetarget}
\] with the following rational values. The first three maximum and
collision values are exact; the subsequent comparisons may be proved
strictly.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}rrrr@{}}
\toprule\noalign{}
\(d\) & \(a_d\) & \(e_d\) & \(b_d\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0 & 1 & 1 & 1 \\
1 & 2 & 5/3 & 1276143/1000000 \\
2 & 22/7 & 15/7 & 711317/500000 \\
3 & 24/5 & 521/200 & 769803/500000 \\
4 & 73/10 & 3069/1000 & 32779/20000 \\
5 & 11 & 707/200 & 862279/500000 \\
6 & 17 & 4001/1000 & 449901/250000 \\
7 & 25 & 2233/500 & 116627/62500 \\
8 & 38 & 1233/250 & 962777/500000 \\
9 & 57 & 5399/1000 & 1979303/1000000 \\
10 & 85 & 2933/500 & 253519/125000 \\
11 & 127 & 3167/500 & 259093/125000 \\
12 & 948/5 & 6803/1000 & 422721/200000 \\
13 & 1896/5 & 7273/1000 & 134447/62500 \\
14 & 20856/35 & 7743/1000 & 109287/50000 \\
15 & 3201/5 & 4107/500 & 2217669/1000000 \\
16 & 4802/5 & 1737/200 & 561799/250000 \\
\end{longtable}
}

The horizons fix the finite work needed by this recipe. Depth sixteen
supplies the retained second-moment block rate \(e_{16}^{1/16}\); depth
twelve supplies the direct fractional rate \(b_{12}^{1/6}\) and the
rational inequality \(b_{12}^2<(57/50)^{12}\), together with its
remainder bounds. The latter rate is smaller, so the comparison
compensates for the fractional branch's extra residual-mass power. The
quantitative comparison (Q.paid) checks this on its stated small-score
range. These are sufficient certificate choices, not minimal depths for
a rate advantage: already \(b_{11}^{32}<e_{16}^{11}\). The twelve-step
fractional formula is retained as a named benchmark. The sixteen-step
certificate gives the smaller propagated denominator rate \[
 b_{16}^{1/8}=1.10650942918\ldots
 <b_{12}^{1/6}=1.13284538025\ldots .                  \tag{F.sixteenrate}
\] These are rates of certified ceilings, not assertions about the true
asymptotic moments. Section 11 compares the complete optimized formulas.

Here is a complete specification of the finite verification and why it
is an upper-bound certificate. Let \(S=2^t\), and suppose the
nonnegative integer array \(z\) bounds \(Sf_{d-1}\) entrywise.
Positivity of (F.transfer) allows its input to be replaced by \(z\). All
divisions below round upward.

In the cyclic algorithm the powers of two enumerate the units modulo
\(3^d\) in a cycle of length \(\ell=2\cdot3^{d-1}\). Indeed, the
valuation formula proved for (T.law)'s root period gives order
\(3^{d-1}\) for four and hence order \(2\cdot3^{d-1}\) for two. Write
\(y_i=2^i\bmod3^d\), and put \(g(i)=z_{(y_i-1)/3}\) on the \(1\)-coset
and zero otherwise. The infinite sum \[
 h(i)=\sum_{a\ge1}2^{-a}g(i+a)
      =\tfrac12(g(i+1)+h(i+1))                        \tag{F.cyclic}
\] is periodic. Its first \(T\) terms at zero plus \((\max z)2^{-T}\)
bound \(h(0)\). Starting with that upward-rounded bound, iterate
(F.cyclic) backwards at \(i=\ell-1,\ldots,1\). Induction gives an upper
bound at every index; no approximate fixed-point solve is used. Assign
\(3h(i)\) to the unit \(y_i\), and zero to the nonunits. The code checks
the whole cycle and uniqueness explicitly.

The separate direct algorithm evaluates every unit independently. Let
\(e=1\) on the \(2\)-coset and \(e=2\) on the \(1\)-coset, and
\(x_0=(2^ey-1)/3\bmod3^{d-1}\), \(x_{j+1}=4x_j+1\). For \(J\) terms put
\(A=\sum_{j=0}^{J-1}4^{J-1-j}z_{x_j}\). The exact positive infinite
parity sum is bounded by \[
 \frac{3A+\max z}{2^{e+2J-2}}.                       \tag{F.direct}
\] To verify the tail, multiply \(3\cdot2^{-e}\sum_{j\ge J}4^{-j}
\max z\) by the displayed denominator; the product is exactly
\(\max z\). This proves both tail and normalization before rounding.

For the depth-sixteen maximum and collision table, use \(t=48\),
\(T=96\), \(J=16\), seeding both algorithms with upward rounding of the
exact depth-two vector \[
 f_2=(0,8/7,16/7,0,11/7,4/7,0,2/7,22/7).             \tag{F.exacttwo}
\] Compute \(\max z/S\) and \(\sum z_y^2/(3^dS^2)\) at every depth
through sixteen. Checked unsigned 64-bit arrays store the entries; all
transfer, energy and comparison arithmetic uses unbounded integers.
Every array assignment rejects overflow. The largest group has
\(3^{16}=43{,}046{,}721\) entries; no residue class is sampled.

For the fractional rows through twelve, both algorithms also run with
\(t=128\), \(T=168\), \(J=32\), starting from \(f_0=1\). For any even
\(t\) and upper vector \(z\ge2^tf_d\), \[
 M_{3/2}(d)\le
 \frac{\sum_y z_y\lceil\sqrt{z_y}\rceil}{3^d2^{3t/2}}.
                                                        \tag{F.sqrtcertificate}
\] The ceiling square root is found by integer square root and a
perfect-square test. Thus no floating approximation of a fractional
power decides a table inequality. Positive partial sums rounded downward
supply independent lower controls. The cyclic \(t=48\), \(T=96\) arrays
give the additional fractional rows through sixteen by the same
inequality, now with denominator \(3^d2^{72}\). The final full-group
computation gives \[
 M_{3/2}(16)\le
 \frac{456815260910074290115278246270}
      {203282392447840896882957090816}
 <\frac{561799}{250000}=2.247196.                    \tag{F.sixteencertificate}
\] The denominator is exactly \(3^{16}2^{72}\). This calculation uses
all \(43{,}046{,}721\) residues, checked unsigned 64-bit storage, and
unbounded integers for arithmetic and the square-root sum. It requires
no second full direct fractional run through sixteen.

As a calibration, an exact rational parity sum through a full period
\(3^{d-1}\) computes every entry through depth five; its denominator
contains \(4^{3^{d-1}}-1\). It checks (F.exacttwo), full means, coset
ratios, projection and the fan identities against both upper algorithms.
The implementations and complete certificate records are supplied in the
\hyperref[formalization_data]{reproducibility archive}. The product
inequality (F.inheritance) extends the finite table bounds to all
levels.

\subsubsection{All-level moment bounds}\label{all-level-moment-bounds}

For \(n=16s+r\), \(0\le r<16\), and separately \(n=12t+j\),
\(0\le j<12\), define \[
 D_n=e_{16}^{s}e_r,\qquad D_n^{(3/2)}=b_{12}^{t}b_j.
                                                        \tag{F.blockceilings}
\] Also define a finite dynamic minimum recursively by \[
 \widehat A_0=1,\qquad
 \widehat A_n=\min_{1\le j\le\min(n,16)}a_j\widehat A_{n-j}.
                                                        \tag{F.dynamic}
\] The inheritance theorem and induction prove \(M_2(n)\le D_n\),
\(M_{3/2}(n)\le D_n^{(3/2)}\), and \(A_n\le\widehat A_n\). Each term in
the minimum is a valid upper bound; minimizing never relies on mutually
compatible extremizers.

Put \(\beta_s=31/20\), \(\beta_f=57/50\). Exact rational comparisons of
the finite table give \[
 a_{12}<\beta_s^{12},\quad
 a_r\le2\beta_s^{r-1}\ (0\le r<12,\ r\ne2),\quad
 a_{12}a_2<2\beta_s^{13},                             \tag{F.supgates}
\] \[
 b_{12}^2<\beta_f^{12},\qquad b_r^2\le4\beta_f^r
       \ (0\le r<12).                               \tag{F.fracgates}
\] For \(n=m+1\ge3\), write \(n=12s+r\). Unless \(r=2\), (F.supgates)
gives \(A_n\le2\beta_s^{n-1}\). In the exceptional case \(s\ge1\); use
\(a_{12}^{s-1}(a_{12}a_2)\) instead. Consequently the following ceilings
are valid for every \(m\ge2\): \[
 \begin{aligned}
 S_m&=\min\{(8/9)\beta_s^m,(4/9)\widehat A_{m+1}\},
       &\|H_m\|_\infty&\le S_m,\\
 V_m&=(64/135)D_{m+1}-\mu^2,
       &\langle(H_m-\mu)^2\rangle_m&\le V_m,\\
 \mathcal B_m&=\frac{3(8/9)^{3/2}}{1+2^{3/2}}D_{m+1}^{(3/2)},
       &\langle H_m^{3/2}\rangle_m&\le\mathcal B_m.
 \end{aligned}                                        \tag{F.ceilings}
\] The variance ceiling is positive: \(D_n\ge521/200>5/3\) for
\(3\le n<16\), and \(D_n\ge1737/200\) for \(n\ge16\). The supremum
envelope's restriction \(m\ge2\) matters:
\(\|H_1\|_\infty=88/63>(8/9)\beta_s\).

The prefactor in \(\mathcal B_m\) is less than one: its square is
\((512/81)/(9+4\sqrt2)<1\). Together with (F.fracgates) and
\(4\beta_f<5\), this yields the useful but weaker comparison bound \[
 \mathcal B_m^2\le5\beta_f^m.                        \tag{F.fracsimple}
\] The density formula uses the exact table expression (F.ceilings), not
(F.fracsimple). Jensen and the exact mean also give
\(\mathcal B_m^2\ge\mu^3\); this will check the radial counting domain.

For the sixteen-step fractional bound set \[
 D_{16,n}^{(3/2)}=b_{16}^{\lfloor n/16\rfloor}b_{n\bmod16},\qquad
 \mathcal B_{16,m}=
 \frac{3(8/9)^{3/2}}{1+2^{3/2}}D_{16,m+1}^{(3/2)},\qquad
 \mathcal B_m^{\rm best}=\min\{\mathcal B_m,\mathcal B_{16,m}\}.
                                                        \tag{F.sixteenceiling}
\] Inheritance and the same fan identity prove that each is a valid
\(3/2\)-moment ceiling. In particular
\(\mathcal B_m^{\rm best}\ge\mu^{3/2}\). Both fractional ceilings are
retained: their minimum is valid without requiring compatible
extremizers.

\subsubsection{Use of the moment
estimates}\label{use-of-the-moment-estimates}

The finite maximum, second-moment and direct fractional-moment tables
supply the capacity inputs used by the density formulas. The two
transfer implementations use distinct recurrences with the same
reference law and rational table targets. The product inequality extends
these finite bounds to every level. The next section applies them to
actual source weights and logarithmic-time convergence.

\subsection{10. Actual-weight capacity and lower natural
density}\label{chapter10}

The parameterized construction supplies integer trajectories reaching
one at every fixed clock above the reference ratio, with the same root
score (R.score). We now count their distinct starting integers. The
aggregate source-weight bound controls weighted sums in residue classes.
An elementary maximum estimate already gives a common positive density;
the certified moment bounds refine it quantitatively. We count each odd
source together with its even multiples, using the actual source weights
throughout.

\subsubsection{Counting notation}\label{counting_notation}

The following lookup collects the quantities already defined in the
proof.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Proof stage
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Symbols and meanings
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Definition
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Integer trajectories & \(w,d,A,C_w,\omega_w\): inverse word, length,
total valuation, affine offset and slope weight & (W.inverse),
(W.offset), (W.charge) \\
Reference distribution & \(G_q,\mu_q,f_q,\rho_q\): residue group,
probability law, density relative to the uniform measure, and its scaled
version & (T.law) \\
Approximation & \(\epsilon_m,C_6\): uniform error bound from level \(m\)
to finer levels, and its fixed coefficient & (M.constants),
(M.envelope) \\
Positive root mass & \(\Pi,V(N),P\): guaranteed reference survival,
total future variation bound, and their positive difference &
(R.certificate), (R.residual) \\
Root family & \(R_s,W_*\): known convergent roots and a lower bound for
their reciprocal-root weighted marked mass & (R.pool), (R.score) \\
Sources and reference factors & \(a_x,H_m\): aggregate weight at integer
\(x\), and the weighted reference fan & (N.fan), (N.everyclock) \\
Moment bounds & \(S_m,V_m,\mathcal B_m\): upper bounds for the fan
maximum, variance, and average \(3/2\)-power & (F.ceilings) \\
Fractional refinement & \(\mathcal B_{16,m},\mathcal B_m^{\rm best}\):
sixteen-step ceiling and the smaller fractional ceiling &
(F.sixteenceiling) \\
Density conversion & \(\mathcal D(u)\): lower-density bound from an
all-scale harmonic mass \(u\) & (I.conversion), (D.radial) \\
\end{longtable}
}

The variance bound \(V_m\) is distinct from the seed variation bound
\(V(N)\). In this section \(U\) denotes total source weight, not the odd
accelerated map, and \(T\) denotes a residue-capacity coefficient.

Fix an arbitrary \(c>c_0=3/\log(4/3)\) throughout this section, and
write \[
 \mathcal G_c=\{x\in\mathbb N_{>0}:\tau_1(x)\le c\log x\},
 \qquad \mu=8/9,\quad L=2\log2,\quad\kappa=16\log2/9.
                                                        \tag{D.constants}
\] The counting density is lower natural density,
\(\underline d(\mathcal G_c)=\liminf_{Y\to\infty}
\#(\mathcal G_c\cap[1,Y])/Y\). The clock is ordinary unaccelerated
Collatz time, and logarithms are natural unless marked \(\log_2\).

\subsubsection{Harmonic sum bound for the source
weights}\label{harmonic-sum-bound-for-the-source-weights}

Fix an odd integer modulus \(Q\), a real \(X>0\), a radius \(R>1\), and
a finite set of positive odd integers in \([X,RX)\) carrying weights
\(0\le a_x\le1/x\). Put \(U=\sum_xa_x\) and
\(w_r=\sum_{x\equiv r\ (Q)}a_x\). Odd representatives of one residue
class modulo \(Q\) have spacing \(2Q\). The monotonicity of \(1/t\) and
comparison of all but the first summand with their preceding intervals
give \[
 \sum_{\substack{X\le x<RX\\x\ {\rm odd},\ x\equiv r\ (Q)}}\frac1x
 \le\frac1X+\frac{\log R}{2Q}.
\] Equivalently, with \[
 T_{X,Q,R}=Q/X+\tfrac12\log R,
 \qquad 0\le w_r\le T_{X,Q,R}/Q,                     \tag{D.residuecap}
\] every nonnegative residue test \(\psi\) satisfies \[
 \sum_xa_x\psi(x)\le T_{X,Q,R}\langle\psi\rangle_Q.
                                                        \tag{D.harmonic}
\] Here \(\langle\cdot\rangle_Q\) is the full average modulo \(Q\),
namely \(\langle\psi\rangle_Q=Q^{-1}\sum_{r\bmod Q}\psi(r)\). In this
local notation the subscript is the modulus itself; elsewhere
\(\langle\cdot\rangle_m\) averages modulo \(3^m\). The proof bounds a
weighted subset by an ambient sum; it does not infer its empirical
distribution from a reference law.

Apply this to the source family produced in \hyperref[chapter05]{the
terminal-source section}. In addition to (N.everyclock), its
construction gives the actual radius
\(R_X=\mathcal R_{b(X)}=16/(1-8^{-b(X)})\to16\), by (N.selector) and
(N.scales), uniformly in the common cutoff intervals. The source set is
contained in \([X,R_XX)\), before it is enlarged to any prescribed
\([X,\Lambda X)\), \(\Lambda>16\). For fixed coarse \(m\ge2\), the
terminal level \(k=k(X)\) eventually exceeds \(m\), and \(3^k/X\to0\).

Every \(F_j\) in (F.fan) permutes \(G_k\). The mixing estimate (T.mix)
for \(f\) and the normalization \(\rho=(2/3)f\) yield \[
 \langle|H_k-H_m\circ\pi_{k,m}|\rangle_k
 \le\frac89\epsilon_m.
                                                        \tag{D.fandiscrepancy}
\] Indeed, sum the individual discrepancies after the affine
permutations; their factors are \(\sum_{j\ge0}4^{-j}=4/3\).
Nonnegativity and absolute convergence justify exchanging sums and
averages. Harmonic charging at the fine modulus \(3^k\) then proves \[
 \mathscr A_X\le\sum_xa_xH_m(x)
             +\frac89 T_{X,3^k,R_X}\epsilon_m,
 \qquad T_{X,3^k,R_X}\longrightarrow L.
                                                        \tag{D.coarse}
\] Thus the limiting error bound is exactly \(\kappa\epsilon_m\). Fixing
\(\Lambda>16\) in the final shell declaration does not replace this
error bound by \((4/9)\log\Lambda\,\epsilon_m\): the physical family
still has its sharper radius tending to sixteen. Conversely, one may not
assume a literal radius sixteen at finite cutoffs.

\subsubsection{Three capacity bounds for the same physical
mass}\label{three-capacity-bounds-for-the-same-physical-mass}

For a fixed level \(m\), let \(Q=3^m\), \(T=T_{X,Q,R_X}\). The exact
mean of \(H_m\) is \(\mu\), and its variance is at most \(V_m\) from
(F.ceilings). Subtract the constant \(U/Q\) from each residue mass; the
centered marker sums to zero. Then \[
 \sum_r(w_r-U/Q)^2=\sum_rw_r^2-U^2/Q
                  \le(TU-U^2)/Q.
\] Cauchy--Schwarz, the maximum bound and weighted Hölder give
respectively \[
 \begin{split}
 \sum_xa_xH_m(x)&\le\mu U+\sqrt{V_mU(T-U)},\\
 \sum_xa_xH_m(x)&\le S_m U,\\
 \sum_xa_xH_m(x)&\le U^{1/3}
                   \left(\sum_xa_xH_m(x)^{3/2}\right)^{2/3}
                 \le U^{1/3}(T\mathcal B_m)^{2/3}.
 \end{split}                                        \tag{D.capacity}
\] The last inequality is (D.harmonic) applied to the nonnegative
\(3/2\)-power. All three bounds use the same actual source weights.
Their validity depends on the source-weight bound (N.charge) established
before the residue masses were formed.

\textbf{Proposition 10.1 (general moment-to-mass conversion).} Let
\(s>1\) and \(B_{s,m}\ge\langle H_m^s\rangle_m\), with \(m\ge2\) fixed.
For a source-family score \(0<W\le27/2^{27}\), set
\(p_m=(W-\kappa\epsilon_m)_+\). Then \[
 v_{s,m}(W)=
 \frac{p_m^{s/(s-1)}}{(LB_{s,m})^{1/(s-1)}}           \tag{D.generalp}
\] is a limiting lower bound on the available unmarked source mass:
every \(0\le u<v_{s,m}(W)\) is available at every sufficiently large
scale, for every fixed containing ratio \(\Lambda>16\).

\emph{Proof.} At a finite cutoff, weighted Hölder and (D.harmonic) give
\[
 \sum_rw_rH_m(r)
 \le U^{1-1/s}\bigl(T_{X,3^m,R_X}B_{s,m}\bigr)^{1/s}.
\] By (D.coarse), the left side is at least
\(W-\eta-\kappa\epsilon_m-o(1)\) for a fixed positive graft tolerance
\(\eta\). Since \(T_{X,3^m,R_X}\to L\), inversion gives every strict
lower bound in (D.generalp) by first choosing a sufficiently small fixed
\(\eta\), then a sufficiently large cutoff. No positive lower bound is
asserted when \(p_m=0\).

Jensen and the mean \(\mu\) give \(B_{s,m}\ge\mu^s>0\). Since
\(p_m\le W<L\mu\), \[
 v_{s,m}(W)\le
 \frac{p_m}{\mu}
       \left(\frac{p_m}{L\mu}\right)^{1/(s-1)}
 \le\frac W\mu .
\] This lies in the radial domain (D.domain), by the numerical bounds
proved there. At \(s=3/2\), the formula is exactly
\(p_m^3/(L^2\mathcal B_m^2)\). \(\square\)

The order is denoted by \(s\) here to distinguish it from the residual
marked mass \(p_m\). The quantity \(B_{s,m}\) is a full-group moment,
not an \(s\)-norm. Further certified orders may be used in this
proposition; the optimized formulas here use the direct \(3/2\) tables.

\subsubsection{Using complementary residue
capacity}\label{using-complementary-residue-capacity}

\textbf{Proposition 10.2 (two-sided moment capacity).} Let \(h_r\ge0\)
on a set of \(Q\) residues, with full mean \(\mu\) and
\(\langle h^s\rangle\le B_s\), \(s>1\). Suppose \(0\le w_r\le T/Q\) and
\(\sum_rw_rh_r\ge p\), where \(0<p<T\mu\). Define
\(q_s(p,T)\in(0,p/\mu]\) by \[
 \frac{p^s}{q_s^{s-1}}+
 \frac{(T\mu-p)^s}{(T-q_s)^{s-1}}=TB_s.             \tag{D.twosidedcapacity}
\] There is one such solution on that interval, and
\(\sum_rw_r\ge q_s(p,T)\). If \(B_s=\mu^s\), its value is \(p/\mu\).

\emph{Proof.} Scale the weights down to marked mass exactly \(p\), which
can only decrease their total mass; call the result \(u\). Complementary
weights \(T/Q-w_r\) have total mass \(T-u\) and marked mass \(T\mu-p\).
Hölder on the occupied and complementary parts, followed by addition,
gives \[
 \frac{p^s}{u^{s-1}}+
 \frac{(T\mu-p)^s}{(T-u)^{s-1}}\le TB_s.            \tag{D.complementholder}
\] Here \(0<u<T\). On \((0,p/\mu)\) the left side is strictly
decreasing: its derivative has the sign of
\(((T\mu-p)/(T-u))^s-(p/u)^s\). It decreases from infinity to
\(T\mu^s\), which is at most \(TB_s\) by Jensen. This proves the stated
solution and lower bound if \(u<p/\mu\); if \(u\ge p/\mu\), the lower
bound is immediate. \(\square\)

An explicit weaker inverse follows by replacing \((T-u)^{s-1}\) with its
upper bound \(T^{s-1}\): \[
 \widetilde v_s(p,T)=
 \frac{p^{s/(s-1)}}{
 [T\{B_s-(\mu-p/T)^s\}]^{1/(s-1)}}\le q_s(p,T).
                                                        \tag{D.complementexplicit}
\] Its denominator is positive. Indeed, putting \(a=p/T\in(0,\mu)\), \[
 B_s-(\mu-a)^s\ge\mu^s-(\mu-a)^s
                   \ge a\mu^{s-1}>0.
\] Consequently \(\widetilde v_s(p,T)\le p/\mu\). It strictly exceeds
the occupied-only bound \(p^{s/(s-1)}/(TB_s)^{1/(s-1)}\), since the
subtracted complementary term is positive.

At a finite cutoff use \(T=T_{X,3^m,R_X}\), the actual capacity
coefficient, and a guaranteed positive marked mass below
\(W-\eta-\kappa\epsilon_m-o(1)\). First fix a sufficiently small graft
tolerance \(\eta\), then take the cutoff large. Continuity as \(T\to L\)
gives every strict lower bound below the displayed inverse with
\(p=p_m=(W-\kappa\epsilon_m)_+\), \(T=L\). Set the inverse to zero when
\(p_m=0\). The bound by \(p_m/\mu\) also gives continuity there and
keeps it in (D.domain). Thus the same radial counting applies; no
limiting capacity is imposed at a finite cutoff.

Fix a score \(0<W\le W_{\max}:=27/2^{27}\) for which the local
source-family theorem holds. Set \[
 p_m=(W-\kappa\epsilon_m)_+,
 \quad B_m(p)=2\mu p+V_mL,
\] \[
 \Psi_m(p)=\frac{2p^2}{B_m(p)+
        \sqrt{B_m(p)^2-4(\mu^2+V_m)p^2}},\qquad
 \Psi_m(0)=0,                                       \tag{D.inverse}
\] \[
 u_m^{\rm MV}(W)=\max\{\Psi_m(p_m),p_m/S_m\},\qquad
 v_m(W)=\frac{p_m^3}{L^2\mathcal B_m^2},\qquad
 u_m(W)=\max\{u_m^{\rm MV}(W),v_m(W)\}.              \tag{D.massrecipe}
\] The stronger branches and their common maximum are \[
 \begin{aligned}
 v_{16,m}(W)&=\frac{p_m^3}{L^2\mathcal B_{16,m}^2},\\
 \widetilde v_m(W)&=
 \frac{p_m^3}{L^2[\mathcal B_m^{\rm best}-(\mu-p_m/L)^{3/2}]^2}
             \quad(p_m>0),\qquad \widetilde v_m(W)=0\quad(p_m=0),\\
 u_{16,m}(W)&=\max\{u_m(W),v_{16,m}(W)\},\\
 u_m^{\rm comp}(W)&=\max\{u_{16,m}(W),\widetilde v_m(W)\}.
 \end{aligned}                                        \tag{D.refinedmass}
\] The complementary branch uses the better of the two moment ceilings.
All branches concern the same actual source family and fixed score.
Their limiting mass bounds are at most \(W/\mu\), as are the original
branches by (D.domain).

The label \({\rm MV}\) denotes the combination of the centered
second-moment and maximum bounds; it does not change the root score or
mixing estimate. The added term \(v_m(W)\) is the direct
fractional-moment bound. Each expression estimates the same unmarked
source mass. The square root and its choice of branch have the following
justification. On \([0,L/2]\), the function
\(g_m(u)=\mu u+\sqrt{V_mu(L-u)}\) is strictly increasing, with
\(g_m(0)=0\) and \(g_m(L/2)\ge\mu L/2>W_{\max}\). Consequently there is
a unique inverse for \(0\le p\le W_{\max}\). Squaring on the branch
\(p-\mu u\ge0\) gives \[
 (\mu^2+V_m)u^2-(2\mu p+V_mL)u+p^2=0.
\] The required solution is the smaller root, whose rationalized
expression is (D.inverse). It obeys \(\Psi_m(p)\le p/\mu<L/2\). Choosing
the other quadratic root would assert a false capacity bound.

The radial domain will also be respected. Since \(S_m\ge\mu\), both
benchmark branches are at most \(W/\mu\). Jensen in (F.fanmoments) gives
\(\mathcal B_m^2\ge\mu^3\). Since \(\log2>2/3\),
\(L^2\mu^3>(16/9)(512/729)>1\). Therefore \(v_m\le W^3\le W\). In
particular \[
 0\le u_m(W)\le W/\mu
 <\tfrac12\log(3/2)<L/2.                            \tag{D.domain}
\] The strict numerical inequality follows already from
\(W_{\max}/\mu<1/100\) and \(\tfrac12\log(3/2)>1/6\), the latter by
integrating \(1/t>2/3\) on \([1,3/2)\).

\textbf{Lemma 10.3 (all-scale unmarked mass).} For each fixed \(m\ge2\),
each \(u<u_m(W)\) with \(u\ge0\), and each fixed \(\Lambda>16\), every
sufficiently large real \(X\) has a finite family of odd sources in
\(\mathcal G_c\cap[X,\Lambda X)\), with \[
 a_x\le1/x,\qquad\sum_xa_x\ge u.                    \tag{D.mass}
\]

\emph{Proof.} Fix \(m,\Lambda\) and a positive graft tolerance \(\eta\).
(N.everyclock) and (D.coarse) give coarse marked mass at least
\(W-\eta-\kappa\epsilon_m-o(1)\); both fine and coarse capacity
coefficients tend to \(L\), uniformly at large cutoffs. Apply
(D.capacity). To justify the limit without postulating one zero-error
graft, first allow \(\eta\downarrow0\) in these scalar inequalities. If
an asserted branch lower bound failed by a fixed positive amount for
every sufficiently small tolerance, one could choose \(\eta_i\to0\) and
corresponding sufficiently large bad cutoffs. Their masses have a
convergent subsequence, since \(U\le T\to L\). The limit \(U_*\) would
satisfy all three inequalities with left side \(p_m\) and capacity
\(L\). If \(U_*\ge L/2\), (D.domain) already contradicts the failure;
otherwise monotonicity of \(g_m\) and the other two inversions give
\(U_*\ge u_m(W)\), again a contradiction. Hence a single sufficiently
small fixed tolerance and a single associated finite graft work for the
chosen strict \(u\) and all large \(X\). At \(p_m=0\), all the asserted
branch bounds are zero and there is nothing positive to prove.
\(\square\)

The same conclusion (D.mass) holds for every
\(0\le u<u_m^{\rm comp}(W)\). For the sixteen-step branch use
(D.generalp) with (F.sixteenceiling); for the complementary branch use
the finite-cutoff argument after (D.complementexplicit). A finite
maximum of valid limiting mass bounds remains valid by choosing an
attaining branch and its fixed tolerance. All lie in (D.domain).

These bounds give the explicit density recipes below.
\hyperref[appendix_profiles]{Appendix D.2} gives the stronger finite
allocation problem using the whole concentration profile, without
asserting a new numerical value for the optimized constant.

\subsubsection{Joint harmonic allocation and dyadic
counting}\label{joint-harmonic-allocation-and-dyadic-counting}

The \emph{dyadic tower} of an odd integer is the set of its multiples by
nonnegative powers of two. We keep these multiples and their source
weights together when converting harmonic mass into an integer count.

For positive \(x\le Y\), let \[
 D_Y(x)=1+\lfloor\log_2(Y/x)\rfloor.
                                                        \tag{D.dyadic}
\] This is the number of members of that tower at most \(Y\). Distinct
odd integers have disjoint dyadic towers. Also \(\mathcal G_c\) is
closed under multiplication by powers of two: for \(r\ge0\),
\(\tau_1(2^rx)\le r+\tau_1(x)\), and \(c\log2>c_0\log2>1\). Thus all the
counted towers remain inside the same literal logarithmic-time set.

\textbf{Theorem 10.4 (conversion from small harmonic mass to lower
density).} Suppose, for every fixed \(R>16\) and every sufficiently
large real \(X\), the odd members of a dyadically closed set \(G\) in
\([X,RX)\) admit weights \(0\le a_x\le1/x\) totaling at least \(u\). If
\(0\le u\le\tfrac12\log(3/2)\), then \[
 \underline d(G)\ge \mathcal D(u):=\frac{32}{225}(e^{2u}-1).
                                                        \tag{D.radial}
\]

The function \(\mathcal D\), introduced in (I.conversion), converts
weighted counts over intervals of sizes comparable to \(X\) into density
below a final cutoff. We call it the radial conversion.

\emph{Proof.} The zero case is immediate. First consider one exact band
\((X_j,16X_j)\), where \(X_j=Y/16^j\), \(j\ge1\) is fixed. Away from its
four dyadic boundaries, the tower count on \((2^hX_j,2^{h+1}X_j)\) is
\(4j-h\), for \(h=0,1,2,3\). Relax integer selection to occupations
\(0\le t_x\le1\) at all ambient odd points, taking \(t_x=xa_x\) on the
actual family and zero elsewhere. Their harmonic mass is \(\sum t_x/x\),
and their fractional counting cost is \(\sum t_xD_Y(x)\). The actual
integer count is at least that cost.

The cost per unit harmonic mass is \(xD_Y(x)\). In the first subband it
increases as \(4jx\). The minimum in any later subband is at least
\(2^h(4j-h)X_j\ge(8j-2)X_j\ge6jX_j\). For fixed \(1<s<3/2\), all odd
points in \((X_j,sX_j)\) therefore cost no more per unit mass than any
remaining point. An exchange of harmonic mass from a dearer occupied
point to a cheaper unfilled one cannot increase cost. At a prescribed
small mass the relaxed minimum is thus obtained by filling the odd
points nearest the bottom, with at most one partial occupation, up to
the required level.

Uniform integral comparisons and odd spacing give \[
 \sum_{\substack{X_j<x<sX_j\\x\ {\rm odd}}}\frac1x
       =\tfrac12\log s+O(X_j^{-1}),\qquad
 \#\{x\text{ odd}:X_j<x<sX_j\}
       =\tfrac12(s-1)X_j+O(1).                      \tag{D.bandcensus}
\] If the prescribed mass tends to \(a\) with \(0<a<\tfrac12\log(3/2)\),
take \(s=e^{2a}\). The \(O(X_j^{-1})\) discrepancy in mass changes the
minimum cost by only \(O(j)\): each available point near this fixed
level has mass of order \(X_j^{-1}\) and cost of order \(j\). It follows
that every occupation of mass at least \(a-o(1)\) costs at least \[
 2j(e^{2a}-1)\frac{Y}{16^j}-o(Y).                   \tag{D.bandcost}
\] At the upper endpoint use every smaller \(a\) and let it increase to
the endpoint. Removing the finitely many dyadic boundary points costs
only \(O(X_j^{-1})\) harmonic mass; their extra tower copies cannot
weaken a lower count. Thus (D.bandcost) covers all boundary conventions.

The available shells do not have exact radius sixteen. Fix a packing
depth \(J_0\ge1\) and a fixed \(R>16\), then choose the hypothesized
families in the pairwise disjoint shells \([Y/R^j,Y/R^{j-1})\),
\(1\le j\le J_0\). Remove sources below \(Y/16^j\). At most \[
 \frac j2\log(R/16)+O(Y^{-1})                       \tag{D.stripdebit}
\] of harmonic mass is lost, by the same odd census, with constants
allowed to depend on the fixed \(j,R\). The remainder lies in the exact
band \([Y/16^j,Y/16^{j-1})\). Its mass is at least \(a_j-o(1)\), where
\(a_j=(u-\tfrac j2\log(R/16))_+\). For each positive \(a_j\), apply
(D.bandcost) with an arbitrarily small fixed downward tolerance; the
zero cases contribute zero. The selected odd sources in different shells
are distinct and their towers are disjoint. After dividing their total
count by \(Y\), first let \(Y\to\infty\), then \(R\downarrow16\) with
\(J_0\) fixed, and finally \(J_0\to\infty\). All inequalities concern
the same set \(G\), so source families and startup cutoffs may depend on
these fixed choices. Since \(\sum_{j\ge1}4j/16^j=64/225\), the result is
\[
 \underline d(G)\ge\frac{e^{2u}-1}{2}
       \sum_{j\ge1}\frac{4j}{16^j}
       =\frac{32}{225}(e^{2u}-1).
\] This proves (D.radial). \(\square\)

The linear consequence is \(\mathcal D(u)\ge64u/225\), which retains the
factor \(32/15\) over the older separate packing-and-doubling
coefficient \(2u/15\). The nonlinear expression is stronger still, but
its ratio to the linear one tends to one as \(u\downarrow0\). No extra
fixed multiplicative improvement is claimed from that small second-order
correction.

\subsubsection{A common positive density without finite moment
certificates}\label{a-common-positive-density-without-finite-moment-certificates}

\textbf{Proposition 10.5 (elementary common-density bound).} Suppose
(T.mix) has \(\epsilon_m\to0\), and a fixed persistent pool supplies a
score \(0<W\le W_{\max}=27/2^{27}\) for (N.everyclock). Choose one fixed
\(m\ge2\) such that \(\kappa\epsilon_m<W/2\). Then \[
 \forall c>c_0:\qquad
 \underline d(\mathcal G_c)\ge\frac{4W}{25\,2^m}>0.
                                                        \tag{D.elementarydensity}
\] Both \(W\) and \(m\) are fixed before \(c\). This deduction uses no
moment certificates at level twelve or sixteen.

\emph{Proof.} Such an \(m\) exists because \(\epsilon_m\to0\). The
elementary recursion (B.markercap) and the fan definition (F.fan) give
\[
 \|H_m\|_\infty
 \le\sum_{j\ge0}4^{-j}\|\rho_m\|_\infty
 \le\frac89\,2^m.                                    \tag{D.elementarycap}
\] For a fixed \(c>c_0\), the source theorem (N.everyclock) and
(D.coarse) therefore supply every mass strictly smaller than \[
 \frac{W-\kappa\epsilon_m}{(8/9)2^m}
 >a_m:=\frac{9W}{16\,2^m}.
\] Indeed, for a fixed positive graft tolerance \(\eta\), the finite
coarse marked mass is at least \(W-\eta-\kappa\epsilon_m-o(1)\). First
make \(\eta\) small enough for the desired strict mass, then take all
cutoffs sufficiently large. This works for every fixed containing ratio
\(\Lambda>16\), using the actual radius tending to sixteen.

Since \(m\ge2\), \(a_m<W\le W_{\max}<1/100\); also
\(\tfrac12\log(3/2)\ge1/6\), by integrating \(1/t\ge2/3\) on
\([1,3/2]\). Thus every \(0<u<a_m\) is in the radial domain. The set
\(\mathcal G_c\) is dyadically closed as proved above. Apply (D.radial),
let \(u\uparrow a_m\), and use continuity and
\(\mathcal D(u)\ge64u/225\): \[
 \underline d(\mathcal G_c)\ge\mathcal D(a_m)
 \ge\frac{64}{225}\frac{9W}{16\,2^m}
 =\frac{4W}{25\,2^m}.
\] The fixed score and coarse level have no dependence on \(c\); the
graft and eventual cutoff may have such a dependence. \(\square\)

\subsubsection{Explicit density bounds}\label{explicit-density-bounds}

Define \[
 c_{\rm MV}(W)=\max_{m\ge2}\mathcal D(u_m^{\rm MV}(W)),\qquad
 c_{\rm FM}(W)=\max_{m\ge2}\mathcal D(u_m(W)).                 \tag{D.densityrecipe}
\] The two refinements are \[
 \begin{aligned}
 c_{{\rm FM},16}(W)&=\max_{m\ge2}\mathcal D(u_{16,m}(W)),\\
 c_{\rm comp}(W)&=\max_{m\ge2}\mathcal D(u_m^{\rm comp}(W)).
 \end{aligned}                                        \tag{D.refinedrecipe}
\] Here \({\rm comp}\) denotes complementary residue capacity.

Here \({\rm FM}\) stands for fractional moment. The two formulas
\(c_{\rm MV}\) and \(c_{\rm FM}\) optimize the same score, finite
tables, mixing error bound and counting function; only the
fractional-moment branch is omitted from \(c_{\rm MV}\). These are the
complete optimized formulas, rather than the simpler exponential upper
bounds used to compare them.

\textbf{Theorem 10.6 (quantitative density at every larger clock).} With
the canonical primitive input (M.primitive), survival theorem
(R.certificate) and finite certificates (F.finitetarget), every
source-family score \(0<W\le W_{\max}\) from a fixed convergent
antichain satisfies \[
 \begin{aligned}
 \underline d(\mathcal G_c)&\ge c_{\rm comp}(W)
      \ge c_{{\rm FM},16}(W)\\
      &\ge c_{\rm FM}(W)\ge c_{\rm MV}(W)>0
             \qquad(c>c_0).
 \end{aligned}                                        \tag{D.headline}
\] In particular the baseline score \(W_*\) gives \[
 \forall c>c_0:\qquad
 \underline d(\mathcal G_c)\ge c_{\rm FM}(W_*)>0.     \tag{D.everyclock}
\] All scores and density functions are independent of \(c\). The same
implications hold for any fixed integer \(C\ge1\) satisfying
(M.primitive), with its corresponding mixing, startup and score recipes.
For fixed \(c>c_0\) and any strict lower bound \(d<c_{\rm comp}(W)\),
all sufficiently large \(X\) have \(\#(\mathcal G_c\cap[1,X])\ge dX\).

\emph{Proof.} The reference-mixing, seed-mark and persistent-root
sections provide the graft premises: (R.graftinput) discharges
(G.marks), and (N.everyclock) supplies all-scale source families in the
fixed set \(\mathcal G_c\). For each \(m\), use (D.mass) and its
extension to (D.refinedmass), followed by (D.radial). Let the strict
mass bound increase to the corresponding limiting value and use
continuity of \(\mathcal D\). Taking the supremum gives each density
formula.

Each supremum is a positive attained maximum. The error envelope tends
to zero, so \(p_m>0\) eventually. The maximum branch tends to zero by
(F.spike), and the centered inverse tends to zero since \(V_m\to\infty\)
and \(\Psi_m\le2W^2/(V_mL)\). Both fractional branches tend to zero
because \(b_{12},b_{16}>1\). Finally
\(\mathcal B_m^{\rm best}\to\infty\); once it exceeds \(2\mu^{3/2}\), \[
 \widetilde v_m(W)\le4\max\{v_m(W),v_{16,m}(W)\}\longrightarrow0.
\] This follows by bounding the subtracted complementary term by
\(\mu^{3/2}\). Thus each positive mass sequence tends to zero and
attains its supremum at a finite level. Inclusion of branches proves the
non-strict comparisons. Section 11 proves the strict improvements.

The pool and score precede \(c\) by (N.everyclock); none of
\(L,\kappa,\epsilon_m\), the moment ceilings or the optimizations
depends on \(c\). Only the graft and eventual cutoffs do. The final
counting assertion is the definition of lower density. In particular,
\(c=10431/1000\) gives the certified numerical specialization.
\(\square\)

\textbf{Corollary 10.7 (an unspecified vanishing clock loss).} If a
constant \(d_0>0\) satisfies the common-clock conclusion above, there
exists a nonincreasing \(\eta:[1,\infty)\to(0,\infty)\), with
\(\eta(x)\to0\), such that \[
 \underline d\{x\ge1:\tau_1(x)\le(c_0+\eta(x))\log x\}
          \ge d_0.                                  \tag{D.vanishingclock}
\] In particular one set of lower density at least \(d_0\) has
\(\limsup_{x\to\infty}\tau_1(x)/\log x\le c_0\), with the limit
restricted to that set. No decay rate for \(\eta\) is specified.

\emph{Proof.} Put \(A_j=\mathcal G_{c_0+1/j}\); these sets decrease with
\(j\). Choose strictly increasing integer cutoffs \(X_j\ge j\) such that
\(\#(A_j\cap[1,X])\ge(d_0-1/j)X\) for every \(X\ge X_j\). Set
\(\eta=1/j\) on \([X_j,X_{j+1})\) and \(\eta=1\) below \(X_1\). If \(X\)
is in the \(j\)-th band, every point of \(A_j\) below \(X\) satisfies
the new clock bound: its earlier band has allowance at least \(1/j\).
The resulting set therefore has at least \((d_0-1/j)X\) points below
\(X\). Let \(X\to\infty\). This diagonalization uses the nested
fixed-clock sets; the endpoint \(c=c_0\) is discussed in Section 5. The
same proof applies to any fixed target with a common density constant
throughout \(c>c_0\). \(\square\)

\textbf{Theorem 10.8 (finite-pool transfer to a fixed target).} Under
the same analytic and moment inputs as (D.everyclock), fix a positive
target \(y_\star\) and a nonempty finite pool satisfying (G.marks),
(W.antichain), and the finite root-to-target path hypothesis of
(N.targetfamily). If \(0<W\le W_{\max}\), then \[
 \forall c>c_0:\qquad
 \underline d(\mathcal G_c(y_\star))\ge c_{\rm comp}(W)
                              \ge c_{\rm FM}(W)>0.
                                                        \tag{D.finitepool}
\] Without the moment-table premise, the same pool gives the elementary
bound (D.elementarydensity), with \(\mathcal G_c(y_\star)\) replacing
\(\mathcal G_c\).

\emph{Proof.} Apply (N.targetfamily). Every step of the
harmonic-capacity and coarse-transfer argument uses its source weights,
radius and precision; none depends on which fixed target is eventually
visited. The target-clock set is dyadically closed because
\(\tau_{y_\star}(2^rx)\le r+\tau_{y_\star}(x)\) and \(c\log2>1\). Thus
(D.mass), including its refined branches, the general set formulation of
(D.radial), and the attainment argument in (D.headline) give the bound.
The elementary maximum argument proves the table-free variant. The pool,
score and coarse estimates precede \(c\), so one constant works
throughout its stated range. \(\square\)

\textbf{Corollary 10.9 (odd sources in every large shell).} Fix
\(c>c_0\), \(\Lambda>16\), \(m\ge2\), and \(0<u<u_m(W)\) for a score in
(D.everyclock). Then for all sufficiently large real \(X\), \[
 \#\{x\in\mathcal G_c\cap[X,\Lambda X):x\text{ odd}\}
       \ge uX.                                      \tag{D.shellcount}
\] Indeed, (D.mass) as used above supplies unmarked mass at least \(u\),
and each source has weight at most \(1/X\). Marked mass alone would not
give this count. The assertion uses \(\Lambda>16\) and a strict mass
below the limiting bound.

\subsubsection{Every prescribed target not divisible by
three}\label{fixed_targets}

Two complete incoming periods suffice for the general target theorem.

\textbf{Theorem 10.10 (every fixed positive unit target).} For every
positive integer \(y_\star\), \(3\nmid y_\star\), an effectively defined
\(d_{y_\star}>0\) satisfies \[
 \forall c>c_0:\qquad
 \underline d(\mathcal G_c(y_\star))\ge d_{y_\star}.
                                                        \tag{D.everytarget}
\]

\emph{Proof.} Use the selected startup \(N\) and \(q=q_N\), as in
(R.markapplication). Write \(y_\star=2^v y\), with \(y\) odd. In
(W.constructor), choose \(t_0\ge0\) so that \(X_{t_0}(y)\ge16^b\) and
\(2t_0+e(y)\ge v+1\). Take the unit roots in each of the disjoint index
intervals \([t_0,t_0+3^q)\) and \([t_0+3^q,t_0+2\cdot3^q)\). Each
contains one root in every unit residue. All roots have next odd value
\(y\). By the cycle-predecessor lemma of Section 1, at most one root in
their union is periodic. At least one whole block therefore satisfies
(W.antichain).

Let \[
 M_{\max}=X_{t_0+2\cdot3^q-1}(y),\qquad
 W_{y_\star}=\min\{W_{\max},K_qP/M_{\max}\}>0,\qquad
 d_{y_\star}=c_{\rm FM}(W_{y_\star}).                  \tag{D.targetscore}
\] The identity (B.physical), uniform over roots, and full future
variation bound (R.latermarks) give \(z_r=(g_N(r)-V(N))_+\) on either
block, with \(\sum_rz_r\ge K_qP\). Hence the suitable block has
\(\sum_Mz_M/M\ge K_qP/M_{\max}\). Its root indexed by \(t\) reaches
\(y_\star\) along the ordinary odd-and-halving segment in
\(1+2t+e(y)-v\) steps. These specified finite paths need no information
about the orbit after \(y_\star\). Apply (D.finitepool).

The score recipe is effective and the same for either candidate block;
no cycle-detection procedure is needed to define it or to prove that one
block is suitable. All choices are finite and precede \(c\). With the
qualitative analytic input, (D.elementarydensity) instead gives
\(4W_{y_\star}/(25\,2^m)>0\) at one fixed \(m\) making the mixing error
smaller than half the score, without the large moment tables.
\(\square\)

This proves (I.targets). It does not assert convergence of the target.

\textbf{Corollary 10.11 (one-period quantitative target score).} Retain
the selected startup \(q=q_N\), \(K=K_q\), \(B=B_q\), \(P=\Pi-V(N)\) and
the index \(t_0\) of the preceding proof. Set \[
 M_1=X_{t_0+3^q-1}(y),\qquad
 W_{y_\star}^{\rm one}=\frac{KP-B}{M_1}.
                                                        \tag{D.oneperiodscore}
\] Then \(0<W_{y_\star}^{\rm one}<2^{-4096}\), and \[
 \forall c>c_0:\qquad
 \underline d(\mathcal G_c(y_\star))
       \ge c_{\rm comp}(W_{y_\star}^{\rm one})>0.      \tag{D.oneperioddensity}
\] Its score strictly improves the two-period value in (D.targetscore):
\[
 \frac{W_{y_\star}^{\rm one}}{W_{y_\star}}
                         >\tfrac12\,4^{3^q}.        \tag{D.oneperiodgain}
\]

\emph{Proof.} Equations (R.denominator) and (R.conductorguards), with
\(b=2^{25}\), \(N\ge16\), and \(3/2>\sqrt2\), give \[
 \frac{KP}{B}=P(3/2)^q
 >2^{q/2-1575N-6305}
 \ge2^{(b/2-1575)N-6305}>2.                          \tag{D.singlecap}
\] The last exponent is at least \(268403951\). One full unit period has
persistent marks totalling at least \(KP\). Remove its periodic root if
present. There is at most one, so its removal costs at most \(B\); the
remaining pool is nonempty and satisfies (W.antichain). It retains the
specified finite paths to the actual target, including its even factor.
Root-uniform persistence gives score at least \((KP-B)/M_1\). Apply
(D.finitepool).

For the domain, put \(T=3^q\). The recurrence \(X_{t+1}(y)=4X_t(y)+1\)
gives \(M_1\ge16^b4^{T-1}\), while \(KP<K<T\) and \(T/4^{T-1}<1\). Hence
\(W_{y_\star}^{\rm one}<16^{-b}<2^{-4096}\). If \(M_2=X_{t_0+2T-1}(y)\),
the same recurrence gives \[
 M_2=4^TM_1+(4^T-1)/3>4^TM_1.
\] The clipping in (D.targetscore) is inactive by the same domain bound.
Since \(KP-B>KP/2\), division proves (D.oneperiodgain). The score is a
finite rational recipe; no cycle-decision procedure is needed to define
it. The two-period construction remains available for the qualitative
theorem without the scalar cap comparison. \(\square\)

\textbf{Corollary 10.12 (exact obstruction to positive-density
hitting).} For every positive integer \(y\) and every fixed \(c>c_0\),
\[
 \boxed{\underline d(\mathcal G_c(y))>0
        \quad\Longleftrightarrow\quad 3\nmid y.}       \tag{D.targetcriterion}
\]

\emph{Proof.} If \(3\nmid y\), apply (D.everytarget). Suppose
\(3\mid y\). An odd predecessor of a number divisible by three is
impossible, since \(3x+1\equiv1\pmod3\). Its only predecessor is
therefore its double, which is again divisible by three. Iterating this
observation backwards along any finite path, and conversely taking
repeated halvings, gives \[
 \begin{aligned}
 \{x\ge1:\tau_y(x)<\infty\}&=\{2^j y:j\in\mathbb Z_{\ge0}\},\\
 \#\{x\le X:\tau_y(x)<\infty\}
   &=1+\left\lfloor\log_2(X/y)\right\rfloor
     =O_y(\log X)\qquad(X\ge y).
 \end{aligned}                                       \tag{D.divisiblepredecessors}
\] The full predecessor basin has natural density zero, and so does its
subset \(\mathcal G_c(y)\). \(\square\)

There can be no positive density constant uniform over all admissible
targets: the predecessor basins of the infinitely many distinct
\(R_s>1\) with \(3\nmid s\) are pairwise disjoint, and these targets are
units modulo three. If any \(J\) such basins each had lower density at
least \(d>0\), their union would have lower density at least \(Jd\le1\).
Letting the finite number \(J\) increase rules out a common positive
\(d\).

\textbf{Remark (a score from one persistent root).} At least one root
\(M\) from (R.pool) has a fixed score \(W_M>0\) such that, for every
\(c>c_0\), \[
 \underline d\{x:\tau_M(x)\le c\log x\}
       \ge c_{\rm FM}(W_M)>0,                        \tag{D.roottarget}
\] where \(\tau_M\) is the least ordinary hitting time of \(M\).

\emph{Proof.} By (R.persistence), \(\sum_s z_s\ge K_qP>0\). Choose the
first \(s\), in increasing order in the finite set \(\mathcal S_q\),
with \(z_s>0\), put \(M=R_s\), and take
\(W_M=\min\{z_s/M,W_{\max}\}>0\). These are finite rational operations,
although no numerical target is evaluated here. The singleton pool obeys
(G.marks) with that score. Every constructed inverse history passes
through \(M\), so its bound on time to one also bounds its time to
\(M\). The latter logarithmic-time set is dyadically closed. Repeat the
proof of (D.everyclock) for this set. This singleton argument selects a
positive entry of the persistent vector; it does not assert that every
entry is positive. \(\square\)

\textbf{Remark (one-block construction for a convergent target).} For
every fixed convergent odd unit \(y\), the set \(\mathcal G_c(y)\) has
positive lower natural density, with one target-dependent constant for
all \(c>c_0\). Indeed choose a barrier exceeding \(16^b\) and every odd
state on the finite trajectory of \(y\). A complete period of the roots
\(X_t(y)\) above that barrier is residue-complete and a convergent
antichain: after its first odd step every later odd state is below the
barrier. The persistent vector has positive total mass on this block.
Apply (D.finitepool) with target \(y\).

\textbf{Corollary 10.13 (qualitative analytic input).} A single positive
lower density bound for all \(c>c_0\) follows from the local primitive
theorem and the seed, persistent-root, graft and terminal constructions,
without the large finite moment certificates. Alternatively, Tao's
published reference-law estimates {[}1{]} suffice without specifying a
numerical analytic coefficient.

\emph{Proof.} For the local route, (E.primitive) supplies (M.primitive),
Section 6 gives its mixing envelope, and Sections 7--8 give a fixed
positive score. Choose one coarse level at which the error is less than
half the score, and apply (D.elementarydensity). This needs no large
moment certificate.

For the alternative route, {[}1, Proposition 1.17{]} applied at order
\(6409\) gives (M.primitive) for an integer coefficient \(C\ge1\), with
the Fourier sign changed by conjugation when necessary. Section 6 and
the finite startup argument then give a positive score \(W(C)\).

Alternatively, {[}1, Proposition 1.14{]} supplies (T.mix) with unhalved
error \(K_A m^{-A}\). Take \(A=2314/25\) and an integer
\(\widehat C>\max\{K_A,2^{8838}\}\). The envelope in
(B.coefficientscope), the survival bound \(\Pi=24/25\), and the root
allocation give a positive score. In either case decrease the score into
\((0,W_{\max}]\), choose a coarse level with error less than half that
score, and apply (D.elementarydensity).

In every route the coefficient, pool, score and coarse level are fixed
before \(c\). The law and norm are those of (T.law) and (T.mix).
\(\square\)

The alternative scores depend on their chosen analytic coefficients. The
explicit density formulas use \(C_{\rm primitive}\) and the finite
tables of Section 9.

\textbf{Corollary 10.14 (explicit rational specialization).} For
rational \(0<W\le W_{\max}\) satisfying the source-family theorem, let
\[
 m_\circ=\max\left\{2,\left\lceil
       \left(\frac{5C_6}{2W}\right)^{25/2314}\right\rceil\right\}.
\] Then the bound announced in (I.rational) holds: \[
 c_{\rm FM}(W)>
       \frac4{1125}W^3(57/50)^{-m_\circ}.             \tag{D.explicit}
\]

\emph{Proof.} The chosen envelope obeys
\(\epsilon_{m_\circ}\le C_6m_\circ^{-2314/25}\le2W/5\). Since
\(\kappa=16\log2/9<100/81<5/4\), its residual \(p_{m_\circ}\) is
strictly greater than \(W/2\). Using \(L^2<2\), (F.fracsimple), and the
fractional branch in (D.massrecipe), gives \[
 u_{m_\circ}(W)>
       \frac{W^3}{80(57/50)^{m_\circ}}.
\] The inequality \(\mathcal D(u)\ge64u/225\) proves (D.explicit). The
logarithmic bounds used here follow from \(\log2<25/36\); then
\(L^2<(25/18)^2<2\). For the canonical integer \(C_6\) and rational
\(W\), the least integer in the ceiling is determined by \[
 m^{2314}(2W)^{25}\ge(5C_6)^{25}.
\] Clearing denominators makes this an integer comparison. The recipe
terminates, although its integers are not of practical size. \(\square\)

For any constant strictly below the displayed density bound, the proof
supplies an eventual all-cutoff lower bound with that constant. A lower
density liminf alone does not assert exact attainment of the displayed
constant at every sufficiently large finite cutoff. Neither the fixed
root pool nor the finite coarse precision is chosen anew at each cutoff.

The estimate combines the source-family theorem, the reference-moment
bounds and the counting argument above. Its analytic input is the
primitive Fourier theorem (M.primitive); the survival and moment
certificates supply the stated finite inequalities. It remains to
quantify the improvement over the formula without fractional moments.

\subsection{11. Quantifying the fractional-moment
improvement}\label{chapter11}

We first compare the twelve-step fractional-moment formula with the
optimized maximum and second-moment bounds. Its fractional branch has
slower growth in the ternary level, but contains an extra power of the
small marked mass; the comparison must account for both effects. We then
prove the strict improvements from sixteen-step propagation and
complementary capacity, retaining the same mixing envelope (M.envelope).

\subsubsection{Two properties of the certified error
envelope}\label{two-properties-of-the-certified-error-envelope}

For every integer \(n\ge2\), the explicit formula (M.envelope) satisfies
\[
 \epsilon_n\ge\frac1{300}n^{-95},\qquad
 \epsilon_m\le\frac nm\epsilon_n
       \quad(m\ge n\ge2,\ \epsilon_n<2).            \tag{Q.error}
\] These inequalities describe the envelope (M.envelope).

To prove them, use \(\log2<25/36\). Throughout the compact range
\(80\le v\le679/5\), one has \(q_v<95\) and \(a(v)>1\), while
\(A=2314/25<95\). The latter exponent bound follows already from
\(6407-(25/72)(679/5)^2>1\). Every nonconstant candidate in (M.envelope)
therefore decreases at least as \(x^{-1}\); in the second term of
(M.widthbound), \(q_v>2\) and \(1/\log x\) is also decreasing. If
\(\epsilon_n<2\), a nonconstant candidate attains that minimum. It
remains available at every larger level, including when crossing
\(m_0\), where more choices are added. This proves the second assertion.
Compactness and continuity ensure attainment of the width minimum.

For the first assertion, the second positive term of each compact-width
candidate is at least \[
 \frac{32}{95^2}n^{-95}>\frac1{300}n^{-95},
\] using \(\log n\le n\) and \(q_v<95\). The constant two and
\(C_6n^{-A}\), with \(C_6\ge1\), also exceed this floor. Taking the
minimum proves (Q.error) without estimating the actual reference
discrepancy from below.

\subsubsection{A bound for the maximum and second-moment
formula}\label{a-bound-for-the-maximum-and-second-moment-formula}

Fix \(0<W\le2^{-4096}\), put \(a=\log_2(1/W)\), and let \[
 n=\min\{m\ge2:W>\kappa\epsilon_m\}.
                                                        \tag{Q.firstpositive}
\] This minimum exists because \(\epsilon_m\to0\). Since \(\kappa>1\),
(Q.error) implies \(W>n^{-95}/300\), and hence \[
 n>2^{(a-9)/95}>1000(2a+32),\qquad n>32.
                                                        \tag{Q.largeconductor}
\] For the second inequality, at \(a=4096\) the middle expression
exceeds \(2^{43}>1000(2\cdot4096+32)\). The logarithmic derivative of
its ratio to \(2a+32\) is \((\log2)/95-1/(a+16)>1/190-1/4112>0\)
thereafter. The constant \(\kappa>1\) follows from \(\log2>2/3\).

For the collision table, exact rational comparisons give \[
 e_{16}>(8/7)^{16},\qquad
 \frac{64}{135}(7/8)^{14}>\frac1{16}.
\] Because every remainder \(e_r\ge1\), writing \(m+1=16s+r\),
\(0\le r<16\), yields \[
 (64/135)D_{m+1}\ge\frac1{16}(8/7)^m.
\] At \(m\ge32\) this exceeds \(2\mu^2\), so \[
 V_m\ge\frac1{32}(8/7)^m.                            \tag{Q.variancefloor}
\] This is a lower bound for the ceiling \(V_m\).

If \(U=\Psi_m(p_m)\), the correct inverse relation in (D.inverse) gives
\(p_m=\mu U+\sqrt{V_mU(L-U)}\), with \(U<L/2\). Thus
\(U\le2p_m^2/(V_mL)\le64W^2(7/8)^m\), since \(L>1\). The other benchmark
branch obeys \(p_m/S_m\le(3/2)W(2/3)^m\), by (F.spike), since \(S_m\) is
a valid upper bound for that maximum. All branches vanish at \(m<n\).
For every \(m\ge n\), both benchmark branches are at most
\(64W(7/8)^n\). Their actual masses are also less than \(1/2\), by
(D.domain). On \(0\le u\le1/2\), convexity of the exponential and
\(e<3\) give \(e^{2u}-1\le2(e-1)u<4u\). Here \(e<3\) follows by summing
\(1/k!\le2^{-(k-1)}\) for \(k\ge2\), with strict inequality at \(k=3\).
Therefore \[
 c_{\rm MV}(W)\le\frac{8192}{225}W(7/8)^n.
                                                        \tag{Q.oldbound}
\] The comparison bounds the formula \(c_{\rm MV}\).

\subsubsection{Strict improvement over the optimized
benchmark}\label{strict-improvement-over-the-optimized-benchmark}

Choose \(m=\lceil101n/100\rceil\), solely for this comparison; the
headline still optimizes all levels. The definition of \(n\) implies
\(\epsilon_n<W/\kappa<2\), so (Q.error) proves \[
 p_m=W-\kappa\epsilon_m>W(1-n/m)\ge W/101.
                                                        \tag{Q.residual}
\] From (F.fracsimple), \(L^2<2\), and \(\mathcal D(u)\ge64u/225\), \[
 c_{\rm FM}(W)>\frac{64}{2250\cdot101^3}
                    W^3(57/50)^{-m}.
                                                        \tag{Q.newbound}
\] The bound \(L^2<2\) follows from \((25/18)^2<2\). Dividing by
(Q.oldbound), and writing \(\beta_f=57/50\), gives \[
 \begin{split}
 \frac{c_{\rm FM}(W)}{c_{\rm MV}(W)}
 &>\frac{W^2}{1280\cdot101^3\beta_f}
      \left(\frac{8/7}{\beta_f^{101/100}}\right)^n\\
 &>2^{n/1000-2a-31}>2.
 \end{split}                                        \tag{Q.paid}
\] The middle inequality is exactly the pair of rational inequalities \[
 (8/7)^{1000}>2\beta_f^{1010},\qquad
 1280\cdot101^3\beta_f<2^{31},                       \tag{Q.ratechecks}
\] and the last is (Q.largeconductor). Each inequality is verified by
integer cross-multiplication in the finite driver. Unlike an
interpolation heuristic, the strict exponential separation compensates
for the extra \(W\) and the fixed displacement of the chosen coarse
level.

The auxiliary first positive level can be eliminated from the
comparison. For every \(0<W\le2^{-4096}\), with \(a=\log_2(1/W)\), we
obtain \[
 \boxed{\frac{c_{\rm FM}(W)}{c_{\rm MV}(W)}
 >2^{\,2^{(a-9)/95}/1000-2a-31}>2.}                  \tag{Q.explicitgain}
\] Indeed, substitute \(n>2^{(a-9)/95}\) from (Q.largeconductor) into
(Q.paid). The other inequality in (Q.largeconductor) gives
\(2^{(a-9)/95}/1000-2a-31>1\). This proves the stated strict factor for
the complete density formulas, with no new estimate or choice of roots.

Combining (D.everyclock), (Q.paid) and (R.scoredomain) gives \[
 \boxed{\forall c>c_0:\quad
 \underline d\{x:\tau_1(x)\le c\log x\}
       \ge c_{\rm FM}(W_*)>2c_{\rm MV}(W_*)>0.}
                                                        \tag{Q.headline}
\] The explicit specialization \(c=10431/1000\) is included. With
\(c_*=c_{\rm FM}(W_*)\), (D.everyclock) proves (I.main), while
(Q.explicitgain) gives the stronger comparison (I.gain). The bound uses
(M.primitive), its specified coefficient, the finite certificates and
the auxiliary estimates proved above. Both comparisons keep the root
score and mixing estimate fixed.

\subsubsection{Improvement from the sixteen-step and complementary
bounds}\label{improvement-from-the-sixteen-step-and-complementary-bounds}

\textbf{Theorem 11.1 (strict refinement at a fixed score).} For
\(0<W\le2^{-4096}\), with \(a=\log_2(1/W)\), \[
 c_{\rm comp}(W)>c_{{\rm FM},16}(W)
                 >\frac{1369}{625}c_{\rm FM}(W),      \tag{Q.sixteengain}
\] and \[
 \frac{c_{{\rm FM},16}(W)}{c_{\rm FM}(W)}
       >2^{\,2^{(a-9)/95}/30-10}.                    \tag{Q.sixteenscoregain}
\] All formulas have the same root score and mixing envelope.

\emph{Proof.} Let \(m_*\) attain the positive maximum defining
\(c_{\rm FM}(W)\). By (Q.paid), its attaining branch is fractional.
Write \(n=m_*+1=48t+r\), \(0\le r<48\). Equation (Q.largeconductor)
gives \(t\ge5\). Every fractional remainder is at least one, and all
rows are at most \(b_{16}\); hence \[
 D_n^{(3/2)}\ge b_{12}^{4t},\qquad
 D_{16,n}^{(3/2)}\le b_{16}^{3t+3}.
\] The exact scalar comparisons are \[
 b_{12}^4>b_{16}^3,\qquad
 25b_{12}^{20}>37b_{16}^{18},\qquad
 b_{12}^{20}>16b_{16}^{15},\qquad b_{16}^6<256.
                                                        \tag{Q.sixteenguards}
\] Writing \(R=b_{12}^4/b_{16}^3\), the first pair implies
\(D_n^{(3/2)}/D_{16,n}^{(3/2)}\ge R^t/b_{16}^3>37/25\). The common
residual and fan prefactor cancel, so \(v_{16,m_*}>(37/25)^2v_{m_*}\).
Increasing convexity of \(\mathcal D\), with \(\mathcal D(0)=0\), proves
the factor \(1369/625\) after optimizing.

For the stronger estimate, the last pair gives \(R^5>16\) and \[
 (D_n^{(3/2)}/D_{16,n}^{(3/2)})^2
   \ge R^{2t}/b_{16}^6
   >2^{(8/5)t-8}>2^{n/30-10},
\] since \(t\ge(n-47)/48\) and \(47/30+8<10\). Use \(n>2^{(a-9)/95}\)
and the same density conversion.

Finally, a maximizing branch of \(c_{{\rm FM},16}\) is also fractional:
\(c_{{\rm FM},16}\ge c_{\rm FM}>c_{\rm MV}\) excludes both nonfractional
branches. At that level the positive complementary term makes
\(\widetilde v_m\) strictly larger than both occupied-only fractional
bounds, since it uses \(\mathcal B_m^{\rm best}\). Monotonicity of
\(\mathcal D\) proves \(c_{\rm comp}>c_{{\rm FM},16}\). All masses
remain in (D.domain). \(\square\)

\subsubsection{How a larger root score improves the full
formula}\label{how-a-larger-root-score-improves-the-full-formula}

\textbf{Theorem 11.2 (cubic score comparison).} For the fixed retained
envelope and finite tables, if \(0<W_1\le2^{-4096}\) and
\(W_1<W_2\le W_{\max}\), then \[
 c_{\rm FM}(W_2)>
       (W_2/W_1)^3c_{\rm FM}(W_1).                  \tag{Q.cubicscore}
\]

\emph{Proof.} The positive maximum at \(W_1\) is attained. By (Q.paid),
no benchmark branch can attain it, so at a maximizing level \(m\),
\(c_{\rm FM}(W_1)=\mathcal D(v_m(W_1))\) with \(v_m(W_1)>0\). Put
\(a=W_2/W_1>1\), \(\delta=\kappa\epsilon_m\). Then
\(W_2-\delta=a(W_1-\delta)+(a-1)\delta\ge a(W_1-\delta)\); hence
\(v_m(W_2)\ge a^3v_m(W_1)\). Strict convexity, monotonicity and
\(\mathcal D(0)=0\) give \(\mathcal D(a^3u)>a^3\mathcal D(u)\) for
\(u>0\). Maximizing at \(W_2\) proves the claim. All intermediate masses
are at most \(v_m(W_2)\), already in (D.domain). \(\square\)

The small-score hypothesis is used at the smaller score to prove which
branch attains the maximum. Merely including a cubic branch would not
suffice. The inequality is a lower comparison between certified
formulas; it gives neither their exact ratio nor an upper bound on that
ratio. The same argument for a globally active order-\(s\) branch gives
exponent \(s/(s-1)\), provided its dominance is separately proved. For
\(c_{{\rm FM},16}\), such dominance follows from
\(c_{{\rm FM},16}\ge c_{\rm FM}>c_{\rm MV}\) at the smaller score. A
maximizing branch is one of the two pure fractional branches, whose
denominator depends only on its level. The identical proof gives \[
 c_{{\rm FM},16}(W_2)>
       (W_2/W_1)^3c_{{\rm FM},16}(W_1).              \tag{Q.sixteencubic}
\] The denominator of \(\widetilde v_m\) also depends on the residual;
no cubic score comparison for \(c_{\rm comp}\) follows from this
argument. The pure-fractional comparisons remain available as lower
bounds through the retained formulas.

Appendix C supplies the available scores
\(W_{\mathcal F}^{\rm joint}>\mathfrak A_bW_*>E_bW_*>0\), all below
\(2^{-4096}\). Therefore (D.finitepool), with target one, and
(Q.cubicscore) give a strictly stronger common-density bound than the
baseline (Q.headline). The explicit comparisons are stated in
(C.densitygain). The meaning of \(W_*\) is unchanged.

\subsubsection{Finite level search}\label{finite-level-search}

Each density formula can be approximated effectively. Once a positive
rational incumbent for the mass maximum has been certified, a finite
level cutoff follows from the decreasing tail bound, valid for
\(m\ge32\), \[
 u_m(W)\le
 64W^2(7/8)^m+\tfrac32W(2/3)^m
       +4W^3b_{12}^{-2\lfloor(m+1)/12\rfloor}.
                                                        \tag{Q.searchtail}
\] The first two terms were proved above without the additional
assumption \(m\ge n\). For the third, all \(b_r\ge1\) and the squared
fan prefactor exceeds \(1/4\): indeed
\((512/81)/(9+4\sqrt2)>512/1215>1/4\). Also \(L^2>1\). This gives the
stated tail, which tends to zero and can be bounded by exact rational
arithmetic when \(W\) is rational. The actual \(W_*\) is rational by
(R.greedy) and the finite rational startup recipe. A rational positive
incumbent exists, for example by using \(\epsilon_m\le C_6m^{-A}\) at a
sufficiently large explicit \(m\) and certified logarithm bounds.
Compact-width minimization on a fixed bounded interval uses continuous
elementary functions with computable uniform error bounds. The remaining
finite maximum can therefore be approximated to any prescribed accuracy,
using certified enclosures for its finitely many values.

For the refined formulas, a tail valid for \(m\ge32\) is \[
 \begin{aligned}
 u_m^{\rm comp}(W)\le{}&64W^2(7/8)^m+\tfrac32W(2/3)^m\\
 &+16W^3\bigl(b_{12}^{-2\lfloor(m+1)/12\rfloor}
                +b_{16}^{-2\lfloor(m+1)/16\rfloor}\bigr).
 \end{aligned}                                        \tag{Q.refinedtail}
\] Indeed both fractional fan ceilings exceed \(2\mu^{3/2}\) there: the
common prefactor exceeds \(1/2\), every remainder is at least one, and
\(b_{12}^2,b_{16}^2>4\). Thus
\(\widetilde v_m\le4\max\{v_m,v_{16,m}\}\). The argument for the third
term of (Q.searchtail) applies to each fractional block length. This
proves the displayed tail and finite search for both new optimizers.
Their expressions are continuous at zero residual by their common bound
\(p_m/\mu\), so equality decisions at a zero residual are unnecessary
for approximation to a requested accuracy.

\subsubsection{The absolute scale of the density
formulas}\label{the-absolute-scale-of-the-density-formulas}

\textbf{Proposition 11.3 (score-to-density scale).} Put
\(a=\log_2(1/W)\) for \(0<W\le2^{-4096}\), and define \[
 m_+(W)=\max\{2,\lceil(3C_6/W)^{25/2314}\rceil\}.
\] Then \[
 \frac{4W}{25\,2^{m_+(W)}}\le c_{\rm FM}(W)
 \le47W\,2^{-\,2^{(a-9)/95}/6}.                    \tag{Q.formulascale}
\]

\emph{Proof.} The first positive level \(n\) of (Q.firstpositive)
satisfies \(n>2^{(a-9)/95}>32\). In (Q.searchtail), use \(b_{12}>2\),
\((8/7)^6>2\), \((3/2)^6>2\), and
\(\lfloor(m+1)/12\rfloor\ge(m-11)/12\). Its three terms are respectively
at most \(64W^2\,2^{-m/6}\), \((3/2)W\,2^{-m/6}\), and
\(16W^3\,2^{-m/6}\), since \(2^{11/6}<4\). As \(W<1\), their sum is at
most \((163/2)W\,2^{-m/6}\). The recipe vanishes below \(n\); on its
radial domain \(\mathcal D(u)\le(128/225)u\). Maximizing and using
\((128/225)(163/2)=10432/225<47\) proves the upper bound.

At \(m=m_+(W)\), (M.envelope) gives
\(\epsilon_m\le C_6m^{-2314/25}\le W/3\). Since \(\kappa<5/4\), the
resulting error is less than \(W/2\). The maximum branch has
\(S_m\le(8/9)2^m\); its inverse and \(\mathcal D(u)\ge64u/225\) give the
lower bound, exactly as in (D.elementarydensity). \(\square\)

These bounds concern the chosen formula. The error-envelope floor used
for the upper bound is not a lower bound on true mixing error. For fixed
\(C_6\) and tables, as \(W\downarrow0\), they imply \[
 \frac a{95}-O(1)
 \le\log_2\log_2(1/c_{\rm FM}(W))
 \le\frac{25a}{2314}+O_{C_6}(1).                    \tag{Q.logscale}
\] For fixed \(H,P>0\), (R.scorelower)--(R.scoreupper) give
\(W(q,P)=2^{-\Theta(3^q)}\) as \(q\to\infty\). Multiplying by the fixed
\(\mathfrak A_b\) retains this score scale; composition with
(Q.formulascale) gives
\(c_{\rm FM}(\mathfrak A_bW(q,P))=2^{-\,2^{\Theta(3^q)}}\). This
describes the formulas at fixed parameters as the residue level grows.
The canonical level satisfies the domain bound (C.domainguard).

The upper bound in (Q.formulascale) retains its literal twelve-step
meaning. For the strongest retained formula, a separate estimate is \[
 c_{\rm comp}(W)<
 55W\,2^{-\frac18\,2^{(a-9)/95}}
 \qquad(0<W\le2^{-4096},\ a=\log_2(1/W)).            \tag{Q.refinedscale}
\] To verify it, the rational rows satisfy \(b_{12}^2>(11/10)^{12}\),
\(b_{16}^2>(11/10)^{16}\), and \(b_{12}^2,b_{16}^2<6\). For either block
length \(d=12,16\), \[
 b_d^{-2\lfloor(m+1)/d\rfloor}
 \le b_d^2(10/11)^{m+1}<6(10/11)^m.
\] Hence each pure fractional mass is at most \(24W^3(10/11)^m\), and
the complementary one at most \(96W^3(10/11)^m\) for \(m\ge32\). The two
nonfractional branches are bounded by \(64W^2(7/8)^m\) and
\((3/2)W(2/3)^m\), so their maximum together with the complementary
branch is at most \(96W(10/11)^m\), since \(W<1\). All branches vanish
below the first positive level \(n\). Use
\(\mathcal D(u)\le(128/225)u\), \((128/225)96<55\), \((11/10)^8>2\), and
\(n>2^{(a-9)/95}\). This proves (Q.refinedscale). The lower bound in
(Q.formulascale) remains valid by inclusion of the old formula. Thus the
two-sided logarithmic scale in (Q.logscale) also holds for
\(c_{{\rm FM},16}\) and \(c_{\rm comp}\), with their own constants.
These upper bounds concern the defined density formulas.

\subsubsection{Comparison with Mazur's printed
bound}\label{comparison-with-mazurs-printed-bound}

With \(L_3(x)=\log_2\log_2\log_2 x\), (E.coefficientcomparison) gives
\(L_3(C_{\rm primitive})<176\) and
\(L_3(C_{\rm primitive}^{\rm Maz})>2^{172}\).
\hyperref[appendix_provenance]{Appendix B} proves that this coefficient
decrease strictly improves the baseline density formula, accounting for
both startup rounding and score allocation.

We compare the actual arithmetic recipes, retaining the root parameters
printed in {[}3{]}. The printed primitive coefficient remains
\(C_{\rm primitive}^{\rm Maz}\), while ours is the smaller local
coefficient in (M.canonicalC). The printed sixth-order adapter is
\(C_{\rm Maz}\) from (M.sourceadapter), while our proved adapter is
\(C_6=2D+2<C_{\rm Maz}\). To preserve the literal printed benchmark,
write \[
 F_{b,{\rm Maz}}=2^{467}b16^b(C_{\rm Maz}+1).
\] The marker normalization contributes the single factor \(2/3\) in
(M.marker); it is not absorbed into either coefficient.

Write \(b_{\rm Maz}=2^{80}\), \(H_{\rm Maz}=2b_{\rm Maz}+1\), and \[
 t_{\rm Maz}=\lceil\log_2F_{b_{\rm Maz},{\rm Maz}}\rceil,\qquad
 N_{\rm Maz}=20000(t_{\rm Maz}+64),
\] Starting from \(\beta_0=b_{\rm Maz}\), let
\(\beta_{j+1}=\beta_j+\lfloor\beta_j/100\rfloor\) and \[
 q_{\rm Maz}=\sum_{j<N_{\rm Maz}}
       \bigl(\beta_j+\lfloor3\beta_j/5\rfloor\bigr)
                     +\lfloor\beta_{N_{\rm Maz}}/4\rfloor.
\] These expand the recurrences in {[}3, equations (8.1)--(8.4){]}. Its
printed constant in equations (8.5)--(8.6) is \[
 \mathcal M=4^{H_{\rm Maz}+3^{q_{\rm Maz}}},\qquad
 m_{\rm Maz}=\left\lfloor(88\mathcal M C_{\rm Maz})^{1/6}\right\rfloor+1,
 \qquad c_{\rm Maz}=\frac3{256\mathcal M2^{m_{\rm Maz}}}.
                                                        \tag{Q.mazrecipe}
\]

\textbf{Proposition 11.4 (comparison with the printed constant).} The
selected score satisfies \[
 W_*>\mathcal M^{-1},\qquad
 c_{\rm MV}(W_*)>\frac{22208}{825}c_{\rm Maz},\qquad
 c_{\rm FM}(W_*)>\frac{44416}{825}c_{\rm Maz}.         \tag{Q.mazgain}
\]

\emph{Proof.} Our construction starts at \(b=2^{25}\), with
\(t=\lceil\log_2F_b\rceil\), \(N\le4t/5\), \(q=q_N\), and \(H=2b+1\).
Since \(F_{b,{\rm Maz}}>F_b\) and these formulas increase with \(b\),
\(t_{\rm Maz}\ge t\) and \(N_{\rm Maz}>N\). The floor recurrence, the
summands in (B.conductor), and the terminal quarter are nondecreasing in
their initial value. The extra positive summand gives
\(q_{\rm Maz}\ge q+1\); also \(H_{\rm Maz}>H\).

By (R.scorelower), (R.denominator), and (R.conductorguards), \[
 \begin{split}
 \log_2(W_*\mathcal M)
 &>3-1575N-6305+q\log_2 3
             +2(H_{\rm Maz}-H)+2(3^{q_{\rm Maz}}-3^q)\\
 &>4\cdot3^q-q-6302>0.
 \end{split}
\] Here \(q\ge bN\ge1575N\). The final expression is already positive at
nine and increases thereafter, whereas our levels exceed nine. This
proves the first assertion.

Set \(m=m_{\rm Maz}\ge2\). The chosen envelope (M.envelope), with
exponent \(2314/25>6\), gives \[
 \epsilon_m\le C_6m^{-6}<C_{\rm Maz}m^{-6}<\frac1{88\mathcal M},\qquad
 p_m>\frac{347}{352\mathcal M},
\] using \(\kappa<5/4\) and \(W_*>\mathcal M^{-1}\). Since
\(S_m\le(8/9)2^m\) and \(\mathcal D(u)\ge64u/225\), \[
 c_{\rm MV}(W_*)\ge\mathcal D(p_m/S_m)
 \ge\frac8{25}p_m2^{-m}
 >\frac{347}{1100\mathcal M2^m}
 =\frac{22208}{825}c_{\rm Maz}.
\] The radial domain is (D.domain). Finally (Q.paid), applied to \(W_*\)
using (R.scoredomain), gives the last assertion. \(\square\)

Retaining the symbolic score in the same calculation gives a stronger
comparison. Put \(R=W_*\mathcal M\) and \(E_q=4\cdot3^q-q-6302\). The
proof above gives \(R>2^{E_q}>1\) and, at \(m=m_{\rm Maz}\),
\(p_m>(R-5/352)/\mathcal M\). Therefore \[
 \frac{c_{\rm MV}(W_*)}{c_{\rm Maz}}
       >\frac{2048}{75}\left(R-\frac5{352}\right),\qquad
 \frac{c_{\rm FM}(W_*)}{c_{\rm Maz}}
       >\frac{4096}{75}\left(R-\frac5{352}\right).
                                                        \tag{Q.mazsymbolic}
\] The first bound uses \((8/25)/(3/256)=2048/75\); the second uses the
certified factor greater than two at the same \(W_*\). Substituting
\(2^{E_q}\) for \(R\) preserves strict lower bounds. The comparison is
symbolic in the score and conductor.

Thus the conservative factor over the printed constant is
\(44416/825\approx53.8376\). Against the benchmark obtained by doubling
that constant through dyadic closure, the factor is
\(22208/825\approx26.9188\). The explicit numerical clock specialization
here is \(10431/1000=10.431\), compared with \(523/50=10.46\) in
{[}3{]}; both count ordinary Collatz steps and use natural logarithms.

This printed benchmark is distinct from \(c_{\rm MV}(W)\), which fixes
our root family and optimizes the maximum and second-moment estimates.
The former comparison measures the change from the stated earlier bound;
the latter isolates the direct fractional-moment gain. The benchmark
{[}3{]} also includes a single explicit finite-cutoff recipe. Here the
proof gives effective eventual thresholds for every strictly smaller
density constant, without assembling them into a comparable final cutoff
formula.

\subsubsection{Further quantitative
improvements}\label{further-quantitative-improvements}

The convex-order inequality (F.convexfan) and optimal allocation formula
(D.hinge) in \hyperref[appendix_reference_consequences]{Appendix D}
identify a further route: certify upper-tail profiles, then compare the
resulting density bound with the complete \(c_{\rm comp}(W_*)\), keeping
the roots and mixing envelope fixed. The challenge is to propagate the
finite distributions efficiently while preserving certified upper bounds
and to control the remaining level search. A quantitative comparison can
use the exact two-sided inverse (D.twosidedcapacity) as well as
propagated profile bounds.

Other direct moment orders can be used in (D.generalp). Interpolating
existing moment ceilings is insufficient on its own. Indeed, suppose
\(1<s_0<s_1\), \(0\le\alpha\le1\), \(s=\alpha s_0+(1-\alpha)s_1\), and
the only new bound is \(B_s=B_{s_0}^{\alpha}B_{s_1}^{1-\alpha}\). For a
positive residual \(p\), let \(v_s=p^{s/(s-1)}/(LB_s)^{1/(s-1)}\). Its
logarithm is the weighted average of \(\log v_{s_0}\) and
\(\log v_{s_1}\), with weights \(\alpha(s_0-1)/(s-1)\) and
\((1-\alpha)(s_1-1)/(s-1)\). Thus it cannot exceed the better endpoint
branch. New direct certificates or additional distribution information
are needed. The rate statement (F.divergencerate) does not by itself
improve the capacity formula as the order decreases. For exact fan
moments and residual \(p>0\), its full logarithm is \[
 \log v_s=\frac{s}{s-1}\log(p/\mu)
       -\frac{\log L}{s-1}-D_s(H_m/\mu),
\] where \(D_s(h)=\log\langle h^s\rangle_m/(s-1)\) for a mean-one
density \(h\). The residual and capacity terms remain in this formula
alongside the divergence. Adding a certified branch to the maximum can
never decrease the bound; a strict gain still needs proof against the
whole optimized formula. Polynomial or subexponential collision and
fractional-moment bounds remain open.

Absolute density also depends on the root score. From (D.domain), \[
 c_{\rm FM}(W)\le
 \frac{32}{225}\left(e^{9W/4}-1\right)
 \sim\frac8{25}W\quad(W\downarrow0).                 \tag{Q.scoreceiling}
\] This bounds the certified formula, not the true convergence density.
Even the exact residue-capacity optimum satisfies
\(\mathcal C_m(p_m)\le W/\mu\), by the feasible uniform allocation in
(D.hinge). Thus a substantial absolute lower bound requires improving
the root score or using further constraints on the actual sources, in
addition to improving concentration estimates.

A separate analytic route concerns the head localization in Section 6.
With the present squared-width loss, its two competing exponents are \[
 a(v)=6407-\tfrac12(\log2)v^2,\qquad
 q_v-1=(\log2)v-1.                                  \tag{Q.headtradeoff}
\] The first decreases and the second increases with \(v>0\). Their
equality determines the best asymptotic exponent within this specific
tradeoff; \(v_*=6749/50\) gives the retained exponent \(2314/25\) with
explicit rational slack. Improving the quadratic localization loss, or
replacing that argument by a multiscale or exponential-moment estimate,
could improve the resulting exponent. Such a change must reprove the
head-frequency estimate, rejection bound, level induction and complete
envelope with explicit constants.

The parameterized clock is established in
(N.everyclock)--(D.everyclock), with the full fixed density bound for
every \(c>3/\log(4/3)\). The endpoint clock remains unproved. A family
of bounds valid for every strictly larger coefficient does not imply the
endpoint, and the reference-model mean does not establish deterministic
optimality below it.

\subsection{12. Sharper persistence and source
counting}\label{chapter12}

The preceding results use a fixed root score and several reductions from
weighted trajectories to distinct integers. This section retains
information discarded in those reductions. It gives a smaller seed
floor, a score based on the location of surviving root mass, adaptive
conditional moment bounds, and additional sources obtained from the
stopping construction. The original constants in (I.constants) retain
their definitions.

The resulting bounds form an explicit family: a seed stage is chosen
once, before the clock and the counting cutoff. Optimization over the
later reference level is part of each bound. The exact product-profile
bound and the bound using conditional moments are both retained; their
complete small-score comparison is proved below. These refinements do
not change \(c_0\).

\subsubsection{A smaller seed floor with its full variation
cost}\label{a-smaller-seed-floor-with-its-full-variation-cost}

Write \(b_{\rm old}=2^{25}\), and retain \(C_6\), \(t\), and the
original startup \(N\) from Section 8. Define \[
\begin{gathered}
 B_0=100000,\qquad B_{j+1}=B_j+\lfloor B_j/100\rfloor,\qquad
 w(B)=\lceil(4096/125)B^{3/5}\rceil,\\
 \alpha=100999/100000,\quad h=503/500,\quad
 \sigma=797/2000,\quad \nu=h\sigma,\quad
 A_h=10923000,\quad \eta=1-A_h^{-1},\\
 a_*=2314/25,\qquad E=t-134160956,\\
 V_\dagger(n)=2^E\left\{\frac{\nu^n}{1-\nu}
                  -\eta\frac{\sigma^n}{1-\sigma}\right\}
       \quad(n\ge200),\qquad \Pi_\dagger=1-2^{-2046}.
                                                        \tag{P.seed}
\end{gathered}
\] At stage \(j\), retain exactly the words of depth \(B_j\) whose
valuation sum differs from \(2B_j\) by at most \(w(B_j)\), with their
original weights.

\textbf{Lemma 12.1 (paid persistence).} These seeds have total reference
survival at least \(\Pi_\dagger\). Their marks are physically realized
at every positive odd root at least \(2^{100000}\). For every
\(n\ge200\), \(V_\dagger(n)\) bounds their entire subsequent variation,
uniformly over these roots. The finite graft and the ordinary-clock
source construction apply to every fixed finite admissible root pool
above this height.

\emph{Proof.} The floor recurrence gives \(B_j\ge100000\alpha^j\). Since
\((101/100)^3<h^5\), \[
 w(B_j)\le32769h^j,\qquad
 1+2\sum_{i<j}w(B_i)\le A_h(h^j-\eta).
                                                        \tag{P.tags}
\] For every \(B\ge100000\), \(w(B)/B\le32769/100000\). Thus each
retained word has logarithmic displacement \[
 A-B\log_2 3>(7231/100000)B>B/16.
\] Its inverse slope is below \(2^{-B/16}\), and its offset is at most
\((3/2)^B-1\). At a parent at least \(2^B\) this offset is less than
half the parent. As \(B/16-1\ge4\lfloor B/100\rfloor\), induction and
the offset composition formula give \[
 x_j\ge2^{100000}16^{B_j-100000},\quad
 \omega_{\rm pre}\le16^{100000-B_j},\quad
 C_{\rm pre}<\frac{32}{29}(3/2)^{100000}<2^{99999}.
                                                        \tag{P.geometry}
\] The partial offsets are smaller, so the same argument realizes every
prefix. Also \(\log_2x_j>100000+(21/4)(B_j-100000)\), using
\(\sum_{i<j}B_i\ge100(B_j-100000)\). Since \(\alpha^{200}>4\), the
stronger old height premise \(x_j\ge16^{B_j}\) holds from stage 200.

The fixed-time geometric tail, with this wider window, gives \[
 1-p_j\le2\exp\{-w(B_j)^2/(4B_j+3w(B_j))\}
       <2e^{-2048\alpha^{j/5}}.
\] Here \(4+3(32769/100000)<5\) and \(4096/125>32\). Since
\((1001/1000)^5<\alpha\), summing gives \[
 \sum_j(1-p_j)
 <2e^{-2048}\frac{3048}{2048}
 <(381/128)2^{-2048}<2^{-2046}.                    \tag{P.survival}
\] Finite products are at least one minus the sum of their deficits.

For variation, keep the full exponent \(a_*\) from (M.powers). The
degree-468 exponential-series term bounds the window failure by
\(S_*B_j^{-a_*}\), where \(S_*=8\cdot468!\cdot576^{468}<2^{8895}<C_6\).
At the actual increment modulus \(q\le501B_j/400\), the boundary
\(16^{100000}4^{-B_j}\) is at most one for \(j\ge200\). The capacity
coefficient is therefore below \(3(3/2)^{100000}\). The signed increment
argument of Section 7, with (P.tags), has coefficient at most \[
 2A_h(3/2)^{100000}(2C_6\,8^{a_*}+S_*)100000^{-a_*}.
\] The exact guards \[
\begin{gathered}
 \sigma^{25}\alpha^{2314}>1,\qquad 8^{a_*}<2^{278},\\
 2A_h(2^{279}+1)<2^{279}b_{\rm old},\qquad
 3^{100000}<2^{158497},\qquad
 (b_{\rm old}/100000)^{a_*}<2^{777}
\end{gathered}
\] bound it by \(2^E\). Indeed
\(2^{279}b_{\rm old}2^{b_{\rm old}}(C_6+1)/b_{\rm old}^{a_*}\) is the
old \(F_b\) times \(2^{-100665798}\); the remaining saving is
\(2^{-33495158}\). Each increment is consequently bounded by
\(2^E(\nu^j-\eta\sigma^j)\). Summing the positive terms proves (P.seed),
with its negative term retained.

For the graft, \(\omega_{\rm pre}C_{\rm app}\to0\), so one common late
splice has total offset below \(2^{99999}+1<2^{100000}\). The original
polynomial tag bound also bounds (P.tags). Transition and continuation
errors still tend to zero, while the recovered late height supplies
their physical premise. The splice is fixed before the physical cutoff.
This verifies the changed interfaces to Sections 4--5. \(\square\)

Call \(n\) \emph{eligible} if \[
 n\ge200,\qquad V_\dagger(n)<3/100.                \tag{P.eligible}
\] There are eligible stages because \(\nu<1\). An explicit comparison
witness is \(n=N-b_{\rm old}\). In fact \(N>2b_{\rm old}\), since
\(V(2b_{\rm old})>1\) by \(t\ge4b_{\rm old}\) and \(\lambda>1/4\). The
rational guard \(\nu<\lambda\), and \(2/5<\nu\), give \[
 V_\dagger(N-b_{\rm old})
 <2^{-134160956}\nu^{-b_{\rm old}}V(N)
 <2^{-89421713}<3/100.                             \tag{P.witness}
\] For the first comparison, bound the new tail above by
\(\nu^{N-b_{\rm old}}/(1-\nu)\), and the old cubic tail below by
\((N+1)^3\lambda^N/(1-\lambda)\). Thus this witness does not depend on
reconstructing a sequence of intermediate startup improvements. Any
earlier eligible stage remains an allowed, separately computable choice.

\subsubsection{Locating persistent mass on the root
list}\label{locating-persistent-mass-on-the-root-list}

Fix an eligible \(n\), and put \[
 D=\sum_{j<n}B_j,\quad a=\lfloor B_n/4\rfloor,\quad q=D+a,\quad
 K=2\cdot3^{q-1},\quad H=50001,\quad R_s=(4^s-1)/3.
                                                        \tag{P.rootdata}
\] List the indices \(H\le s<H+3^q\) not divisible by three as
\(s_1<\cdots<s_K\). Every \(R_{s_i}\) exceeds \(2^{100000}\) and has
next odd iterate one; the roots are an admissible antichain.

The concatenated seed family has exactly depth \(D\). Its mark \(g\) has
payload \(\rho_a\), so it is precisely the selected density
\(\mathcal A_{\mathcal V,q}\) of (T.selected), with no change of
padding. If \(p=\prod_{j<n}p_j\), then \[
 0\le g\le\rho_q,\qquad
 \sum_{r\ {\rm unit}}(\rho_q(r)-g(r))=K(1-p),\qquad
 p>\Pi_\dagger.                                    \tag{P.subdensity}
\] This is not a normalized conditional distribution. Fixed total depth
and the equality \(q-D=a\) are essential.

Let \(V=V_\dagger(n)\) and \(z_i=(g(R_{s_i})-V)_+\). These are
persistent physical marks by Lemma 12.1. For \(1\le m\le q\), write
\(K_m=2\cdot3^{m-1}\). The identity \(\nu_3(4^u-4^v)=1+\nu_3(u-v)\)
shows that \(s\mapsto R_s\bmod3^m\) is a bijection of one period and
takes unit indices to unit residues. Hence \(\rho_m(R_{s_i})\) has
period \(K_m\) and sum \(K_m\) over each period. Nonnegativity gives a
prefix sum at least \(j-K_m\). Reference mixing, in unit normalization,
gives total absolute discrepancy at most \(K\epsilon_m\). Its negative
part has mass at most \(K\epsilon_m/2\), since both full vectors have
total \(K\). Subtracting this loss and the entire selected deficit in
(P.subdensity) therefore proves \[
 \sum_{i\le j}z_i\ge
 [(1-V)j-K_m-K(1-p+\epsilon_m/2)]_+.               \tag{P.prefix}
\]

The coefficient has not been hidden in the choice \(m=a\). From the
definition of \(E\), \(2^E\ge2^{57264}(C_6+1)\). The first positive term
in the tail, \(n\ge200\), and \(h^{200}>3/2\) give
\(V>2^{57263}C_6\sigma^n\). As \(a\ge B_n/8\) and
\(\alpha^{-a_*}<\sigma\), \[
 \epsilon_a\le C_6a^{-a_*}<2^{-56985}V,\qquad
 K_a/K=3^{-D}<2^{-2048}.                           \tag{P.prefixerror}
\] Define the following exact rational quantities: \[
 \gamma=1-V,\quad
 E_{\rm pre}=K_a+K(2^{-2046}+2^{-56986}V),\quad
 j_0=\lfloor E_{\rm pre}/\gamma\rfloor+1,
\] \[
 W_{\rm pre}(n)=
 \max_{j\in\{j_0,j_0+1\}}
       \frac{\gamma j-E_{\rm pre}}{R_{s_j}},\qquad
 s_j=50001+\lfloor(3j-1)/2\rfloor.                 \tag{P.prefixscore}
\] Both candidates lie between 1 and \(K\). Indeed
\(E_{\rm pre}/K<11\cdot2^{-2049}\) and \(\gamma>97/100\). For
\(\bar j=\lceil K/2^{2044}\rceil\), \[
 (\gamma\bar j-E_{\rm pre})>(501/800)\bar j>\bar j/2.
\] Before \(j_0\) the positive part vanishes. After \(j_0+1\) the
numerator increases by a factor less than two at each step, whereas
consecutive unit roots increase by a factor greater than four. Thus
(P.prefixscore) is exactly the best single-prefix consequence of
(P.prefixerror); it requires two comparisons, rather than enumerating
the root period.

Summation by parts, or just
\(\sum_{i\le j}z_i/R_{s_i}\ge(\sum_{i\le j}z_i)/R_{s_j}\), proves \[
 0<W_{\rm pre}(n)\le2^{-100000}<2^{-4096}.          \tag{P.scoredomain}
\] It is a valid score before \(c\) is selected. Several prefix
constraints could be combined to improve it; global optimality is not
asserted.

For comparison, rebuild the residue-complete blocks of Appendix C at
height \(2^{100000}\). Their full-prefix budgets are
\(49996,49994,49993\); the prefix-specific corrections are unchanged.
Their later states stay below the height, their roots above it, and
their compensated incoming valuations remain at least two. There are
\(J<2^{916}\) blocks. Let \(W_{\rm mc}(n)\) denote their old shared
mean-and-cap score. A feasible allocation avoids the first
\(\ell=\lfloor K/(2J)\rfloor\) positions of every block and gives \[
 W_{\rm mc}(n)\le(KJ/2^{100000})4^{-\ell}
                  \le2^{-\ell},\qquad \ell>K/2^{918}.
\] To construct it, remove the union of these \(J\ell\le K/2\) positions
in residue coordinates and distribute the required mass with height at
most two on the complement. The geometric root tails give the displayed
cost. The inherited cap exceeds two. Here \(K>16J^2\), so
\(K\le\ell^2\le2^\ell\). The prefix witness above has
\(W_{\rm pre}(n)>2^{-6\bar j}\), with \(\bar j\le K/2^{2043}\) and
\(H\le\bar j\). Consequently \[
 W_{\rm pre}(n)>2^{K/2^{919}}W_{\rm mc}(n).          \tag{P.rootgain}
\] This compares guaranteed scores for the same finite pool; the scores
cannot be added over their overlapping roots.

\subsubsection{A radius-four source family and its stopping
antichain}\label{a-radius-four-source-family-and-its-stopping-antichain}

Retain the terminal parameters \(b,w_b,l_b,h_b,e_b,r_b\) from Section 5.
Replace its barrier and shift set by \[
 H_v(s)=2b+\lceil(\log_2 3)(s-b)+v\rceil-r_b,\qquad
 v\in\{j/b:0\le j\le b(2r_b-1)\}.                  \tag{P.barrier}
\] The single ceiling has error in \([0,1)\), also when \(s<b\). The
endpoint inequalities \(H_v(l_b)\ge2l_b+2e_b\) and
\(H_v(h_b)\le2h_b-2e_b-1\) prove the same two binomial-tail inclusions.
The barrier is nondecreasing, so its geometric overshoot argument is
unchanged. Thus the reference deficit is at most
\(2e^{-b/64000}+2^{-(K_{\rm cap}+1)}\).

After the even-overshoot compression of Lemma 5.2, the endpoint
satisfies \[
 2^vL_b^+(y)\le x<\frac4{1-8^{-b}}2^vL_b^+(y),
 \qquad L_b^+(y)=(1-8^{-b})(4/3)^b2^{-r_b}y.
\] The least mesh shift with \(2^vL_b^+(y)\ge X\) therefore gives \[
 X\le x<R_bX,\qquad R_b=4\,2^{1/b}/(1-8^{-b})\longrightarrow4.
                                                        \tag{P.shell}
\] The common logarithmic interval loses only one unit of width. Its
positive linear width and logarithmic endpoint motion still cover all
sufficiently large cutoffs. The new number of shift classes is at most
\(2b^2+1\le B^2\), where \(b=\lfloor\theta B\rfloor\) at the terminal
stage and \(0<\theta\le1/1000\) is fixed. One must pay for all these
classes. With fixed \(\theta>0\), \(k=\lceil\theta B\rceil\), and the
fixed graft constants, their total error is bounded by \[
 \frac23P_t(B+1)^2(C_*+1)[b(2r_b-1)+1]
 \{2C_6/k^6+2e^{-b/64000}+2^{-(e_b+1)}\}=o(1).     \tag{P.shiftpayment}
\] Its polynomial part is \(O_\theta(P_tB^{-2})\). The original
total-step allowance \(481b/100\), fine-precision condition, and
\(c_\theta-c_0<3\theta\) remain valid. This proves the source theorem
with \(R_X\to4\), the same score, and every fixed \(c>c_0\).

We will use one more producer property. At each fixed cutoff the
selected odd sources form an antichain for
\(U(x)=(3x+1)/2^{\nu_2(3x+1)}\). To see this, parse complete reversed
histories at their fixed seed cuts, their prefix-free transition, and
their fixed number of prefix-free macro blocks. Comparable central words
have the same cuts and the same parent. The deterministic terminal shift
at that parent is then the same. Compressed terminal words still obey
the first-crossing rule; a proper extension would already have crossed.
The complete word family is therefore prefix-free. If \(U^h(x)=z\) for
selected sources and \(h>0\), distinct root owners contradict the root
antichain; the same owner contradicts prefix-freeness. All roots are
visited before one, excluding a cycle exception. This property follows
from the actual construction, rather than from the reciprocal-weight
inequality alone. For a general fixed target, the same reasoning applies
at all sufficiently large cutoffs. If that target lies on a cycle,
exclude its finite set of cycle states by increasing the cutoff; if it
is not periodic, a path cannot return from the target to a source that
already reaches it. This uses no assumption that the target itself
reaches one.

\subsubsection{Conditional reference laws and a finite convex
envelope}\label{conditional-reference-laws-and-a-finite-convex-envelope}

Let \(X_n\) be the mean-one law of \(f_n\) on either unit coset divided
by its first-digit value \(f_1(a)\). The two cosets have the same
normalized law, and \(X_1=1\). In the affine mixture (F.mixture),
condition on the coarse residue \(Y\bmod3^v\) and a suffix word of
length \(v-1\). Its coefficient is \(3^{v-1}\theta_w f_1(a_w)\); these
coefficients sum to \(f_v(Y)\). Each normalized fine fibre has law
\(X_u\). Jensen for these actual coefficients gives \[
 X_{u+v-1}\preceq_{\rm cx}X_uX_v,\qquad u,v\ge1,    \tag{P.shared}
\] where the variables on the right are independent comparison
variables. Zero coarse density gives zero contributions, and the
countably many words can be grouped by their finitely many induced maps
before Jensen. Projection gives \(X_j\preceq_{\rm cx}X_n\) for
\(j\le n\). Consequently \[
 H_m/\mu\preceq_{\rm cx}\prod_{i=1}^{d_m}X_{16}^{(i)},
 \qquad \mu=8/9,\quad d_m=\lceil m/15\rceil.         \tag{P.product}
\] The product is an envelope, not the distribution of independent
physical Collatz paths.

Here is a compact finite replacement for \(X_{16}\). Use the upward
recurrence of Section 9 at scale \(S=2^{48}\) on its \(3^{15}\) entries
in the first unit coset. Spread each upper entry to its adjacent
endpoints in the grid \(\{0\}\cup\{2^{-24}(17/16)^k:0\le k\le378\}\),
preserving its mean. For a bin with one entry retain that entry itself.
In particular the two singleton values are \[
 40016666875724526/S,\qquad135156244001121987/S.
\] Bin counts and scaled sums determine these endpoint probabilities
exactly. Remove the excess mean from the smallest positive atoms,
transferring the corresponding probability to zero and splitting at the
threshold. Denote the resulting 146-point probability law by
\(X^\sharp\), including its zero atom.

For clarity, this repair has a proof. If \(U\ge X_{16}\) is the upper
array and \(V\) its mean-preserving endpoint spread, put
\(X'=(X_{16}/U)V\), with zero at \(U=0\). Then
\(X_{16}\preceq_{\rm cx}X'\le V\). For any convex \(\Phi\), the slopes
\((\Phi(v)-\Phi(0))/v\) increase with \(v>0\). The chord bound shows
that, among variables of mean one bounded by \(V\), retaining mean at
the largest atoms maximizes every convex test. This is exactly the
stated repair. Singleton contractions preserve it: the removed excess is
below both changed bins. Thus \[
 X_{16}\preceq_{\rm cx}X^\sharp,\quad EX^\sharp=1,\quad
 E(X^\sharp)^{33/32}<10227/10000,\quad
 E\sqrt{X^\sharp}<24/25.                           \tag{P.envelope}
\] The last inequality also follows from (P.product) and \(X_2\) uniform
on \(\{8/7,11/7,2/7\}\), whose square-root mean is less than
\(143/150\). Directed rational root enclosures certify the displayed
finite moment; floating-point values are not certificate premises.

A stronger conditional bound retains two digits. For \(u\ge h\) and
\(f_h(a)>0\), let \(X_{u\mid h,a}\) have values \(f_u(a+3^hz)/f_h(a)\)
under uniform fine lifts. In the suffix mixture of length \(v-h\), use
coefficients \(\beta_w=3^{v-h}\theta_w f_h(a_w)\). Their sum is exactly
\(f_v(Y)\). Therefore \[
 M_p(u+v-h)\le M_p(v)\max_a E X_{u\mid h,a}^{\,p},
       \qquad p\ge1,\quad u,v\ge h.               \tag{P.conditional}
\] The maximum cannot be replaced by a uniform average of the fibres;
their moments need not agree.

At \(h=2\), the states \(1,4,7\bmod9\) have normalizers
\(8/7,11/7,2/7\); coset doubling accounts for the other unit states.
Split the same depth-sixteen histogram by these states, normalize each,
and apply the mean-one repair separately. Exact rational certificates
give \[
 \max_a E X_{16\mid2,a}^{33/32}<B:=5101/5000,
       \qquad EX_2^{33/32}<B.
\] A full block adds fourteen digits. Paying for the initial law and a
possible partial last block yields \[
 E(H_m/\mu)^{33/32}\le B^{L_m},\qquad
 L_m=1+\lceil(m-1)/14\rceil,\qquad m\ge2.            \tag{P.conditionalfan}
\] The unconditional and three conditional histograms cover every entry
of the same depth-sixteen array. Their exact counts, sums, recurrence
hashes, and rational moment enclosures are supplementary finite
certificates; they are not additional analytic assumptions.

The same finite laws also permit the order to depend on the required
mass. Under size bias, their log means, variances, and centered log
radii, including the initial law, have the rational upper bounds \[
 h_{\rm ad}=61623/100000,\qquad v_{\rm ad}=3/2,\qquad
 c_{\rm ad}=16/9,\qquad |\log X-E_Q\log X|\le3c_{\rm ad}.
\] Expanding the centered exponential and using \(j!\ge2\cdot3^{j-2}\)
gives a common log-moment bound. The conditional recurrence, with its
initial and partial blocks, yields \[
 \log E(H_m/\mu)^{1+t}
 \le L_m\left\{h_{\rm ad}t+
       \frac{v_{\rm ad}t^2}{2(1-c_{\rm ad}t)}\right\},
       \qquad0<t<9/16.                            \tag{P.adaptivemoment}
\] For \(0<r<1\), put \(a=\log(1/r)\) and \[
 t_*(m,r)=\frac{\sqrt{2a}}
                 {\sqrt{L_mv_{\rm ad}}+c_{\rm ad}\sqrt{2a}},\qquad
 q_{\rm ad}(m,r)=r\exp\{-L_mh_{\rm ad}
            -\sqrt{2L_mv_{\rm ad}a}-c_{\rm ad}a\}. \tag{P.adaptivequery}
\] Hölder and exact minimization prove this allocation lower bound. At
\(r=0\) set it to zero; at \(r=1\) use the continuous values
\(q_{\rm ad}=e^{-L_mh_{\rm ad}}\) and \(t_*=0\). If \(a\le L_m/10^6\),
the rational inequalities \(\sqrt{3/10^6}+(16/9)10^{-6}<177/100000\) and
\(32\log B>639/1000\) give \[
 q_{\rm ad}(m,r)\ge r e^{-(309/500)L_m},\quad
 t_*(m,r)<1/32,\quad
 \log\frac{q_{\rm ad}(m,r)}{r^{33}B^{-32L_m}}
           >(21/1000)L_m+32a.
\] The square-root and residual penalties are retained in the query. Its
leading exponent per reference level is \(h_{\rm ad}/14\), about
\(0.0440164\), compared with \(32\log B/14\), about \(0.0457113\), for
the fixed-order query. The following recipe keeps both orders.

\subsubsection{A closed conditional matrix with its tilt
cost}\label{a-closed-conditional-matrix-with-its-tilt-cost}

The conditional maximum can be sharpened by retaining the state vector.
Fix \(v=16\) and \(A=\{1,4,7\}\bmod9\). Let \(q_a\) equal \(f_2\) on the
pair \(\{a,2a\bmod9\}\) and vanish elsewhere, and let \(\beta_a\) be its
image under \(v-2\) original positive linear reference transfers. These
fields sum to \(f_v\). For \(b\in A\), define \[
 \mathsf T_v(t)_{ba}=
 \frac1{3^{v-2}f_2(b)}
 \sum_{\substack{Y\in G_v\\Y\equiv b\ (9)}}
       \beta_a(Y)\left(\frac{f_v(Y)}{f_2(b)}\right)^t,
       \qquad t\ge0.                              \tag{P.statematrix}
\] Zero density contributes zero. If
\(e_u(a,1+t)=E X_{u\mid2,a}^{1+t}\), conditional Jensen on each
\(b\)-fibre gives the componentwise inequality \[
 \boldsymbol e_{u+v-2}(1+t)
       \le\mathsf T_v(t)\boldsymbol e_u(1+t),\quad u\ge2.
                                                        \tag{P.stateclosure}
\] The suffix length is fixed, so one matrix can be iterated.

At \(t=0\), every row is \(\pi=(8/21,11/21,2/21)\), for every \(v\ge3\).
Indeed the depth-one projection of \(q_a\) is \(\pi_a f_1\). Commutation
of the linear transfer with uniform projection therefore gives the
depth-two projection \(\pi_a f_2\) after the suffix transfers. The
identity \(L\phi(2y)=2L\phi(y)\) for \(y\equiv1\pmod3\) follows by
shifting the geometric summation index; its omitted term has the wrong
integrality residue. It identifies the paired conditional moments. Thus
the rank-one order-one matrix and the closure follow from the actual
transfer, rather than from a numerical transition model.

The three repaired state laws have size-biased entropy upper bounds \[
 h_1=h_7=423112/10^6,\quad h_4=616230/10^6,\quad
 h_{\rm st}=\sum_a\pi_a h_a=220193/420000.
\] Set \(d_a=h_a-h_{\rm st}\) and \(w_a(t)=1+td_a\). Then
\(\pi\cdot d=0\) and \(|d_a|<1/5\). For an actual conditional law
\(X=f_{16}/f_2(b)\), the positive transfer bound gives \(X<2^{18}\).
Under its size bias put \(Z=\log X\). Convex-order domination supplies
\(E_QZ\le h_b<1\). The inequalities \(x|\log x|\le1/e\) and
\(x(\log x)^2\le4/e^2\) on \(0<x<1\) give \(E_Q|Z|<2\) and
\(E_Q(Z_-)^2<1\). For \(0<t\le1/36\), Taylor's remainder and
\(e^{18t}<2\) imply \[
 \sum_a\mathsf T_v(t)_{ba}\le1+th_b+325t^2,\qquad
 \sum_a|\mathsf T_v(t)_{ba}-\pi_a|<4t.
\] Consequently \[
 \mathsf T_v(t)w(t)
       \le[1+h_{\rm st}t+330t^2]w(t),\quad0<t\le1/36. \tag{P.statevector}
\] To check the constants, the left side is at most \(1+th_b+326t^2\);
the right side is at least \(1+th_b+(330-1/5-330/180)t^2\). This pays
the tilted weights explicitly.

Iterate from \(\boldsymbol e_2=\boldsymbol1\), and use projection to pad
a partial last block. The initial law has entropy below \(17/100\);
(P.adaptivemoment)'s centered estimate gives its log moment at most
\((17/100)t+t^2\) here. Also \(\log(w_{\max}/w_{\min})<(1/2)t\). With
\(L_m=1+\lceil(m-1)/14\rceil\), this proves \[
 \log E(H_m/\mu)^{1+t}
 \le[h_{\rm st}L_m+67/100]t+330L_mt^2,\quad0<t\le1/36.
                                                        \tag{P.statemoment}
\] For \(0<r<1\), \(a=\log(1/r)\), define \[
 t_{\rm st}(m,r)=\min\{1/36,\sqrt{a/(330L_m)}\},\qquad
 q_{\rm st}(m,r)=r\exp\{-h_{\rm st}L_m-67/100
                         -a/t_{\rm st}-330L_mt_{\rm st}\}. \tag{P.statequery}
\] This is Hölder's allocation query with the paid order constraint. Its
last two penalties are \(2\sqrt{330L_ma}\) when \(a\le330L_m/1296\), and
\(36a+330L_m/36\) otherwise. Set it to zero at \(r=0\); at \(r=1\), use
\(e^{-h_{\rm st}L_m-67/100}\) and order zero. If \(a\le L_m/10^8\),
rational bounds give \[
 q_{\rm st}(m,r)\ge r\exp\{-(66/125)L_m-67/100\}.
\] The leading exponent per level is \(h_{\rm st}/14\), about
\(0.0374478\). This is a smaller exponential ceiling, with the initial
and square-root costs retained. It does not assert subexponential moment
growth.

\subsubsection{Factored moment queries and the retained complementary
branch}\label{factored-moment-queries-and-the-retained-complementary-branch}

For a finite mean-one law \(X=X^\sharp\), put \(M(t)=EX^{1+t}\),
\(M_\infty=\max X\), \(t>0\). For each positive upper tail let
\(A_i=E[X1_{X\ge x_i}]\) and \(P_i=\Pr(X\ge x_i)\), and set \[
 B_X(t)=\max_i A_i^{1+t}/P_i^t,\qquad
 c_t=t^t/(1+t)^{1+t}.
\] Writing the hinge as the maximum of its tail lines proves \[
 \sup_{s>0}s^t E(X-s)_+=c_tB_X(t),\qquad B_X(t)<M(t).
\] The strict inequality is Hölder on each tail and strict convexity on
the full nonconstant positive support. Conditioning on one factor of a
\(d\)-fold product bounds its hinge by \(c_tB_X(t)M(t)^{d-1}s^{-t}\).

A second bound controls the concentration of its logarithm under the
tilted law \(Q_t(x)=x^{1+t}\Pr(X=x)/M(t)\). Fix two distinct positive
atoms \(x<y\), put \(\Delta=\log(y/x)\), and set \[
 \alpha_t=2\min\{x\Pr(X=x)(x/M_\infty)^t,
                       y\Pr(X=y)(y/M_\infty)^t\}.
\] This positive number is at most twice either corresponding tilted
probability. A tilted factor contains a fair two-point component with
probability \(\alpha_t\). Among \(d\) factors its count is
\(\operatorname{Bin}(d,\alpha_t)\). Chebyshev bounds the event with
fewer than \(\alpha_td/2\) such components by \(4/(\alpha_td)\); off
that event the largest lattice atom is at most \(2/\sqrt{\alpha_td}\).
The unimodal function \(g_t(v)=(e^{-tv}-e^{-(t+1)v})1_{v>0}\) has
supremum \(c_t\) and integral \(1/[t(t+1)]\). Its lattice sum is at most
\(2c_t+1/[\Delta t(t+1)]\), by comparison with integrals on either side
of the maximum. The resulting hinge coefficient is \[
\begin{split}
 R_d(t)&=\frac4{\alpha_td}
       +\frac2{\sqrt{\alpha_td}}\left(2+
                    \frac1{c_t\Delta t(t+1)}\right),\\
 C_d(t)&=\min\{B_X(t)M(t)^{d-1},\,M(t)^dR_d(t)\},\\
 q_t(d,r)&=r^{1+1/t}C_d(t)^{-1/t},\qquad
 q_{\rm fac}(d,r)=\sup_{t>0}q_t(d,r).
\end{split}                                             \tag{P.factored}
\] Set both queries to zero when \(r=0\). These are lower bounds for the
product allocation profile. They retain the ordinary moment query since
\(B_X(t)<M(t)\). At the top-atom endpoint the \(t\to\infty\) limit is
\(r/M_\infty^d\); at \(r=1\) the zero-order factor limit is also
retained. No claim of a strict scalar gain is made where the old moment
query already equals the exact top-atom profile. The two atoms may, for
definiteness, be the positive-atom indices 33 and 97, starting at zero,
in the sorted certificate.

We retain the old complementary information as well. Put \(L=2\log2\),
\(p_{16,m}=(W-L\mu\epsilon_m)_+\), and \[
 \tau=(1+2^{3/2})/3,\quad
 \gamma_{15}=160514/91153,\quad J_f=\mu^{3/2}/\tau,\quad
 B'_m=\min\{\mathcal B_m^{\rm best},
           J_f\gamma_{15}^{\lfloor m/15\rfloor}b_{1+(m\bmod15)}\}.
\] Here \(b_i\) and \(\mathcal B_m^{\rm best}\) are the fractional rows
and fan ceiling of Sections 9--10. Formula (P.shared) proves this
ceiling: each length-sixteen block adds fifteen digits, and
\(638071/500000<\tau\) is the denominator used to form \(\gamma_{15}\).
For \(p_{16,m}>0\), define \[
 u_{\rm ov,m}=\max\left\{u_m^{\rm comp}(W),
 \frac{p_{16,m}^3}
 {L^2[B'_m-(\mu-p_{16,m}/L)^{3/2}]^2}\right\},       \tag{P.complement}
\] and set it to zero otherwise. It is a valid harmonic-mass lower bound
also for the new smaller shell. For \(m\ge60\), its explicit decreasing
bound is \[
 U_m(W)=64W^2(7/8)^m+(3/2)W(2/3)^m
             +16W^3\gamma_{15}^{-2(\lfloor m/15\rfloor-1)}.
                                                        \tag{P.oldtail}
\] For the last term, \(B'_m\ge
J_f\gamma_{15}^{\lfloor m/15\rfloor-1}>2\mu^{3/2}\); the first two terms
are the maximum and second-moment branches. The shared complementary
branch dominates the older fractional branches.

\subsubsection{A single density recipe retaining the completed
refinements}\label{a-single-density-recipe-retaining-the-completed-refinements}

The harmonic capacity of the new shell is \(T=\log2\), rather than
\(2\log2\). At fixed \(m\ge2\) define \[\begin{gathered}
 p_m=(W-\mu T\epsilon_m)_+,\quad r_m=p_m/(\mu T),\quad
 d_m=\lceil m/15\rceil,\\
 q_{\rm con,m}=r_m^{33}B^{-32L_m},\\
 q_{\rm ad,m}=q_{\rm ad}(m,r_m),\quad q_{\rm st,m}=q_{\rm st}(m,r_m),
\end{gathered}\] \[
 u_m=\max\{u_{\rm ov,m},\ Tq_{\rm fac}(d_m,r_m),\
                   Tq_{\rm con,m},\ Tq_{\rm ad,m},\ Tq_{\rm st,m}\}.        \tag{P.mass}
\] The actual finite census coefficient is \(3^m/X+\tfrac12\log R_X\),
before taking the cutoff limit. Thus \(p_m\) includes the changed mixing
loss; it is not obtained by replacing a finite capacity by its limit
prematurely. For \(W\le2^{-4096}\), all the displayed masses are at most
\(W/\mu<\log(9/8)\).

At cutoff \(Y\), put \(X_j=Y/4^j\). An odd source at \(x=X_jt\),
\(1\le t<4\), has at least \[
 d_j(t)=
 \begin{cases}2j,&1\le t<2,\\2j-1,&2\le t<4\end{cases}
\] dyadic multiples below \(Y\). The minimal relaxed cost of harmonic
mass \(u\le\log(9/8)\) in one band is \[
 J^{\rm seq}_1(u)=2(e^u-1),\qquad
 J^{\rm seq}_j(u)=j(e^{2u}-1)\ (j\ge2).
\] At \(j=1\), the bottoms of the two half-bands have the same cost per
harmonic mass and must be filled together. For \(j\ge2\), filling the
lower half alone suffices on this mass range. Summation gives \[
 \mathcal D_4(u)=\sum_{j\ge1}4^{-j}J^{\rm seq}_j(u)
       =\tfrac12(e^u-1)+\tfrac7{36}(e^{2u}-1),
 \quad \tfrac89u\le\mathcal D_4(u)\le2u.            \tag{P.radial}
\] This proves a factor at least \(6575/2176>3\) over the old
radius-sixteen conversion at the same positive mass. The capacity change
also improves every profile branch: if \(r_i=p_i/(\mu T_i)\), then
\(r_4\ge2r_{16}\), and convexity of a profile \(P\), with \(P(0)=0\),
gives \(T_4P(r_4)\ge T_{16}P(r_{16})\).

For \(t>0\), define the radial power mean \[
 \mathcal M_{-t,j}
 =\left\{\frac1{2T}\int_1^4[d_j(s)s]^{-t}\frac{ds}{s}
   \right\}^{-1/t}.                               \tag{P.powermean}
\] It is at most its geometric-mean limit \(2\sqrt{2j(2j-1)}\le4j\). The
complete band bound is \[\begin{gathered}
 F_{j,m}=\max\left\{\begin{gathered}
 J^{\rm seq}_j(u_m),\\
 M_\infty^{-d_m}J^{\rm seq}_j(Tr_m),\\
 T\sup_{t>0}\mathcal M_{-t,j}q_t(d_m,r_m),\\
 T\mathcal M_{-1/32,j}q_{\rm con,m},\\
 T\mathcal M_{-t_*(m,r_m),j}q_{\rm ad,m},\\
 T\mathcal M_{-t_{\rm st}(m,r_m),j}q_{\rm st,m}
 \end{gathered}\right\},\\ C_m=\sum_{j\ge1}4^{-j}F_{j,m}.     
\end{gathered}\tag{P.bandrecipe}\] All terms are zero at \(r_m=0\). This shorter maximum retains the
earlier moment, adaptive-order, factored-hinge and singleton-refinement
bounds: their moment queries are bounded by \(q_{\rm fac}\), their caps
by \(M_\infty\), and their sequential terms by \(u_m\). More explicitly,
the two chosen atoms and their size-biased probabilities are unchanged
by the singleton refinement, while the maximum decreases. Thus its
tilted-mixture probability increases, and both hinge coefficients
decrease. The inherited entropy query is bounded by the \(t=1/32\) term,
since \(E(X^\sharp)^{33/32}<10227/10000<8423/8192\) and
\(r_m\ge2r_{16,m}\). These observations also cover the previous adaptive
and fixed-order branches. No competing branch is discarded.

Here is the direct source-to-count justification. Put \(o_x=xa_x\le1\).
For \(\lambda,\zeta\ge0\), \[
 o_xd_j(x/X_j)\ge
 o_x\frac{\lambda H_m(x)+\zeta}{x/X_j}
 -\left(\frac{\lambda H_m(x)+\zeta}{x/X_j}
                          -d_j(x/X_j)\right)_+.
\] Sum the last term over all odd integers in the band. Each coarse
residue class has spacing \(2\cdot3^m\). Integral comparison on the two
monotone half-bands has error at most \(2\cdot3^m\sup\psi\), where
\(\psi\) is that positive-part function. This is \(o(X_j)\) at fixed
\(m,\lambda,\zeta\). Convex-order domination bounds its averaged
penalty; inserting the hinge bound from (P.factored) gives the third
term of (P.bandrecipe). Hölder with (P.conditionalfan) gives the fourth;
(P.adaptivemoment) gives the fifth and (P.statemoment) the sixth. At
zero order the power mean is interpreted by its geometric-mean limit. A
mean-one law bounded by \(M_\infty^{d_m}\) is convex-dominated by the
law taking that value with probability \(M_\infty^{-d_m}\) and zero
otherwise; its band allocation is the second term. The first term is
(P.radial). These arguments concern actual source occupations and assume
no favourable distribution of physical sources.

The stronger exact product-profile alternative remains available. For
\(Y_m=\prod_{i=1}^{d_m}X_{16}^{(i)}\), define \[
 P_{Y_m}(r)=\min_{0\le a\le1,\ E[aY_m]\ge r}E[a],\quad
 u^{\rm ex}_m=\max\{u_{\rm ov,m},TP_{Y_m}(r_m)\},
\] \[\begin{gathered}
 \mathcal J_j(p,u;Y_m)=
 \sup_{\lambda,\zeta\ge0}\left\{\lambda p+\zeta u
 -\frac12E\int_1^4
       \left(\frac{\lambda\mu Y_m+\zeta}{s}-d_j(s)\right)_+ds\right\},
\\
 \mathcal C_{\rm ex}(W)=
       \max_{m\ge2}\sum_{j\ge1}4^{-j}\mathcal J_j(p_m,u^{\rm ex}_m;Y_m).
\end{gathered}\tag{P.exactprofile}\] The same census proves this bound. Equivalently, \(\mathcal J_j\)
minimizes the band cost over occupations with marked mass at least \(p\)
and harmonic mass at least \(u\). Finite support and weak-* compactness
give primal attainment; a strictly feasible constant occupation gives
duality for our interior mass range. The dual also attains its maximum:
its objective is at most \((3j-1)-\lambda(\mu T-p)-\zeta(T-u)\). Its
separate residue-then-radius relaxation is
\(J^{\rm seq}_j(\max\{u,TP_{Y_m}(r)\})\). Equality occurs exactly when
that harmonic mass already supplies \(p\) at the mean marker \(\mu\).
Thus retaining residue and radius can strictly improve the separate
relaxations.

The exact-profile and conditional branches use different information.
The small-score comparison (P.adaptivegain) below pays for both complete
alternatives, without assuming an ordering of their individual bands.

\subsubsection{Additional sources with paid overlap and the same
clock}\label{additional-sources-with-paid-overlap-and-the-same-clock}

Fix finitely many bands and trim their actual sources to \[
 A_j=S_{X_j}\cap[X_j,4X_j-1).
\] The removed harmonic mass is
\(\tfrac12\log(R_{X_j}/4)+O(1/X_j)=o(1)\). Trim after the fine-to-coarse
comparison: at fixed \(m\), the removed coarse marked mass is at most
\(\max H_m\) times this loss. Each \(A_j\) remains an odd-orbit
antichain.

For \(x\in A_j\), \(j\ge3\), choose \((e,r)=(2,1)\) if \(x<2X_j\), and
\((e,r)=(1,2)\) otherwise. There is a unique \(k\in\{0,1,2\}\) with
\(x+k\equiv r\pmod3\). Set \[
 y=4^kx+(4^k-1)/3,\quad z=(2^ey-1)/3,\quad b=j-k,
 \qquad f(x)=\begin{cases}y,&y\notin A_b,\\z,&y\in A_b.\end{cases}
                                                        \tag{P.fresh}
\] Both \(y,z\) are odd integers in the same band \([X_b,4X_b)\); the
unit-width trim pays the additive upper-end offsets. The residue choice
gives integrality of \(z\), and \[
 U(y)=U(x),\qquad U(z)=y,\qquad \nu_2(3z+1)=e.
\] If \(y\in A_b\), its predecessor \(z\) cannot be in \(A_b\) by the
antichain property. Hence \(f(x)\) is outside every selected \(A_i\).

For one base band the map is injective. Different \(k\) have disjoint
target bands. Within fixed \(k\), each output type determines its input.
For \(k\ge1\), \(y\)-outputs have valuation at least three whereas
\(z\)-outputs have valuation one or two; they cannot collide. For
\(k=0\), \(y=x\) is already selected and only the \(z\)-case occurs. Use
base bands \(j=3,6,9,\ldots\); their target triples are disjoint. All
fresh odd cores and their dyadic towers are therefore distinct from one
another and from the original towers.

Choose \(c_0<c'<c\) for the source theorem. For large \(x\), the shared
next odd iterate and the one added inverse step give \[
 \tau_1(f(x))\le c'\log x+7
     \le c'\log f(x)+7+c'\log2.
\] The fixed additive cost is absorbed by \((c-c')\log f(x)\) as
\(Y\to\infty\) with finitely many bands fixed. Dyadic closure uses
\(c\log2>1\). The same upper inequalities hold for a fixed target once
\(x\) exceeds it; no target-to-one orbit assumption is introduced.

At level \(m\), \(\#A_j\ge X_j(u_m-o(1))\). Each fresh output from base
band \(j\) has at least \(2j-5\) dyadic multiples below \(Y\). The
additional density contribution is consequently \[
 u_m\sum_{n\ge1}(6n-5)4^{-3n}=\frac{23}{1323}u_m.
\] This is an integer injection, not a new reference mark. Define \[
 \mathcal C_1(W)=\max_{m\ge2}C_m,\qquad
 \mathcal C_2(W)=\max_{m\ge2}\{C_m+(23/1323)u_m\},
 \qquad
 \mathcal C_{\rm rev}(W)=
       \max\{\mathcal C_{\rm ex}(W),\mathcal C_2(W)\}.       \tag{P.finalrecipe}
\]

\textbf{Theorem 12.2 (refined quantitative convergence).} For every
eligible seed stage \(n\), and every \(c>c_0\), \[
 \underline d(\mathcal G_c)\ge
 \max\{c_{\rm comp}(W_{\mathcal F}^{\rm joint}),
                   \mathcal C_{\rm rev}(W_{\rm pre}(n))\}>0.
                                                        \tag{P.density}
\] For any admissible fixed-target pool realized by the same source
construction and supplying a score \(W\) in the same small-score domain,
the counting conclusion
\(\underline d(\mathcal G_c(y))\ge\mathcal C_{\rm rev}(W)\) also holds.
The explicit canonical prefix score above is for target one.

\emph{Proof.} Lemma 12.1 and (P.prefixscore) supply persistent root
marks. The fixed-pool graft and (P.shell) supply the actual source
families. Use the census and mass bounds for finitely many trimmed
bands, then let the physical cutoff tend to infinity. Take arbitrarily
close fixed dual or moment witnesses before that limit. Send the fixed
graft tolerance to zero, and then increase the finite band collection.
All counts are nonnegative; distinct odd cores have disjoint dyadic
towers. This proves both alternatives in (P.finalrecipe). The earlier
density theorem remains valid independently, giving the maximum in
(P.density). The pool, score and reference level precede the choice of
clock. \(\square\)

\subsubsection{Comparisons, approximation, and
scope}\label{comparisons-approximation-and-scope}

Since \(F_{j,m}\le8ju_m\), one has \(C_m\le(32/9)u_m\). At an attaining
level of the complete \(\mathcal C_1\) formula, \[
 \mathcal C_2(W)\ge\frac{4727}{4704}\mathcal C_1(W).
                                                        \tag{P.freshgain}
\] Thus \(23/4704\), approximately \(0.48895\%\), is the last counting
improvement only. It is not the combined improvement of this section,
nor a measurement of the density of convergent integers.

For comparison with the previous complete factored formula, omit only
the conditional queries and their joint terms in
(P.mass)--(P.bandrecipe), calling the result \(\mathcal C_0\). For
\(0<W\le2^{-4096}\), \[
 \mathcal C_1(W)>(508/263)\mathcal C_0(W).           \tag{P.conditionalgain}
\] Here is a direct comparison paying for every branch. Let
\(A=\log_2(1/W)\), and let \(m\) attain \(\mathcal C_0(W)>0\). Then
\(m>2^{(A-9)/95}>2^{43}\) by the lower error envelope. Set
\(d=\lceil m/15\rceil\), \(k=\lceil1001m/1000\rceil\), and
\(P=P_{\prod_{i=1}^dX^{\sharp(i)}}(r_m)\). Under the size-biased
single-factor law, \(E\log X^\sharp>277/400\) and \(|\log X^\sharp|<8\);
these are rationally enclosed properties of the finite certificate.
Chebyshev supplies a product size-biased event of mass at least \(3/4\)
on which the product exceeds \(\exp(d(277/400)-16\sqrt d)\). A fraction
of that event carrying mass \(r_m<1/25\) is feasible for the profile, so
\[
 P\le r_m\exp\{-d(277/400)+16\sqrt d\}.
\] Every band of \(\mathcal C_0\) is at most
\(J^{\rm seq}_j(u_{\rm ov,m})+8jTP\). The error scaling gives
\(p_k\ge W/1001\), \(r_k\ge W/1001\), whereas \(r_m<2W\). Using
\(\log B<1/50\), \(\log1001<7\), and the initial and remainder factor in
\(L_k\), one obtains \[
 \log(q_{\rm con,k}/P)>m/5000-32A-234>4.
\] The last inequality follows at \(A=4096\) from \(m>2^{43}\) and then
from monotonicity of \(2^{(A-9)/95}/(32A+238)\). To cover the
complementary branch directly, (P.oldtail) and \(7/4<\gamma_{15}<2\)
give \(u_{\rm ov,m}<322e^{-m/15}\). The same conditional query obeys \[
 \log\!\left(\frac{Tq_{\rm con,k}}{u_{\rm ov,m}}\right)
       >m/50-33A-240>4
\] whenever \(u_{\rm ov,m}>0\); a zero value needs no division. Thus
\(q_{\rm con,k}>16P\) and \(Tq_{\rm con,k}>16u_{\rm ov,m}\). It follows
that \(\mathcal C_0(W)<(25/72)Tq_{\rm con,k}\), whereas
\(\mathcal C_1(W)\ge(8/9)Tq_{\rm con,k}\). Their ratio exceeds
\(64/25>508/263\), proving the stated conservative comparison without
assuming a winning old moment order.

The adaptive orders also give strict comparisons with complete formulas.
Let \(\mathcal C_{28}\) be \(\mathcal C_2\) with both adaptive queries
and their joint terms omitted, and let \(\mathcal C_{29}\) omit only the
state-vector query and its joint term. Write
\(\mathcal B_{28}=\max\{\mathcal C_{\rm ex},\mathcal C_{28}\}\). For
\(0<W\le2^{-4096}\), put \(A=\log_2(1/W)\) and \(R_A=2^{(A-9)/95}\).
Then \[
 \mathcal C_{29}(W)>e^{R_A/1000}\mathcal B_{28}(W), \tag{P.adaptivegain}
\] \[
 \mathcal C_2(W)>e^{R_A/250}\mathcal C_{29}(W)
              >e^{R_A/200}\mathcal B_{28}(W).     \tag{P.stateweightedgain}
\] These compare complete lower-bound formulas at the same score.

We first bound the actual product-profile alternative in the required
direction. The depth-sixteen original-law entropy certificate gives \[
 E_Q\log X_{16}=D_1(16)-(2/3)\log2>69/100.
\] Moreover \(X_{16}\le2^{16}\), so its size-biased log variance is
below \(16^2+1=257\): the positive log is below sixteen, and the
negative second moment is at most \(4/e^2<1\). Chebyshev and
\(257/34^2<1/4\) therefore give \[
 P^{\rm actual}_m:=P_{Y_m}(r_m)
       \le r_m e^{-(69/100)d_m+34\sqrt{d_m}}.      \tag{P.actualprofileupper}
\] A fractional occupation on the size-biased event proves this bound;
its probability is at least \(3/4>r_m\). In each exact joint band, an
occupation depending only on the product has cost
\((3j-1)P^{\rm actual}_m\). Taking its pointwise maximum with the
sequential occupation supplying \(u_{\rm ov,m}\) preserves both mass
constraints. Since \(\sum_{j\ge1}4^{-j}(3j-1)=1\), the complete exact
level is at most \[
 \mathcal D_4(u_{\rm ov,m})+P^{\rm actual}_m
       \le2u_{\rm ov,m}+P^{\rm actual}_m.
\] Let \(P^\sharp_m\) be the repaired product profile used above. Thus
both old complete alternatives at level \(m\) are at most four times \[
 \max\{u_{\rm ov,m},TP^\sharp_m,TP^{\rm actual}_m,Tq_{\rm con,m}\},
                                                        \tag{P.oldrecipeupper}
\] using \(T>1/2\) and \(4727/1323<4\).

Choose a level \(m\) attaining \(\mathcal B_{28}>0\), and put
\(k=\lceil1001m/1000\rceil\). The same residual calculation gives
\(m>R_A>2^{43}\), \(r_k\ge W/1001\), \(r_m<2W\), and
\(L_k\le1001m/14000+2\). The ratio \(R_A/(A+7)\) increases for
\(A\ge4096\); its base value gives \(\log(1/r_k)<A+7<L_k/10^6\). Hence
\(q_{\rm ad,k}\ge r_ke^{-(309/500)L_k}\). Put
\(g=(309/500)(1001/14000)=44187/10^6\). For each positive denominator,
the logarithmic new-to-old ratios exceed \[
\begin{aligned}
 [(277/6000)-g]m-16\sqrt m-10&>m/800,\\
 [(69/1500)-g]m-34\sqrt m-10&>m/800,\\
 [(639/14000)-g]m+32A\log2-42&>m/800,\\
 [(1/15)-g]m-A-16&>m/800.
\end{aligned}
\] The profile rate gaps exceed \(19/10000\) and \(18/10000\);
\(34\sqrt m<m/80000\) follows from \(m>2^{43}>(34\cdot80000)^2\). The
fixed-order gap exceeds \(7/5000\). For the last inequality use
\((1/15)-g>1/50\), \((15/800)2^{43}>4096+16\), and the increasing ratio
\(R_A/(A+16)\). Zero denominators need no division. The new level is at
least \((1199/1323)Tq_{\rm ad,k}\). The prefactor
\(1199/(4\cdot1323)>1/5\), with \(\log5<2<m/4000\), proves
(P.adaptivegain). This includes the exact-profile alternative as well as
all old moment orders and fresh sources.

For the state-vector comparison, choose an attaining level of
\(\mathcal C_{29}\) and use the same \(k\). The stronger base bound
\(2^{43}>14\cdot10^8(4096+7)\) gives \(\log(1/r_k)<L_k/10^8\). Now
\(q_{\rm st,k}\ge r_ke^{-(66/125)L_k-67/100}\), with paid rate
\(g_{\rm st}=(66/125)(1001/14000)=37752/10^6\). Add \(Tq_{\rm ad,m}\) to
(P.oldrecipeupper)'s maximum and use
\(q_{\rm ad,m}\le r_m e^{-h_{\rm ad}L_m}\). The old rate gaps above
\(g_{\rm st}\) exceed, respectively, \(8/1000,8/1000,7/1000,1/40\), and
\(3/500\) for the adaptive term. The same square-root and residual
payments, including the initial \(67/100\), make each log ratio greater
than \(m/200\). Multiplying by \(1199/(4\cdot1323)>1/5\) and using
\(m/1000>2\) gives \(\mathcal C_2>e^{R_A/250}\mathcal C_{29}\).
Combining the two exponents proves (P.stateweightedgain).

All these consumers scale at least linearly with \(W\). At a fixed
level, increasing \(W\) by a factor \(s\ge1\) increases each positive
residual by at least \(s\). The queries \(q_t/r\), \(q_{\rm con}/r\),
\(q_{\rm ad}/r\) and \(q_{\rm st}/r\) increase with \(r\); both chosen
adaptive orders decrease, so their radial power means increase;
sequential and cap terms are increasing convex functions vanishing at
zero. The exact joint dual is convex and increasing in its two mass
constraints. Maxima, sums and an old attaining level preserve the
comparison. Thus (P.rootgain) reaches the complete consumer, for example
\[
 \mathcal C_1(W_{\rm pre}(n))>
  2^{\lfloor K/2^{919}\rfloor}\mathcal C_1(W_{\rm mc}(n)).
                                                        \tag{P.rootdensitygain}
\] At the explicit witness (P.witness), the new conductor is at least
\(100000b_{\rm old}>1800\) below the old conductor: the new block
recurrence is smaller at every common stage. The geometric ceiling used
above, applied to the old complete pool, and the elementary new baseline
bound \(W_{\rm base}>2^{-4\cdot3^q}\) then give
\(W_{\rm base}>2^{3^q}W_{\mathcal F}^{\rm joint}\). Also
\(W_{\rm pre}(n)>W_{\rm mc}(n)>W_{\rm base}\). For every valid score,
(P.mass) retains \(u_m^{\rm comp}(W)\); (P.radial) therefore gives
\(\mathcal C_1(W)>3c_{\rm comp}(W)\). Together with the score comparison
this proves that the revision improves the previous complete bound for
an explicit eligible choice, rather than only at an isolated reference
level. No percentage for the combined canonical improvement is
evaluated.

For completeness, the maxima and suprema define effective bounds. The
ordinary product profile has \(P(r)\le r\rho^{d_m}/(1-\rho^{d_m})\),
\(\rho=24/25\): use a fractional allocation on the event that the
product is at least one. Together with (P.oldtail) and
\(q_{\rm con,m}\le[W/(\mu T)]^{33}B^{-32L_m}\) and
\(q_{\rm ad,m}\le[W/(\mu T)]e^{-h_{\rm ad}L_m}\), together with
\(q_{\rm st,m}\le[W/(\mu T)]e^{-h_{\rm st}L_m-67/100}\), supply a
decreasing coarse-level tail tending to zero. For the exact joint
formula, combine that feasible product allocation with the sequential
occupation and cap their sum at one. Its complete band sum is at most
\(r_m\rho^{d_m}/(1-\rho^{d_m})+2u_m^{\rm ex}\), which also tends to
zero. Positive incumbents prove finite attainment.

The band tails are explicit: \[
 \sum_{j>J}4^{-j}F_{j,m}
 \le\tfrac89(3J+4)4^{-J}u_m,\qquad
 \sum_{n>L}(6n-5)64^{-n}
 =64^{-L-1}\left\{\frac{6L+1}{1-1/64}
                      +\frac{6/64}{(1-1/64)^2}\right\}.
                                                        \tag{P.tails}
\] Finite-law logarithms, powers and moments admit directed rational
enclosures. Infinite-order and zero-order limits of (P.factored) are
handled separately; interior orders can be approximated on compact
intervals with their numerical error included in the full logarithm of
the bound. These facts give terminating certified approximation, not a
feasible expansion of the canonical product or root arrays.

The Fourier coefficient and clock threshold have not improved here. The
absolute bound remains extremely small. Subexponential growth of higher
reference moments, general mixing for weighted physical source sets, and
efficient evaluation of the entire canonical concentration profile are
not premises of Theorem 12.2. The new seed, conditional certificates,
root-prefix and fresh-source arguments are paper proofs with finite
computational checks; the selected eighteen-statement Lean release does
not yet formalize them.

\subsection{Appendix A. Comparison of fixed-depth and first-crossing
seeds}\label{appendix_fixed_budget}

This appendix compares the fixed-depth seed with a central
first-crossing benchmark. The constants of both constructions are
specified below. Throughout this appendix \(b=2^{25}\), the sequence
\(b_j\) and the root index origin \(H=2b+1\) are fixed. The following
comparison is uniform in a fixed integer primitive coefficient
\(C\ge1\). Put \(D=C20^{6409}\); use the same \(C\) in both seed
recipes. The canonical instance takes \(C=C_{\rm primitive}\). The
comparison with {[}3{]} takes \(C=C_{\rm primitive}^{\rm Maz}\). Each
comparison uses one common value of \(C\). In this appendix \(W_*\)
denotes the fixed-depth score at that coefficient; it agrees with
(R.score) in the canonical instance.

\subsubsection{The two seed recipes}\label{the-two-seed-recipes}

Use \(+\) for the fixed-depth seed and its local adapter, and \(-\) for
the first-crossing benchmark: \[
 C_6^+=2D+2,\qquad C_6^-=2D+2+2^{481}=:C_{\rm fc}(C),
\] \[
 q^+(n)=\sum_{j<n}b_j+\lfloor b_n/4\rfloor,\qquad
 q^-(n)=\sum_{j<n}(b_j+\lfloor3b_j/5\rfloor)+\lfloor b_n/4\rfloor.
                                                               \tag{Q.seedrecipes}
\] The level \(q_n\) in (B.conductor) is \(q^+(n)\). The first-crossing
survival certificate uses \(\Pi^-=C_{\rm fc,surv}/2^{1024}\), with the
literal integer \(C_{\rm fc,surv}\):

\begin{verbatim}
20617628314526275611176215079302618796161541826143958813539212954061565810783736808553005094090229880155492984737918050925474012626755862828385841557826047063282191704522378342863853189519310456714109487194639513012960066163451504920988540481985
\end{verbatim}

Direct integer comparison gives \[
 3\,2^{-214}<\Pi^-<\frac14<\Pi^+:=\frac{24}{25}.       \tag{Q.oldsurvival}
\] This integer belongs to the first-crossing survival certificate. The
fixed-depth survival proof (R.certificate) does not use that
computation.

Set \(F_b^\pm=2^{467}b16^b(C_6^\pm+1)\) and
\(t^\pm=\lceil\log_2F_b^\pm\rceil\). These rounded exponents agree
exactly. The common \(C\) is an integer, so \(2D\) is divisible by
\(2^{12819}\). Both \(2D+3\) and \(2D+3+2^{481}\) lie strictly between
\(2D\) and \(2D+2^{12819}\). There is no power of two in this interval:
any such power would exceed \(2D\ge2^{12819}\) and would itself be
divisible by \(2^{12819}\). Multiplication by \(2^{467}b16^b\), a power
of two at \(b=2^{25}\), preserves the equality of the ceiling
logarithms. Hence \[
 t^+=t^-=t,\qquad V^+(n)=V^-(n)=V(n),\qquad
 L_t=\lceil\log_2(t+1)\rceil.                \tag{Q.roundinginvariance}
\] The retained conservative variation majorant is the same for this
comparison; its separate optimization has not been used.

Define the first-crossing startup and scores by \[
 N^-=\min\{n\ge16:V(n)<\Pi^-\},\qquad
 P^-=\Pi^--V(N^-),\qquad W_{\rm fc}=W(q^-(N^-),P^-),
\] \[
 N^-_{\rm fixed}=\lceil100(t+3L_t+214)/131\rceil=N_{\rm fixed},
 \qquad
 W_{{\rm fixed,fc}}=
 W(q^-(N^-_{\rm fixed}),\Pi^--2^{-213}).              \tag{Q.previousscore}
\] These scores use the first-crossing level and survival constant;
\(W_{{\rm fixed,fc}}\) also fixes the residual budget in advance. Both
scores are positive: (R.searchendpoint)'s first three bounds put
\(V(N^-_{\rm fixed}-1)<3\,2^{-214}<\Pi^-\). The same term-ratio argument
also gives \[
 V(N^-_{\rm fixed})<\tfrac12 V(N^-_{\rm fixed}-1)
    <\frac{32}{25}2^{-214}<2^{-213}.                 \tag{Q.previousadmissible}
\] Thus the fixed-budget allocation is admissible.

\subsubsection{Level reduction and earlier
startup}\label{level-reduction-and-earlier-startup}

At every \(n\ge16\), \[
 q^+(n)<\frac{63}{100}q^-(n).                        \tag{Q.conductortrim}
\] To prove it, set \(S=\sum_{j<n}b_j\) and
\(a_n=\lfloor b_n/4\rfloor\). The recurrence gives \(b_n\le b+S/100\),
while \(S\ge nb\), so \(a_n/S\le1/(4n)+1/400\le29/1600\). Also \[
 \sum_{j<n}\lfloor3b_j/5\rfloor
 \ge\left(\frac35-\frac4{5b}\right)S.
\] Since \((1+x)/(1+\delta+x)\) increases in \(x\) for \(\delta>0\), \[
 \frac{q^+(n)}{q^-(n)}
 \le\frac{1+29/1600}{8/5-4/(5b)+29/1600}<\frac{63}{100};
\] the last inequality is rational at \(b=2^{25}\). This is a reduction
greater than 37 percent at a common stage. Moreover \(b_n=b+S/100+O(n)\)
and \(n=o(b_n)\), by geometric growth, so the same-stage ratio tends to
\(401/641\).

Write \(N^+=N\) for the fixed-depth startup. The tail at 16 exceeds one
after multiplication by \(2^t\), so \(N^-\ge17\). For \(n\ge1\), \[
 T_3(n-1,\lambda)
 =\lambda^{-1}\sum_{k\ge n}k^3\lambda^k
 <\lambda^{-1}T_3(n,\lambda).
\] Together with \(\lambda^{-1}<5/2\) and (Q.oldsurvival), this gives \[
 V(N^--1)<(5/2)\Pi^-<5/8<24/25,\qquad N^+<N^-.
                                                               \tag{Q.earlierseed}
\] In particular \(q^+(N^+)<(63/100)q^-(N^-)\) as well.

The fixed-depth startup bound (R.startupoptimum), evaluated at \(n=N^-\)
and \(p=P^-\), followed by (R.conductormonotone), gives \[
 W_*>2^{12193}W(q^+(N^-),P^-)>2^{12193}W_{\rm fc}.
                                                               \tag{Q.seedscoregain}
\] The corresponding fixed-budget comparison follows from the same
allocation estimates. In the following denominator, \(a,d\) are the rate
integers of (R.variationdata). The positive rational \(\Pi^--V(N^-)\)
has denominator dividing \(2^{1024}d^{N^-}(d-a)^4\), and so exceeds
\(2^{-1575N^--7324}\). The bounds \(q^-(n)\ge bn\), \(H\le8q^-(n)+7\)
and \(q^-(n+1)\ge q^-(n)+1\) also hold. Apply the proof of
(R.startupoptimum) with \(q^-\), \(N^-\) and that denominator bound.
Since \(N^-<N^-_{\rm fixed}\), it proves \[
 W_{\rm fc}>2^{12193}W_{{\rm fixed,fc}},\qquad
 W_*>2^{24386}W_{{\rm fixed,fc}}.                  \tag{Q.historicalscoregain}
\]

\subsubsection{Passing the gains to the complete density
formulas}\label{passing-the-gains-to-the-complete-density-formulas}

Here \(L=2\log2\) is the density interval length, distinct from \(L_t\).
For fixed \(m\), the function used in (D.inverse) is increasing and
concave on \([0,L/2]\), and its inverse is increasing and convex.
Consequently the maximum branch, the centered second-moment branch and
the direct fractional-moment branch are convex in \(W\); the last is a
positive multiple of a cubed positive part. Their maximum, its
composition with the increasing convex \(\mathcal D\), and the supremum
over levels remain convex. Both density formulas vanish at zero. For
either formula \(c\), \[
 c(aW)\ge a\,c(W)
 \quad(a\ge1,\ 0\le W\le aW\le W_{\max}).             \tag{Q.scoregain}
\] Let \(c_{{\rm FM},\pm}\) and \(c_{{\rm MV},\pm}\) denote the complete
formulas with adapter \(C_6^\pm\); all reference tables and the
compact-width terms \(E_v\) are identical. Thus
\(\epsilon_m^+\le\epsilon_m^-\) and each \(+\) formula dominates its
\(-\) counterpart at fixed score. Within this comparison, formulas
without subscripts are the \(+\) formulas at the chosen common \(C\); at
the canonical instance these are the main text's local formulas.

All scores above lie in \((0,2^{-4096})\), by (R.scoreupper) and their
large levels. The quantitative comparison (Q.paid) holds for either
adapter: its proof uses the same compact envelope and a coefficient at
least one. Applying (Q.scoregain) with the actual score ratios,
(Q.seedscoregain) and (Q.historicalscoregain) now gives \[
 c_{\rm FM}(W_*)>
 2^{12193}c_{{\rm FM},-}(W_{\rm fc}),\qquad
 c_{\rm FM}(W_*)>
 2^{24387}c_{{\rm MV},-}(W_{{\rm fixed,fc}})>0.
                                                               \tag{Q.retainedgain}
\] The second inequality includes the certified fractional-moment factor
greater than two. These inequalities hold separately at each common
coefficient \(C\). For the coefficient in {[}3{]}, use
\(C=C_{\rm primitive}^{\rm Maz}\) throughout this appendix, then apply
(D.coefficientgain) to its left-hand current-seed formula. Thus the main
text's local formula also retains the displayed strict gains over those
specified first-crossing bounds. The rounding identity
(Q.roundinginvariance) is used at a common primitive coefficient.

\subsection{Appendix B. Dependence on the analytic
coefficient}\label{appendix_provenance}

Fix the reference law, seed schedule, and finite moment tables. This
appendix compares the resulting startup, root score, and density bound
as the valid primitive-decay coefficient varies.

\subsubsection{Dependence on the analytic
coefficient}\label{dependence-on-the-analytic-coefficient}

Write \(t(C),V_C,N(C),P(C),W(C)\) for the fixed-depth startup and
allocation of Section 8 with integer primitive coefficient \(C\ge1\) and
adapter \(2C20^{6409}+2\). The seed, its survival probability, the rate
\(\lambda\), and the level sequence \(q(n)\) are fixed. The coefficient
guards in Sections 6--8 hold for every such \(C\). If \(C_1\le C_2\),
then \[
 t(C_1)\le t(C_2),\quad V_{C_1}(n)\le V_{C_2}(n),\quad
 N(C_1)\le N(C_2),\quad W(C_1)\ge W(C_2).            \tag{R.coefficientmonotonicity}
\] Moreover \(t(C_1)<t(C_2)\) implies \(W(C_1)>W(C_2)\).

\emph{Proof.} The first three comparisons follow from the increasing
adapter, the ceiling logarithm and the definition of the first positive
residual. If the startup indices agree, the smaller variation tail gives
a larger residual at that same level; use the strict increase in
(R.greedy). If \(N(C_1)<N(C_2)\), apply (R.startupoptimum) for \(C_1\)
to the later level \(N(C_2)\) and budget \(P(C_2)\le1\). Its proof is
uniform in the integer coefficient: (R.denominator) is unchanged because
\(2^{t(C)}\) is an integer. It gives even \(W(C_1)>2^{12193}W(C_2)\). If
the rounded exponents differ but startup indices agree, the residual
comparison is strict. \(\square\)

The arithmetic bounds (E.coefficientcomparison) give
\(C_{\rm primitive}^{\rm Maz}>4C_{\rm primitive}\). To see that the
factor four is allowed, (E.local-size) implies
\(L_3(4C_{\rm primitive})<177<2^{172}\). Consequently the ratio of the
corresponding \(F_b\)'s exceeds two, so
\(t(C_{\rm primitive}^{\rm Maz})\ge t(C_{\rm primitive})+1\). Thus \[
 W_* = W(C_{\rm primitive})>
 W(C_{\rm primitive}^{\rm Maz})>0.                  \tag{R.localcoefficientgain}
\] The comparison includes both the rounded startup and the resulting
allocation residual.

\subsubsection{Density bounds}\label{density-bounds}

\textbf{Corollary B.1 (coefficient improvement through the complete
formula).} For the same reference tables, let \(c_{{\rm FM},C}\) denote
the density formula with coefficient \(C\). If \(C_1\le C_2\) are valid
integer primitive coefficients, every term of the mixing envelope for
\(C_1\) is no larger than the corresponding term for \(C_2\). The
maximum and moment branches therefore give \[
 c_{{\rm FM},C_1}(W)\ge c_{{\rm FM},C_2}(W)
 \quad(0\le W\le W_{\max}).
\] The score scaling (Q.scoregain), whose proof uses only the defining
functions, then implies, with \(W_i=W(C_i)\), \[
 c_{{\rm FM},C_1}(W_1)
 \ge \frac{W_1}{W_2}\,c_{{\rm FM},C_2}(W_2).
                                                               \tag{D.coefficientgain}
\] Both scores are in the required small-score domain by
(R.scoredomain). For \(C_1=C_{\rm primitive}\),
\(C_2=C_{\rm primitive}^{\rm Maz}\), (R.localcoefficientgain) makes this
a strict improvement of the baseline density formula. The larger
coefficient is also a valid primitive bound by (E.primitive) and
(E.coefficientcomparison). The other retained branches remain valid with
the new envelope, and every fixed-target source construction still fixes
its new startup, pool and score before choosing the clock.

\subsection{Appendix C. Proofs and certificates for the finite-root
refinement}\label{appendix_roots}

This appendix proves the finite-root refinement (I.rootdensity). The
finite-pool theorem (D.finitepool) and the allocation comparison
(R.blockcomparison) reduce that task to residue coverage, separation of
root trajectories, and a lower bound for the combined score. We verify
these properties for valuation redistributions of certified trajectories
and evaluate their parameter counts exactly.

Section C.1 fixes the notation. Sections C.2--C.5 supply the
constructions and counting lemmas; Section C.6 assembles the score
comparison. Section C.7 gives the canonical finite certificates. The
final two sections explain a strict shared-allocation gain and the
limitations of increasing the number of blocks at fixed height. The
baseline score \(W_*\) and the density formulas in the main text retain
their definitions.

\subsubsection{C.1. Setup and notation}\label{c.1.-setup-and-notation}

In this appendix, a \emph{seed} is a certified finite trajectory used to
construct additional roots. It is distinct from the fixed-depth word
family used for the initial marks in Sections 4 and 7.

The constructor (W.constructor) supplies each incoming block. We
redistribute valuations along certified finite trajectories while
keeping complete residue coverage and a finite root-to-one clock.
Throughout this appendix, \(b\ge2^{25}\), \(H=2b+1\), and the residue
period and unit index set are those of the root-pool section. All blocks
use the same analytic inputs.

Let a seed have a certified first-hitting trajectory \[
 y_0\xrightarrow{a_1}y_1\xrightarrow{a_2}\cdots\xrightarrow{a_D}1,
 \qquad 3y_{i-1}+1=2^{a_i}y_i,
\] and let \(A_j=\sum_{i\le j}a_i\), \(A_0=0\). Fix \(e=e(y_0)\),
\(d\ge0\), and \[
 2^ey_0\equiv4^d\pmod9,\qquad
 \alpha_0=2^ey_0/4^d>3/4.
 \tag{C.seed}
\] The finite base-height condition and the certified trajectory-height
condition must also hold: \[
 (2^ey_0\,4^{H-d}-1)/3\ge16^b,
 \qquad \max_j y_j<16^b,
 \qquad d\le H.
 \tag{C.baseheight}
\] The base conditions imply \(T_0=2b-d+e-1\ge0\). Its only possible
negative case is \(e=1,d=H\), when the base root
\((2y_0-1)/3<y_0<16^b\), contradicting the height condition.

For a prefix of length \(r\), put \[
 L_j^{(r)}=\frac{2^{A_r-A_j}y_r}{3^{r-j}},\quad
 \beta_r=\frac{2^e}{4^d}L_0^{(r)},\quad
 \Gamma_r=\frac{2^e}{4^d}\max_{0\le j<r}L_j^{(r)}.
 \tag{C.leading}
\] The depth \(D\) and prefix length \(r\) below refer only to the
certified seed trajectory. They are unrelated to the reference moments
and divergence notation used elsewhere.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Notation
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Role in this appendix
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(y_0,\ldots,y_D=1;\ a_i,A_j\) & Certified seed trajectory, its
valuations and their partial sums. \\
\(b,H=2b+1;\ e,d\) & Fixed height parameter, initial root index, and
seed-dependent parameters in (C.seed). \\
\(r,\ell_i,S_j\) & Prefix length, added valuations and their partial
sums in the general construction below. \\
\(Y_j,M_s\) & Modified trajectory states and the incoming root with
index \(s\). \\
\(L_j^{(r)},\beta_r,\Gamma_r\) & Leading height coefficients defined in
(C.leading); \(L_j^{(r)}\) is unrelated to the counting constant
\(L\). \\
\(\chi_r,T_r\) & Height correction and remaining increment budget,
defined in (C.heightdebit) and (C.budget). \\
\(N_r,Q_r,\Lambda_{y,r}\) & Rectangular count, quotient-simplex count
and selected layer count, defined in (C.rectcount), (C.quotientcount)
and (C.selectedcount). \\
\(E_b,\mathfrak A_b\) & Rectangular benchmark and canonical guaranteed
score multiplier. \\
\end{longtable}
}

\subsubsection{C.2. Rectangular redistribution and retained
layers}\label{c.2.-rectangular-redistribution-and-retained-layers}

The rectangular rule takes \[
 t_i=3^{i+1}k_i,\quad h=\sum_it_i\le T_0:=2b-d+e-1,
\] \[
 Y_r=y_r,\quad Y_{i-1}=\frac{2^{a_i+2t_i}Y_i-1}{3},\quad
 M_s=\frac{2^{2(s-d-h)+e}Y_0-1}{3}.
 \tag{C.rectangular}
\] A sufficient rectangular condition is \(\Gamma_r<1\). It implies
\(\beta_r<1\).

\textbf{Proof of its arithmetic interface.} The valuation identity
\(\nu_3(4^t-1)=1+\nu_3(t)\) gives \(4^{t_i}\equiv1\pmod{3^{i+2}}\).
Backwards induction gives \(Y_j\equiv y_j\pmod{3^{j+2}}\). In particular
\(Y_0\equiv y_0\pmod9\), and \(h\) is a multiple of nine, so the root's
compensated affine coefficient is one modulo nine. The original unit
index set is therefore unchanged.

The geometric and clock arguments are the special case \(\ell_i=2t_i\)
of the height and clock lemmas below. Every new root is at least
\(16^b\), all later odd states are below \(16^b\), and its clock is
\(2s+e+1+\tau_1(y_0)-2d\). A parameter vector is recovered from its
actual valuations. Across different seeds, distinct full first-hitting
depths are a sufficient distinctness certificate. \(\square\)

\textbf{Theorem C.1 (exact count recurrence).}

Set \[
 N_r(T)=\#\{k\in\mathbb Z_{\ge0}^r:\sum_{i=1}^r3^{i+1}k_i\le T\},
\] with \(N_r(T)=0\) for \(T<0\) and \(N_0(T)=1\) for \(T\ge0\). Then \[
 \boxed{N_r(T)=N_{r-1}(T)+N_r(T-3^{r+1}).}
 \tag{C.rectcount}
\] The number with last nonzero coordinate exactly \(r\) is \[
 \Delta_r(T)=N_r(T-3^{r+1}).
 \tag{C.rectlayer}
\]

\textbf{Proof.} Partition by \(k_r=0\) or \(k_r>0\). In the second part
subtract one from \(k_r\); this is a bijection to the indicated
lower-budget set. \(\square\)

For \(T\ge0\), the unit-cube bounds give \[
 \frac{T^r}{r!\,3^{r(r+3)/2}}\le N_r(T)
 \le\frac{(T+\sum_{i=1}^r3^{i+1})^r}{r!\,3^{r(r+3)/2}}.
 \tag{C.volume}
\] Flooring points of the real simplex proves the lower bound via unit
cubes; its cube cover lies inside the enlarged simplex for the upper
bound. The resulting asymptotic is for fixed \(r\), not uniformly
growing dimension.

\textbf{Theorem C.2 (retention of sharper earlier layers).}

Unrolling the original prefix gives \[
 L_0^{(r)}=y_0+\sum_{i=1}^r\frac{2^{A_{i-1}}}{3^i},
 \qquad
 \beta_{r+1}-\beta_r=\frac{2^{e+A_r}}{4^d3^{r+1}}>0.
 \tag{C.betastep}
\] Thus replacing each retained block ceiling by the final \(\beta_r\)
can weaken a coarse certificate. Instead define \[
 G_R(T)=\alpha_0^{-1}+\sum_{r=1}^R\frac{N_r(T-3^{r+1})}{\beta_r}.
 \tag{C.rectscore}
\] Then \[
 \boxed{G_R(T)-G_{R-1}(T)=N_R(T-3^{R+1})/\beta_R.}
 \tag{C.rectincrement}
\] The right side is positive exactly when that new rectangular layer is
nonempty.

\textbf{Proof.} The zero vector gives the base target block and the
factor \(\alpha_0^{-1}\). A nonzero vector has a unique last nonzero
coordinate \(r\); its later coordinates vanish, so the target is exactly
its \(r\)-prefix construction, with coefficient less than \(\beta_r\).
Apply (R.blockcomparison) separately to those \(\Delta_r\) blocks and
retain their budgets. \(\square\)

Equation (C.rectincrement) gives the exact increment of the guaranteed
multiplier.

\paragraph{Exact evaluation without canonical root
enumeration}\label{exact-evaluation-without-canonical-root-enumeration}

The same counts admit the following exact radix evaluation. Let \[
 H_{r,p}(n)=[z^n](1-z)^{-(p+1)}\prod_{j=0}^{r-1}(1-z^{3^j})^{-1}.
\] Then \(N_r(T)=H_{r,0}(\lfloor T/9\rfloor)\),
\(H_{0,p}(n)=\binom{n+p}{p}\), and all values with \(n<0\) vanish. For
\(n=3m+a\), \(a\in\{0,1,2\}\), define \[
 c_j(p,a)=\sum_{v=0}^j(-1)^v\binom jv
                 \binom{-3(v+1)+a+p+1}{p+1}.
\] Using generalized binomial coefficients for negative upper arguments,
\[
 H_{r,p}(3m+a)=\sum_{j=0}^{p+1}c_j(p,a)H_{r-1,j}(m).
 \tag{C.radix}
\] To prove it, expand the polynomial \(\binom{3u+a+p+1}{p+1}\) in the
basis \(\binom{u+j}{j}\), whose coefficients are the displayed backward
differences. Apply the generating-function identity for division of the
geometric weights by three. This is a signed-integer recurrence; no
decimal values decide the counts.

The canonical rectangular prefixes \((7,15,14)\) give \[
 E_b=1+G_{101,7}(2b-4)+G_{193,15}(2b-4)+G_{12289,14}(2b-7).
 \tag{C.E}
\] It remains a separately named benchmark in the canonical comparison
below.

\subsubsection{C.3. General increments, heights, residues and
clocks}\label{c.3.-general-increments-heights-residues-and-clocks}

Now allow \textbf{arbitrary nonnegative integer increments}
\(\ell_1,\ldots,\ell_r\), not necessarily even. Write \[
 S=\sum_{i=1}^r\ell_i,\qquad S_j=\sum_{i=1}^j\ell_i.
\] Define, whenever the divisions are integral, \[
 Y_r=y_r,\qquad
 Y_{i-1}=\frac{2^{a_i+\ell_i}Y_i-1}{3},
 \tag{C.redistribution}
\] and let the incoming root exponent be \[
 a_{\rm in}(s)=2(s-d)+e-S,\qquad
 M_s=\frac{2^{a_{\rm in}(s)}Y_0-1}{3}.
 \tag{C.incoming}
\] Here \(e\) is the original seed parameter. It need not equal
\(e(Y_0)\). Correct incoming parity will follow from the compensated
congruence; one must not substitute a nonintegral half-shift into the
one-step constructor formula.

Assume the backward values are positive odd units and satisfy \[
 2^eY_0\equiv4^d2^S\pmod9.
 \tag{C.compensated}
\] The residue-completion theorem gives a complete deterministic way to
meet these conditions.

\textbf{Lemma C.3 (geometry and exact affine coefficient).}

For \(0\le j<r\), \[
 2^{S-S_j}y_j\le Y_j<L_j^{(r)}2^{S-S_j}.
 \tag{C.geometry}
\] Consequently \[
 \alpha(\ell)=\frac{2^eY_0}{4^d2^S},\qquad
 \alpha_0\le\alpha(\ell)<\beta_r,
 \qquad
 M_s=\alpha(\ell)R_s+\frac{\alpha(\ell)-1}{3}.
 \tag{C.affine}
\] The exact subtraction terms are \[
 \boxed{
 \alpha(\ell)=\beta_r-
 \frac{2^e}{4^d}
       \sum_{i=1}^r\frac{2^{A_{i-1}}}{3^i2^{\ell_i+\cdots+\ell_r}}.
 }
 \tag{C.exactalpha}
\]

\textbf{Proof.} Backwards induction proves the lower bound. If
\(Y_i\ge2^{S-S_i}y_i\), then \[
 Y_{i-1}\ge2^{S-S_{i-1}}y_{i-1}
                   +\frac{2^{S-S_{i-1}}-1}{3}
 \ge2^{S-S_{i-1}}y_{i-1}.
\] Dropping the subtractive one in each inverse step proves the strict
upper bound; already the last inverse step is strictly below its leading
term. Unrolling the complete affine composition yields (C.exactalpha).
Dividing (C.geometry) at \(j=0\) by the stated powers gives (C.affine).
\(\square\)

\textbf{Lemma C.4 (height correction).}

Assume \(\beta_r<1\). There is no need to impose \(\Gamma_r<1\). Define
the least nonnegative integer \[
 \chi_r=\min\{v\ge0:\Gamma_r2^{e-2}\le4^v\},
 \qquad
 T_r=2b-d+e-1-\chi_r.
 \tag{C.heightdebit}
\] Restrict the total increment by \[
 S\le2T_r.
 \tag{C.budget}
\] If \(T_r<0\), use no nonzero vectors at this layer. Under the base
conditions (C.seed)--(C.baseheight), every selected root is at least
\(16^b\), every subsequent modified odd state is strictly below
\(16^b\), and the incoming exponent is positive.

\textbf{Proof.} At \(s\ge H\), \[
 a_{\rm in}(s)\ge2H-2d+e-2T_r=4-e+2\chi_r\ge2.
\] The lower bound \(\alpha\ge\alpha_0\) retains the finite minimum-root
height condition. On the other hand, \[
 Y_j<L_j^{(r)}2^{2T_r}
 \le\Gamma_r2^{e-2}4^{-\chi_r}16^b
 \le16^b.
 \tag{C.height}
\] The inequality is strict because the leading-term bound is strict.
The unchanged tail already lies below \(16^b\). \(\square\)

Thus a large intermediate leading coefficient costs a fixed number of
budget units rather than automatically prohibiting the prefix. Earlier
layers keep their own \(\chi_j,T_j,\beta_j\); a later height correction
must not be imposed on them.

\textbf{Lemma C.5 (residues, distinctness, and clock).}

Under (C.compensated), the coefficient \(\alpha\) is one modulo nine in
the dyadic-rational sense. Therefore \(r\mapsto\alpha r+(\alpha-1)/3\)
is an invertible affine map modulo every \(3^q\), with constant term
divisible by three. The baseline indices \(\mathcal S_q\) give one root
in every unit residue, unchanged.

For every selected vector, \[
 \tau_1(Y_0)=\tau_1(y_0)+S,
 \qquad
 \boxed{\tau_1(M_s)=2s+e+1+\tau_1(y_0)-2d.}
 \tag{C.clock}
\]

\textbf{Proof.} Multiplying (C.compensated) by the inverse of \(4^d2^S\)
proves the coefficient congruence. The root-period lemma for \(R_s\),
followed by the affine permutation, gives complete coverage.

Oddness of each \(Y_i\) makes its valuation exactly \(a_i+\ell_i\). The
lower geometry bound implies \(Y_j\ge y_j>1\) for \(j<r\), so there is
no premature hit of one. The unchanged tail follows from \(Y_r=y_r\).
Sum the ordinary step costs and cancel \(S\) against the incoming
exponent in (C.incoming). \(\square\)

Within one seed, the full vector of increments, padded by zeros to the
original first-hitting depth, is recovered from the actual valuation
word. Different vectors give different targets. To combine different
seeds, require distinct perturbed targets; distinct original full
first-hitting depths are a sufficient certificate, used in the canonical
example. The height barrier then proves the joint root antichain,
including the unchanged baseline block.

\subsubsection{C.4. Residue completion}\label{c.4.-residue-completion}

The necessary congruences can be solved backwards from the certified
endpoint, with a bounded correction at each step.

\textbf{Theorem C.6 (complete residue-completion algorithm).}

Fix a prefix of length \(r\ge1\), with base conditions (C.seed), and
choose \[
 (k_1,\ldots,k_r)\in\mathbb Z_{\ge0}^r,
 \qquad (\varepsilon_1,\ldots,\varepsilon_{r-1})\in\{1,2\}^{r-1}.
\] The labels \(\varepsilon_i\) prescribe the unit residues of the
intermediate states \(Y_i\). They are deterministic branch labels, not
probabilities.

Start with \(Y_r=y_r\). For \(i=r,r-1,\ldots,2\), choose the unique
\(c_i\in\{0,\ldots,5\}\) such that \[
 2^{a_i+c_i}Y_i\equiv3\varepsilon_{i-1}+1\pmod9,
 \qquad
 \ell_i=6k_i+c_i,
 \qquad
 Y_{i-1}=\frac{2^{a_i+\ell_i}Y_i-1}{3}.
 \tag{C.internal}
\] Put \(S'=\sum_{i=2}^r\ell_i\), with \(S'=0\) when \(r=1\), and form
\[
 D\equiv2^{e+a_1}Y_1-3\cdot4^d2^{S'}\pmod{27}.
 \tag{C.topresidue}
\] Choose the unique \(c_1\in\{0,\ldots,17\}\) with \[
 2^{c_1}D\equiv2^e\pmod{27},
 \qquad
 \ell_1=18k_1+c_1,
 \qquad
 Y_0=\frac{2^{a_1+\ell_1}Y_1-1}{3}.
 \tag{C.top}
\] This always constructs positive odd unit states, exact valuations
\(a_i+\ell_i\), and the compensated congruence (C.compensated).

Moreover, the construction is a bijection onto the nonnegative increment
vectors for which all the backward states are positive odd units and
(C.compensated) holds. No coordinatewise condition
\(3^{i+1}\mid\ell_i/2\) is required.

\textbf{Proof: internal steps.} Powers of two have order six modulo nine
and enumerate all its units. Since \(Y_i\) is a unit, exactly one
exponent residue gives each of the two target numerator residues \(4\)
and \(7\). Division by three gives
\(Y_{i-1}\equiv\varepsilon_{i-1}\pmod3\). The quotient is integral and
odd. Positivity and the lower bound by the original state follow from
the induction in Lemma C.3.

\textbf{Proof: first step and root condition.} The residue \(D\) is a
unit modulo three and hence modulo 27. Powers of two have order eighteen
modulo 27 and enumerate all units: \(2^9\equiv-1\pmod{27}\), while
\(2^6\not\equiv1\pmod{27}\) and \(2^2\not\equiv1\pmod{27}\), excluding
the proper candidate orders after using the nine-step sign. Thus (C.top)
has exactly one residue solution.

Reducing (C.top) modulo three gives \(2^{a_1+\ell_1}Y_1\equiv1\pmod3\),
so \(Y_0\) is integral. In full precision it reads \[
 2^e(2^{a_1+\ell_1}Y_1-1)
 \equiv3\cdot4^d2^{S'+\ell_1}\pmod{27}.
\] Divide this congruence by three, using the integer numerator, to
obtain \[
 2^eY_0\equiv4^d2^S\pmod9.
\] It also implies \(3\nmid Y_0\). Positive oddness follows as before.

\textbf{Proof: bijection.} Conversely, take any vector satisfying the
stated physical and congruence conditions. For \(i\ge2\), the residue of
\(Y_{i-1}\) determines \(\varepsilon_{i-1}\), and \(\ell_i\bmod6\) must
be the unique solution of (C.internal). Its quotient is
\(k_i=\lfloor\ell_i/6\rfloor\). The final compensated congruence is
equivalent to (C.top), so \(\ell_1\bmod18\) is the unique first residue
and \(k_1=\lfloor\ell_1/18\rfloor\). These recovered inputs reproduce
the vector. \(\square\)

For \(r=1\), one has \(D=2^e+3(2^ey_0-4^d)\equiv2^e\pmod{27}\), so the
base congruence makes \(c_1=0\). Thus \(\ell_1=18k_1\), exactly the
original single-parameter lift. For a general prefix, \[
 S=18k_1+6\sum_{i=2}^rk_i+\sum_{i=1}^rc_i.
 \tag{C.totalincrement}
\] The uniformly bounded residue corrections give the counting cost.

\paragraph{A small parity-changing
example}\label{a-small-parity-changing-example}

Use the seed \(101\), with \(d=4,e=1\), and its first two valuations
\((4,1)\), ending at \(29\). Set \(k=(0,0)\) and choose
\(Y_1\equiv2\pmod3\). The algorithm gives \[
 (\ell_1,\ell_2)=(11,2),\qquad
 Y_1=77,\qquad Y_0=841045.
\] Indeed \[
 3\cdot841045+1=2^{15}\cdot77,\qquad
 3\cdot77+1=2^3\cdot29.
\] The total added valuation is 13. The roots are \[
 M_s=(841045\,2^{2s-20}-1)/3,
 \qquad \tau_1(M_s)=2s+19.
\] For example, at \(b=5,H=11,s=11\), the root is \(1121393>16^5\),
while all its subsequent odd states are below \(16^5\). Its ordinary
first hitting time is 41. This is an arithmetic example only; the
density theorem still retains its canonical analytic range for \(b\).

Here \(e(Y_0)=2\), although the seed parameter is \(e=1\). The
compensated incoming exponent has automatically changed parity. Keeping
\(e(Y_0)=e(y_0)\) would wrongly exclude this valid family.

\paragraph{Relation to the rectangular
family}\label{relation-to-the-rectangular-family}

Every rectangular vector satisfies the completed family's conditions: it
is integral, all intermediate states are units, and its affine
coefficient is one modulo nine. Theorem C.6 therefore recovers it
uniquely. The completed family is strictly larger; the example above
contains an odd increment and cannot be a rectangular vector.

The original recurrence (C.rectcount) remains the exact count of its
original rectangular set. It must not be presented as the exact count of
the larger residue-completed set.

\subsubsection{C.5. Counting completed
layers}\label{c.5.-counting-completed-layers}

\textbf{Lemma C.7 (quotient-simplex count).}

For \(r\ge1\), define \[
 Q_r(n)=\#\{k\in\mathbb Z_{\ge0}^r:3k_1+k_2+\cdots+k_r\le n\},
 \qquad Q_r(n)=0\ (n<0).
\] Then \[
 \boxed{
 Q_r(n)=\sum_{v=0}^{\lfloor n/3\rfloor}
                  \binom{n-3v+r-1}{r-1}.
 }
 \tag{C.quotientcount}
\] This counts all choices of the remaining \(r-1\) coordinates and
unused budget after choosing \(k_1=v\).

For an efficient exact evaluation, write \(n=3m+a\), \(a\in\{0,1,2\}\),
and \[
 P_{r,a}(u)=\binom{3u+a+r-1}{r-1},\qquad
 d_j=\sum_{v=0}^j(-1)^{j-v}\binom jvP_{r,a}(v).
\] Then \[
 \boxed{
 Q_r(3m+a)=\sum_{j=0}^{r-1}d_j\binom{m+1}{j+1}.
 }
 \tag{C.quotienteval}
\]

\textbf{Proof.} Reindex the sum in (C.quotientcount) as
\(\sum_{u=0}^mP_{r,a}(u)\). The polynomial has degree \(r-1\), so its
finite Newton expansion is \(P(u)=\sum_{j=0}^{r-1}d_j\binom uj\).
Summing and using \(\sum_{u=0}^m\binom
uj=\binom{m+1}{j+1}\) proves (C.quotienteval). All arithmetic is integer
arithmetic. \(\square\)

Thus the dimension-43 count is evaluated from a degree-42 polynomial
using exact binomial operations.

\textbf{Lemma C.8 (disjoint last-nonzero layers with explicit correction
budgets).}

A nonzero increment vector has a unique last nonzero coordinate \(r\).
Later coordinates are zero, so it is the \(r\)-prefix construction. At
its last internal step, \(Y_r=y_r\). The two residue completions for
\(c_r\) are \[
 c_r=0\quad\text{or}\quad
 c_r=\sigma_r:=\begin{cases}
 2,&y_{r-1}\equiv1\pmod3,\\
 4,&y_{r-1}\equiv2\pmod3.
 \end{cases}
\] The first choice preserves the original residue of \(y_{r-1}\), and
the other switches it.

For \(r\ge2\), each of the earlier \(r-2\) internal residues is freely
chosen from two units. The first correction is at most 17, and those
earlier internal corrections are at most five each. Consequently a fixed
last correction \(c\in\{0,\sigma_r\}\) has total correction at most \[
 \delta_{r,c}=17+5(r-2)+c=5r+7+c.
 \tag{C.correctionbudget}
\]

To ensure \(\ell_r>0\), use three disjoint classes:

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1667}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2222}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2222}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2222}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1667}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Class
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Last residue correction
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Last quotient
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Earlier branch choices
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Guaranteed free-quotient budget
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
A & \(0\) & \(k_r\ge1\) & \(2^{r-2}\) & subtract \(\delta_{r,0}+6\) from
\(2T\) \\
B & \(\sigma_r\) & \(k_r\ge1\) & \(2^{r-2}\) & subtract
\(\delta_{r,\sigma_r}+6\) from \(2T\) \\
C & \(\sigma_r\) & \(k_r=0\) & \(2^{r-2}\) & subtract
\(\delta_{r,\sigma_r}\) from \(2T\) \\
\end{longtable}
}

Subtract one from \(k_r\) in A and B. In C omit the last quotient. The
exact number in the selected parameter classes is \[
 \boxed{
 \begin{aligned}
 \Lambda_r(T)=2^{r-2}\bigg[&
 Q_r\!\left(\left\lfloor\frac{2T-\delta_{r,0}-6}{6}\right\rfloor\right)
 +Q_r\!\left(\left\lfloor\frac{2T-\delta_{r,\sigma_r}-6}{6}\right\rfloor\right)\\
 &+Q_{r-1}\!\left(\left\lfloor\frac{2T-\delta_{r,\sigma_r}}6\right\rfloor\right)
 \bigg]
 \quad(r\ge2),
 \end{aligned}}
 \tag{C.selectedcount}
\] where \(\Lambda_r(T)=0\) for \(T<0\), and \[
 \Lambda_1(T)=\max(0,\lfloor T/9\rfloor).
\]

\textbf{Proof.} The last-step residues follow by multiplying the
original numerator residue, either four or seven modulo nine, by powers
of two. The alternate valid unit output occurs at exponent two or four
respectively. At this last step, \(c_r\) is independent of its own
quotient \(k_r\), because \(2^6\equiv1\pmod9\). Earlier corrections may
depend on downstream quotients through the computed states; the uniform
bounds cover that dependence.

For each fixed earlier branch string, (C.totalincrement) and the
correction budget ensure \(S\le2T\). The quotient counts are precisely
(C.quotientcount). Theorem C.6 is injective in all the choices, and the
three last-quotient/residue classes are disjoint. Therefore
multiplication by \(2^{r-2}\) and addition are exact counts of the
chosen parameter classes. At \(r=1\), the nonzero shifts are exactly
\(18k_1\le2T\), \(k_1\ge1\). \(\square\)

These are exact counts of \textbf{explicitly selected safe parameter
sets}. They are lower bounds on the count of all admissible completed
vectors, because an individual vector can have a smaller correction than
the common budget used above. Neither rounding nor a distributional
assumption enters the selected counts.

\paragraph{The larger finite domain}\label{the-larger-finite-domain}

For every prefix \(r\), let \(\mathscr L_r\) consist of all nonnegative
vectors with last nonzero coordinate \(r\), satisfying the physical unit
conditions, (C.compensated), and \(S\le2T_r\). This is a finite,
deterministically decidable set. Theorem C.6 enumerates it by bounded
quotient vectors and unit branches, followed by its literal total-budget
test. It contains the selected classes of Lemma C.8.

Padded zero suffixes identify these as disjoint layers of the full
original certificate. The single all-zero vector is added once per seed,
not once for every prefix.

For a depth-\(D\) seed, all these choices inject into the unrestricted
depth-\(D\) completion parameters with
\(18k_1+6\sum_{i\ge2}k_i\le2T_0\). Thus the number of its blocks,
including its zero vector, is at most \[
 2^{D-1}Q_D(\lfloor T_0/3\rfloor).
 \tag{C.blockcount}
\] This upper bound deliberately ignores some completion and height
costs. It is used only for the domain condition.

\paragraph{Structural count improvement at fixed
dimension}\label{structural-count-improvement-at-fixed-dimension}

For fixed \(r\), let \(\mathcal N_r(T)\) count all completed vectors
with \(S\le2T\), before imposing a prefix-specific height correction.
For \(r\ge2\), the last residue correction is at most four, the first is
at most seventeen, and the other corrections total at most \(5(r-2)\).
Thus \[
 2^{r-1}Q_r\!\left(\left\lfloor\frac{2T-(5r+11)}6\right\rfloor\right)
 \le \mathcal N_r(T)
 \le2^{r-1}Q_r(\lfloor T/3\rfloor).
\] The same quotient-simplex argument as for (C.volume), now with
weights \((3,1,\ldots,1)\), gives \(Q_r(n)=n^r/(3r!)+O_r(n^{r-1})\).
Therefore \[
 \mathcal N_r(T)=
 \frac{2^{r-1}}{3^{r+1}r!}T^r+O_r(T^{r-1}).
\] For \(r=1\) and \(T\ge0\), the exact count is
\(1+\lfloor T/9\rfloor\), with the same leading coefficient. The
selected last-layer formula (C.selectedcount) has this same degree-\(r\)
leading coefficient: the first two terms supply it, while the third and
the shorter layers have lower degree.

Relative to the rectangular lattice's degree-\(r\) coefficient in
(C.volume), the ratio is \[
 2^{r-1}3^{(r-1)(r+2)/2}.
\] This asymptotic comparison holds with \(r\) fixed. The canonical
finite result uses the explicit counts and inequalities below.

\paragraph{Retained-layer multiplier for the completed
construction}\label{retained-layer-multiplier-for-the-completed-construction}

Define \[
 \widehat G_R
 =\alpha_0^{-1}+\sum_{r=1}^R\frac{\Lambda_r(T_r)}{\beta_r}.
 \tag{C.layerscore}
\] Then \[
 \widehat G_R-\widehat G_{R-1}=\Lambda_R(T_R)/\beta_R\ge0.
\] Every nonempty selected new layer gives a strictly positive
increment. Crucially, a later \(\beta_R\), height correction, or shorter
budget never replaces the earlier layers' retained certificates. This is
the analogue of (C.rectincrement), with both residue corrections and
height bounds included.

Using the exact count of \(\mathscr L_r\), or finer per-vector
coefficients from (C.exactalpha), can improve this convenient explicit
multiplier further. The selected-set formula is not asserted to equal
the exact shared score.

\subsubsection{C.6. Finite-family score
comparison}\label{c.6.-finite-family-score-comparison}

\textbf{Theorem C.9 (residue-completed finite-family score comparison).}

Retain the analytic and counting inputs of the main text. Fix a nonempty
finite collection of certified convergent odd unit seeds \(y\), greater
than one, each with parameters \(e=e(y),d\) satisfying
(C.seed)--(C.baseheight). For each seed choose a terminal prefix length
\(1\le R\le D\), where \(D\) is its certified first-hitting depth, and
assume \(\beta_R<1\). Earlier leading coefficients are smaller by
(C.betastep). Form \(\chi_r,T_r\) separately for every \(1\le r\le R\).

Use the zero vector once and any or all of the finite completed layers
\(\mathscr L_r\). In particular one may use the full layer sets. Require
that generated targets from different seeds be distinct; pairwise
distinct full accelerated first-hitting depths suffice. Retain the
original block \(\{R_s:s\in\mathcal S_q\}\).

The finite score comparisons below hold for every \(q\ge2\). For the
persistent-mark and density conclusions, take \(q=q_N\) and \(p=P\), as
in (R.markapplication). The resulting root family is a finite convergent
antichain, partitioned into complete unit-residue blocks; at \(q=q_N\)
these blocks carry the common persistent marks (G.marks). With the
selected classes included, set \[
 \mathfrak A=1+\sum_{\text{seeds }y}\widehat G_{R_y}.
\] Then \[
 \boxed{
 W_{\mathcal F}^{\rm joint}(q,P)>\mathfrak A\,W(q,P)>0.
 }
 \tag{C.master}
\] All roots are at least \(16^b\), every later odd state from a new
root is below \(16^b\), the largest root is the largest baseline root,
and every root clock is given by (C.clock).

Let \[
 J_{\rm up}=1+\sum_y2^{R_y-1}Q_{R_y}(\lfloor T_{0,y}/3\rfloor).
\] The following bound holds: \[
 W_{\mathcal F}^{\rm joint}
 <\frac43J_{\rm up}16^{-b}.
 \tag{C.domain}
\] At \(q=q_N\), whenever the shared score is within \(W_{\max}\),
(D.finitepool) gives the corresponding every-clock density bound. If the
right side of (C.domain) is at most \(2^{-4096}\), all positive scores
in (C.master) are also in the cubic comparison range.

\textbf{Proof.} The geometric and residue lemmas prove each block's
admissibility. A target's modified first-hitting depth is unchanged, so
the stated cross-seed condition proves target distinctness. Within a
seed, actual valuations recover the increment vector and hence its
unique layer. A root's next odd value identifies its block. The height
barrier proves no root subsequently visits any selected root. Therefore
there is one aggregate \(1/x\) bound on each source weight.

Every block uses the same capacity \(B_q\) and mass requirement
\(K_qP\). At \(q=q_N\), the mark identity, uniform over roots, and full
variation bound supply these as actual persistent marks in every
complete block. For the zero vector use the factor \(\alpha_0^{-1}\). In
layer \(r\), (C.affine) gives \(M_s<\beta_rR_s\), so (R.blockcomparison)
supplies a strict block factor \(\beta_r^{-1}\). Count the disjoint
selected classes by (C.selectedcount), sum their budgets, retain the
baseline block, and apply the shared-score dominance (R.jointdominance).
This proves (C.master).

For (C.domain), the constant vector \(v_r=P\le1\) is feasible in
(R.jointscore). Each block obeys \(M_{s+1}=4M_s+1\) on the full sequence
of consecutive indices and starts at least at \(16^b\). Its finite
unit-subset reciprocal sum is strictly less than
\(\sum_{j\ge0}4^{-j}16^{-b}=(4/3)16^{-b}\). Bound the number of blocks
by (C.blockcount) and include the baseline block. This proves an upper
bound on the finite allocation minimum, with no sum over infinitely many
physical histories. The remaining density conclusion is (D.finitepool).
\(\square\)

For a seed used only through a proper prefix, (C.blockcount) and
(C.domain) use that prefix length and pad shorter layers only to it.
Distinctness still uses the full first-hitting depth of its certified
original trajectory. The canonical application below uses full prefixes,
so these lengths coincide there.

\paragraph{Strongest finite certificate retained by the
theorem}\label{strongest-finite-certificate-retained-by-the-theorem}

For the explicitly defined finite family, (R.jointscore) retains the
full residue coupling and exact root denominators. It dominates the sum
of individual block minima, which in turn dominates the exact
coefficient sum (R.blockcomparison) and the selected-count multiplier
(C.master). The resulting certificate hierarchy is \[
 \begin{gathered}\text{shared residue allocation}\ \ge\ \text{separate block allocations}\\
 \ >\ \text{exact affine-coefficient comparison}\ \ge\ \text{certified cell/layer comparisons}.\end{gathered}
\] The rectangular \(E_b\) certificate is retained as a benchmark. In
the canonical completed family its rectangular blocks are contained in
the full completed layers: their original prefixes have zero height
correction, their budgets are unchanged, and the completion theorem
recovers their vectors. The larger family is not obtained by changing
the definition of \(E_b\).

\subsubsection{C.7. Canonical certificates and density
bounds}\label{c.7.-canonical-certificates-and-density-bounds}

Here \(q=q_N\), \(p=P\), and
\(W_{\mathcal F}^{\rm joint}=W_{\mathcal F}^{\rm joint}(q_N,P)\). The
three certificates used here have the following exact data:

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1481}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1481}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1481}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1481}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1481}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1481}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1111}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
Seed \(y\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(d\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(e\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Full odd depth \(D\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Ordinary time
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Maximum odd state
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\alpha_0\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
101 & 4 & 1 & 7 & 25 & 101 & \(\tfrac{101}{128}\) \\
193 & 5 & 2 & 43 & 119 & 3077 & \(\tfrac{193}{256}\) \\
12289 & 8 & 2 & 14 & 50 & 12289 & \(\tfrac{12289}{16384}\) \\
\end{longtable}
}

Their complete valuation words, in forward order and ending at the first
hit of one, are:

\begin{verbatim}
101:
  4, 1, 3, 1, 2, 3, 4

193:
  2, 2, 3, 2, 1, 1, 1, 1, 2, 2, 1, 2, 1, 1, 2,
  1, 1, 1, 2, 3, 1, 1, 2, 1, 2, 1, 1, 1, 1, 1,
  3, 1, 1, 1, 4, 2, 2, 4, 3, 1, 1, 5, 4

12289:
  2, 2, 2, 2, 2, 4, 1, 5, 3, 3, 1, 2, 3, 4
\end{verbatim}

Apply \(3y+1\), check the displayed exact valuation, and divide by its
power of two at every step. This reconstructs each finite certificate;
no assumption about an uncertified trajectory is needed.

The full-prefix leading data are

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1818}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1818}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1364}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1364}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1818}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1818}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
Seed
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(A_D\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\beta_D\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\Gamma_D\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(\chi_D\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Final \(T_D\) at \(b=2^{25}\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
101 & 18 & \(\tfrac{2048}{2187}\) & \(\tfrac{2048}{2187}\) & 0 & 67,108,860 \\
193 & 76 & \(\tfrac{2^{68}}{3^{43}}\) & \(\tfrac{262144}{19683}\) & 2 & 67,108,858 \\
12289 & 36 & \(\tfrac{4194304}{4782969}\) & \(\tfrac{4194304}{4782969}\) & 0 &
67,108,857 \\
\end{longtable}
}

All full-prefix \(\beta_D\) are less than one, and hence so are the
earlier \(\beta_r\). For 193, \(\Gamma_{43}\) lies strictly between four
and sixteen, so the least height correction is exactly two. Its earlier
layers retain the smaller correction appropriate to each prefix.

The base minimum-root excesses over \(16^b\) are, respectively, \[
 \frac{5\,16^b-32}{96},\qquad
 \frac{16^b-64}{192},\qquad
 \frac{16^b-4096}{12288}.
\] They are positive for \(b\ge4\), and the maximum certified odd state
of each target is below \(16^4\). These verify the finite base
conditions. The analytic application continues to use \(b=2^{25}\).

\paragraph{Exact score multiplier}\label{exact-score-multiplier}

For every seed and prefix, compute
\(\beta_{y,r},\Gamma_{y,r},\chi_{y,r}\) from (C.leading) and
(C.heightdebit), and \(\Lambda_{y,r}\) from (C.selectedcount). Define \[
 \boxed{
 \mathfrak A_b
 =1+\sum_{(y,d,D)=(101,4,7),(193,5,43),(12289,8,14)}
 \left[
 \frac1{\alpha_y}
 +\sum_{r=1}^D
 \frac{\Lambda_{y,r}(2b-d+e(y)-1-\chi_{y,r})}{\beta_{y,r}}
 \right].
 }
 \tag{C.factor}
\] This is an exact rational definition involving 64 prefix layers. Each
integer count is evaluated by the finite-difference formula
(C.quotienteval). It does not require a root list, a residue table at
the canonical \(q_N\), or an optimized value of \(c_{\rm FM}\).

At \(b=2^{25}\), \[
 \begin{aligned}
 \mathfrak A_b
   &\approx2.9273409933096237\times10^{275},\\
 \mathfrak A_b^3
   &\approx2.5085337209674080\times10^{826},\\
 (\mathfrak A_b/E_b)^3
   &\approx2.0173520932097131\times10^{697}.
 \end{aligned}
\] The following strict inequalities \[
 \mathfrak A_b^3>\frac{250}{100}10^{826},\qquad
 (\mathfrak A_b/E_b)^3>\frac{201}{100}10^{697}
 \tag{C.numericguards}
\] are checked by integer cross-multiplication of exact fractions.
Decimal displays play no role in the inequalities.

\paragraph{Benchmark root families}\label{benchmark-root-families}

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3000}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.4000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Certificate
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Fixed meaning
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Guaranteed score multiplier over \(W_*\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(C_b\) & One-coordinate period-nine lifts &
\(\begin{gathered}57101167060327/1953295\\\approx2.9233253\times10^7\end{gathered}\) \\
\(D_b\) & Rectangular multivariate volume estimate, prefixes
\((7,13,13)\) & \(\begin{gathered}5.324667695451\ldots\\\times10^{42}\end{gathered}\) \\
\(E_b\) & Exact rectangular counts with retained layers, prefixes
\((7,15,14)\) & \(\begin{gathered}1.0753406914595744\ldots\\\times10^{43}\end{gathered}\) \\
\(\mathfrak A_b\) & Residue-completed increments, height corrections,
full prefixes \((7,43,14)\) &
\(\begin{gathered}2.9273409933096237\ldots\\\times10^{275}\end{gathered}\) \\
\end{longtable}
}

For clarity, the one-coordinate and rectangular-volume benchmarks are
the literal quantities \[
 \begin{aligned}
 C_b={}&1+\left(1+\left\lfloor\frac{2b-4}{9}\right\rfloor\right)
          \left(\frac{24}{19}+\frac{192}{145}\right)
       +\left(1+\left\lfloor\frac{2b-7}{9}\right\rfloor\right)\frac{12288}{9217},\\
 D_b={}&1+\frac{(2b-4)^7}{7!\,2^{11}3^{28}}
 +\frac{(2b-4)^{13}}{13!\,1269760\,3^{91}}
 +\frac{(2b-7)^{13}}{13!\,1310720\,3^{91}}.
 \end{aligned}
 \tag{C.earlier}
\] The affine comparison and the rectangular simplex bound give these
weaker benchmarks by retaining their indicated blocks and leading
ceilings. The definition of \(E_b\) in (C.E) retains each earlier
layer's sharper coefficient. The full completed family contains those
rectangular blocks: their original prefixes have zero height correction
and unchanged budgets. None of these symbols is redefined to mean the
larger completed family. The exact counts and rational evaluations
accompany the computational evidence.

\paragraph{Domain and root clocks}\label{domain-and-root-clocks}

The canonical block-count upper bound is \[
 J_{\rm up}=1+
 2^6Q_7(\lfloor67108860/3\rfloor)+
 2^{42}Q_{43}(\lfloor67108860/3\rfloor)+
 2^{13}Q_{14}(\lfloor67108857/3\rfloor).
\] The exact scalar check is \[
 4J_{\rm up}<3\cdot2^{916}.
 \tag{C.countguard}
\] Equations (C.master)--(C.domain) therefore give \[
 0<\mathfrak A_bW_*<W_{\mathcal F}^{\rm joint}
 <2^{916-4b}=2^{-134216812}<2^{-4096}.
 \tag{C.domainguard}
\] The feasible constant vector supplies this upper bound for the
allocation minimum.

The large relative factor has a separate absolute scale. All retained
mass bounds are at most \(W/\mu\), including (D.refinedmass), so \[
 c_{\rm comp}(W)\le\frac{32}{225}(e^{9W/4}-1)\le\frac{16}{25}W<W
 \qquad(0<W\le2^{-4096}),
\] using \(e^z-1\le z/(1-z)\le2z\) for \(0\le z\le1/2\). Thus the
strengthened \textbf{certified formula itself} remains smaller than
\(2^{-134216812}\). The displayed power is a small-score domain
condition, not an evaluation of the absolute density formula. The
further level loss is quantified for the named formulas in
(Q.formulascale) and (Q.refinedscale). Neither statement bounds the
actual convergence density from above.

The ordinary root-clock excess over the indexed baseline root \(R_s\),
whose clock is \(2s+1\), is \[
 e(y)+\tau_1(y)-2d=
 \begin{cases}18,&y=101,\\111,&y=193,\\36,&y=12289.\end{cases}
\] The baseline block is retained, and every seed's zero block is
retained. Thus the largest root is exactly the largest baseline root,
and the largest root clock is exactly the old maximum plus 111. None of
the quotient vectors, residue choices, prefix lengths, or height
corrections changes these formulas.

\paragraph{Consequence for the density
formula}\label{consequence-for-the-density-formula}

Apply (D.finitepool) to the completed family with target one, and apply
(Q.cubicscore) directly to the pairs \((W_*,\mathfrak A_bW_*)\),
\((E_bW_*,\mathfrak A_bW_*)\), and
\((\mathfrak A_bW_*,W_{\mathcal F}^{\rm joint})\). Their hypotheses
follow from (C.domainguard), (C.numericguards), and positivity of
\(E_b\). With the constants named in (I.constants), this proves
(I.rootdensity). For every \(c>c_0\), \[
 \begin{aligned}
 \underline d(\mathcal G_c)
 &\ge c_{\rm FM}(W_{\mathcal F}^{\rm joint})
 >c_{\rm FM}(\mathfrak A_bW_*)
 >2.50\times10^{826}\,c_{\rm FM}(W_*),\\
 c_{\rm FM}(\mathfrak A_bW_*)
 &>2.01\times10^{697}\,c_{\rm FM}(E_bW_*).
 \end{aligned}
 \tag{C.densitygain}
\] These compare certified lower-bound formulas at the same analytic
envelope and moment tables. They do not compare actual densities or
evaluate the absolute optimized constant. The second line follows from
the literal score pair, not division of independent lower bounds. The
primary quantitative improvement of this appendix is the score guarantee
(C.master).

Within these three fixed prefixes and incoming budgets, replacing every
selected count and every reciprocal coefficient by its allowed upper
bound changes the additive comparison factor by at most \[
 \frac{1+(4/3)(J_{\rm up}-1)}{\mathfrak A_b}
 =1.1989376587603659\ldots<1.199.
 \tag{C.localceiling}
\] Every block coefficient exceeds \(3/4\), so each contributes less
than \(4/3\), and (C.blockcount) bounds the number. This bounds that
additive coefficient comparison only. It does not bound the shared
allocation minimum, other seeds, or a changed height geometry.

The combined refined bound is
\(\underline d(\mathcal G_c)\ge c_{\rm comp}(W_{\mathcal F}^{\rm joint})\)
for every \(c>c_0\), by (D.finitepool). Equation (Q.sixteengain) makes
it strictly larger than the pure-fractional bound displayed here. The
cubic multipliers in (C.densitygain) retain their named \(c_{\rm FM}\)
meaning; (Q.sixteencubic) supplies the corresponding comparison for
\(c_{{\rm FM},16}\), not for \(c_{\rm comp}\).

\subsubsection{C.8. A shared-allocation example: the 101
block}\label{c.8.-a-shared-allocation-example-the-101-block}

There is a strict gain beyond summing separate minima even before the
valuation extension. For the base block \[
 M_s=\frac{101}{128}R_s-\frac9{128},
 \qquad
 \phi(r)=128^{-1}(101r-9)\pmod{3^q},
\] the affine permutation sends the baseline root residue to the new
one. Writing \(\alpha=101/128\), the valuation identity gives \[
 \phi^k(r)-r=(\alpha^k-1)(r+1/3),\qquad
 \nu_3(\phi^k(r)-r)=2+\nu_3(k)
 \quad(k\ge1).
 \tag{C.101orbits}
\] Indeed \(\nu_3(\alpha-1)=3\); cubing a unit congruent to one modulo
three raises the valuation of its difference from one by one, and an
exponent prime to three preserves it. Also \(\nu_3(r+1/3)=-1\) for every
integer \(r\). Thus, for \(q\ge3\), every unit orbit has length
\(3^{q-2}\).

For \(q\ge4\), \(0<p\le1\), both separate allocation minima uniquely
fill the largest roots first, to the common cap \(B_q=(2/3)2^q\), with
at most one partial entry. This follows by transferring mass from a
larger reciprocal cost to a smaller one; all costs are distinct. Their
minimizing index vectors therefore agree. A common residue-labeled
minimizer would have to be \(\phi\)-invariant. Its nonempty support has
size \[
 \left\lceil\frac{K_qp}{B_q}\right\rceil
 \le \left\lceil(3/2)^q\right\rceil<3^{q-2}.
\] For the last inequality, \((3/2)^q/3^{q-2}=9/2^q\le9/16\) and
\(3^{q-2}\ge9\). Such a support cannot contain a whole orbit. By
(R.jointdominance), \[
 W_{\{R,M\}}^{\rm joint}(q,p)>W(q,p)+W_{101}(q,p)
 >(1+128/101)W(q,p).
 \tag{C.strict101}
\] No invariance of \(g_N\) under \(\phi\) is used. The strict
conclusion excludes \(p=0\); at \(q=1,2\) the affine map is the
identity. This argument supplies strictness without a numerical lower
bound on the extra shared-allocation gap.

\subsubsection{C.9. Limits at fixed
height}\label{c.9.-limits-at-fixed-height}

The completed construction remains in a specific height geometry. Put
\(X=16^b\), with the canonical \(b=2^{25}\). Its affine blocks have \[
 M_s=4^{s-H}n+\frac{4^{s-H}-1}{3},\qquad
 X\le n\le R_H=\frac{4X-1}{3}.
\] To preserve exactly the baseline unit index set, one requires
\(n\equiv2\pmod3\), since \(H\equiv2\pmod3\). For an odd \(n\) in this
interval, the next odd value is below \(X\) exactly when
\(\nu_2(3n+1)\ge2\): valuation one gives a value exceeding \(X\), while
valuation at least two gives a value at most \(X\), with equality
impossible for an odd output. Hence \(n\equiv1\pmod4\). As
\(X\equiv4\pmod{36}\), the exact list satisfying these structural
conditions is \[
 n=X+1+12j,\quad 0\le j\le\frac{X-4}{36},
 \qquad J_{\rm struct}=\frac{X+32}{36}.
 \tag{C.structuralcount}
\] This counts candidates. Convergence and the remaining
trajectory-height conditions still require certificates. Distinct seed
descriptions cannot be counted twice if they give the same \(n\).

There is a separate upper bound on the score obtainable within this
geometry. For \(J\ge1\) distinct such complete blocks, put
\(K=K_q=2\cdot3^{q-1}\) and \(\ell=\lfloor K/(2J)\rfloor\). Remove the
\(\ell\) smallest-index roots from every block and exclude all their
residue classes. At least \(K/2\) residues remain, and every root at a
remaining residue is at least \(X4^\ell\). Assign total mass \(KP\)
uniformly to the remaining residues. Its entries are at most
\(2P\le2\le B_q\), so it is feasible for (R.jointscore). Therefore \[
 W_{\mathcal F}^{\rm joint}
 \le \frac{KPJ}{X}\,4^{-\ell}.
 \tag{C.geometryceiling}
\] At the canonical level, \(N\ge17\): \(V_N\le1\) cannot hold at
\(N=16\), since \(t\ge4b\), \(\lambda>1/4\), and \(V_{16}>2^{4b-32}>1\).
Consequently \(q\ge17b\ge16b\), \(K\ge2^q\ge X^4\), and
\(J\le J_{\rm struct}\le X\). It follows that \[
 \ell\ge K/(4X)\ge2^{12b-2},\qquad
 K\le\ell^2\le2^\ell,\qquad
 W_{\mathcal F}^{\rm joint}
 \le2^{-\ell}\le2^{-\,2^{402653182}}.
 \tag{C.fixedceiling}
\] The floor costs at most a factor two, and \(\ell\ge\sqrt K\), since
\(K\ge X^4\ge16X^2\). The integer inequality \(\ell^2\le2^\ell\) holds
for \(\ell\ge4\). This bounds the stated mean-and-capacity allocation
certificate. Since \(c_{\rm comp}(W)<W\) in the small-score domain, it
also bounds that formula. It places no upper bound on the actual density
of convergent integers. Other height geometries or stronger information
about the reference marks are outside this counting ceiling.

\subsection{Appendix D. Further consequences of the reference-law
estimates}\label{appendix_reference_consequences}

This appendix records consequences of the reference-law estimates beyond
the three branches used in the explicit density recipe
(D.densityrecipe). Convex-order inequalities propagate the whole
concentration profile, whose finite allocation problem gives
(D.profiledensity). Projectivity and summable mixing also give bounded
relative entropy (F.entropybound). These results require no change to
the root or counting constructions; a strict numerical improvement from
the profile remains unproved.

The notation is inherited from Sections 9 and 10: \(f_n\) has mean one
on \(G_n\), \(H_m\) has mean \(\mu=8/9\), and \(L=2\log2\) is the
limiting capacity coefficient. In Section D.2, \(W\) is a source-family
score in the range of (D.mass), and \(p_m=(W-\kappa\epsilon_m)_+\) is
its coarse marked-mass bound. The symbols \(D_s(n)\) and \(r_s\) in
Section D.3 denote divergence and its rate; they are unrelated to the
seed-prefix depth \(D\) in Appendix C.

\subsubsection{D.1. Convex-order inequalities for the reference density
and fan}\label{appendix_convex}

The affine mixture (F.mixture), which proves the moment inequality
(F.inheritance), also permits a general convex test.

\textbf{Proposition D.1 (convex-order inequality).} For every finite
convex function \(\Phi:[0,\infty)\to\mathbb R\) and integers
\(u,v\ge0\), \[
 \langle\Phi(f_{u+v})\rangle_{u+v}
 \le\frac1{3^{u+v}}\sum_{x\in G_u}\sum_{y\in G_v}
                 \Phi(f_u(x)f_v(y)).                 \tag{F.convex}
\]

\emph{Proof.} Fix \(y\) in (F.mixture). If \(f_v(y)>0\), divide its
coefficients by their sum \(f_v(y)\) and apply Jensen to the convex
function \(z\mapsto\Phi(f_v(y)z)\). Averaging over the affine
permutations of \(G_u\) gives \[
 3^{-u}\sum_{z\in G_u}\Phi(f_{u+v}(y+3^vz))
 \le3^{-u}\sum_{x\in G_u}\Phi(f_v(y)f_u(x)).
\] If \(f_v(y)=0\), both sides equal \(\Phi(0)\). Average over \(y\).
The countable mixture can be grouped by the finitely many values of
\(f_u\), so ordinary finite Jensen suffices. A zero-length block gives
equality. \(\square\)

Both compared distributions have mean one. Thus (F.convex) is a
convex-order bound: every convex test has no larger average for the
combined law than for the product of the two independent finite-table
variables. Moment inheritance is its power-function specialization. The
positive-part tests used in (D.hinge) will retain more of the upper tail
than one power moment.

The same mixture gives the version needed for the whole fan: \[
 \langle\Phi(H_{u+v})\rangle_{u+v}
 \le\frac1{3^{u+v}}\sum_{x\in G_u}\sum_{y\in G_v}
                   \Phi(f_u(x)H_v(y)).               \tag{F.convexfan}
\] To prove this, split \(f_{u+v+1}\) into a prefix of length \(u\) and
a suffix of length \(v+1\). In the fiberwise proof of (F.convex),
restrict the suffix residue to the \(2\bmod3\) coset and replace the
test by \(z\mapsto\Phi(4z/9)\). The bijections \(\phi_{u+v}\) and
\(\phi_v\) turn the two sides into (F.convexfan). The suffix coset has
\(3^v\) elements, giving the displayed normalization. This also covers
\(v=0\), for which the suffix has length one and \(H_0=8/9\). Both sides
have mean \(8/9\). Repeated application therefore bounds convex tests by
product distributions; it need not recover the exact distribution of
\(H_{u+v}\).

\subsubsection{D.2. The full concentration profile and optimal residue
allocation}\label{appendix_profiles}

The moment-to-mass estimate (D.generalp) is one way to use residue
capacity. The following finite optimization records the strongest bound
obtained from the whole marker distribution and that capacity alone.

\textbf{Proposition D.2 (optimal capacity bound).} Fix \(m\ge2\), put
\(Q=3^m\), and let \(0\le p\le L\mu\). Define \[
 \mathcal C_m(p)=
 \min\left\{\sum_{r\in G_m}w_r:
      0\le w_r\le L/Q,\quad
      \sum_{r\in G_m}w_rH_m(r)\ge p\right\}.
                                                        \tag{D.allocation}
\] Then \[
 \mathcal C_m(p)=
 \sup_{t>0}
 \frac{\bigl[p-L\langle(H_m-t)_+\rangle_m\bigr]_+}{t},
 \qquad 0\le\mathcal C_m(p)\le p/\mu.                 \tag{D.hinge}
\]

\emph{Proof.} Put \(h_r=H_m(r)\) and \(c=L/Q\). For every admissible
allocation and \(t>0\), \[
 p\le\sum_rw_rh_r
 \le t\sum_rw_r+c\sum_r(h_r-t)_+.
\] This proves the lower bound by the displayed supremum. To attain it
when \(p>0\), order the entries as \(h_1\ge\cdots\ge h_Q\) and let \(j\)
be the least index with \(c\sum_{i\le j}h_i\ge p\). Feasibility follows
from \(c\sum_i h_i=L\mu\), and \(h_j>0\). Fill the first \(j-1\) entries
to capacity, allocate \((p-c\sum_{i<j}h_i)/h_j\) at entry \(j\), and
leave the others empty. The mass is \[
 c(j-1)+\frac{p-c\sum_{i<j}h_i}{h_j}.
\] Choosing \(t=h_j\) in (D.hinge) gives exactly this number, including
ties. Thus there is an optimizer with at most one partially occupied
entry. At \(p=0\), both sides are zero. The uniform allocation
\(w_r=p/(Q\mu)\) is feasible and has mass \(p/\mu\), proving the upper
bound. \(\square\)

For any finite set \(\mathcal S\subset(1,\infty)\) of orders with valid
moment ceilings, the allocation optimum dominates all their capacity
lower bounds simultaneously: \[
 \max\bigl(\{u_m^{\rm comp}(W)\}\cup
            \{v_{s,m}(W):s\in\mathcal S\}\bigr)
 \le\mathcal C_m(p_m)\le W/\mu.                     \tag{D.profiledominates}
\] The zero-residual case is immediate. Otherwise apply (D.capacity),
(D.generalp), and (D.complementexplicit) to an allocation attaining
\(\mathcal C_m(p_m)\). Its mass is at most \(p_m/\mu\le W/\mu<L/2\), so
the centered inverse uses exactly the increasing branch justified in
(D.inverse). Hölder gives each other branch. There is no implied
ordering of the bounds as \(s\) decreases. For example, for a constant
marker one, capacity coefficient one and residual mass \(1/2\), the
order \(2,3/2,5/4\) bounds are respectively \(1/4,1/8,1/32\).

The feasible range is exact. At \(p=L\mu\), all positive-marker entries
may be filled and zero-marker entries left empty. If \(p>L\mu\), no
allocation is feasible, and the hinge supremum is infinite as
\(t\downarrow0\). Optimality here concerns the residue-capacity
constraints, not realization of an optimizing allocation by integer
orbits.

For actual finite source families the coefficient is
\(T_X=T_{X,3^m,R_X}\), not \(L\). If \(p_X\ge0\) is a guaranteed coarse
marked mass at that cutoff, the correct finite inequality is \[
 U_X\ge
 \frac{\bigl[p_X-T_X\langle(H_m-t)_+\rangle_m\bigr]_+}{t}.
                                                        \tag{D.finitehinge}
\] For fixed \(m\), any strict lower bound below \(\mathcal C_m(p_m)\)
can be witnessed by one fixed threshold \(t>0\). First choose that
threshold, then a sufficiently small fixed graft tolerance, then a
cutoff beyond which \(T_X\) and the coarse error bound have their
required accuracy. This proves the analogue of (D.mass) with
\(\mathcal C_m(p_m)\) in place of \(u_m(W)\). Its radial domain follows
from \(\mathcal C_m(p_m)\le W/\mu\). Consequently (D.radial) also gives
the valid fixed-level bound \[
 \underline d(\mathcal G_c)\ge\mathcal D(\mathcal C_m(p_m)).
                                                        \tag{D.profiledensity}
\] Only a fixed threshold is needed before the cutoff limit.

The functions \(z\mapsto(z-t)_+\) are increasing and convex. Thus
(F.convexfan), and finite pointwise upper tables with directed rounding,
can supply upper bounds for their averages. General convex tests need
not be increasing and cannot automatically use such upper tables. An
efficient representation of these propagated profiles would permit
quantitative comparison with the explicit bound \(c_{\rm comp}\) and the
exact two-sided inverse in (D.twosidedcapacity).

\subsubsection{D.3. Rényi divergence rates and bounded relative
entropy}\label{appendix_entropy}

For \(s>1\) define the Rényi divergence from the uniform law, with
relative entropy at order one, by \[
 D_s(n)=\frac{\log M_s(n)}{s-1},\qquad
 D_1(n)=\langle f_n\log f_n\rangle_n,
 \quad 0\log0:=0.
\] These are normalized using the mean-one density \(f_n\).

\textbf{Proposition D.3 (rates justified by inheritance).} For every
\(s\ge1\), \[
 r_s:=\lim_{n\to\infty}\frac{D_s(n)}n
     =\inf_{n\ge1}\frac{D_s(n)}n\ge0.               \tag{F.divergencerate}
\] The rates are nondecreasing in \(s\), and
\(\lim_{s\downarrow1}r_s=r_1\). For a fixed \(s>1\), if a block length
\(\ell\ge1\) has certificates \(M_s(j)\le B_j\) for \(0\le j\le\ell\),
with \(B_0=1\), then \[
 D_s(n)\le n\bar r_s+O_{s,\ell}(1),\qquad
 \bar r_s=\frac{\log B_\ell}{(s-1)\ell}\ge r_s.
                                                        \tag{F.blockrate}
\] The implicit constant here also depends on the fixed finite
certificates.

\emph{Proof.} For \(s>1\), (F.inheritance) makes \(D_s\) subadditive;
Jensen gives nonnegativity. Finite-level differentiation at order one
gives \(D_s(n)\to D_1(n)\), including zero entries by continuity. Taking
this limit in subadditivity proves it also for \(D_1\). For any
nonnegative subadditive sequence \(a_n\), write \(n=k\ell+j\),
\(0\le j<\ell\). Then \(a_n\le ka_\ell+a_j\), so
\(\limsup a_n/n\le a_\ell/\ell\). Taking the infimum over \(\ell\) and
using the opposite bound from the definition of the infimum proves
(F.divergencerate). The same division into blocks using
\(\log B_j/(s-1)\) proves (F.blockrate).

For a finite mean-one density, Hölder makes
\(s\mapsto\log\langle f^s\rangle\) convex. Its value at one is zero, so
its secant slope from one, \(D_s\), is nondecreasing. Thus \(r_s\) is
nondecreasing, and the two infima commute: \[
 \inf_{s>1}r_s
 =\inf_{s>1}\inf_{n\ge1}\frac{D_s(n)}n
 =\inf_{n\ge1}\inf_{s>1}\frac{D_s(n)}n=r_1.
\] This proves the order-one limit. \(\square\)

For a fixed \(s>1\), subadditivity gives \(D_s(n)=nr_s+o(n)\); by itself
it does not upgrade that remainder to \(O(1)\) at the true rate. The
block rate \(\bar r_s\) is a certified upper bound. At order one,
projectivity and the summable mixing envelope give more.

\textbf{Proposition D.4 (bounded order-one divergence).} For every
\(n\ge2\), \[
 0\le D_1(n)-D_1(n-1)\le\min\{\log3,\epsilon_{n-1}\}.             \tag{F.entropyincrement}
\] Consequently \(D_1(n)\) increases to a finite limit \(D_1^\infty\),
and \[
 \begin{split}
 \sup_{n\ge0}D_1(n)=D_1^\infty
 &\le\frac23\log2+
       \sum_{j\ge1}\min\{\log3,C_6j^{-2314/25}\}<\infty,\\
 0\le D_1^\infty-D_1(n)&\le\sum_{j\ge n}\min\{\log3,\epsilon_j\}
       \qquad(n\ge1),\\
 r_1&=0,\qquad\lim_{s\downarrow1}r_s=0.
 \end{split}                                        \tag{F.entropybound}
\]

\emph{Proof.} Fix \(n\ge2\) and put \(g=f_{n-1}\circ\pi_{n,n-1}\). By
the projectivity following (T.law), \(g\) is the average of \(f_n\) on
each three-point fiber. Nonnegativity gives \(f_n=0\) on a zero-\(g\)
fiber, and \(0\le f_n/g\le3\) on every other fiber.

For \(0\le u\le3\), define \(\phi(u)=u\log u-u+1\), with \(0\log0=0\).
Convexity and its minimum at one give \(\phi(u)\ge0\). If \(u\le1\),
then \(u\log u\le0\), so \(\phi(u)\le1-u\). If \(1\le u\le3\), its chord
from one to three gives \[
 \phi(u)\le\frac{3\log3-2}{2}(u-1)\le u-1.
\] Here \(\log3=(\log_2 3)\log2<(8/5)(7/10)=28/25<4/3\), using the
elementary logarithmic inequalities already established in the
construction. Thus \(0\le\phi(u)\le|u-1|\) on the whole interval.

On each nonzero fiber, the sum of \(f_n-g\) is zero and \(\log g\) is
constant. These facts cancel the linear and \(\log g\) terms in the
entropy difference, giving \[
 D_1(n)-D_1(n-1)
 =\langle g\phi(f_n/g)\rangle_n
 \le\langle|f_n-g|\rangle_n\le\epsilon_{n-1}.
\] The integrand is defined as zero on zero-\(g\) fibers. Its
nonnegativity proves the lower bound; the last inequality is precisely
the unhalved bound (T.mix). The same fiber cancellation also writes the
increment as \(\langle f_n\log(f_n/g)\rangle_n\). Since \(f_n/g\le3\)
wherever \(f_n>0\) and \(\langle f_n\rangle_n=1\), this is at most
\(\log3\), proving (F.entropyincrement).

At level zero \(f_0=1\), while the even and odd geometric letters give
\(f_1(0)=0,f_1(1)=1,f_1(2)=2\). Hence \(D_1(0)=0\) and
\(D_1(1)=(2/3)\log2\). Summing (F.entropyincrement) and using
(M.envelope) proves boundedness, since \(2314/25>1\). Summing from
\(n+1\) onward gives the stated tail. Boundedness gives \(r_1=0\), and
(F.divergencerate) gives the right-hand limit in the order \(s\).
\(\square\)

For scale, the following values are certified to round to four decimal
places; the complete record covers every \(0\le n\le16\).

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}lrrrrrr@{}}
\toprule\noalign{}
\(n\) & 1 & 2 & 4 & 8 & 12 & 16 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(D_1(n)\) & 0.4621 & 0.6304 & 0.8240 & 1.0087 & 1.1008 & 1.1544 \\
\(D_1(n)/n\) & 0.4621 & 0.3152 & 0.2060 & 0.1261 & 0.0917 & 0.0721 \\
\end{longtable}
}

These are finite-level values, not an estimate of \(D_1^\infty\). The
comparison \(\bar r_{3/2}=(\log b_{12})/6\approx0.1247\) is a certified
block-rate upper bound from (F.blockrate), not an identified value of
\(r_{3/2}\). The proof identifies \(r_1=0\).

The computation uses positive upper arrays as in
\hyperref[chapter09]{Section 9}, rather than treating their rounded
entries as the exact law. For an upper density \(h\ge f_n\), put
\(\eta=\langle h\rangle_n-1\), \(B=\max h\), and
\(T=\langle h\log h\rangle_n\). For \(0<\eta<1\), \[
 T-\eta(\log B+1)\le D_1(n)\le T-\eta\log\eta.
                                                        \tag{F.entropyrounding}
\] Indeed, with \(d=h-f_n\ge0\), the identity
\(h\log h-f_n\log f_n=d\log h+f_n\log(h/f_n)\) and \(\log(1+x)\le x\)
bound this difference above by \(d(\log B+1)\) and below by \(d\log d\).
Zero entries are interpreted by continuity. Averaging and convexity of
\(d\log d\) prove the two bounds; at \(\eta=0\), \(h=f_n\). Rational
logarithm enclosures and this correction give intervals of width less
than \(1.3\times10^{-7}\) for the displayed entropies. The archive
contains the rational interval endpoints determining the displayed
rounding.

The tail estimate concerns convergence as the level \(n\) increases. It
gives no quantitative rate as \(s\downarrow1\), no conclusion \(r_s=0\)
at a fixed \(s>1\), and no polynomial moment bound at orders \(3/2\) or
\(2\). Nor does it improve the optimized density constant without a
further quantitative capacity comparison. For the fan, whose mean is
\(\mu=8/9\), divergence is computed from \(H_m/\mu\). The capacity
branches retain their residual-mass powers and capacity coefficient.

\subsection{Appendix E. Primitive decay from the original pair
process}\label{appendix_primitive_local}

We prove an explicit primitive Fourier-decay estimate for the reference
law. The argument uses the pairing and separated-triangle method of Tao
{[}1, Section 7{]} and its quantitative development in {[}3{]}. Working
directly with the original pair process gives an exact binomial
first-passage law. Its exponential moment yields a linear vertical
window and the degree-four recurrence used to specify the coefficient.

\subsubsection{E.1. Primitive Fourier decay and its
coefficient}\label{e.1.-primitive-fourier-decay-and-its-coefficient}

Let independent positive integers \(K_i\) satisfy \(\Pr(K_i=a)=2^{-a}\),
and put \[
 X_n=\sum_{i=1}^n3^{i-1}2^{-(K_1+\cdots+K_i)}\pmod{3^n},
 \qquad F_n(\xi)=\mathbb E e^{2\pi i\xi X_n/3^n}.
                                                               \tag{E.law}
\] This is (T.law), with the unnormalized positive Fourier convention of
Section 6. All inverse powers of two are taken in the indicated residue
ring.

For a positive integer \(B\), define \[
 \epsilon=2^{-78},\quad d=\epsilon^2/2,\quad
 \eta=d/(32B),\quad \delta=(16\cdot10^B)^{-1},
\] \[
 K=16(B+1)/\epsilon^2,\quad R=4(K+16(B+1))+1,
 \quad A=64/\delta,\quad H=2^{17}A^2/\delta.
\] The symbols \(K,R,A,H\) in this appendix are local parameters; in
particular \(K\) is not a valuation letter \(K_i\). They are positive
integers. Set \[
 u(p)=H(p+1)^4,\qquad v_0=K,\qquad
 v_{i+1}=v_i+u(v_i)+K+2\quad(0\le i<R),
\] \[
 P=v_R+K+2,\qquad Z=128A(P+1)^2/\delta,
\] \[
 M=\left\lceil\max\left\{
 64B/d,\ 20(P+1),\ (2560(B+1))^2,\ Z^2/\eta,\ 4096
 \right\}\right\rceil,\qquad C_B^{\rm loc}=(3M)^B.   \tag{E.recipe}
\] This is a finite integer recipe fixed before the level and frequency.

\textbf{Theorem E.1 (local primitive decay).} For every positive integer
\(B\), every \(n\ge1\), and every \(\xi\) with \(3\nmid\xi\), \[
 |F_n(\xi)|\le C_B^{\rm loc}n^{-B}.                 \tag{E.primitive}
\] For real requested order \(b>0\), the integer order
\(B=\lceil b\rceil\) supplies the same assertion with \(n^{-b}\). We
prove the theorem below.

\subsubsection{E.2. Pairing and the discounted
process}\label{e.2.-pairing-and-the-discounted-process}

Fix \(n,\xi\) as in the theorem and let \(N=\lfloor n/2\rfloor\). The
case \(n=1\) follows from \(|F_n|\le1\); assume \(n\ge2\). Put
\(B_j=K_{2j-1}+K_{2j}\) and \(S_j=B_1+\cdots+B_j\), with \(S_0=0\). Then
\[
 \Pr(B_j=b)=(b-1)2^{-b}\quad(b\ge2).
\] Conditional on a pair sum \(b\), its first letter is uniform on
\(1,\ldots,b-1\). The contribution of that pair, after \(j\) preceding
pairs and total valuation \(l\), is \[
 3^{2j}2^{-l}\bigl(2^{-a}+3\,2^{-b}\bigr).
\] The conditional character is a unit-modulus factor times
\((b-1)^{-1}\sum_{a=1}^{b-1}e_{3^n}(\xi3^{2j}2^{-(l+a)})\). Its modulus
is at most one. When \(b=3\), that modulus is \(\cos(\pi\theta(j,l))\),
where \[
 \theta(j,l)=\operatorname{bal}\left(
 \frac{\xi3^{2j}2^{-(l+2)}}{3^n}\right)\in(-1/2,1/2]
 \quad(0\le j<N,\ l\in\mathbb Z).                 \tag{E.phase}
\] Here \(\operatorname{bal}\) selects the balanced representative
modulo one. Call a point black if \(|\theta|\le\epsilon\), and white
otherwise. Since \(1-\cos(\pi t)\ge2t^2\) for \(|t|\le1/2\), the pair
factor at a white state is at most \(1-2\epsilon^2\) when the next pair
sum is three.

Given the pair sums, different first-letter choices are independent, and
the state of each pair depends only on earlier pair sums. Multiplying
these conditional bounds and bounding a possible last odd letter by one
gives \[
 |F_n(\xi)|\le U(0,0),
\] where \(U(j,l)\) is the expectation, from that state, of the product
up to column \(N\) of \[
 (1-2\epsilon^2)^{\mathbf1_W(j+t,l+S_t)
                             \mathbf1_{\{B_{t+1}=3\}}}.         \tag{E.kill}
\] Set \(U=1\) at and beyond \(N\); in particular \(0\le U\le1\). At a
white state the one-step kernel has total mass
\(1-\tfrac14(2\epsilon^2)=1-d\). For products of the discount factors we
use \((1-2\epsilon^2)^k\le e^{-2\epsilon^2 k}\).

\subsubsection{E.3. Black triangles and
separation}\label{e.3.-black-triangles-and-separation}

\textbf{Lemma E.2 (geometry).} The black lattice points are partitioned
into triangles \[
 \Delta=\{(j,l):j\ge j_0,\ l\le l_0,
       (j-j_0)\log9+(l_0-l)\log2\le t\},             \tag{E.triangle}
\] with integer corners \((j_0,l_0)\), \(j_0\ge0\), and \(t\ge0\). Every
triangle lies in \(j\le N-16\). Every lattice point in the state space
\(0\le j<N\), outside a triangle but within distance sixteen of it, is
white. Here distance is Euclidean distance to the triangle's lattice
points. Distinct triangles have disjoint lattice points.

\emph{Proof.} The exact phase relations are \[
 \theta(j+1,l)=9\theta(j,l)\pmod1,\qquad
 \theta(j,l-1)=2\theta(j,l)\pmod1.                   \tag{E.phase-steps}
\] Call a point weakly black if its phase has modulus at most \(1/100\).
Three elementary implications will be used. A weakly black point with a
black east or south neighbor is black, since multiplication by nine or
two does not wrap at that size. If east and south neighbors are weakly
black, the identity
\(\theta=\theta_{\rm east}-4\theta_{\rm south}\pmod1\) first bounds the
parent by \(5/100\); its doubled phase then equals the south phase as a
real number and bounds it by \(1/200\). If west and south neighbors are
weakly black, the west relation first bounds the parent by \(9/100\);
doubling again bounds it by \(1/200\).

Starting from a black point \((j,l)\), move up along its black run to
the last black point \((j,l_0)\), then left along the black row to its
first black point \((j_0,l_0)\), possibly at \(j_0=0\). The upward run
is finite: otherwise its nonzero phase would halve indefinitely,
contradicting its minimum modulus \(3^{-(n-2j)}\). Write
\(|\theta(j_0,l_0)|=\epsilon e^{-t}\). Multiplication along the known
black row and column does not wrap, so the starting point belongs to
(E.triangle). The same multiplication formula makes every lattice point
in that triangle black.

For the collar put \(r=16\). All amplifications below are at most
\(18^{r+1}\), and \(100\cdot18^{17}<2^{78}\). Thus they carry a phase of
modulus at most \(\epsilon\) to one of modulus less than \(1/100\). For
a point southeast of the corner and within distance \(r\), its excess
logarithmic weight over the triangle is at most \(r(\log9+\log2)\).
Outside the triangle its phase is therefore strictly between
\(\epsilon\) and \(1/100\), with no wraparound; it is white.

For a northeast point \((j',l')\) with \(l_0<l'\le l_0+r\), suppose it
were black. Multiply down to height \(l_0+1\). Propagate weak blackness
left to column \(j\) using east and south neighbors if \(j'\ge j\), or
right using west and south neighbors if \(j'<j\). The necessary lower
row inside the triangle is black. Beyond its last top-row column it is
still weakly black: at most sixteen additional east steps give modulus
at most \(\epsilon9^{16}<2^{-27}<1/100\). The resulting weakly black
point \((j,l_0+1)\), with black south neighbor, is black, contradicting
the choice of \(l_0\).

For a point west of the corner, \(j_0-r\le j'<j_0\), suppose it were
black. Amplify east to column \(j_0-1\). If \(l'\ge l_0\), amplify down
to \(l_0\); if \(l'<l_0\), propagate weak blackness upward using east
and south neighbors. The east column is weakly black throughout the
required range because \((l_0-l')\log2\le t+r\log2\). The point
\((j_0-1,l_0)\) is weakly black and has a black east neighbor, so is
black, contradicting the choice of \(j_0\). There is no west case when
\(j_0=0\). These cases prove the collar.

Each lattice triangle is connected to its corner by north and west unit
steps. Two intersecting lattice triangles must have the same lattice
set: a path from an intersection to a point in their difference would
cross the white collar. They then have the same extreme corner and, by
its phase, the same \(t\). This gives the asserted partition. Finally
the corner phase is at least \(3^{-(n-2j_0)}\), whence \[
 j_0+t/\log9\le n/2+\log\epsilon/\log9.
\] Since \(9^{17}<2^{78}\), this places the whole triangle before
\(j=N-16\). \(\square\)

\subsubsection{E.4. First passage and white
exits}\label{e.4.-first-passage-and-white-exits}

For integer \(s\ge0\), let \(J_s=\min\{j\ge1:S_j>s\}\) and
\(H_s=S_{J_s}-s\). Realize each geometric letter as the waiting time for
one success of fair coin tosses. If \(T_s\) counts the successes in the
first \(s\) tosses, then \[
 T_s\sim\operatorname{Bin}(s,1/2),\qquad
 J_s=\lfloor T_s/2\rfloor+1.                        \tag{E.passage}
\] Conditional on \(T_s\), the overshoot waits for two more successes
when \(T_s\) is even and one when it is odd. Future tosses are
independent. Consequently, for integers \(j,h\ge1\), with out-of-range
binomial coefficients zero, \[
 \Pr(J_s=j,H_s=h)=2^{-s-h}
 \left[\binom{s}{2j-2}(h-1)+\binom{s}{2j-1}\right].  \tag{E.joint}
\] In particular \[
 J_s\le s/2+1,\quad \mathbb EH_s\le4,\quad
 \Pr(H_s>h)\le(h+1)2^{-h}.                          \tag{E.overshoot}
\] For \(s\ge1,a>0\), the variance \(s/4\) of \(T_s\) gives \[
 \Pr(|J_s-s/4|>a\sqrt{s}+1)\le(16a^2)^{-1},\qquad
 \sup_j\Pr(J_s=j)\le4/\sqrt{s}.                     \tag{E.passage-bounds}
\] For the atom bound, each atom is the sum of two binomial atoms. The
central estimate \(\binom{2k}{k}/4^k\le1/\sqrt{k+1}\) follows by
induction: its squared step is \((2k+1)^2(k+2)\le4(k+1)^3\), with
difference \(3k+2\). The odd case follows from the neighboring even
case, so one binomial atom is at most \(\sqrt{2/(s+1)}\), proving the
displayed bound.

For \(s\ge1\) and \(t\ge0\), we also use \[
 \Pr(T_s-s/2\ge t)\le e^{-2t^2/s}.                  \tag{E.binomial-tail}
\] Indeed its centered exponential moment is
\(\cosh(a/2)^s\le e^{sa^2/8}\), by integrating \(\tanh x\le x\);
exponential Markov with \(a=4t/s\) gives the claim.

Start at \((j,l)\) in a triangle with top \(l_0\), and set \(s=l_0-l\).
Except with probability \(e^{-8}\), \(J_s\le s/4+\sqrt{s}+1\); for
\(s=0\) this holds deterministically. The top right corner is at least
\(s\log2/\log9\) columns to the right of \(j\). Since
\(\log2/\log9>5/16\) and \(\sqrt{s}\le s/16+4\), the exit's horizontal
overshoot past the last top-row lattice point is less than six. Also
\(H_s\le8\) except with probability \(9/256\). On their intersection the
exit lies outside the triangle within distance ten, and is before \(N\).
Its collar makes it white. Thus \[
 \Pr\bigl((j+J_s,l_0+H_s)\text{ is white}\bigr)
 \ge1-e^{-8}-9/256>15/16.                           \tag{E.white-exit}
\]

\subsubsection{E.5. Long crossings and the degree-four
threshold}\label{e.5.-long-crossings-and-the-degree-four-threshold}

Observe the process \(p\ge0\) steps after that exit. Its position is
\((j+J_s+p,l_0+V_p)\), where \(V_p=H_s+B_{J_s+1}+\cdots+B_{J_s+p}\). For
\(1<z<2\), a geometric letter has moment \(z/(2-z)\). Conditional on the
parity at time \(s\), \(V_p\) is the sum of either \(2p+1\) or \(2p+2\)
fresh geometric letters. Hence \(\mathbb E(4/3)^{V_p}\le4^{p+1}\). With
\(Y=A(p+1)\), using \(\log(4/3)\ge1/4\), \(\log4<2\), \(A\ge32\) and
\(e^x\ge x^2/2\), we obtain \[
 \Pr(V_p>Y)\le e^{-(A/4-2)(p+1)}
 \le e^{-A(p+1)/8}
 \le\frac{128}{A^2(p+1)^2}\le\frac4{A(p+1)^2}.       \tag{E.vertical-tail}
\] Together with (E.passage-bounds), this puts the point in the
rectangle \[
 |x-(j+s/4+p)|\le W:=A(p+1)\sqrt{s}+1,
 \qquad l_0<y\le l_0+Y,
\] except with probability \(1/(16A^2(p+1)^2)+4/(A(p+1)^2)\). No
conditioning on the realized vertical coordinate is used.

Assume \(\sqrt{s}\ge Z\) and \(p<P\). The recipe implies
\(W,Y,p\le s/64\), \(Y\le W\) and \(W\le2A(p+1)\sqrt{s}\). The
horizontal range of the rectangle, even with \(Y\) subtracted at its
left end, lies in the old triangle's top segment: use
\(\log2/\log9-1/4>1/16\) for its right end.

Consider a different triangle of size \(t'\ge u=u(p)\) meeting the
rectangle at a lattice point \((x,y)\), with left column \(a\). Then
\(x-Y<a\le x\). Otherwise \((x-Y,l_0)\) would lie in both triangles:
moving left by \(Y\) saves \(Y\log9\) of weight and moving down costs at
most \(Y\log2\). Also \(a\) is in the old top segment. Let \(b'\) be the
lower endpoint of the new triangle's real vertical section at column
\(a\). Disjointness at the lattice point \((a,l_0)\) gives \(b'>l_0\).
Moving from \((x,y)\) to \((a,y)\) decreases the triangle weight, so
\(b'\le y\le l_0+Y\).

At the common integer height \(l_*=l_0+\lceil u/(2\log2)\rceil\), each
such triangle has a horizontal lattice interval starting at \(a\), of
length at least \(u/12\). Its top, at \(b'+t'/\log2\), is above \(l_*\).
Since \(u\ge4Y\log2\) and \(u\ge64\), the real section length is \[
 \frac{(l_*-b')\log2}{\log9}
 \ge\frac{u/2-Y\log2}{\log9}
 \ge\frac{u}{4\log9}>\frac{u}{10}.
\] Taking an integer part loses less than one, while \(u/10-1\ge u/12\).
These lattice intervals are disjoint, so their left columns are
separated by at least \(u/32\).

All such left columns lie in an interval of length at most \(2W+Y+2\).
Each makes at most \(Y+1\) columns of the rectangle bad, because
\(x-Y<a\le x\). Thus the total number of bad columns is at most \[
 (Y+1)\bigl(1+32(2W+Y+2)/u\bigr)\le2Y+320YW/u.
\] This is a deterministic set of columns covering the whole rectangle.
Apply the unconditional atom bound in (E.passage-bounds), then add the
rectangle error. Since \(u(p)=H(p+1)^4\), \[
 \Pr(\text{triangle size at }J_s+p\ge u(p))
 \le\frac{4/A+1/(16A^2)+2560A^2/H}{(p+1)^2}
       +\frac{8A(p+1)}{\sqrt{s}}.                  \tag{E.large-triangle}
\] Use \(\sum_{r\ge1}r^{-2}\le2\), \(\sum_{r=1}^P r\le(P+1)^2/2\) and
\(\sqrt{s}\ge Z\) to get \[
 \Pr(\exists p<P:\text{triangle size at }J_s+p\ge u(p))
 \le2(4/A+1/(16A^2)+2560A^2/H)+\delta/32<\delta.
                                                               \tag{E.large-union}
\]

\subsubsection{E.6. White visits and predictable
cancellation}\label{e.6.-white-visits-and-predictable-cancellation}

For this subsection extend all columns \(j\ge N\) as white. Write the
walk as \(z_t=(j+t,l+S_t)\). Define its first entry by
\(\sigma_1=\inf\{t\ge0:z_t\text{ is black}\}\). At an entry
\(\sigma_i<\infty\), let \(l_i\) be the top of its triangle and put \[
 \tau_i=\inf\{t>\sigma_i:l+S_t>l_i\},\qquad
 \sigma_{i+1}=\inf\{t\ge\tau_i:z_t\text{ is black}\},
\] with \(\inf\varnothing=\infty\). In particular, a black exit is the
next entry at that same time. The top \(l_i\) stays fixed during its
crossing. The gaps before the first entry and between each exit and the
next entry are white, and the exit times are strictly increasing.

By (E.white-exit) and the strong Markov property, the conditional
expectation of \(e^{-\mathbf1_{\{\text{white exit}\}}}\) at each entry
is at most \(1-(15/16)(1-e^{-1})\le3/4\). Iterating with the indicator
that the next entry exists gives \[
 \Pr(R\text{ entries before }P,\ \#\text{white states before }P<K)
 \le e^K(3/4)^{R-1}\le\delta.                       \tag{E.entries}
\] The iteration is valid even if entries cease: that path contributes
zero to the event of \(R\) entries. On the counted event, the first
\(R-1\) exit factors concern times before \(P\), and their white exits
are a subset of all white states. The final bound follows from
\(\log(4/3)\ge1/4\), so its logarithm is at most \(-16(B+1)\), whereas
\(\log(1/\delta)<4+3B\).

Now start immediately after the long crossing in E.5. Outside the event
(E.large-union), every triangle entered at time \(p<P\) has size less
than \(u(p)\). Its top is at distance less than \(u(p)/\log2<2u(p)\), so
is passed within \(u(p)+1\) pair steps. If fewer than \(K\) white states
occur, the initial gap and each later gap have length at most \(K\). The
recurrence defining \(v_i\) bounds successive entry and exit times.
Fewer than \(R\) entries with fewer than \(K\) whites cannot fill
\(P=v_R+K+2\) steps. The simultaneous quantifier over all \(p<P\) in
(E.large-union) includes the random entry times without another union
bound. Consequently \[
 \Pr(\#\text{white states in these }P\text{ steps}<K)\le2\delta.
\]

At each white state, the next pair sum is sampled freshly and equals
three with probability \(1/4\). The state is known before that sample.
The marks at the first \(K\) white states are therefore independent
Bernoulli \((1/4)\) variables; the white extension makes these sampling
times finite. Their lower-tail bound is \[
 \Pr(\text{fewer than }K/8\text{ marks among the first }K\text{ whites})
 \le e^{-K/32}\le\delta.
\] For completeness, the centered log moment of a Bernoulli variable has
second derivative at most \(1/4\); integrating twice gives an upper
bound \(a^2/8\). Exponential Markov at deviation \(K/8\) gives the
stated exponent. On \(K/8\) marked whites, the product in (E.kill) is at
most \(e^{-\epsilon^2 K/4}=e^{-4(B+1)}\le\delta\). We conclude that the
auxiliary product over the \(P\) post-exit steps obeys \[
 \mathbb E\prod_{p=0}^{P-1}
 (1-2\epsilon^2)^{\mathbf1_W(z_{J_s+p})
                  \mathbf1_{\{B_{J_s+p+1}=3\}}}
 \le4\delta=\frac1{4\cdot10^B}.                     \tag{E.postexit}
\]

\subsubsection{E.7. Weighted induction and the terminal
event}\label{e.7.-weighted-induction-and-the-terminal-event}

The function \(U(j,l)\) is periodic in \(l\), with period dividing
\(2\cdot3^{n-1}\). For \(0\le m\le N\), set \[
 D_m=\max_{N-m\le j\le N,\ l\bmod 2\cdot3^{n-1}}
                \max(N-j,1)^B U(j,l).
\] Then \(D_0=1\), and \(D_m\ge D_{m-1}\). We prove the reverse
inequality when \(M\le m\le N\). Only the new layer \(j=N-m\) needs
checking. Put \(D=D_{m-1}\ge1\); it bounds all strictly later states
with their displayed weights.

At a white state with remaining distance \(r\ge8B/d\) whose later states
are controlled by \(D\), the kernel mass \(1-d\) gives \[
 U(j',l')\le(1-d)D(r-1)^{-B}\le(1-d/2)Dr^{-B}.       \tag{E.white-bound}
\] Indeed \(\log(r/(r-1))\le2/r\) and \(e^{d/4}\le1+d/2\). This handles
a white state on the new layer.

For a black state let \(s\) be its vertical distance to the triangle's
top. If \(s\le\eta m\), stop at \(J_s\). Deterministically, \[
 J_s/m\le d/(32B),\quad m-J_s\ge m/2\ge8B/d,
 \quad(1-J_s/m)^{-B}\le1+d/8.
\] Here \(J_s\le\eta m/2+1\) and \(m\ge64B/d\). This includes \(s=0\),
where \(J_0=1\). Discard all factors before the stop. At white exits use
(E.white-bound), and elsewhere use the ordinary later-layer bound. By
(E.white-exit), \[
 U(j,l)\le Dm^{-B}(1+d/8)(1-15d/32)<Dm^{-B}.         \tag{E.short}
\]

If \(s>\eta m\), the recipe gives \(\sqrt{s}\ge Z\). The triangle fits
before \(N\), so \(s\log2\le m\log9\) and \(s<16m/5\). Also
\(P\le m/20\). Thus \(J_s+P>9m/10\) implies \(J_s>17m/20\), and
(E.passage) gives \(T_s-s/2>m/10-2\ge m/20\). The binomial tail implies
\[
 \Pr(J_s+P>9m/10)\le e^{-m/640}.                    \tag{E.terminal-tail}
\] On the complementary event all sampled states are before \(N\), and
the remaining distance is at least \(m/10\). Discard factors before
\(J_s\), use (E.postexit), and then the later-layer bound. On the
exceptional event use one. Since \(D\ge1\), \[
 \frac{U(j,l)}{Dm^{-B}}
 \le10^B\mathbb E[\text{post-exit auxiliary product}]
                    +m^Be^{-m/640}\le\frac14+\frac14<1.         \tag{E.long}
\] For the second term, \(\log m\le\sqrt m\) and \(m\ge(2560(B+1))^2\)
give \(m^Be^{-m/640}\le e^{-m/1280}\le1/4\). On the good event, every
factor of the auxiliary product is before column \(N\) and agrees with
the original product. On the exceptional event, the bound uses \(U\le1\)
and its probability in (E.terminal-tail).

This proves \(D_m=D_{m-1}\) for \(m\ge M\). For \(m<M\), \(U\le1\) gives
\(D_m\le M^B\). Hence \(U(0,0)\le M^B\max(N,1)^{-B}\). Since
\(\lfloor n/2\rfloor\ge n/3\) for \(n\ge2\), (E.primitive) follows with
\(C_B^{\rm loc}=(3M)^B\). This also completes the odd-length case.
\(\square\)

\subsubsection{E.8. Size of the
coefficient}\label{e.8.-size-of-the-coefficient}

For \(B=6409\), the scalar definitions give \[
 K<2^{173},\quad R<2^{175},\quad A<2^{25646},\quad
 \delta^{-1}<2^{25640},\quad H+3<2^{77000}.
\] Writing \(w_i=v_i+1\), we have \(w_{i+1}\le(H+3)w_i^4\) and
\(w_0<2^{174}\). Therefore \[
 \log_2 w_R<(174+77000/3)4^R<2^{15}4^R,\qquad
 \log_2(P+1)<2^{16}4^R.
\] Also \(Z<2^{51293}(P+1)^2\), \(\eta^{-1}<2^{175}\), and
\(M<2^{102862}(P+1)^4\). The deliberately loose last prefactor bounds
every entry in (E.recipe). It follows that \[
 \log_2 M<2^{19}4^R,\quad
 \log_2 C_{6409}^{\rm loc}<2^{33}4^R,\quad
 \log_2\log_2 C_{6409}^{\rm loc}<33+2R<2^{176}.       \tag{E.local-size}
\]

For comparison, write the coefficient in {[}3{]} as
\(C_{\rm primitive}^{\rm Maz}\). Its finite recipe is \[
 B_0=6409,\quad E_0=2^{170},\quad L_0=2^{80},\quad
 T_0=10B_0\,2^{3E_0},\quad
 R_0=2^{E_0}(T_0+3\cdot8195+1)+1,
\] \[
 p_0=T_0,\quad p_{i+1}=p_i+10\cdot8^{32768}(p_i+1)^3+1+T_0,
 \quad P_{\max}=p_{R_0-1},\quad P'=P_{\max}+1,\quad S_0=2^{34}P'.
                                                               \tag{M.primitiveiteration}
\] Set \[
 T_1=(128B_0\,2^{3E_0})^2+2,\quad
 T_2=\max\{2(T_1+L_0^2+1)+4,\ 2^{8192B_0\,2^{3E_0}},\ 2\},
\] \[
 T_{3,s}=2+P'+P_{\max}^{10}
 +(8^{32768}(1+P_{\max})^3)^3+(100S_0)^2,
\] \[
 T_{3,t}=(2^{38}B_0)^2+2^{38}(P'+65),\quad
 T_* =\max\{T_1,T_2,1,T_{3,s},T_{3,t}\},\quad
 C_{\rm primitive}^{\rm Maz}=(32B_0T_*)^{B_0}.        \tag{E.mazur-coefficient}
\] This is the coefficient recipe in {[}3{]}, used for the numerical
comparison below. Put \(r=R_0-1\). Then \(r>2^{4E_0}\), \(p_0\ge2\), and
\(p_{i+1}\ge p_i^3\), so \(p_r\ge2^{3^r}\). The coefficient is at least
\(p_r\) through its \(P_{\max}^{10}\) term. With
\(L_3(x)=\log_2\log_2\log_2 x\), we obtain \[
 L_3(C_{6409}^{\rm loc})<176,
 \qquad L_3(C_{\rm primitive}^{\rm Maz})>2^{172},
 \qquad C_{6409}^{\rm loc}<C_{\rm primitive}^{\rm Maz}.          \tag{E.coefficientcomparison}
\] The comparison follows from the defining recurrences and their growth
bounds, without expansion of the resulting integers.

\subsubsection{E.9. Mixing exponents and coefficient
dependence}\label{e.9.-mixing-exponents-and-coefficient-dependence}

For a primitive input of order \(\beta\), the two leading powers of the
fixed-width conversion are \[
 a_\beta(v)=\beta-2-\tfrac12(\log2)v^2,\qquad
 q(v)-1=v\log2-1.                                  \tag{E.budget}
\] For \(\beta>A_*+2\), both exceed \(A_*\) precisely on the
intersection of \([80,679/5]\) with
\(((A_*+1)/\log2,\allowbreak\sqrt{2(\beta-2-A_*)/\log2})\). For \(\beta\le A_*+2\),
the intersection is empty. At width 80 the smallest integral \(\beta\)
making both exceed six is \[
 \beta\ge2227.                                     \tag{E.floor}
\] At \(\beta=2227\), the smaller power is about 6.929. The order-92
seed estimate and geometric level contraction use the stronger choice
\(\beta=6409\): the rational width \(6749/50\) gives both powers
strictly above \(2314/25\), as in (M.exponentguards). Thus the entire
Section 6 envelope and order-92 seed estimate use the new coefficient
without a change of exponent.

Lower-bound guards and quantitative sensitivity have different roles.
For any valid primitive coefficient \(C\ge1\), the adapter
\(C_6(C)=2C20^{6409}+2\) satisfies \(C_6(C)>2^{27700}\), enough for
(B.coefficientscope), \(S_{92}<C_6\), and the small-level mixing bound.
It remains strictly increasing in \(C\). In particular \[
 F_b(C)=2^{467}b16^b(C_6(C)+1),\qquad
 V_C(n)=2^{\lceil\log_2F_b(C)\rceil}T_3(n,\lambda)
\] are coefficient-dependent, and the envelope decreases when \(C\)
decreases. The factor \(20^{6409}\) does not erase a decrease of \(C\).
The coefficient comparison can therefore improve certified formulas;
Appendix B traces this dependence through startup, allocation, and the
density formula. The clock threshold remains \(c_0\).

\subsection{Formalization and computational
data}\label{formalization_data}

\subsubsection{Scope of the Lean
formalization}\label{scope-of-the-lean-formalization}

A companion Lean 4 development supplies eighteen selected statements.
The main convergence theorem gives one positive lower natural-density
constant for every clock strictly above the threshold; the fixed-target
theorem gives one such constant for each positive target not divisible
by three. These are existence statements: the formal release does not
claim the complete optimized density formulas of this paper.

The selected results have the following scope.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Result family
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Formalized conclusion
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Collatz convergence to one & Common-clock positive lower density, the
rational clock specialization, and selected depth-eleven second-moment
and fractional bounds. \\
Fixed-target hitting & Positive lower density for every positive target
not divisible by three, the exact target criterion, and corresponding
depth-eleven bounds. \\
Corollaries & A positive individual-root consequence and
vanishing-clock-loss statements for convergence to one and for each
admissible target. \\
Concentration profiles & Exact finite fan allocation and its hinge dual,
each real-moment lower bound, and profile-density bounds at an
existential positive paid level. \\
Reference entropy & Increment bounds, a finite monotone limit with an
explicit tail, and zero normalized growth, including the positive-index
normalized infimum. \\
\end{longtable}
}

The primitive Fourier-decay argument of Appendix E is proved within the
formal development, including its all-order coefficient recipe and the
order-6409 specialization used in Section 6. The selected proof
dependencies do not assume Mazur's numerical primitive-decay theorem.
Adapted probability and word constructions retain their original
attribution and license notices. The coefficient-size estimate, its
comparison with the historical coefficient, and the resulting
optimized-density comparisons remain paper proofs. The other
divergence-rate results, the Rényi-order right limit, complementary
capacity, deeper tables, full optimization, and amplified root families
are outside the selected Lean release.

The additional results in Section 12 are also outside that release: the
coupled seed schedule, persistent-root prefix score, radius-four
terminal family, conditional depth-sixteen certificates, factored and
joint counting formulas, and fresh-source injection. Their exact finite
checks support the written proofs; they do not constitute Lean or
registry verification of the stronger constants.

\subsubsection{Source record and Palomar
registration}\label{source-record-and-palomar-registration}

The companion development defines the ordinary Collatz map, logarithmic
hitting sets, and lower natural density directly. Its theorem map
records the correspondence with this paper, and its dependencies are
pinned to specified Lean and Mathlib versions. The eighteen selected
statements have passed local compilation and axiom audits.

The formal artifact and any \href{https://palomar-registry.org/}{Palomar
registry} record concern the selected statements and their pinned source
revision. This revised source draft makes no registry-verification claim
for the new Section 12 bounds. The scope table above describes the
companion development; the manuscript proofs stand independently of
registration.

\subsubsection{Computational data and
reproducibility}\label{computational-data-and-reproducibility}

The finite certificates are specified by the recurrences, pseudocode,
and integer inequalities in Section 9 and the appendices. The
reference-density tables use exact integer arithmetic, upward rounding,
and explicit positive-tail bounds. The depth-sixteen cyclic calculation
covers all \(3^{16}=43{,}046{,}721\) residues. Fractional-moment bounds
use integer square roots, and entropy values use rational logarithm
enclosures. Section 9 specifies the transfer recurrences and certificate
inequalities. The supplementary computations also include scalar
comparisons, root-trajectory certificates, and residue-counting
calculations used in the explicit bounds; these broader paper
computations should be distinguished from the selected formal proof
package.

Section 12 additionally uses two supplementary exact histogram records:
the \href{anc/profile_envelope_depth16_2026_09_27.json}{unconditional
depth-sixteen envelope} (SHA-256
\texttt{\seqsplit{39440f290eba119bfb0549588bf77e598c48257b66460b41cdb7ce210efe939d}})
and the \href{anc/conditional_profile_depth16_2026_09_28.json}{three
conditional histograms} (SHA-256
\texttt{\seqsplit{0622b7e5390741e0c3ec287768d7cc6f947951a0bd9472260012bb018be5aa4e}}).
Counts and scaled sums reconstruct the mean-one laws and their rational
moment enclosures. The native recurrence agrees with the retained
full-array hashes at every depth through sixteen. This is a reproducible
finite calculation, not a second independent derivation of that
recurrence or a formal proof of the complete optimization.

\subsubsection{Use of AI-assisted tools}\label{use-of-ai-assisted-tools}

AI-assisted tools were used in manuscript preparation, Lean proof
development, code preparation, and editorial revision.

\subsection{References}\label{references}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  Terence Tao, \emph{Almost all orbits of the Collatz map attain almost
  bounded values}, Forum of Mathematics, Pi 10 (2022), e12.
  \href{https://arxiv.org/abs/1909.03562v7}{Corrected author preprint,
  v7}, 16 July 2026.
\item
  Terence Tao, \emph{Equidistribution of Syracuse random variables and
  density of Collatz preimages}, 25 January 2020.
  \href{https://terrytao.wordpress.com/2020/01/25/equidistribution-of-syracuse-random-variables-and-density-of-collatz-preimages/}{Author's
  exposition}.
\item
  L. Mazur, \emph{Explicit Positive-Density Collatz Convergence in
  Logarithmic Time}, manuscript v2.1, 6 September 2026.
  \href{https://www.proofatlas.ai/formalizations/positive-density-log-time-collatz/}{Manuscript
  and supplementary material}.
\item
  L. Mazur, \emph{Positive Lower Density of Collatz Predecessors},
  manuscript v1.0, 6 September 2026.
  \href{https://www.proofatlas.ai/formalizations/positive-lower-density-collatz-predecessors/}{Manuscript
  and theorem statements}.
\item
  Alex Kontorovich and Jeffrey C. Lagarias, \emph{Stochastic Models for
  the \(3x+1\) and \(5x+1\) Problems}, in Jeffrey C. Lagarias (ed.),
  \emph{The Ultimate Challenge: The \(3x+1\) Problem}, American
  Mathematical Society, 2010, pp.~131--188.
  \href{https://arxiv.org/abs/0910.1944}{Author preprint}.
\item
  Ilia Krasikov and Jeffrey C. Lagarias, \emph{Bounds for the \(3x+1\)
  Problem using Difference Inequalities}, Acta Arithmetica 109 (2003),
  237--258. \href{https://arxiv.org/abs/math/0205002}{Author preprint};
  \href{https://doi.org/10.4064/aa109-3-4}{published article}.
\item
  Idris Ali Shaik, \emph{Polylogarithmic Descent for Almost All Collatz
  Orbits in Natural Density}, preprint, 6 September 2026.
  \href{https://papers.ssrn.com/sol3/papers.cfm?abstract_id=7290240}{SSRN
  7290240},
  \href{https://doi.org/10.2139/ssrn.7290240}{doi:10.2139/ssrn.7290240}.
\item
  Idris Ali Shaik, \emph{Quantitative Endpoint Transport for the Collatz
  Map with a Natural-Density Descent Application}, preprint, 6 September
  2026.
  \href{https://papers.ssrn.com/sol3/papers.cfm?abstract_id=7341398}{SSRN
  7341398},
  \href{https://doi.org/10.2139/ssrn.7341398}{doi:10.2139/ssrn.7341398}.
\item
  Riho Terras, \emph{A stopping time problem on the positive integers},
  Acta Arithmetica 30 (1976), no. 3, 241--252.
  \href{https://doi.org/10.4064/aa-30-3-241-252}{doi:10.4064/aa-30-3-241-252}.
\item
  C. J. Everett, \emph{Iteration of the number-theoretic function
  \(f(2n)=n\), \(f(2n+1)=3n+2\)}, Advances in Mathematics 25 (1977), no.
  1, 42--45.
  \href{https://doi.org/10.1016/0001-8708(77)90087-1}{doi:10.1016/0001-8708(77)90087-1}.
\item
  Ivan Korec, \emph{A density estimate for the \(3x+1\) problem},
  Mathematica Slovaca 44 (1994), no. 1, 85--89.
  \href{https://dml.cz/handle/10338.dmlcz/133225}{DML-CZ article
  record}.
\item
  Jeffrey C. Lagarias, \emph{The \(3x+1\) problem and its
  generalizations}, American Mathematical Monthly 92 (1985), no. 1,
  3--23.
  \href{https://www.cecm.sfu.ca/organics/papers/lagarias/}{Author's
  article}.
\item
  Manuel Inselmann, \emph{An approximation of the Collatz map and a
  lower bound for the average total stopping time}, preprint (2024),
  arXiv:2402.03276. \href{https://arxiv.org/abs/2402.03276}{Author
  preprint}.
\end{enumerate}

\end{document}